\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,microtype}
\usepackage[a4paper,left=25mm,right=25mm,top=27mm,bottom=29mm,
  headheight=15pt,headsep=7.5mm,footskip=11mm]{geometry}
\usepackage{array,booktabs,fancyhdr,needspace,xcolor,tikz}
\usepackage[font=footnotesize,labelfont=bf,labelsep=period,skip=7pt]{caption}
\usetikzlibrary{arrows.meta,calc,patterns,positioning}
\usepackage[unicode,bookmarksopen,bookmarksnumbered,colorlinks]{hyperref}

\definecolor{navy}{HTML}{142E54}
\definecolor{slate}{HTML}{3C424A}
\newcommand{\papertitle}{Absence of Infinite and Macroscopic Cycles\\[-1pt]
  in Random Interchange on the Square Lattice}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\paperdate}{December 23, 2026}
\hypersetup{pdftitle={Absence of Infinite and Macroscopic Cycles in Random Interchange on the Square Lattice},
  pdfauthor={Kou Misaki},pdfsubject={Random interchange on the two-dimensional square lattice},
  linkcolor=navy,citecolor=navy,urlcolor=navy}
\numberwithin{equation}{section}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.30\linespacing}{0.50\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.8\linespacing\@plus0.20\linespacing}{0.32\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.55em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.2em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.15pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.55\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.22\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.55\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother

\newtheoremstyle{paper}{8pt plus 2pt}{5pt plus 1pt}{\itshape}{0pt}
  {\bfseries}{.}{0.5em}{\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}
\newtheoremstyle{paperremark}{6pt plus 2pt}{5pt plus 1pt}{\normalfont}{0pt}
  {\bfseries}{.}{0.5em}{\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{paperremark}
\newtheorem{remark}[theorem]{Remark}

\renewenvironment{abstract}{%
  \begin{list}{}{\setlength{\leftmargin}{9mm}\setlength{\rightmargin}{9mm}%
  \setlength{\topsep}{5pt}\setlength{\parsep}{0pt}}%
  \item\small\noindent\textbf{Abstract.}\enspace\ignorespaces
}{\end{list}}

\begin{document}
\thispagestyle{firstpage}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{15.2pt}{19pt}\selectfont\papertitle\par}
  \vspace{9pt}
  {\scshape\paperauthor\par}
  \vspace{2pt}
  {\small\itshape\affiliation\par}
  \vspace{2pt}
  {\footnotesize\color{slate}\paperdate\par}
\end{center}
\vspace{4pt}
\begin{abstract}
We prove that at every fixed positive time, the random interchange process (random stirring) on the two-dimensional square lattice $\mathbb Z^2$ with independent rate-one Poisson clocks on nearest-neighbor edges and unit cycle weight has only finite cycles almost surely. The infinite-volume permutation is constructed via almost-sure local stabilization along all integer torus side lengths, with finite-torus cycle-length tails converging to their infinite-volume limits at every fixed cutoff. Assuming a positive density of infinite cycles, annular path closing shows that the reciprocals of the dyadic strip-crossing conductances are summable, whereas bounds on geometrically stopped orbit displacements and on independently marked cycle arcs force the same conductances to grow at most linearly in the dyadic scale index, yielding a contradiction. On finite square tori of arbitrary diverging side length, it follows that for every fixed nonnegative time the fraction of vertices in cycles exceeding any diverging cutoff vanishes in mean and in probability. In particular, the largest cycle fraction (and hence every fixed ranked cycle fraction) converges to zero in probability, establishing the two-dimensional identity-start case of Conjecture 1(i) of Ioffe and T\'oth. The main theorems and the model construction are formally verified in Lean~4.
\end{abstract}

\tableofcontents

\Needspace{9\baselineskip}
\section{Introduction and main results}\label{sec:opening}

In random interchange, or random stirring, each unoriented edge carries an
independent rate-one Poisson clock. Each ring exchanges the labels at its
endpoints. This construction goes back to Harris's work on symmetric
exclusion~\cite[Sec.~2]{Harris}. Powers~\cite{Powers} studied the isotropic
Heisenberg model via a random walk on the permutation group.
T\'oth~\cite[Sec.~3, Theorem~2]{T93} expressed the partition function of
the spin-$1/2$ Heisenberg ferromagnet in terms of the cycles of random
stirring. We study the permutation itself, starting from the identity
and giving each cycle weight one.

We prove that on $\mathbb Z^2$ all cycles are almost surely finite at each
fixed positive time. This is the square-lattice case of Angel's conjecture
for recurrent graphs~\cite[Conjecture~9]{Angel} and the two-dimensional
part of T\'oth's conjecture as stated by Elboim and Sly~\cite[p.~1]{ES}.
On growing square tori we prove that the fraction of vertices in cycles
longer than any diverging cutoff vanishes in mean and in probability.
This implies the ranked-cycle conjecture of Ioffe and
T\'oth~\cite[Conjecture~1(i), Eq.~(10)]{IT}.

\Needspace{6\baselineskip}
\subsection{A fixed time and one repeated permutation}\label{sub:opening-1}

Fix a physical time $0<s<\infty$ for the unweighted nearest-neighbor random interchange process started from the identity permutation. To realize the finite-volume and infinite-volume permutations on a single probability space, Section~\ref{sec:clocks} subdivides $[0,s]$ into $M=\lceil 8s\rceil+1$ independent equal time layers under the product law $\mathbb P_s$, so that each layer has edge-activation probability at most $1/8$, finite active clusters, and immediate local stabilization. On this common sample space, let $\pi_{s,L}$ denote the resulting torus permutation acting on the centered representative square $\mathcal V_L$ of side $L+3$ and fixing the exterior $\mathcal V_L^c$, with induced law $\mathbb P_{s,L+3}$, and define $\pi_s x$ to be the eventual value of $\pi_{s,L}x$ as $L\to\infty$ (setting $\pi_s x=x$ if no eventual value exists).
For any map $\pi$, let $\ell_x(\pi)=\inf\{n\ge1:\pi^n x=x\}$, with $\inf\varnothing=\infty$; every iterate $\pi^n$ reuses the same sampled permutation $\pi$. We set
\[
 p_{s,L}(a)=\mathbb P_s(\ell_0(\pi_{s,L})>a),\qquad
 p_s(a)=\mathbb P_s(\ell_0(\pi_s)>a),
\]
for integers $L,a\in\mathbb N$ (including zero), and denote by $\theta(s)=\mathbb P_s(\ell_0(\pi_s)=\infty)$ the probability that the origin belongs to an infinite cycle.

Repeating the clock record with period $s$ gives the cyclic time random
walk of T\'oth~\cite[Eqs.~(4.4)--(4.6)]{T93} and
Angel~\cite[Proposition~7]{Angel}. The walk started at $x$ is at
$\pi_s^n x$ at time $ns$. Thus a return to $x$ at a positive multiple of
$s$ is exactly the event that $x$ lies in a finite cycle.

\Needspace{6\baselineskip}
\begin{theorem}[Finite cycles on the square lattice]\label{thm:main}
For each fixed real $s>0$, $\mathbb P_s$ is a probability measure and each coordinate $\omega\mapsto\pi_s x$ is measurable. Almost surely $\pi_s$ is bijective and
\[
 \forall x\in\mathbb Z^2\ \forall n\in\mathbb N\ \exists L_0\,
 \forall L\ge L_0,\qquad \pi_{s,L}^{\,n}x=\pi_s^{\,n}x .
\]
Taking first the volume limit along all integer side lengths at each fixed $a\in\mathbb N$ and then the cutoff limit $a\to\infty$ in the plane gives
\[
 \lim_{L\to\infty}p_{s,L}(a)=p_s(a),\qquad
 \lim_{a\to\infty}p_s(a)=\theta(s)=0.
\]
In measure form,
\[
 \mathbb P_s\{\ell_0(\pi_s)=\infty\}
 =\mathbb P_s\{\exists x\in\mathbb Z^2:\ell_x(\pi_s)=\infty\}=0.
\]
\end{theorem}
\begin{proof}
Fix $s>0$. Proposition~\ref{prop:construction} establishes that $\mathbb P_s$
is a probability measure, that every coordinate map $\omega\mapsto\pi_s x$ is
measurable, and that on a single full-measure event (depending on $s$) the
stabilized map $\pi_s$ is bijective and satisfies eventual agreement
$\pi_{s,L}^n x = \pi_s^n x$ for all $x\in\mathbb Z^2$ and $n\in\mathbb N$.
Proposition~\ref{prop:limits} derives both limits
$\lim_{L\to\infty}p_{s,L}(a)=p_s(a)$ (for every fixed $a\in\mathbb N$) and
$\lim_{a\to\infty}p_s(a)=\theta(s)$ without assuming absence of infinite
cycles, and reduces the entire conjunction to the scalar identity
$\theta(s)=0$. Finally, Proposition~\ref{prop:assembly} in
Section~\ref{sec:conclusion} assumes $\theta(s)>0$, constructs the three
incompatible estimates on a common dyadic conductance sequence and pair of
stopped moments, and concludes that $\theta(s)=0$, that
$\mathbb P_s\{\ell_0(\pi_s)=\infty\}=\mathbb P_s\{\exists x\in\mathbb Z^2:\ell_x(\pi_s)=\infty\}=0$,
and that $p_s(a)\to 0$ as $a\to\infty$.
\end{proof}

An immediate three-line consequence of the iterated limits in
Theorem~\ref{thm:main} excludes a macroscopic cycle passing through the
origin on finite tori.

\Needspace{6\baselineskip}
\begin{corollary}[A tagged vertex on the torus]\label{cor:macro}
For each fixed $s>0$ and every $\varepsilon>0$,
\[
 \lim_{L\to\infty}\mathbb P_{s,L+3}\{\ell_0>\varepsilon(L+3)^2\}=0 .
\]
\end{corollary}
\begin{proof}
Fix $s>0$, $\varepsilon>0$, and any $\delta>0$. By Theorem~\ref{thm:main},
$p_s(a)\to 0$ as $a\to\infty$, so we may pick an integer $a\ge 1$ with
$p_s(a)<\delta$. By the fixed-cutoff volume limit in Theorem~\ref{thm:main},
$p_{s,L}(a)\to p_s(a)<\delta$ as $L\to\infty$, hence there exists $L_1$ such
that $p_{s,L}(a)<\delta$ for all $L\ge L_1$. Moreover, since
$\varepsilon(L+3)^2\to\infty$, there exists $L_2$ such that
$\varepsilon(L+3)^2\ge a$ for all $L\ge L_2$. Whenever
$L\ge\max(L_1,L_2)$, the event $\{\ell_0(\pi_{s,L})>\varepsilon(L+3)^2\}$ is
contained in $\{\ell_0(\pi_{s,L})>a\}$, so
\[
 0 \le \mathbb P_{s,L+3}\{\ell_0>\varepsilon(L+3)^2\} \le p_{s,L}(a) < \delta.
\]
Since $\delta>0$ is arbitrary, the limit is zero.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,>=Stealth]
  \begin{scope}[shift={(0,0)}]
    \draw[slate!40,step=4mm,line width=0.25pt] (-24,-24) grid (24,24);
    \draw[slate,line width=0.7pt,dashed] (-20,-20) rectangle (20,20);
    \node[font=\scriptsize,slate,anchor=south east,fill=white,inner sep=1pt] at (19.6,20.4) {$\mathcal V_{L_2}$};
    \draw[navy,line width=0.9pt] (-15,-15) rectangle (15,15);
    \node[font=\scriptsize,navy,anchor=south east,fill=white,inner sep=1pt] at (14.6,15.4) {$\mathcal V_{L_0}$};
    \fill[navy!12,rounded corners=2pt] (-11,-11) rectangle (11,11);
    \draw[navy!55,line width=0.5pt,rounded corners=2pt] (-11,-11) rectangle (11,11);
    \draw[black!60,line width=0.55pt,densely dotted] (-7.5,-7.5) rectangle (7.5,7.5);
    \node[font=\scriptsize,black!75,anchor=south east,fill=navy!12,inner sep=0.8pt] at (7.1,7.8) {$\mathcal V_{L_1}$};
    \fill[black] (0,0) circle (0.95mm);
    \node[font=\scriptsize,anchor=north east,fill=navy!12,inner sep=1pt] at (-0.8,-0.8) {$x$};
    \draw[navy,line width=0.85pt,->] (0,0) -- (4,0) -- (4,4) -- (-4,4) -- (-4,-4) -- (0,-4);
    \fill[navy] (0,-4) circle (0.85mm);
    \node[font=\scriptsize,navy,anchor=west,fill=navy!12,inner sep=1pt] at (1.2,-4.0) {$\pi_s^n x$};
    \node[font=\footnotesize,align=center] at (0,-29)
      {(a) Coupled centered tori $\mathcal V_L$:\\[-1pt]
       $\pi_{s,L}^n x = \pi_s^n x$ for all $L\ge L_0(\omega,x,n)$};
  \end{scope}

  \begin{scope}[shift={(76,0)}]
    \draw[->,black,line width=0.7pt] (-24,-18) -- (28,-18) node[right,font=\scriptsize] {$L$ (side $L+3$)};
    \draw[->,black,line width=0.7pt] (-24,-18) -- (-24,20) node[above,font=\scriptsize] {cutoff $a$};
    \foreach \y/\lbl in {-8/a_1, 2/a_2, 12/a_3}{
      \draw[slate!55,line width=0.5pt] (-24,\y) -- (22,\y);
      \node[left,font=\scriptsize,slate] at (-24.5,\y) {$\lbl$};
      \draw[->,navy,line width=0.65pt] (-14,\y) -- (19,\y);
    }
    \draw[black,line width=0.95pt] (22,-18) -- (22,19);
    \node[font=\scriptsize,above] at (22,19) {$L=\infty$};
    \draw[->,navy,line width=1.0pt] (22,-8) -- (22,16.5);
    \node[font=\scriptsize,navy,right,align=left] at (23,6) {$p_s(a)\to\theta(s)=0$\\[-1pt]as $a\to\infty$};
    \draw[black,line width=0.8pt,dashed] (-22,-16.5) .. controls (-8,-14) and (1,-6) .. (7,2) .. controls (11,7.33) and (14.5,12.5) .. (18,17);
    \node[font=\scriptsize,black,anchor=south east] at (15.5,14.5) {$a_L\to\infty$};
    \fill[navy] (7,2) circle (0.9mm);
    \draw[slate,densely dotted,line width=0.55pt] (7,2) -- (7,-18);
    \node[font=\scriptsize,below,slate] at (7,-18) {$L_2$};
    \node[font=\footnotesize,align=center] at (2,-29)
      {(b) Limit order: $L\to\infty$ at fixed $a$,\\[-1pt]
       then $a\to\infty$ (bounding any $a_L\to\infty$)};
  \end{scope}
\end{tikzpicture}
\caption{Coupled stabilization and limit order. (a) On the full-measure event
of regular samples $\omega$, for each site $x$ and iterate $n$, the finitely
many layer traps encountered during the first $n$ iterations from $x$ lie
strictly inside $\mathcal V_{L_0}$ for $L\ge L_0$, so
$\pi_{s,L}^n x=\pi_s^n x$ for all $L\ge L_0$. (b) Taking $L\to\infty$ first
through all integer sides at each fixed cutoff $a$ yields
$p_{s,L}(a)\to p_s(a)$, and letting $a\to\infty$ gives $\theta(s)=0$. For any
diverging sequence $a_L\to\infty$ (illustrated by a monotone curve), at each
fixed cutoff $a$ one has $a_L\ge a$ and hence $p_{s,L}(a_L)\le p_{s,L}(a)$
eventually (for $L\ge L_2$ at $a=a_2$); taking $\limsup_{L\to\infty}$ and then
$a\to\infty$ proves $p_{s,L}(a_L)\to 0$.}\label{fig:coupling}
\end{figure}

\Needspace{6\baselineskip}
\subsection{Ranked cycles and total mass}\label{sub:opening-2}

Denote by $\mathcal V_L$ the set of torus representatives and by $N_L=(L+3)^2$ its cardinality. Listing the lengths of the distinct torus cycles of $\pi_{s,L}$ in nonincreasing order (retaining ties), we write $b_{L,i}$ for the length at rank $i\ge 1$, set $b_{L,0}=0$, pad the list with zeros, and define
\[
 P_{L,i}=b_{L,i}/N_L,\qquad
 H_L(a)=N_L^{-1}\sum_{x\in \mathcal V_L}\mathbf1_{\{\ell_x(\pi_{s,L})>a\}}.
\]
At each fixed $s\ge0$, Theorem~\ref{thm:mass} shows that $H_L(a_L)$ converges to zero in mean and in probability for every diverging sequence $a_L\to\infty$. Consequently, for every $i\ge1$ and every $\varepsilon>0$,
\[
 \mathbb P_{s,L+3}(P_{L,i}\ge\varepsilon)\longrightarrow0,
\]
which Theorem~\ref{thm:ranks} establishes as the two-dimensional case of Ioffe and T\'oth~\cite[Sec.~1.6, Conjecture~1(i), Eq.~(10)]{IT} for stirring started from the identity, while Theorem~\ref{thm:model} verifies the model construction and normalization independently of the absence argument.

The ranking and zero padding follow Ioffe and T\'oth~\cite[Sec.~1.2]{IT}.
Counting a cycle once for each of its vertices, as in
T\'oth~\cite[Eq.~(3.13)]{T93}, gives
$H_L(a)=\sum_{i:\,b_{L,i}>a}P_{L,i}$.
On finite graphs, Alon and Kozma~\cite{AK} gave a character expansion
for the number of cycles of each length and a spectral formula for the
probability that a single cycle fills the graph, here $P_{L,1}=1$.

Goldschmidt, Ueltschi and Windridge~\cite[Eqs.~(4.20)--(4.21)]{GUW}
distinguish long cycles from macroscopic ones by taking the volume
$\liminf$ at a fixed length cutoff or a fixed positive fraction of the
volume, respectively, before removing the cutoff. Our bound also covers
intermediate scales such as $a_L=\lfloor\sqrt{N_L}\rfloor$.

The initial condition matters for the ranked lengths. On the same tori,
Ioffe and T\'oth~\cite[Secs.~1.3--1.5]{IT} start with a uniform
permutation and rescale time to obtain a stationary split-and-merge
limit with Poisson--Dirichlet marginals of parameter one. On the complete
graph, Schramm~\cite{Schramm} obtained the same limiting distribution
starting from the identity after $\lceil cn\rceil$ independent uniform
transpositions on $n$ vertices, for fixed $c>1/2$, with lengths normalized
by the size of the largest component of the transposition graph.

Notice that Corollary~\ref{cor:macro} controls only the cycle containing a
single tagged vertex, whereas Theorems~\ref{thm:mass} and~\ref{thm:ranks}
control the entire finite-torus cycle partition simultaneously. Passing from
the tagged vertex to all ranked lengths uses translation invariance of the
finite-torus permutation law (proved via conjugacy of ordered edge words,
without assuming pathwise translation equivariance of the tie-breaking rule)
together with the expectation identity $\mathbb E_s H_L(a)=p_{s,L}(a)$.
Table~\ref{tab:targets} summarizes the four main theorems of the paper,
each independently verified in Lean~4.36.0 (Appendix~\ref{sec:verification}).

\begin{table}[htbp]
\centering
\caption{Summary of the four formally verified theorems and their quantifier
scopes. Throughout, $L\in\mathbb N$ runs over all integer side lengths $L+3$,
and the full-measure event in Theorem~\ref{thm:main} may depend on $s$.}\label{tab:targets}
\footnotesize
\begin{tabular}{@{}llll@{}}
\toprule
Result & Time range & Core statement & Section \\
\midrule
Theorem~\ref{thm:main} & Fixed $s>0$ & Stabilization, bijectivity, $\lim_L p_{s,L}(a)=p_s(a)\to\theta(s)=0$, & \ref{sec:opening}, \ref{sec:conclusion} \\
 & & and $\mathbb P_s\{\exists x\in\mathbb Z^2:\ell_x(\pi_s)=\infty\}=0$ & \\
Theorem~\ref{thm:model} & $s\in\mathbb R$, $s=0$, $s>0$ & Simple torus graph, cycle partition, measurability, $\pi_{0,L}=\mathrm{id}$ a.s., & \ref{sec:clocks} \\
 & & exact Poisson word law, stabilization, and both limits & \\
Theorem~\ref{thm:mass} & Fixed $s\ge 0$ & For every $a_L\to\infty$, $H_L(a_L)\to 0$ in $L^1(\mathbb P_s)$ and in probability & \ref{sec:publication} \\
Theorem~\ref{thm:ranks} & Fixed $s\ge 0$ & For every $i\ge 1$ and $\varepsilon>0$, $\mathbb P_{s,L+3}(P_{L,i}\ge\varepsilon)\to 0$ & \ref{sec:publication} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Previous bounds for random interchange.}
The edges that ring by time $s$ form independent bond percolation with
parameter $1-e^{-s}$. Each cycle stays in one component, so subcritical
percolation rules out infinite cycles~\cite[Theorem~2]{Angel}.
For sufficiently small $s$, Goldschmidt, Ueltschi and
Windridge~\cite[Theorem~6.1]{GUW} give an exponential bound on the
cycle length, uniform over finite graphs of bounded degree.
On $\mathbb Z^d$, $d\ge2$, M\"uhlbacher~\cite[Corollary~2.2]{Muehlbacher}
found an interval of times for which these edges percolate but the cycle
length at the origin still has an exponential tail. Betz, Klippel and
Kraft~\cite[Theorem~1.2]{BKK} gave a quantitative criterion separating
link percolation from loop percolation in their finite-volume exhaustion.
In dimensions $d\ge5$, Elboim and Sly~\cite[Theorem~1]{ES} proved that
infinite cycles occur almost surely at sufficiently large fixed times.

\paragraph{Cycle weights.}
At zero field T\'oth's representation~\cite[Eqs.~(3.8) and~(4.1)]{T93} gives each
permutation the extra factor $2^{\#\mathrm{cycles}}$ before
normalization~\cite[Eq.~(11)]{IT}. In Ueltschi's loop
model~\cite{Ueltschi}, interchange uses only crosses ($u=1$) and has
loop weight one. The two-dimensional power-law upper bound of Benassi,
Fr\"ohlich and Ueltschi~\cite[Theorem~3.1]{BFU} concerns the probability
that two sites belong to the same loop for integer loop weights at least
two. The weight-one case lies outside that theorem.

\paragraph{Scope of the results.}
Our plane result holds at each fixed $s>0$ without a restriction on its
size. We obtain no decay rate for the tail of $\ell_0(\pi_s)$ or bound on
its mean in general. We make no assertion about a common full-measure
event for all real times, rates of convergence in $L$, almost-sure
convergence of the ranks along all volumes, higher dimensions or the
cycle-weighted ferromagnet.

\Needspace{6\baselineskip}
\subsection{Strategy of the proof and guide to the paper}\label{sub:opening-strategy}

The contradiction ruling out $\theta(s)>0$ for a fixed $s>0$ rests on deriving
two incompatible estimates for the same dyadic conductance sequence $K_i$:
closing long trajectories into finite orbits forces summability of $K_i^{-1}$,
whereas combining a fast-crossing bound on stopped displacements with the
variation of an independent site-marking density forces $K_i$ to grow at most
linearly in $i$. Section~\ref{sec:conclusion} places these bounds on a common
sequence to obtain a contradiction. Table~\ref{tab:notation} gathers the
principal global symbols used throughout the proof.

\begin{table}[htbp]
\centering
\caption{Principal global notation shared across the proof.}\label{tab:notation}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Meaning & Introduced \\
\midrule
$s,\ M,\ \lambda$ & Fixed time, layer count $M=\lceil 8s\rceil+1$, layer rate $\lambda=\max(s/M,0)$ & Sec.~\ref{sec:clocks} \\
$\mathbb P_s,\ \mathbb E_s$ & Product law of clock layers on $E=\mathbb Z^2\times\{0,1\}$ and its expectation & Sec.~\ref{sec:clocks} \\
$\mathcal V_L,\ E_L,\ N_L$ & Centered torus vertices of side $L+3$, bonds, and volume $N_L=(L+3)^2$ & Sec.~\ref{sec:clocks} \\
$\pi_{s,L},\ \pi_s$ & Torus permutation (fixing $\mathcal V_L^c$) and stabilized plane bijection & Sec.~\ref{sec:clocks} \\
$\ell_x(\pi),\ p_{s,L}(a),\ p_s(a)$ & First return time $\inf\{n\ge 1:\pi^n x=x\}$ and tail probabilities at $0$ & Sec.~\ref{sec:opening} \\
$H_L(a),\ P_{L,i}$ & Fraction of torus sites with $\ell_x>a$ and $i$-th largest cycle fraction & Sec.~\ref{sec:opening} \\
$X_n,\ m_k(n),\ M_k(t)$ & Orbit $\pi_s^n 0$, stopped $2k$-th moment, and geometric-time average & Sec.~\ref{sec:profiles} \\
$D(t),\ B(t),\ U_j$ & Normalized second moment $M_1(t)/t$, fourth-moment bound $1+\sqrt{M_2(t)}/t$, & Sec.~\ref{sec:profiles} \\
 & and least upper bound $U_j$ of $\{1\}\cup\{1+D(t):1\le t\le 2^j\}$ & \\
$h_n,\ K(n),\ K_i$ & Mean directed strip crossing flux per site, conductance $nh_n$, and $K(2^i)$ & Sec.~\ref{sec:profiles} \\
$f(n,l),\ F_i(l)$ & Fast-crossing flux (at most $l$ period returns) and $2^i f(2^i,l)$ & Sec.~\ref{sec:profiles} \\
$\mathbb J_t,\ \mathbb E_t$ & Joint product law of clocks and independent site marks of density $1/t$ & Sec.~\ref{sec:marks} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{1. Construction, exact finite-torus law, and common observables (Sections~\ref{sec:clocks}--\ref{sec:profiles}).}
Subdividing $[0,s]$ into $M=\lceil 8s\rceil+1$ equal layers reduces each
single-layer edge-activation probability to $1-e^{-\lambda}\le\lambda\le 1/8$.
A Peierls union bound over simple edge supports of size $n$ (at most $4^n$
candidates) yields a radius-$n$ active-edge trap around any site with failure
probability at most $2^{-n}$ (Lemma~\ref{lem:trap}). Hence every layer
decomposes almost surely into finite active components, making each layer
stabilize as $L\to\infty$ and yielding the measurable plane bijection $\pi_s$
along with exact finite-torus Poisson word probabilities
$e^{-|E_L|s}s^{|w|}/|w|!$ (Propositions~\ref{prop:words}--\ref{prop:limits}).

To compare geometric crossings with orbit displacement, Section~\ref{sec:profiles}
introduces two objects on the same probability space:
\begin{itemize}
\item the \emph{dyadic conductance sequence} $K_i = 2^i h_{2^i}$, where $h_n$
  is the mean number of directed trace departures from a site that cross a
  strip of width $n$ without returning to the departure wall, together with
  its fast counterpart $F_i(l)=2^i f(2^i,l)$ requiring at most $l$ returns
  to time zero;
\item the \emph{geometrically smoothed stopped moments}
  $D(t) = t^{-1}\sum_{i\ge 0} t^{-1}(1-t^{-1})^i m_1(i+1)$ and
  $B(t) = 1 + t^{-1}\sqrt{M_2(t)}$, with least upper envelope
  $U_j = \sup(\{1\}\cup\{1+D(t):1\le t\le 2^j\})$.
\end{itemize}
All three main pillars of the contradiction, denoted $\mathsf R$ (summable
resistance), $\mathsf S$ (speed bound), and $\mathsf V$ (marked variation),
are stated in Section~\ref{sec:profiles} for this single triple $(K,D,B)$.

\paragraph{2. Adaptive readers and divergence of conductance (Sections~\ref{sec:readers}--\ref{sec:orbits}).}
Trace crossings do not arise from independent edge sets, because different
trajectories can inspect the same Poisson clock. Section~\ref{sec:readers}
establishes two general inequalities on a finite product space: a log-moment
and variance bound with factor~$16$ for adaptive readers in which every
coordinate is inspected by at most two readers (Theorem~\ref{thm:readers},
proved via an explicit two-density refreshment ledger), and a three-group
orientation inequality $4P(Z=1)P(Z=-1)\le\operatorname{Var}Z\le 9P(Z=0)$ for
closed routing circuits with at least three starts and the pivotal switching
property (Lemma~\ref{lem:orientation}). Refining time on a finite edge frame
transfers the reader moment and variance bounds to Poisson clock records in
Section~\ref{sec:readers} (Propositions~\ref{prop:mesh} and~\ref{prop:passages}),
while the orientation inequality enters the finite-edge resampling argument
of Section~\ref{sec:orbits}.

Under the contradiction hypothesis $\theta(s)>0$, Section~\ref{sec:orbits}
rules out any finite positive number of infinite orbits by combining a
local-insertion null-preservation lemma (Lemma~\ref{lem:separate}) with the
three-group orientation inequality applied to finite-edge resampling
(Lemma~\ref{lem:exterior}, Proposition~\ref{prop:many}). Infinitely many
distinct infinite orbits force the first-exit conductance $K(n)$ to diverge
as $n\to\infty$ (Proposition~\ref{prop:growing}), which in turn guarantees
abundant \emph{good dyadic scales} where $h_m$ varies by at most a fixed
factor across nearby scales (Lemma~\ref{lem:good}).

\paragraph{3. Local clock surgery, hidden-contact repair, and joining crossings (Sections~\ref{sec:switches}--\ref{sec:strips}).}
To manipulate trajectories quantitatively, we partition a finite domain $D$
into coarse clock rooms and analyze what happens when two arriving
trajectories are rerouted onto each other's continuations. At a retained
visible pivot, the canonical pivot and the exchanged path decomposition are
recoverable, and the corresponding clock events satisfy a uniform mass
comparison (Sections~\ref{sec:switches}--\ref{sec:renewal}, using
time-layer stretching to create gaps and an adaptive survey of the room
layout). In the absence of a retained visible pivot, the geometric hypotheses
supply a surviving \emph{hidden contact}, and Section~\ref{sec:repair}
performs a connected region repair that produces a recoverable output anchor,
while an exponential boundary penalty controls the number of possible repair
shapes rooted at that anchor. This yields a scale-independent two-route
switching inequality (Theorem~\ref{thm:switch}).

Combining switching with passage concentration lets us glue crossings of
overlapping rectangles into crossings of fixed aspect ratio
(Section~\ref{sec:tubes}), and then iterate ordered turns along explicit
finite sequences of bars (Section~\ref{sec:strips}): a 36-strip itinerary
producing a central rim together with a rim in each of an outer prefix and
suffix (Theorem~\ref{thm:coils}), and a 27-bar narrow corridor connecting two
widely separated windows (Theorem~\ref{thm:rods}).

\paragraph{4. Branch~1: Annular closing forces $\sum_i K_i^{-1}<\infty$ (Section~\ref{sec:closing}).}
Eventually on the selected good scales $G_{6,v}(i)$, Theorem~\ref{thm:coils}
bounds the expected number of winding passages below by a positive multiple of
$K_i$. Two exchange comparisons on a common survey decomposition relate the
arm probabilities across $14$ dyadic steps by
$q_{i+14}\le L+F^2 K_i(q_i-q_{i+14})$ (Proposition~\ref{prop:annulus}). Under
$\theta(s)>0$, choosing $L\le\theta(s)/2\le q_{i+14}/2$ absorbs the error and
gives $\frac12 q_{i+14}\le C K_i(q_i-q_{i+14})$ (Theorem~\ref{thm:closing}).
Telescoping over good scales and interpolating across gaps yields the
resistance condition $\mathsf R$: $K_i>0$ for all $i$ and
$\sum_{i=0}^\infty K_i^{-1}<\infty$ (Theorem~\ref{thm:resistance}).

\paragraph{5. Branch~2: Fast crossings control stopped displacement (Sections~\ref{sec:fast}--\ref{sec:speed}).}
Using the 27-bar narrow corridor (Theorem~\ref{thm:rods}) together with
simultaneous trace-length control and a tracked-witness visible exchange,
Section~\ref{sec:fast} builds a short connection between two distant windows
(Proposition~\ref{prop:internal}). Section~\ref{sec:bridge} translates this
short connection across placements to compare fast crossings at scale $i$
with crossings at a smaller intermediate scale (Theorem~\ref{thm:bridge}).
Summability $\sum_i K_i^{-1}<\infty$ from Branch~1 allows selecting an
intermediate scale with tiny flux ratio, yielding a fourth-power bound on
fast crossings (Proposition~\ref{prop:rapid}). Converting spatial escape
into fast crossings (Lemma~\ref{lem:escape}) and controlling slow departures
by pair counts (Lemma~\ref{lem:pairs}) yields the speed condition
$\mathsf S$ of~\eqref{eq:speed}: $K_i\le C U_j$ for $2i\le j$ and
$B(t)\le C U_j$ for $2^j\le t\le 2^{j+1}$ (Theorem~\ref{thm:speed}).

\paragraph{6. Branch~3: Independent site marking controls $t D'(t)$ (Sections~\ref{sec:marks}--\ref{sec:bands}).}
Introduce independent Bernoulli site marks of density $p=1/t$ on $\mathbb Z^2$,
with $q=1-p$. With unavailable displacements set to zero, Section~\ref{sec:marks}
identifies $D(t)=\mathbb E_t|f_1(0)|^2$ (the squared forward displacement from
a marked origin) and the two-sided derivative identity
$\mathbb E_t\langle a_0(0),f_0(0)\rangle=-\frac{qt^2}{2}D'(t)$ connecting the
backward and forward marked displacements at an unmarked origin
(Proposition~\ref{prop:score}). For $t\ge 2$, controlling $|t D'(t)|$ in terms of
$B(t)$ reduces to finding a spatial window supporting affordable two-site
reconnection exchanges and occupation control (Proposition~\ref{prop:slope}).

Constructing those exchanges requires three-port rerouting: transposing
precisely two departures inside a square domain while preserving prescribed
exterior reports and controlling permitted refinements. Section~\ref{sec:access}
builds the conditional exchange for the derivative test itself
(Theorem~\ref{thm:access}), while Sections~\ref{sec:uniform}--\ref{sec:levels}
construct a \emph{scale-uniform} three-port exchange (at uniform capacity $1030$,
using at most $8\cdot 64+1=513$ auxiliary channels in addition to the two
distinguished channels) that carries a family of at most $64$ disjoint
prescribed paths through three surgeries and integrates over all upper level
sets (Theorems~\ref{thm:uniform} and~\ref{thm:paid}). Section~\ref{sec:occupation}
runs a 63-step rank contraction (using third moments from multiplicity-two
readers) to bound closed and open tile occupations
(Theorem~\ref{thm:contract}). Finally, Section~\ref{sec:bands} selects a
ladder of spaced good scales whose reciprocal conductances and reserves
budget the derivative weights $a_j$ across every band $[2^{j+1},2^{j+2}]$,
establishing $\mathsf V$ of~\eqref{eq:budget} (Theorem~\ref{thm:variation}).

\paragraph{7. Closing the contradiction and passing to finite tori (Sections~\ref{sec:conclusion}--\ref{sec:publication}).}
Combining $\mathsf S$ and $\mathsf V$ via the mean value theorem gives the
one-step envelope growth $U_{j+2}\le (1+Ca_j)U_{j+1}$
(Lemma~\ref{lem:envelope}). Feeding $R=CU_{2i+1}\ge\max_{k\le i}K_k$ into
the budget~\eqref{eq:budget} with $\epsilon=1/(2C)$ absorbs $\frac12\log R$
and forces linear growth $K_i\le C'(i+1)$, contradicting
$\sum_i K_i^{-1}<\infty$ by divergence of the harmonic series
(Proposition~\ref{prop:incompatible}). Hence $\theta(s)=0$, completing
Theorem~\ref{thm:main}. Section~\ref{sec:publication} then proves torus
translation invariance of $\pi_{s,L}$ through ordered edge words, derives
$\mathbb E_s H_L(a)=p_{s,L}(a)$, and deduces Theorems~\ref{thm:mass}
and~\ref{thm:ranks} (including $s=0$).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,
  box/.style={align=center,font=\footnotesize,inner xsep=2.2mm,inner ysep=1.9mm,
    draw=navy!60,fill=navy!3,line width=0.45pt},
  accent/.style={align=center,font=\footnotesize,inner xsep=2.2mm,inner ysep=1.9mm,
    draw=navy,fill=navy!7,line width=0.6pt},
  arrow/.style={-{Stealth[length=1.8mm,width=1.25mm]},draw=navy,line width=.55pt},
  cross/.style={-{Stealth[length=1.6mm,width=1.15mm]},draw=slate,line width=.45pt,dashed}]
  \node[box,minimum width=140mm] (common) at (0,0)
    {Assume $\theta(s)>0$. Adaptive readers, infinite orbits ($K_i\to\infty$),\\
     and local clock switching (Sections~\ref{sec:readers}--\ref{sec:strips}).};
  \node[box,minimum width=44mm] (closed) at (-48,-24)
    {\textbf{Annular closing}\\Section~\ref{sec:closing}\\$\mathsf R:\ \sum_i K_i^{-1}<\infty$};
  \node[box,minimum width=44mm] (fast) at (0,-24)
    {\textbf{Fast crossings}\\Sections~\ref{sec:fast}--\ref{sec:speed}\\
      $\mathsf S:\ K_i\le CU_j\ (2i\le j)$\\
      $B(t)\le CU_j\ (2^j\le t\le 2^{j+1})$};
  \node[box,minimum width=44mm] (marks) at (48,-24)
    {\textbf{Marked arcs}\\Sections~\ref{sec:marks}--\ref{sec:bands}\\
      $\mathsf V:\ |t D'(t)|\le a_j B(t)$\\
      $(2^{j+1}\le t\le 2^{j+2})$};
  \foreach \s in {closed,fast,marks}
    \draw[arrow] (common.south -| \s.north) -- (\s.north);
  \draw[cross] (closed.east) -- (fast.west);
  \draw[cross] (closed.south east) -- ++(2,-4) -| ([xshift=-12mm]marks.south);
  \node[accent,minimum width=92mm] (bound) at (24,-49)
    {\textbf{Least envelope and budget} (Section~\ref{sec:conclusion})\\
     $U_{j+2}\le(1+Ca_j)U_{j+1}\ \Longrightarrow\ K_i\le C'(i+1)$};
  \foreach \s in {fast,marks}
    \draw[arrow] (\s.south) -- (\s.south |- bound.north);
  \node[box,draw=black,fill=white,line width=0.65pt,minimum width=140mm] (endpt) at (0,-67)
    {\textbf{Harmonic series contradiction} $\sum_i(i+1)^{-1}=\infty$.\\
     Hence $\theta(s)=0$ (Theorem~\ref{thm:main}) $\Longrightarrow$ Torus limits (Theorems~\ref{thm:mass}--\ref{thm:ranks}).};
  \draw[arrow] (closed.south) -- (closed.south |- endpt.north);
  \draw[arrow] (bound.south) -- (bound.south |- endpt.north);
\end{tikzpicture}
\caption{Global proof architecture for a fixed physical time $s>0$. All three
branches act on the same dyadic conductance sequence $K_i$ and stopped
moments $(D,B)$. Dashed arrows indicate that summability $\sum_i K_i^{-1}<\infty$
from annular closing also enters the scale selection in both right-hand
branches.}\label{fig:route}
\end{figure}

\Needspace{9\baselineskip}
\section{Clocks, finite words and stabilization}\label{sec:clocks}

This section builds the underlying probability space $\mathbb P_s$, identifies
the exact finite-torus Poisson word law and torus graph geometry, and proves
that the finite-torus permutations $\pi_{s,L}$ stabilize locally to a
measurable plane bijection $\pi_s$ along all integer side lengths. Every
result here is proved unconditionally, without assuming absence of infinite
cycles, and provides both the model-faithfulness theorem
(Theorem~\ref{thm:model}) and the foundation for all subsequent sections.

\Needspace{6\baselineskip}
\subsection{Product space and edge representatives}\label{sub:clocks-1}

Throughout the proof $s>0$ is fixed unless a wider range is stated. Set
$M=\lceil 8s\rceil_{\mathbb N}+1$ and $\lambda=\max(s/M,0)$ (using the same
formulas when finite-volume definitions are evaluated at other real times),
and write $V=\mathbb Z^2$ and $E=V\times\{0,1\}$ for the lattice vertices and
the positively oriented horizontal and vertical bonds. A single-edge
\emph{clock} is a pair $(N,U)\in\mathbb N\times[0,1]^{\mathbb N}$ recording a
ring count $N$ and a sequence of relative ring times $U=(U_j)_{j\in\mathbb N}$;
a \emph{layer} is a configuration $c\in\mathrm{Clock}^E$, and a \emph{sample}
is a sequence $\omega=(\omega_i)_{i\in\mathbb N}$ of layers drawn from the
product probability space
\[
 \kappa_s=\mathrm{Pois}(\lambda)\otimes\mathrm{Unif}[0,1]^{\otimes\mathbb N},
 \qquad \nu_s=\kappa_s^{\otimes E},\qquad
 \mathbb P_s=\nu_s^{\otimes\mathbb N}.
\]
For a finite bond set $F\subset E$ and a layer $c$, only the first $N_e$
entries of each clock $c(e)=(N_e,U_e)$ are active, forming the finite tick set
$\mathcal I_F(c)=\{(e,j):e\in F,\,0\le j<N_e\}$. Sorting $\mathcal I_F(c)$ by
the injective lexicographic key $\kappa_c(e,j)=(U_{e,j},x_1,x_2,d,j)$ for
$e=((x_1,x_2),d)$ (ordering by time, base coordinates, direction, and
within-edge index) produces a duplicate-free tick word $w_F(c)$. Projecting
each tick $(e,j)$ onto its bond $e$ gives the layer edge word $u_F(c)$, and
concatenating $u_F(\omega_i)$ over $0\le i<h$ yields the $h$-layer bond word
$W_F(h)$. Given an endpoint map $f:E\to V$, applying the transpositions
$(e_1\ f(e))$ from left to right along $w_F(c)$ defines the one-layer
permutation $x\mapsto R_f(w_F(c),x)$, and composing $R_{\partial_L}$ over
layers $0,\dots,M-1$ with $F=E_L$ defines the torus permutation $\pi_{s,L}$.

\Needspace{6\baselineskip}
\begin{proposition}[Simple periodic graph]\label{prop:geometry}
Put $l_L=-\lfloor(L+3)/2\rfloor$, $\mathcal V_L=([l_L,l_L+L+2]\cap\mathbb Z)^2$ and $E_L=\mathcal V_L\times\{0,1\}$. There are $(L+3)^2$ vertices and $2(L+3)^2$ bonds. For $x,y\in \mathcal V_L$ exactly one bond joins them iff one coordinate agrees and the absolute difference of the other is $1$ or $L+2$. For all real $s$ and every input $\pi_{s,L}$ is bijective and fixes $\mathcal V_L^c$.
\end{proposition}
\begin{proof}
Let $J_L=[l_L,h_L^{\rm rep}]\cap\mathbb Z$ with $h_L^{\rm rep}=l_L+L+2$.
Since $|J_L|=L+3$, we immediately have $|\mathcal V_L|=|J_L|^2=(L+3)^2$ and
$|E_L|=2|\mathcal V_L|=2(L+3)^2$. For $z\in J_L$, define the wrapped successor
$z^+=l_L$ if $z=h_L^{\rm rep}$ and $z^+=z+1$ otherwise; then $z^+\in J_L$ and
$z^+-z\in\{1,-(L+2)\}$. The wrapped endpoint $\partial_L e$ of $e=(x,d)\in E_L$
advances $x_1$ to $x_1^+$ when $d=0$ and $x_2$ to $x_2^+$ when $d=1$, so
$\partial_L e\in\mathcal V_L$.

Say that $x$ advances to $y$ if one coordinate agrees and the other satisfies
$y_\alpha=x_\alpha^+$ (equivalently $y_\alpha-x_\alpha\in\{1,-(L+2)\}$).
Because $L+3\ge 3$, we have $L+2\ge 2>1$; hence the sets $\{1,-(L+2)\}$ and
$\{-1,L+2\}$ are disjoint, and the forward relation is asymmetric: $x$ and $y$
cannot both advance to each other. Two vertices $x,y\in\mathcal V_L$ satisfy
the adjacency condition (one coordinate equal and the other differing in
absolute value by $1$ or $L+2$) if and only if either $x$ advances to $y$ or
$y$ advances to $x$. In the first case there is a unique coordinate $\alpha\in\{1,2\}$
with $y_\alpha=x_\alpha^+$, so $e=(x,\alpha-1)\in E_L$ is the unique bond with
base $x$ and endpoint $y$, and asymmetry excludes any bond with base $y$ and
endpoint $x$. The second case is symmetric, giving a unique bond joining $x$
and $y$. Conversely, any bond $e\in E_L$ satisfies $e_1,\partial_L e\in\mathcal V_L$
and advances $e_1$ to $\partial_L e$, proving the equivalence.

Finally, for any $e\in E_L$, both $e_1$ and $\partial_L e$ lie in $\mathcal V_L$,
so the transposition $(e_1\ \partial_L e)$ is a bijection on $V$ that fixes
every $x\notin\mathcal V_L$. For every real $s$ and every sample $\omega$,
each layer fold $R_{\partial_L}(w_{E_L}(\omega_i),\cdot)$ is a finite
composition of such transpositions, and $\pi_{s,L}$ is the composition of
these $M$ bijections. Thus $\pi_{s,L}$ is bijective and fixes $\mathcal V_L^c$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[Joint counts and distinct times]\label{prop:clocks}
For $s>0$, the vector $(\sum_{i<M}N_{i,e})_{e\in E}$ has product law $\mathrm{Pois}(s)^{\otimes E}$. Almost surely, in every layer all relative times of distinct labels are different.
\end{proposition}
\begin{proof}
Fix $s>0$. Since $M=\lceil 8s\rceil+1>8s$, the per-layer rate satisfies
$\lambda=s/M\in(0,1/8]$ and $M\lambda=s$. Because $\mathbb P_s=(\kappa_s^{\otimes E})^{\otimes\mathbb N}$
is a countable product of copies of $\kappa_s$, transposing the countable
index set $\mathbb N\times E\to E\times\mathbb N$ via
$\omega\mapsto (e\mapsto (i\mapsto\omega_i(e)))$ is measure-preserving from
$\mathbb P_s$ to $(\kappa_s^{\otimes\mathbb N})^{\otimes E}$. For each fixed
edge $e\in E$, the counts $(N_{i,e})_{i<M}$ are independent
$\mathrm{Pois}(\lambda)$ random variables, so by finite induction on the
convolution of independent Poisson laws their sum $\sum_{i<M}N_{i,e}$ has law
$\mathrm{Pois}(M\lambda)=\mathrm{Pois}(s)$. Applying this measurable map
coordinatewise across $e\in E$ preserves product structure and yields
$\mathrm{Pois}(s)^{\otimes E}$.

For the second assertion (which holds for every real $s$, since the relative
times are independent $\mathrm{Unif}[0,1]$ random variables regardless of
$\lambda$), fix a layer index $i\in\mathbb N$ and two distinct
labels $t=(e,j)\neq t'=(e',j')$ in $E\times\mathbb N$. Under $\nu_s$, the
pair $(U_{i,e,j},U_{i,e',j'})$ is distributed as $\mathrm{Unif}[0,1]^{\otimes 2}$
(independently whether $e=e'$ with $j\neq j'$, or $e\neq e'$). Since Lebesgue
measure on $[0,1]^2$ assigns measure zero to the diagonal,
$\mathbb P_s(U_{i,e,j}=U_{i,e',j'})=0$. As $E\times\mathbb N$ and $\mathbb N$
are countable, taking the countable union over all $i\in\mathbb N$ and all
pairs $t\neq t'$ shows that almost surely the map $(e,j)\mapsto U_{i,e,j}$ is
injective for every layer $i$, including unused indices $j\ge N_{i,e}$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[The ordered law and its action]\label{prop:words}
For any finite $F$, $h,k\in\mathbb N$ and word $w\in F^k$, the first identity holds for all real $s$ and the second for $s>0$.
\[
 \mathbb P_s(W_F(h)=w)=e^{-|F|h\lambda}(h\lambda)^k/k!,
 \qquad
 \mathbb P_s(W_F(M)=w)=e^{-|F|s}s^k/k!.
\]
The list is supported on $F$. For all real $s$, with $F=E_L$, applying $W_F(M)$ with wrapped endpoints gives $\pi_{s,L}$ on every sample.
\end{proposition}
\begin{proof}
Fix a finite set $F\subset E$ and let $s\in\mathbb R$ be arbitrary, with
$\lambda=\max(s/M,0)$ and the convention $0^0=1$. First consider a single
layer $c$ under $\nu_s$ and a word $l\in F^k$. For each $e\in F$, let
$n_e=\#\{r:l_r=e\}$ be the multiplicity of $e$ in $l$, so
$\sum_{e\in F}n_e=k$. The event $\{u_F(c)=l\}$ is the disjoint union over
the finite set $\mathcal A(l)$ of duplicate-free tick words $v$ whose ticks are
precisely $\{(e,j):e\in F,\,0\le j<n_e\}$ and whose edge projection is $l$.
Choosing $v\in\mathcal A(l)$ amounts to ordering the $n_e$ distinct serial
indices $\{0,\dots,n_e-1\}$ at the $n_e$ positions of $e$ in $l$ for each
$e\in F$, so $|\mathcal A(l)|=\prod_{e\in F}n_e!$. For each fixed
$v\in\mathcal A(l)$, the event $\{w_F(c)=v\}$ requires $N_e=n_e$ for every
$e\in F$ and, off the null set of ties in Proposition~\ref{prop:clocks}, that
the $k$ independent $\mathrm{Unif}[0,1]$ times of the ticks in $v$ appear in
the strict increasing order of $v$. By symmetry of the $k!$ orderings and
independence of counts and times,
\[
 \nu_s(w_F(c)=v)
 =\frac{1}{k!}\prod_{e\in F}\frac{e^{-\lambda}\lambda^{n_e}}{n_e!}.
\]
Summing over the $\prod_{e\in F}n_e!$ disjoint measurable events $\{w_F(c)=v\}$
cancels every $n_e!$ factor and yields
$\nu_s(u_F(c)=l)=e^{-|F|\lambda}\lambda^k/k!$.

We now prove $\mathbb P_s(W_F(h)=w)=e^{-|F|h\lambda}(h\lambda)^k/k!$ by
induction on $h\in\mathbb N$ for all $w\in F^k$. For $h=0$, $W_F(0)$ is the
empty list, matching the right-hand side ($1$ if $k=0$ and $0$ if $k>0$).
For the inductive step from $h$ to $h+1$, since $W_F(h+1)$ concatenates
$W_F(h)$ and $u_F(\omega_h)$, the event $\{W_F(h+1)=w\}$ decomposes as the
disjoint union over cut positions $i\in\{0,1,\dots,k\}$ of
$\{W_F(h)=w_{<i}\}\cap\{u_F(\omega_h)=w_{\ge i}\}$, where $w_{<i}$ and
$w_{\ge i}$ denote the prefix of length $i$ and suffix of length $k-i$.
Each pair of events depends on disjoint layer coordinates and is measurable,
so independence, the induction hypothesis, and the one-layer formula give
\begin{align*}
 \mathbb P_s(W_F(h+1)=w)
 &=\sum_{i=0}^k \frac{e^{-|F|h\lambda}(h\lambda)^i}{i!}
  \cdot\frac{e^{-|F|\lambda}\lambda^{k-i}}{(k-i)!}\\
 &=\frac{e^{-|F|(h+1)\lambda}}{k!}\sum_{i=0}^k\binom{k}{i}(h\lambda)^i\lambda^{k-i}
 =\frac{e^{-|F|(h+1)\lambda}((h+1)\lambda)^k}{k!}.
\end{align*}
When $s>0$, substituting $h=M$ uses $M\lambda=s$ to give the second identity.

Every tick in $w_F(\omega_i)$ has its edge in $F$, so $W_F(h)$ is supported
on $F$ for every sample. Finally, for each tick $t=(e,j)$, the applied
transposition $(e_1\ \partial_L e)$ in $R_{\partial_L}(w_{E_L}(\omega_i),\cdot)$
depends only on the underlying edge $e$, so folding swaps along
$w_{E_L}(\omega_i)$ equals folding along its edge projection
$u_{E_L}(\omega_i)$ on every sample, including at ties. Concatenating the $M$
layer folds from left to right shows that
$T_{\partial_L}(W_{E_L}(M))=\pi_{s,L}$ identically.
\end{proof}

\Needspace{9\baselineskip}
\subsection{A finite trap in each layer}\label{sub:clocks-2}

The short-time decomposition follows Harris's 1972 construction for exclusion,
as described by Liggett~\cite[Sec.~4]{Liggett}. During a short interval
only finite components of active edges need to be examined. We keep the
same components when comparing the plane with all sufficiently large tori.

\begin{lemma}[One-layer localization]\label{lem:trap}
Call an edge active when its count is positive. Let $\mathcal H_n(x)$ mean that a set containing $x$ within $d_1$-radius $n$ is closed under all active edges, where $d_1$ is Manhattan distance. Then $\nu_s(\mathcal H_n(x)^c)\le2^{-n}$. Almost surely every layer admits such a finite set at every site for some radius.
\end{lemma}
\begin{proof}
For a layer $c$, a forbidden set $U\subset V$, a site $x\in V$, and
$n\in\mathbb N$, write $\mathcal H(c,U,x,n)$ for the existence of a set
$S\subset V$ containing $x$ with $d_1(x,y)\le n$ for all $y\in S$ such that
every active edge incident to a vertex $y\in S\setminus U$ has its other
endpoint in $S\cup U$. Thus $\mathcal H_n(x)=\{c:\mathcal H(c,\varnothing,x,n)\}$.
Define recursively a finite collection $\mathcal S(x,n)$ of edge sets by
$\mathcal S(x,0)=\{\varnothing\}$ and
\[
 \mathcal S(x,n+1)=\bigcup_{d\in\{\pm e_1,\pm e_2\}}
 \bigl\{\{e(x,d)\}\cup F : F\in\mathcal S(x+d,n)\bigr\},
\]
where $e(x,d)\in E$ is the unique unoriented bond joining $x$ and $x+d$.
Induction on $n$ immediately gives $|\mathcal S(x,n)|\le 4^n$.

We claim by induction on $n$ that if $\mathcal H(c,U,x,n)$ fails, then there
exists $F\in\mathcal S(x,n)$ of cardinality $|F|=n$ such that every $e\in F$
is active in $c$ and has both endpoints outside $U$. The case $n=0$ holds
with $F=\varnothing$. For $n+1$, suppose $\mathcal H(c,U,x,n+1)$ fails. Then
$x\notin U$ (else $S=\{x\}$ would witness $\mathcal H(c,U,x,n+1)$), and there
must exist a direction $d\in\{\pm e_1,\pm e_2\}$ such that $x+d\notin U$, the
edge $e(x,d)$ is active in $c$, and $\mathcal H(c,U\cup\{x\},x+d,n)$ fails;
otherwise, taking $S=\{x\}$ united with the witnessing sets for all active
neighbors $x+d\notin U$ would produce a witness for $\mathcal H(c,U,x,n+1)$.
By the induction hypothesis applied to $(U\cup\{x\},x+d,n)$, there is
$F\in\mathcal S(x+d,n)$ with $|F|=n$ consisting of active edges having neither
endpoint in $U\cup\{x\}$. In particular $e(x,d)\notin F$ because $e(x,d)$ is
incident to $x$. Thus $\{e(x,d)\}\cup F\in\mathcal S(x,n+1)$ has cardinality
$n+1$ and satisfies all required properties.

Setting $U=\varnothing$, every $c\in\mathcal H_n(x)^c$ makes all edges in some
$F\in\mathcal S(x,n)$ with $|F|=n$ simultaneously active. Since $s>0$,
$\lambda=s/M\le 1/8$, and each edge is active independently with probability
$1-e^{-\lambda}\le\lambda\le 1/8$. Hence each such $F$ has all edges active
with $\nu_s$-probability at most $8^{-n}$. A union bound over the at most
$4^n$ sets $F\in\mathcal S(x,n)$ of size $n$ yields
\[
 \nu_s(\mathcal H_n(x)^c)\le 4^n\cdot 8^{-n}=2^{-n}.
\]
Because $2^{-n}\to 0$, $\nu_s(\bigcup_{n\in\mathbb N}\mathcal H_n(x))=1$ for
every $x\in V$. Whenever $c\in\mathcal H_n(x)$, any witnessing set $S$ lies in
$[x_1-n,x_1+n]\times[x_2-n,x_2+n]$ and is therefore finite and closed under
all active edges of $c$. Intersecting over the countably many sites $x\in V$
and layers $i\in\mathbb N$ gives $\mathbb P_s(\forall i\,\forall x\,\exists n,
\ \omega_i\in\mathcal H_n(x))=1$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[A measurable stabilized bijection]\label{prop:construction}
The product law is a probability measure. Each $\omega\mapsto \pi_s x$ is measurable. On a single event of full measure $\pi_s$ is bijective and for every $x,n$ one has $\pi_{s,L}^{\,n}x=\pi_s^{\,n}x$ for all sufficiently large $L$ depending on the sample, site and iterate.
\end{proposition}
\begin{proof}
Each factor $\kappa_s$ is a product of probability measures, so $\nu_s$ and
$\mathbb P_s$ are probability measures. For any finite $F\subset E$ and fixed
tick word $w$, we have $w_F(c)=w$ if and only if $w$ has no duplicates, its
elements are precisely $\{(e,j):e\in F,\,j<N_e\}$, and its entries are
pairwise nondecreasing under $\le_c$. Each condition is a finite Boolean
combination of measurable coordinate comparisons, so $\{c:w_F(c)=w\}$ is
measurable. Since the set of finite tick words is countable, each finite-box
map $\omega\mapsto\pi_{s,L}x$ is measurable. For fixed $x,y\in V$, the
eventual-agreement set $P_y=\{\omega:\exists L_0\,\forall L\ge L_0,\,\pi_{s,L}x=y\}$
is a countable union of countable intersections of measurable sets, hence
measurable. By definition of $\pi_s$,
\[
 \{\omega:\pi_s x=y\}=P_y\cup\Bigl(\Bigl(\bigcup_{z\in V}P_z\Bigr)^c\cap\{\omega:x=y\}\Bigr),
\]
which is measurable for every $y\in V$, establishing measurability of
$\omega\mapsto\pi_s x$.

Next let $c$ be any regular layer (meaning every site lies in a finite set
closed under active edges of $c$), and denote by $\sigma_L(c)=R_{\partial_L}(w_{E_L}(c),\cdot)$
the one-layer torus map. If $S\subset V$ is finite and closed under active
edges of $c$, choose $L_0$ large enough that every $y\in S$ lies strictly in
the interior of $\mathcal V_L$ for all $L\ge L_0$, meaning all four bonds
incident to $y$ lie in $E_L$ and have unwrapped endpoints equal to their
wrapped endpoints $\partial_L$. For $L\ge L_0$, every active edge of $c$ in
$E_L$ either has both endpoints in $S$ (hence belongs to the finite set
$E(S)=S\times\{0,1\}$ with $\partial_L=\partial$) or has neither endpoint in
$S$ (hence fixes every element of $S$). Inducting along the sorted word
$w_{E_L}(c)$, filtering out all ticks outside $E(S)$ preserves the trajectory
of any $x\in S$ and keeps it inside $S$. Since filtering $w_{E_L}(c)$ to
$E(S)$ yields $w_{E(S)}(c)$ identically for all $L\ge L_0$, the value
$\sigma_L(c)(x)$ stabilizes to $g_c(x):=R_{\partial}(w_{E(S)}(c),x)\in S$.

Because every $x\in V$ lies in some finite closed set, $g_c(x)=\lim_L\sigma_L(c)(x)$
exists for all $x\in V$. If $g_c(x)=g_c(y)$, choosing a common $L$ at which
both stabilize gives $\sigma_L(c)(x)=\sigma_L(c)(y)$, hence $x=y$ since
$\sigma_L(c)$ is bijective; thus $g_c$ is injective. For surjectivity onto any
$x\in V$, take a finite closed set $S\ni x$; then $g_c$ maps $S$ injectively
into itself, hence surjectively by finiteness of $S$, so $x\in g_c(S)$.

If two sequences of maps satisfy $f_L\to g$ and $f'_L\to g'$ pointwise with
bijective limits, then for each $x$ choosing $L$ large enough that both
$f'_L(x)=g'(x)$ and $f_L(g'(x))=g(g'(x))$ gives $(f_L\circ f'_L)(x)=(g\circ g')(x)$.
By finite induction over the $M$ layers and then over the iterate $n\in\mathbb N$,
whenever $\omega$ lies in the full-measure event of Lemma~\ref{lem:trap} on
which every layer $\omega_i$ ($i\in\mathbb N$) is regular, the limit map
$\pi_s$ is bijective and satisfies $\pi_{s,L}^n x=\pi_s^n x$ for all
sufficiently large $L$ depending on $(\omega,x,n)$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[Two limits and the origin reduction]\label{prop:limits}
For every $a$, $p_{s,L}(a)\to p_s(a)$ as $L\to\infty$, and $p_s(a)\to\theta(s)$ as $a\to\infty$. At this fixed $s$, the conjunction in Theorem~\ref{thm:main} is equivalent to $\theta(s)=0$.
\end{proposition}
\begin{proof}
Fix $s>0$ and $a\in\mathbb N$. On the full-measure stabilization event of
Proposition~\ref{prop:construction}, there is a sample-dependent $L_0$ such
that $\pi_{s,L}^{i+1}0=\pi_s^{i+1}0$ simultaneously for all $0\le i<a$ and
all $L\ge L_0$. Hence the measurable indicators
$\mathbf1_{\{\ell_0(\pi_{s,L})>a\}}$ converge almost surely to
$\mathbf1_{\{\ell_0(\pi_s)>a\}}$ as $L\to\infty$. Dominated convergence on
the probability space gives $p_{s,L}(a)\to p_s(a)$. Next, the measurable
events $E_a=\{\ell_0(\pi_s)>a\}$ decrease monotonically with $a$ and have
intersection $\bigcap_{a\in\mathbb N}E_a=\{\ell_0(\pi_s)=\infty\}$. Since
$\mathbb P_s$ is finite, continuity of measure from above gives
$p_s(a)=\mathbb P_s(E_a)\to\mathbb P_s\{\ell_0(\pi_s)=\infty\}=\theta(s)$
as $a\to\infty$.

For the equivalence, Theorem~\ref{thm:main} trivially implies $\theta(s)=0$.
Conversely, suppose $\theta(s)=0$. Because $\mathbb P_s$ is a probability
measure, the real equality $\theta(s)=0$ is equivalent to the null-set
identity $\mathbb P_s\{\ell_0(\pi_s)=\infty\}=0$, and the cutoff limit above
gives $p_s(a)\to 0$. For any $v\in V$, define the spatial shift $\tau_v$ on
samples by $(\tau_v\omega)_i(x,d)=\omega_i(x+v,d)$. Because $\mathbb P_s$ is
an i.i.d. product over $V\times\{0,1\}\times\mathbb N$, $\tau_v$ preserves
$\mathbb P_s$. Whenever $\tau_v\omega$ is regular in every layer, translating
a finite closed set $S$ of $(\tau_v\omega)_i$ by $+v$ gives a finite closed
set $S+v$ of $\omega_i$; moreover, because adding a constant vector $v$ to
base coordinates preserves the lexicographic key order on ticks, the local
sorted runs are equivariant and satisfy
$\sigma_L((\tau_v\omega)_i)(x)+v=\sigma_L(\omega_i)(x+v)$ for all
sufficiently large $L$. Inducting over the $M$ layers gives
$\pi_s(\tau_v\omega)x+v=\pi_s(\omega)(x+v)$, and iterating yields
$\pi_s(\tau_v\omega)^n 0+v=\pi_s(\omega)^n v$ for all $n\in\mathbb N$.
Consequently, on a full-measure event, $\ell_v(\pi_s(\omega))=\infty$ if and
only if $\ell_0(\pi_s(\tau_v\omega))=\infty$. By measure preservation of
$\tau_v$,
\[
 \mathbb P_s\{\ell_v(\pi_s)=\infty\}
 =\mathbb P_s\{\ell_0(\pi_s)=\infty\}=0
\]
for every $v\in\mathbb Z^2$. Taking the countable union over $v\in\mathbb Z^2$
yields $\mathbb P_s\{\exists x\in\mathbb Z^2:\ell_x(\pi_s)=\infty\}=0$, and
combining with Proposition~\ref{prop:construction} and the two limits gives
the full conjunction of Theorem~\ref{thm:main}.
\end{proof}

\Needspace{9\baselineskip}
\subsection{The finite partition and the model check}\label{sub:clocks-3}

\begin{lemma}[Finite orbits and the return test]\label{lem:partition}
For all real $s$, indices $L$ and samples, put $f=\pi_{s,L}$. The distinct sets $C_L(f,x)=\mathcal V_L\cap\{f^n x:n\ge0\}$ for $x\in \mathcal V_L$ partition $\mathcal V_L$. The sorted list $\mathbf b_L$ of their sizes has positive entries, is nonincreasing and sums to $N_L$. For every $x\in \mathcal V_L$ and $a\ge0$ integral,
\[
 \ell_x(f)>a\quad\Longleftrightarrow\quad a<|C_L(f,x)|.
\]
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:geometry}, $f=\pi_{s,L}$ is bijective and fixes
every $z\notin\mathcal V_L$. Hence $f$ maps $\mathcal V_L$ into itself (if
$x\in\mathcal V_L$ had $f(x)\notin\mathcal V_L$, then $f(f(x))=f(x)$ would
force $f(x)=x\in\mathcal V_L$ by injectivity), so $f^n x\in\mathcal V_L$ for
all $x\in\mathcal V_L$ and $n\ge 0$.

If $y\in C_L(f,x)$, say $y=f^n x$, then $f^k y=f^{k+n}x$ gives
$C_L(f,y)\subseteq C_L(f,x)$. Conversely, $f^n$ maps $C_L(f,x)$ injectively
into $C_L(f,y)$ (since $f^n(f^k x)=f^k(f^n x)=f^k y\in\mathcal V_L$), so
$|C_L(f,x)|\le|C_L(f,y)|$ and therefore $C_L(f,y)=C_L(f,x)$. It follows
immediately that any two orbit sets $C_L(f,u)$ and $C_L(f,v)$ that share a
vertex coincide. Since $x=f^0 x\in C_L(f,x)\subseteq\mathcal V_L$ for every
$x\in\mathcal V_L$, the collection $\mathcal P_L(f)=\{C_L(f,x):x\in\mathcal V_L\}$
of distinct orbit sets is a partition of $\mathcal V_L$ into nonempty finite
sets. Sorting the multiset $\{|C|:C\in\mathcal P_L(f)\}$ in nonincreasing
order yields a list $\mathbf b_L$ whose entries are strictly positive and sum
to $\sum_{C\in\mathcal P_L(f)}|C|=|\mathcal V_L|=N_L$.

For the return equivalence, fix $x\in\mathcal V_L$ and $a\in\mathbb N$.
Suppose first that $\ell_x(f)\le a$, so $f^{k+1}x=x$ for some $0\le k<a$.
Then every iterate satisfies $f^n x=f^{n\bmod(k+1)}x$, whence
$C_L(f,x)\subseteq\{f^j x:0\le j\le k\}$ and $|C_L(f,x)|\le k+1\le a$.
Conversely, suppose $\ell_x(f)>a$, meaning $f^{r+1}x\neq x$ for all $0\le r<a$.
If $0\le i<j\le a$ satisfied $f^i x=f^j x=f^i(f^{j-i}x)$, injectivity of $f^i$
would give $f^{j-i}x=x$ with $1\le j-i\le a$, a contradiction. Thus the $a+1$
vertices $x,fx,\dots,f^a x$ are pairwise distinct elements of $C_L(f,x)$, so
$|C_L(f,x)|\ge a+1>a$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Measurability and time zero]\label{lem:event}
For any real $s$, any $L$ and any predicate $A$ on maps $V\to V$, $\{\omega:A(\pi_{s,L})\}$ is measurable. For each $L$, $\mathbb P_0(\pi_{0,L}\ne\mathrm{id})=0$ and $p_{0,L}(1)=0$.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:words}, $\pi_{s,L}=T_{\partial_L}(W_{E_L}(M))$ on
every sample. Since each single-layer edge-word fiber $\{c:u_{E_L}(c)=u\}$ is
a finite union of measurable tick-word fibers (Proposition~\ref{prop:construction})
and there are countably many edge words, every fiber
$\{\omega:W_{E_L}(M)=w\}$ is measurable. Consequently,
\[
 \{\omega:A(\pi_{s,L})\}=\bigcup_{\substack{w\in E^{\ast}\\ A(T_{\partial_L}(w))}}
 \{\omega:W_{E_L}(M)=w\}
\]
is a countable union of measurable sets and therefore measurable.

At $s=0$, we have $\lambda=0$ and Proposition~\ref{prop:words} applied to the
empty word $w=\varnothing$ gives $\mathbb P_0(W_{E_L}(M)=\varnothing)=e^0 0^0/0!=1$.
Its complement therefore has $\mathbb P_0$-measure zero, so almost surely
$W_{E_L}(M)=\varnothing$ and hence $\pi_{0,L}=T_{\partial_L}(\varnothing)=\mathrm{id}$.
In particular $\pi_{0,L}(0)=0$ almost surely, which violates $\ell_0(\pi_{0,L})>1$
and gives $p_{0,L}(1)=0$.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Model faithfulness]\label{thm:model}
For every $L$ the cardinalities and unique-edge equivalence of Proposition~\ref{prop:geometry} hold. For all real $s$ and all samples the finite action is bijective, fixes $\mathcal V_L^c$ and satisfies the partition and return assertions of Lemma~\ref{lem:partition}. All permutation predicates are measurable and the time-zero action is almost surely the identity as in Lemma~\ref{lem:event}. For every $s>0$ the joint counts and distinct times of Proposition~\ref{prop:clocks}, the support, full-period probabilities and action of Proposition~\ref{prop:words} on every $E_L$, the construction and both limits of Propositions~\ref{prop:construction} and~\ref{prop:limits} hold.
\end{theorem}
\begin{proof}
Each clause is assembled directly from the preceding results without any
density hypothesis: Proposition~\ref{prop:geometry} gives the vertex and bond
counts, the unique-edge adjacency equivalence, bijectivity, and exterior
fixation for all $L$, all $s\in\mathbb R$, and every sample;
Lemma~\ref{lem:partition} gives the sorted positive partition of $N_L$ and the
return equivalence $\ell_x(\pi_{s,L})>a\iff a<|C_L(\pi_{s,L},x)|$;
Lemma~\ref{lem:event} supplies measurability of every predicate of $\pi_{s,L}$
and the null event $\mathbb P_0(\pi_{0,L}\neq\mathrm{id})=0$ at $s=0$; and
for every $s>0$, Propositions~\ref{prop:clocks}, \ref{prop:words},
\ref{prop:construction}, and~\ref{prop:limits} supply the product
$\mathrm{Pois}(s)^{\otimes E}$ count law, almost-sure injectivity of relative
times in every layer, the support, probability, and left-fold action of
$W_{E_L}(M)$, and the plane construction together with both limits.
\end{proof}

\Needspace{9\baselineskip}
\section{The trace and the three estimates}\label{sec:profiles}

Using the stabilized plane permutation $\pi_s$ and layer localization of
Section~\ref{sec:clocks}, this section introduces the two families of
observables shared across all three branches of the proof: the geometrically
smoothed stopped moments $D(t), B(t)$ (with least envelope $U_j$) and the
continuous-time trace with its directed strip-crossing conductances $K_i$ and
fast-crossing counts $F_i(l)$. It concludes by formulating the three main
estimates $\mathsf R$, $\mathsf S$, and $\mathsf V$ whose incompatibility will
eliminate $\theta(s)>0$ in Section~\ref{sec:conclusion}.

\Needspace{6\baselineskip}
\subsection{Displacement before the first return}\label{sub:profiles-1}

Put $X_n=\pi_s^n0$, $W_n=d_1(0,X_n)$, $C_k=\mathbb E_s W_1^k$ and $Q_r=[-r,r]^2\cap V$. With $d_2$ Euclidean distance, $t\ge1$ and $q=1-t^{-1}$, set
\[
 m_k(n)=\mathbb E_s[d_2(0,X_n)^{2k}\mathbf1_{\{\ell_0>n\}}],
 \qquad M_k(t)=\sum_{i\ge0}t^{-1}q^i m_k(i+1).
\]
This uses a positive geometric time of mean $t$, independent of the permutation. The stopped displacement is defined to be zero at and after the first return. Write
\[
 D(t)=M_1(t)/t,\qquad B(t)=1+\sqrt{M_2(t)}/t .
\]

\Needspace{6\baselineskip}
\begin{lemma}[One period and deterministic rerooting]\label{lem:movement}
For each integer $n\ge0$, the shift $\rho_n\omega=\tau_{X_n}\omega$ preserves $\mathbb P_s$ and
\[
 \mathbb P_s(W_1>Mn)\le M(2Mn+1)^2 2^{-n}.
\]
For integers $k\ge1$, $C_k<\infty$, $\mathbb E_s W_n^k\le n^k C_k$ and $m_k(n)\le n^{2k}C_{2k}$.
\end{lemma}
\begin{proof}
Fix $s>0$ and $n\in\mathbb N$. Because $X_n=\pi_s^n 0$ is measurable into the
countable space $V$ and each shift $\tau_x$ is measurable, $\rho_n$ is
measurable. For any measurable set $E$, decompose
$\rho_n^{-1}(E)=\bigsqcup_{x\in V}A_x$ where $A_x=\{X_n=x,\,\tau_x\omega\in E\}$,
and set $B_x=\{\pi_s^n(-x)=0,\,\omega\in E\}$. By translation invariance of
$\mathbb P_s$ and the almost-sure equivariance
$\pi_s^n(\tau_x\omega)(-x)+x=\pi_s^n(\omega)(0)=X_n(\omega)$ from
Proposition~\ref{prop:limits}, we have $\mathbb P_s(A_x)=\mathbb P_s(B_x)$ for
every $x\in V$. On the full-measure event where $\pi_s$ is bijective
(Proposition~\ref{prop:construction}), the sets $B_x$ are pairwise disjoint
(by injectivity of $\pi_s^n$) and their union coincides with $E$ (by
surjectivity onto $0$). Summing over $x\in V$ gives
$\mathbb P_s(\rho_n^{-1}(E))=\sum_{x\in V}\mathbb P_s(B_x)=\mathbb P_s(E)$.
Note also that on the full-measure regular bijective event,
$X_{i+n}(\omega)-X_n(\omega)=\pi_s^i(\rho_n\omega)(0)$ for all $i\ge 0$, so
$\ell_0(\pi_s(\rho_n\omega))>a\iff \ell_0(\pi_s(\omega))>a$ for all $a\ge 0$.

For the one-period tail, suppose a sample $\omega$ satisfies
$\omega_i\in\mathcal H_n(x)$ for every $0\le i<M$ and every $x\in Q_{Mn}$.
We prove by induction on $m\in\{0,\dots,M\}$ that the $m$-layer finite-box
composition starting at $0$ eventually stabilizes to a site $y_m$ with
$d_1(0,y_m)\le mn$. For $m=0$ we take $y_0=0$. Given $y_m$ with
$d_1(0,y_m)\le mn\le Mn$, we have $y_m\in Q_{Mn}$, so $\omega_m\in\mathcal H_n(y_m)$
provides a finite closed set $S\ni y_m$ with $d_1(y_m,z)\le n$ for all
$z\in S$. As in Proposition~\ref{prop:construction}, layer $m$ stabilizes on
$S$ to a site $y_{m+1}\in S$, so the triangle inequality gives
$d_1(0,y_{m+1})\le mn+n=(m+1)n$. At $m=M$, this yields $W_1=d_1(0,y_M)\le Mn$.
Consequently $\{W_1>Mn\}\subseteq\bigcup_{i<M}\bigcup_{x\in Q_{Mn}}\{\omega_i\notin\mathcal H_n(x)\}$.
Since $|Q_{Mn}|=(2Mn+1)^2$ and each layer has marginal $\nu_s$,
Lemma~\ref{lem:trap} and a union bound give
$\mathbb P_s(W_1>Mn)\le M(2Mn+1)^2 2^{-n}$.

To bound the moments, partition the sample space into $E_0=\{W_1\le M\}$ and
$E_j=\{Mj<W_1\le M(j+1)\}$ for $j\ge 1$. On $E_j$ we have
$W_1^k\le M^k(j+1)^k$, while $\mathbb P_s(E_j)\le M(2M+1)^2(j+1)^2 2^{-j}$
(using $2Mj+1\le(2M+1)(j+1)$ for $j\ge 1$, and $1\le M(2M+1)^2$ at $j=0$).
Summing over $j\ge 0$ shows $W_1^k\in L^1(\mathbb P_s)$, so $C_k<\infty$.
For any $n\ge 0$ and $k\ge 1$, the triangle inequality on the almost-sure
decomposition $X_{i+1}-X_i=\pi_s(\rho_i\omega)(0)$ yields
$W_n\le\sum_{i=0}^{n-1}W_1(\rho_i\omega)$. By H\"older's inequality
$(\sum_{i=0}^{n-1}a_i)^k\le n^{k-1}\sum_{i=0}^{n-1}a_i^k$ for $a_i\ge 0$
(trivial for $n=0$), integrating and using measure preservation of $\rho_i$
gives $\mathbb E_s W_n^k\le n^{k-1}\sum_{i=0}^{n-1}\mathbb E_s[W_1(\rho_i\omega)^k]=n^k C_k$.
Finally, $d_2(0,X_n)^{2k}\mathbf1_{\{\ell_0>n\}}\le W_n^{2k}$ yields
$m_k(n)\le n^{2k}C_{2k}$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Geometric smoothing and the least envelope]\label{lem:series}
For $k\ge1$ the moment series converges. With $G(q)=\sum_{i\ge0}q^i m_1(i+1)$ and $t\ge1$,
\[
 D=t^{-2}G(q),\qquad D'=-2t^{-3}G(q)+t^{-4}G'(q).
\]
The least upper bound $U_j$ of $\{1\}\cup\{1+D(t):1\le t\le2^j\}$ is finite.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:movement}, $0\le m_k(i+1)\le (i+1)^{2k}C_{2k}$ for every
$i\ge 0$ and $k\ge 1$. For any $t\ge 1$, the parameter $q=1-t^{-1}$ lies in
$[0,1)$, so $\sum_{i\ge 0}q^i(i+1)^{2k}<\infty$ and hence $M_k(t)$ converges
absolutely. Given any $q\in(-1,1)$, choose $r\in(|q|,1)$. On the open
interval $(-r,r)$, the termwise derivative $i y^{i-1}m_1(i+1)$ is bounded in
absolute value by $i r^{i-1}(i+1)^2 C_2$, which is summable in $i\ge 0$.
Term-by-term differentiation of power series therefore shows that $G$ is
differentiable at $q$ with $G'(q)=\sum_{i\ge 1}i q^{i-1}m_1(i+1)$.

By definition $D(t)=M_1(t)/t=t^{-2}G(1-t^{-1})$ for $t\ge 1$. Since
$\frac{d}{dt}(1-t^{-1})=t^{-2}$, the product and chain rules yield
\[
 D'(t)=-2t^{-3}G(q)+t^{-2}\cdot t^{-2}G'(q)=-2t^{-3}G(q)+t^{-4}G'(q).
\]
In particular $D$ is differentiable and hence continuous on $[1,\infty)$.
For every $j\in\mathbb N$, the continuous function $t\mapsto 1+D(t)$ is
bounded on the compact interval $[1,2^j]$, so the set
$\{1\}\cup\{1+D(t):1\le t\le 2^j\}$ has a finite least upper bound $U_j\ge 1$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Counting departures, with or without a time bound}\label{sub:profiles-2}

A trace point records a site, a layer index, and an optional last tick (written $\varnothing$ at the start of a layer prior to any clock ring). From any trace point, follow the first later incident tick, advancing a layer cyclically when none remains. Give each arrival at a time-zero trace state $\bar x=(x,0,\varnothing)$ charge one, and all other arrivals charge zero. In a signed coordinate $r_d$, count departures from $x$ by a ring in direction $d$ that reach $r_d(x)+n$ or higher while strictly ahead of the departure wall from the landing onward. Write $N_d(x,n)$ for this count and set
\[
 h_n=\tfrac14\sum_d\mathbb E_s N_d(0,n),\qquad
 K(n)=nh_n,\qquad K_i=K(2^i).
\]
Write $f(n,l)$ for the analogous average requiring at most $l$ charged arrivals after the landing, and $F_i(l)=2^i f(2^i,l)$.

\Needspace{6\baselineskip}
\begin{lemma}[Trace identification and symmetry]\label{lem:flux}
Between successive time-zero points the trace follows $\pi_s$ almost surely. For every site and direction $\mathbb E_s N_d(x,n)=h_n$, with the corresponding fast identity. Moreover $h_1=s$, $h_{n+1}\le h_n$ and $0\le F_i(l)\le K_i$.
\end{lemma}
\begin{proof}
Work on the full-measure regular event of Lemma~\ref{lem:trap} where every
layer $\omega_m$ decomposes into finite active-edge closed sets. Starting
from any site $y$ at the beginning of layer $m<M$, choose a finite closed
set $S\ni y$ for $\omega_m$. Within $S$, the trace follows the first later
incident tick in $w_{E(S)}(\omega_m)$ at each hop until no later incident
tick remains, which executes the exact left fold of swaps in $w_{E(S)}(\omega_m)$
and exits layer $m$ at $(z,m+1\bmod M,\varnothing)$ with $z=\sigma_L(\omega_m)(y)$
for all sufficiently large $L$. Concatenating layers $0,\dots,M-1$ inductively
shows that the trace from $\bar x=(x,0,\varnothing)$ reaches
$\overline{\pi_s x}=(\pi_s x,0,\varnothing)$ with no intervening time-zero
point. In particular, if two traces starting from $\bar x$ and $\bar y$ both
visit a common trace point $q$, continuing deterministically from $q$ to the
next time-zero point gives $\pi_s^a x=\pi_s^b y$ for some $a,b\in\mathbb N$;
by injectivity of $\pi_s$ (Proposition~\ref{prop:construction}), either
$y=\pi_s^{a-b}x$ or $x=\pi_s^{b-a}y$, so the two forward orbits are comparable.

Because the spatial shift $\tau_x$ preserves $\mathbb P_s$ and shifts the
departure set at $0$ to that at $x$, we obtain
$\mathbb E_s N_d(x,n)=\mathbb E_s N_d(0,n)$ for every $x\in V$ and every
direction $d\in\{\pm e_1,\pm e_2\}$, and identically for the fast count with
at most $l$ charged arrivals. Next, any coordinate permutation or reflection
of $\mathbb Z^2$ induces a bijection on the unoriented bond set $E$ (sending
each directed step to its unoriented representative) and therefore preserves
the i.i.d. product law $\mathbb P_s$. On the full-measure event of
Proposition~\ref{prop:clocks} where all relative times within each layer are
distinct, the chronological order of ticks depends solely on the relative
times and not on the tie-breaking key, so the lattice isometry commutes with
trace hops, crossings, and time-zero charges. Hence $\mathbb E_s N_d(0,n)$ is
independent of $d$ and equals its four-direction average $h_n$, and likewise
the fast crossing mean equals $f(n,l)$.

At width $n=1$, every tick in layers $0,\dots,M-1$ on the single bond from
$0$ in direction $d$ lands at signed coordinate $r_d(0)+1$, which already
achieves the target without needing any subsequent hops. Thus $N_d(0,1)$ is
the total number of rings on that bond over the $M$ layers, whose law is
$\mathrm{Pois}(s)$ by Proposition~\ref{prop:clocks}, giving $h_1=s$.
Every crossing reaching signed coordinate at least $r_d(0)+n+1$ strictly ahead
of $r_d(0)$ also reaches at least $r_d(0)+n$, so $N_d(0,n+1)\le N_d(0,n)$
pointwise and $h_{n+1}\le h_n$. Finally, dropping the upper bound $l$ on
charged arrivals shows that the fast count is nonnegative and at most
$N_d(0,n)$, yielding $0\le f(n,l)\le h_n$ and hence $0\le F_i(l)\le K_i$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Common hypotheses for the contradiction}\label{sub:profiles-3}

For this same sequence and these same moments, $\mathsf R$ means $K_i>0$ for all $i$ and $\sum_i1/K_i<\infty$. Write $\mathsf S$ for the existence of a least envelope $U$ as above and $C\ge1$ with
\begin{equation}\label{eq:speed}
 K_i\le C U_j\quad(2i\le j),\qquad
 B(t)\le C U_j\quad(2^j\le t\le2^{j+1}).
\end{equation}
Write $\mathsf V$ for the existence of $a_j\ge0$ such that on every $[2^{j+1},2^{j+2}]$, $D$ is differentiable and $|tD'(t)|\le a_j B(t)$, and for each $\epsilon>0$ there is $b\in\mathbb R$ such that for every $i$ and every $R\ge1$ dominating $K_0,\ldots,K_i$,
\begin{equation}\label{eq:budget}
 \sum_{j<2i}a_j\le b+\epsilon\bigl(\log(i+1)+\log R\bigr).
\end{equation}
The two band indices in these definitions differ by one.

\Needspace{9\baselineskip}
\section{Adaptive readers on a finite product}\label{sec:readers}

Because distinct random-interchange trajectories can query the same edge
clocks, crossing counts are not sums of independent variables. This section
proves general log-moment and variance inequalities for adaptive readers on a
finite product space when each coordinate is inspected by at most two readers,
together with a three-group orientation inequality for the associated closed
routing circuits (with at least three starts and the pivotal switching
property), and transfers the moment and variance bounds to Poisson clock
records via time-mesh refinement. These concentration tools feed the
infinite-orbit lower bound in Section~\ref{sec:orbits} and every
passage-counting argument in Sections~\ref{sec:tubes}--\ref{sec:occupation}.

\Needspace{6\baselineskip}
\subsection{Two normalized factors}\label{sub:readers-1}

Let $P$ be a finite product of possibly different laws on a finite alphabet and write $E$ for its expectation. A reader $(T,X)$ selects a set of coordinates and returns a real value. Changing any one unread coordinate must preserve both outputs. The multiplicity condition bounds the number of readers of each coordinate by two on each input. Put $A_i f=E_i f$ for refreshment of coordinate $i$, $J(f)=E[f\log f]$ and $H(y)=y\log y-y+1$, with $H(0)=1$.

For fixed coordinate sets, related estimates include Finner's
generalized H\"older inequality on product spaces~\cite{Finner} and the
concentration bound of Gavinsky, Lovett, Saks and Srinivasan for
read-$k$ families~\cite{GLSS}. Here the set $T$ can depend on the input.
A clock can be inspected by many different trajectories across samples,
even though at most two inspect it on any one sample.

\Needspace{6\baselineskip}
\begin{lemma}[The two-density estimate]\label{lem:densities}
For $f>0$, $Ef=1$, set $u=A_i f$, $r=f/u$, $v=2-r$ if $r\le1$ and $v=1/r$ otherwise. Then $A_i r=A_i(v/A_i v)=1$ and
\[
 C_i=-\log(rv)+A_i v-1\ge0,\qquad
 E[f C_i]\le2(J(f)-J(u)).
\]
There is a common array $U$ with $\sum_i U_i=\log f$ such that every reader satisfies
\[
 E[fX]-\log E e^X\le b_T:=E\Big[f\sum_{i\in T}U_i\Big]\le4J(f),
 \qquad b_T\ge0.
\]
\end{lemma}
\begin{proof}
Consider the scalar function $\tau(x)=2-x$ for $0<x\le 1$ and $\tau(x)=1/x$
for $x>1$. We verify pointwise for all $x>0$ that $x\tau(x)\le 1$,
$\tau(x)+x\ge 2$, and
\begin{equation}\label{eq:scalar-tilt}
 -x\log(x\tau(x))+\tau(x)+x-2\le 2H(x).
\end{equation}
If $0<x\le 1$, then $2-x>0$, $x\tau(x)=1-(1-x)^2\in(0,1]$, and
$\tau(x)+x=2$. Applying $\log z\ge 1-z^{-1}$ at $z=x(2-x)$ and multiplying
by $x(2-x)>0$ yields $-x(2-x)\log(x\tau(x))\le 1-x(2-x)=(1-x)^2\le (2-x)(1-x)^2$,
whence $-x\log(x\tau(x))\le(1-x)^2$. The function $g_1(x)=2H(x)-(1-x)^2$
vanishes at $x=1$ and has $g_1'(x)=2(\log x+1-x)\le 0$ on $(0,1]$, so
$(1-x)^2\le 2H(x)$. If $x>1$, then $x\tau(x)=1$, $\log(x\tau(x))=0$, and
$\tau(x)+x-2=(x-1)^2/x\ge 0$. The function $g_2(x)=2H(x)-(x+x^{-1}-2)$
satisfies $g_2(1)=g_2'(1)=0$ and $g_2''(x)=2(x^{-1}-x^{-3})\ge 0$ for $x\ge 1$,
so $g_2(x)\ge 0$. Thus~\eqref{eq:scalar-tilt} holds for all $x>0$.

Now fix $f>0$ with $Ef=1$ and a coordinate $i$. Because $u=A_i f>0$ does not
depend on coordinate $i$, we have $A_i r=A_i(f/u)=(A_i f)/u=1$. Moreover
$v=\tau(r)>0$, so $A_i(v/A_i v)=1$. Taking $A_i$ of $v+r\ge 2$ gives
$A_i v\ge 1$, and $rv\le 1$ gives $-\log(rv)\ge 0$, so
$C_i=-\log(rv)+A_i v-1\ge 0$. Multiplying~\eqref{eq:scalar-tilt} at $x=r$ by
$u$ produces $-f\log(rv)+u(v+r-2)\le 2(f\log f-f\log u-f+u)$. Taking $E$ and
using $E[uv]=E[(A_i f)v]=E[f(A_i v)]$ (by product independence of coordinate
$i$), $E[ur]=E[f]=E[u]=1$, and $E[f\log u]=E[u\log u]$ yields
\[
 E[f C_i]=E[-f\log(rv)+f(A_i v)-f]\le 2(E[f\log f]-E[u\log u])=2(J(f)-J(u)).
\]

We build the common array $(U_i,W_i,C_i)$ inductively over the finite set $S$
of coordinates on which $f$ depends. If $S=\varnothing$, then $f\equiv 1$ and
we set $U_i=W_i=C_i=0$. When adding a coordinate $i$ to $S$, let $u=A_i f$
(which depends only on $S$), apply the induction hypothesis to $u$ to obtain
$(U',W',C')$ ignoring coordinate $i$, and define
$U_i=\log(f/u)$, $W_i=\log(v/A_i v)$, leaving $U_j=U'_j$ and $W_j=W'_j$ for
$j\neq i$, and set $C_{\rm tot}=C'_{\rm tot}+C_i$. By induction:
(i) $\sum_j U_j=\log f$;
(ii) $E[f C_{\rm tot}]=E[u C'_{\rm tot}]+E[f C_i]\le 2J(u)+2(J(f)-J(u))=2J(f)$
(since $C'_{\rm tot}$ ignores coordinate $i$);
(iii) for every coordinate subset $T$,
\[
 -\sum_{j\notin T}U_j-\sum_{j\notin T}W_j\le C_{\rm tot},
\]
because at each coordinate $j\notin T$ the inequality $\log(A_j v_j)\le A_j v_j-1$
implies $-U_j-W_j=-\log(r_j v_j)+\log(A_j v_j)\le C_j$, while $C_j\ge 0$ for
$j\in T$;
(iv) for every reader $(T,X)$,
\[
 E\Bigl[\exp\Bigl(X+\sum_{j\notin T}U_j\Bigr)\Bigr]=Ee^X,
 \qquad
 E\Bigl[\exp\Bigl(X+\sum_{j\notin T}W_j\Bigr)\Bigr]=Ee^X.
\]
Indeed, in the inductive step at coordinate $i$, the existing quantities
$U'_j,W'_j$ ignore $i$. Conditioning on all coordinates other than $i$: if
$i\in T$, the $i$-th term does not appear and the factor is $1$; if
$i\notin T$, changing coordinate $i$ preserves both $T$ and $X$, so
refreshing coordinate $i$ integrates $e^{U_i}=r_i$ (or $e^{W_i}=v_i/A_i v_i$)
to $1$ while leaving $X$ and the remaining terms fixed. Thus the expectation
reduces to the induction hypothesis on $S$.

Finally, apply the Gibbs variational inequality $E[f Z]\le J(f)+\log E e^Z$
to $Z=X+\sum_{j\notin T}U_j$ using~(iv) and $\sum_{j\in T}U_j=\log f-\sum_{j\notin T}U_j$:
\[
 E[f X]+J(f)-b_T=E[f Z]\le J(f)+\log E e^X,
\]
giving $E[f X]-\log E e^X\le b_T$. Taking $X\equiv 0$ yields $b_T\ge 0$.
Applying Gibbs to $Z=\sum_{j\notin T}W_j$ (with $X\equiv 0$, so
$\log E e^Z=0$) gives $E[f\sum_{j\notin T}W_j]\le J(f)$. By~(i) and~(iii),
$\sum_{j\in T}U_j=\log f-\sum_{j\notin T}U_j\le\log f+\sum_{j\notin T}W_j+C_{\rm tot}$;
multiplying by $f$ and taking expectations gives
$b_T\le J(f)+J(f)+2J(f)=4J(f)$.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Multiplicity two]\label{thm:readers}
For finitely many such readers of multiplicity at most two, $Y=\sum_j X_j$ satisfies
\[
 16\log E e^Y\le\sum_j\log E e^{16X_j},\qquad
 \operatorname{Var}Y\le16\sum_j\operatorname{Var}X_j .
\]
For binary $X_j$ with $m=EY$ the probabilities of $Y\ge ym$ for $y\ge1$ and $Y\le ym$ for $0\le y\le1$ are at most $\exp(-mH(y)/16)$.
\end{theorem}
\begin{proof}
Let $(T_j,X_j)_{j\in I}$ be a finite family of readers of multiplicity at
most~$2$, and let $f>0$ satisfy $Ef=1$ with common array $U$ from
Lemma~\ref{lem:densities}. Sample an independent uniform subset $B\subseteq I$
(including each $j$ with probability $1/2$), writing $E_*$ for the
expectation over $B$, and set $T_*(x)=\bigcup_{j\in B}T_j(x)$ and
$T_{\rm all}(x)=\bigcup_{j\in I}T_j(x)$. On any input $x$, each coordinate
$i$ belongs to $m_i(x)=\#\{j:i\in T_j(x)\}\in\{0,1,2\}$ read sets, so its
discovery probability $P_*(i\in T_*(x))$ equals $0,1/2,3/4$ for
$m_i(x)=0,1,2$ respectively. In all three cases,
$m_i(x)=4P_*(i\in T_*(x))-\mathbf1_{\{i\in T_{\rm all}(x)\}}$.
Multiplying by $f(x)U_i(x)$, summing over $i$, and taking $E$ yields the
exact identity $\sum_j b_{T_j}=4E_* b_{T_*}-b_{T_{\rm all}}$. Because every
fixed union $\bigcup_{j\in B}T_j$ is itself a valid read set for the constant
output $0$, Lemma~\ref{lem:densities} gives $b_{T_*}\le 4J(f)$ and
$b_{T_{\rm all}}\ge 0$, whence $\sum_j b_{T_j}\le 16J(f)$.

Choose the tilted density $f=e^Y/E e^Y$, which satisfies $f>0$, $Ef=1$, and
$E[fY]=J(f)+\log E e^Y$. Applying Lemma~\ref{lem:densities} to each reader
$(T_j,16X_j)$ and summing over $j$ gives
\[
 16(J(f)+\log E e^Y)=\sum_j E[f\cdot 16X_j]
 \le\sum_j b_{T_j}+\sum_j\log E e^{16X_j}
 \le 16J(f)+\sum_j\log E e^{16X_j}.
\]
Canceling $16J(f)$ yields $16\log E e^Y\le\sum_j\log E e^{16X_j}$.
Replacing $X_j$ by $t X_j$ ($t\in\mathbb R$), the smooth function
$F(t)=\sum_j\log E e^{16tX_j}-16\log E e^{tY}$ satisfies $F(t)\ge 0=F(0)$
for all $t$ and $F'(0)=0$, so $F''(0)\ge 0$. Since the second derivative of
$t\mapsto\log E e^{tZ}$ at $t=0$ is $\operatorname{Var}Z$, this gives
$256\sum_j\operatorname{Var}X_j-16\operatorname{Var}Y\ge 0$, proving
$\operatorname{Var}Y\le 16\sum_j\operatorname{Var}X_j$.

Now assume $X_j\in\{0,1\}$ with $p_j=E X_j$ and $m=\sum_j p_j=EY$. For any
$z\in\mathbb R$, applying the exponential inequality to $(z/16)X_j$ and using
$\log(1+u)\le u$ gives
\[
 16\log E e^{zY/16}\le\sum_j\log\bigl(1+p_j(e^z-1)\bigr)\le(e^z-1)m,
\]
so $E e^{zY/16}\le\exp((e^z-1)m/16)$. For $y\ge 1$, Markov's inequality at
$z=\log y\ge 0$ yields
$P(Y\ge ym)\le e^{-zym/16}E e^{zY/16}\le\exp(-m(y\log y-y+1)/16)=\exp(-mH(y)/16)$.
For $0<y\le 1$, the same inequality at $z=\log y\le 0$ bounds $P(Y\le ym)$
by $\exp(-mH(y)/16)$. At $y=0$, since $Y\ge 0$ we have
$P(Y\le 0)=P(Y=0)\le E e^{zY/16}\le\exp((e^z-1)m/16)$ for every $z\in\mathbb R$;
letting $z\to-\infty$ gives $P(Y\le 0)\le e^{-m/16}=e^{-mH(0)/16}$.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Circuits and a three-group test}\label{sub:readers-2}

\begin{lemma}[The orientation inequality]\label{lem:orientation}
Consider a finite circuit on independent finite inputs. Starts are distinct, steps have unique incoming states and avoid starts, and each input is queried at at most two states. Changing an unqueried input there preserves local queries, signal and step. Suppose terminal states signal distinct exit labels in the start set, which has size $r\ge3$. Color starts by three cyclic groups. Let $Z$ be $+1$ or $-1$ if all destinations advance or retreat one group respectively, and zero otherwise. Then
\[
 4P(Z=1)P(Z=-1)\le\operatorname{Var}Z\le9P(Z=0).
\]
\end{lemma}
\begin{proof}
Let $S$ be the finite state space, $I$ the start index set of size $r\ge 3$,
and $x$ an input configuration. Because steps never enter a start state and
every state has at most one predecessor, a path started from $\mathrm{start}(a)$
can never revisit a state (the first repeated state would either be a start or
have two distinct predecessors) and therefore terminates in at most $|S|$
steps. For the same reason, paths from distinct starts $a\neq b$ are
state-disjoint. Let $T_a(x)$ be the union of input coordinates queried along
the path from $a$. Changing any coordinate $i\notin T_a(x)$ leaves local
queries, signals, and steps unchanged at every visited state, hence leaves
$T_a(x)$ and the terminal exit label $\phi_x(a)\in I$ unchanged. Moreover,
since each coordinate $i$ is queried at at most two states in $S$ and the
start paths are disjoint, at most two starts query $i$ on input $x$.

Since terminal states signal distinct labels in $I$, the exit map
$\phi_x:I\to I$ is injective and hence a bijection on the finite set $I$.
If changing coordinate $i$ to $b$ changes $\phi_x$ (in particular, if it
changes $Z(x)$), then $\phi_{x[i\mapsto b]}(a)\neq\phi_x(a)$ for some
$a\in I$; taking $d\in I$ with $\phi_x(d)=\phi_{x[i\mapsto b]}(a)$ gives
$d\neq a$ and $\phi_{x[i\mapsto b]}(d)\neq\phi_x(d)$ by injectivity of
$\phi_{x[i\mapsto b]}$. Both $a$ and $d$ must therefore belong to
$\{j:i\in T_j(x)\}$, so every coordinate pivotal for $Z$ at $x$ is read by
\emph{exactly} two starts: $m_i(x):=\#\{j:i\in T_j(x)\}=2$.

For each $a\in I$, let $X_a(x)\in\{-1,0,+1\}$ be the local group vote of
$\phi_x(a)$ relative to $a$ ($+1$ if the group advances by one, $-1$ if it
retreats by one, $0$ if unchanged). Then $(T_a,X_a)$ is a reader, and
$X_a(x)=Z(x)$ whenever $Z(x)\in\{\pm 1\}$, while $|Z(x)-X_a(x)|\le 1$ when
$Z(x)=0$; hence $E[(Z-X_a)^2]\le P(Z=0)$ for every $a$.

Now build martingale-like residuals $M_a$ inductively over the finite set of
coordinates $S_0$ on which a function $f$ depends (initialized at $f=Z$):
when eliminating coordinate $i$ by replacing $f$ with $A_i f$, set
$d_i=f-A_i f$ and add $\mathbf1_{\{i\notin T_a\}}d_i$ to $M_a$. At each step,
$E[d_i\mid\text{off }i]=0$, while $\mathbf1_{\{i\notin T_a\}}$ and the
remaining sum $M'_a$ do not change when coordinate $i$ is refreshed (on
$i\notin T_a$). Thus the cross term vanishes:
$E[\mathbf1_{\{i\notin T_a\}}d_i\,M'_a]=0$, giving
$E[(\mathbf1_{\{i\notin T_a\}}d_i+M'_a)^2]\le E[d_i^2]+E[(M'_a)^2]$.
Since $\operatorname{Var}f=E[d_i^2]+\operatorname{Var}(A_i f)$, induction
yields $E[M_a^2]\le\operatorname{Var}f$ for every $a$. Furthermore, for each
step $i$, when $i\notin T_a$ the quantity $X_a$ is independent of coordinate
$i$, so $E[\mathbf1_{\{i\notin T_a\}}d_i X_a]=0$. Summing over $a\in I$ gives
\[
 \sum_{a\in I}E\bigl[\mathbf1_{\{i\notin T_a\}}d_i(Z-X_a)\bigr]
 =E\bigl[(r-m_i)d_i Z\bigr].
\]
Because $m_i(x)$ does not depend on coordinate $i$ (for each $a$, whether
$i\in T_a$ is determined before querying $i$) and $(2-m_i(x))Z(x)$ is
constant in coordinate $i$ (any coordinate changing $Z$ has $m_i=2$), we have
$E[(2-m_i)d_i Z]=0$, so $E[(r-m_i)d_i Z]=(r-2)E[d_i Z]$. Telescoping over all
coordinates with $f=Z$ produces
\[
 \sum_{a\in I}E[M_a(Z-X_a)]=(r-2)\operatorname{Var}Z.
\]
Using $6M_a(Z-X_a)\le M_a^2+9(Z-X_a)^2$ (from $(M_a-3(Z-X_a))^2\ge 0$),
taking expectations, and summing over the $r$ starts gives
\[
 6(r-2)\operatorname{Var}Z\le r\operatorname{Var}Z+9r\,P(Z=0).
\]
Since $r\ge 3$, we have $6(r-2)-r=5r-12\ge r$, so dividing by $r$ yields
$\operatorname{Var}Z\le 9P(Z=0)$. Finally, for any $\{-1,0,1\}$-valued
variable with $p_+=P(Z=1)$ and $p_-=P(Z=-1)$,
\[
 \operatorname{Var}Z=p_++p_--(p_+-p_-)^2
 =(p_++p_-)(1-p_+-p_-)+4p_+p_-\ge 4p_+p_-,
\]
completing the proof.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Refinement at fixed finite support}\label{sub:readers-3}

\begin{proposition}[From gates to Poisson records]\label{prop:mesh}
Fix finite $F$. For a fixed finite family of word scores each bounded in absolute value by $C\exp(a\,\mathrm{size})$ with $a,C\ge0$, the variance bound of Theorem~\ref{thm:readers} holds if their approximations on every mesh admit readers of multiplicity two or less. For an exponentially bounded score $Y$ approximated on each mesh by a sum of such binary readers, possibly varying in number, $\operatorname{Var}Y\le16\mathbb E Y$ and both binary tail bounds hold with $m=\mathbb E Y$.
\end{proposition}
\begin{proof}
Fix a finite edge set $F\subset E$. For a single clock $(N,U)\sim\kappa_s$
and any measurable subset $A\subseteq[0,1]$, conditioning on $N=k$ shows that
the void event $\{\forall j<N,\,U_j\notin A\}$ has probability
$\sum_{k=0}^\infty e^{-\lambda}\frac{\lambda^k}{k!}(1-|A|)^k=e^{-\lambda|A|}$.
Given a finite measurable partition $(B_j)_{j\in J}$ of $[0,1]$, let
$b_j\in\{0,1\}$ indicate whether at least one active time falls in $B_j$.
For any disjoint subsets $Z,T\subseteq J$, induction on $|T|$ using
$\{b_Z=0,\,b_{T\cup\{i\}}=1\}=\{b_Z=0,\,b_T=1\}\setminus\{b_{Z\cup\{i\}}=0,\,b_T=1\}$
and additivity of Lebesgue measure over disjoint bins gives
\[
 \kappa_s(b_Z=0,\,b_T=1)
 =\Bigl(\prod_{j\in Z}e^{-\lambda|B_j|}\Bigr)
  \Bigl(\prod_{j\in T}(1-e^{-\lambda|B_j|})\Bigr).
\]
Hence the occupancy bits $(b_{i,e,j})$ across layers $i<M$, edges $e\in F$,
and bins $j\in J$ form a finite product of independent Bernoulli random
variables under $\mathbb P_s$, matching the finite product law $P$ of
Theorem~\ref{thm:readers}.

For each $n\ge 1$, partition $[0,1]$ into the $n$ bins
$B_{n,j}=\{u\in[0,1]:\min(\lfloor nu\rfloor,n-1)=j\}$ ($0\le j<n$). Retaining
the $M$ time layers separately, write $R_F=(u_F(\omega_i))_{0\le i<M}$ for the
ordered $M$-layer edge-word record on $F$, whose size is the total word length
$|R_F|=\sum_{i<M}|u_F(\omega_i)|=N_F$. Form the mesh approximation
$R_F^{(n)}$ by replacing the ticks in each layer $i<M$ separately with the
occupied gates in increasing order of bin $j$ and edge $e$ (using a fixed
order on $F$). On the full-measure event of Proposition~\ref{prop:clocks}
where all relative times in every layer are distinct, once $n$ exceeds the
reciprocal of the minimum of $1$ and all positive within-layer pairwise time
gaps among the finitely many active ticks on $F$ in layers $0,\dots,M-1$
(layers containing fewer than two ticks require no separation condition),
distinct active ticks fall into distinct bins in the exact same chronological
order in every layer, so $R_F^{(n)}=R_F$ eventually almost surely.

Because the size of $R_F^{(n)}$ is at most the total number
$N_F=\sum_{i<M,e\in F}N_{i,e}\sim\mathrm{Pois}(|F|s)$ of active ticks on $F$,
any score $X$ on $M$-layer records satisfying $|X(r)|\le C e^{a|r|}$ is
dominated uniformly in $n$ by $C e^{a N_F}$, which lies in $L^2(\mathbb P_s)$
because Poisson random variables have all exponential moments. By dominated
convergence, means and variances of the mesh approximations (with the score
function on records held fixed) converge to those of the limiting record
scores. For a fixed finite family $(X_j)$, passing the finite-mesh bound
$\operatorname{Var}(\sum_j X_j^{(n)})\le 16\sum_j\operatorname{Var}X_j^{(n)}$
from Theorem~\ref{thm:readers} to $n\to\infty$ gives the first claim.

For a score $Y$ approximated on mesh $n$ by a sum $Y^{(n)}=\sum_j X_j^{(n)}$
of binary readers of multiplicity at most two, each binary variable satisfies
$\operatorname{Var}X_j^{(n)}\le\mathbb E X_j^{(n)}$, so
$\operatorname{Var}Y^{(n)}\le 16\mathbb E Y^{(n)}$; taking $n\to\infty$
gives $\operatorname{Var}Y\le 16\mathbb E Y$. For the tail bounds, fix any
$z\in\mathbb R$ and threshold $\alpha\in\mathbb R$: for any event
$A\subseteq\{zY\ge z\alpha\}$, the same exponential inequality on mesh $n$
gives $\mathbb P_s(zY^{(n)}\ge z\alpha)\le\exp(((e^z-1)\mathbb E Y^{(n)}-z\alpha)/16)$.
Since $R_F^{(n)}=R_F$ eventually almost surely, the left-hand side
converges to $\mathbb P_s(zY\ge z\alpha)$ while $\mathbb E Y^{(n)}\to m=\mathbb E Y$,
giving $\mathbb P_s(zY\ge z\alpha)\le\exp(((e^z-1)m-z\alpha)/16)$. Setting
$\alpha=ym$ and $z=\log y$ gives $\exp(-mH(y)/16)$ for $y\ge 1$ (upper tail)
and $0<y\le 1$ (lower tail). At $y=0$, passing the finite-mesh bound
$\mathbb P_s(Y^{(n)}\le 0)\le\exp(-\mathbb E Y^{(n)}/16)$ directly to
$n\to\infty$ gives $\mathbb P_s(Y\le 0)\le e^{-m/16}$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[Concentration of accepted entrances]\label{prop:passages}
For finite $U\subset V$, cut set $C\subset V$ and any predicate of the entering edge and its single recorded history, let $Y$ count the accepted passages into $U$. Then $Y$ is measurable, nonnegative and integrable. For $m=\mathbb E_sY$,
\[
 \mathbb E_sY^2\le m^2+16m,\qquad
 \mathbb E_s e^{zY}\le\exp((e^{16z}-1)m/16)\quad(z\in\mathbb R).
\]
In particular $\mathbb P_s(Y\le r/4)\le e^{-r/64}$ for $r\le m$ and $\mathbb P_s(Y\ge r)\le e^{-r/64}$ for $r\ge4m$.
\end{proposition}
\begin{proof}
Let $F\subset E$ be the finite set of all bonds having at least one endpoint
in $U$. Every passage entering $U$ enters across a boundary tick on $F$ in one
of the layers $0,\dots,M-1$, and its trace inside $U$ (until exiting $U$ or
stopping at a cut in $C$ at time zero) records the initial landing, every
subsequent hop, layer advances, and any terminal exit, keeping each visited
site together with its time-zero charge (ordered with the latest arrival
first). An entrance is accepted when the prescribed predicate holds on some
finite initial portion of this history. Because all such decisions depend only
on the ordered $M$-layer record $R_F=(u_F(\omega_i))_{0\le i<M}$, $Y$ is a
measurable function of $R_F$ and satisfies the linear bound $0\le Y\le N_F$
(where $N_F=|R_F|\sim\mathrm{Pois}(|F|s)$ is the total incident tick count).
Hence $Y, Y^2$, and $e^{zY}\le e^{|z|N_F}$ all lie in $L^1(\mathbb P_s)$ for
every $z\in\mathbb R$.

On each mesh refinement $n$, represent the occupied gates as a binary array
over $F\times\{0,\dots,M-1\}\times\{0,\dots,n-1\}$, producing the approximate
$M$-layer record $R_F^{(n)}$ and its passage count $Y^{(n)}\le N_F$. For each
potential boundary entrance gate $g$, define a binary reader $(T_g,X_g)$ that
checks whether $g$ is occupied and, if so, follows the discrete trace inside
$U$ until exit or cut, recording every gate inspected along the way (including
empty intermediate gates skipped on incident edges) in $T_g$ and setting
$X_g=1$ if the recorded history satisfies the given predicate. Changing any
gate outside $T_g$ leaves every hop decision along the trace from $g$
unchanged, preserving both $T_g$ and $X_g$. Moreover, each gate $w$ sits on
an edge $e\in F$ with two endpoints $\{e_1,\partial e\}$; tracing backward
deterministically from each of the two sides of $w$ at the moment of $w$
leads to at most one entering boundary gate per side. Therefore every gate
$w$ belongs to $T_g$ for at most two entrances $g$, establishing multiplicity
at most two.

Applying Proposition~\ref{prop:mesh} (and passing the finite-mesh bound
$\mathbb E_s e^{z Y^{(n)}}\le\exp((e^{16z}-1)\mathbb E_s Y^{(n)}/16)$ from
Theorem~\ref{thm:readers} to $n\to\infty$ by dominated convergence using
$e^{zY^{(n)}}\le e^{|z|N_F}\in L^1(\mathbb P_s)$) yields
$\operatorname{Var}Y\le 16m$, i.e., $\mathbb E_s Y^2\le m^2+16m$, and
$\mathbb E_s e^{zY}\le\exp((e^{16z}-1)m/16)$ for all $z\in\mathbb R$.
Finally, if $r\le m$, taking $z=-1/16$ in Markov's inequality and using
$e^{-1}\le 1/2$ gives
\[
 \mathbb P_s(Y\le r/4)
 \le e^{r/64}\exp\bigl((e^{-1}-1)m/16\bigr)
 \le\exp\bigl(r/64-m/32\bigr)\le e^{-r/64}.
\]
Similarly, if $r\ge 4m$, taking $z=1/32$ and using $e^{1/2}\le 2$ gives
\[
 \mathbb P_s(Y\ge r)
 \le e^{-r/32}\exp\bigl((e^{1/2}-1)m/16\bigr)
 \le\exp\bigl(-r/32+m/16\bigr)\le e^{-r/64}. \qedhere
\]
\end{proof}

\Needspace{9\baselineskip}
\section{From infinite orbits to growing flux}\label{sec:orbits}

This section enters the contradiction argument under $\theta(s)>0$. Combining
null-preservation under local insertions with the three-group orientation
inequality of Section~\ref{sec:readers}, we rule out any finite positive
number of infinite orbits, deduce that the strip conductance $K(n)$ diverges
through all integers, and extract abundant good dyadic scales on which the
crossing flux $h_m$ varies by at most a bounded factor. These good scales
drive the geometric constructions of Sections~\ref{sec:tubes}--\ref{sec:closing}
and the dyadic band ladder of Section~\ref{sec:bands}.

\Needspace{6\baselineskip}
\subsection{Order observed in distant windows}\label{sub:orbits-1}

Write $x\preceq y$ if an iterate of $\pi_s$ of nonnegative order sends $x$ to $y$. A representative set contains one point on each infinite orbit and no other points. Write $A\prec B$ when both are finite representative sets, $A$ is nonempty and no point of $B$ reaches one of $A$.

Angel~\cite[proof of Proposition~5]{Angel} modifies clocks near the
end of the time interval. El Alami, Pete and
Tim\'ar~\cite[Theorem~1.1 and Sec.~3.1]{EPT} use a related modification
to prove indistinguishability of infinite interchange cycles on Cayley
graphs. We insert rings at the beginning to interchange two departures
and control the order of visits to distant sets.

\Needspace{6\baselineskip}
\begin{lemma}[Null preservation and remote order]\label{lem:separate}
Every almost-sure predicate of $\pi_s$ holds almost surely for $\pi_s\circ(x\,y)$ for any fixed $x,y$. For finite $D,E$ and $v_n$ eventually outside every finite set,
\[
 \mathbb P_s\{\exists i,j\in D,\ u,w\in E:
 i\preceq u+v_n,\ w+v_n\preceq j\}\longrightarrow0 .
\]
\end{lemma}
\begin{proof}
First fix a single bond $e\in E$ joining $e_1$ and $\partial e$. Consider the
product $\mathbb P_s\otimes\mathrm{Unif}[0,1]$ and the map $(\omega,a)\mapsto\omega'$
that increments the count $N_{0,e}$ of bond $e$ in layer $0$ by $1$, assigns
relative time $a$ to the newly activated tick $(e,N_{0,e})$, and leaves all
other coordinates unchanged. Because $\lambda=s/M>0$, the pushforward of
$\mathrm{Pois}(\lambda)$ under $k\mapsto k+1$ is absolutely continuous with
respect to $\mathrm{Pois}(\lambda)$, and hence the law of $\omega'$ is
absolutely continuous with respect to $\mathbb P_s$. Now suppose a predicate
$Q(\pi)$ holds for $\mathbb P_s$-almost every $\pi_s(\omega)$. Then
$Q(\pi_s(\omega'))$ holds for $(\mathbb P_s\otimes\mathrm{Unif}[0,1])$-almost
every $(\omega,a)$. By Fubini's theorem, for $\mathbb P_s$-almost every
$\omega$ (which is also regular in every layer and has positive relative times
at all active ticks), $Q(\pi_s(\omega'))$ holds for Lebesgue-almost every
$a\in[0,1]$. Choosing a finite closed set $S$ for layer $\omega_0$ containing
both $e_1$ and $\partial e$, let $a_*$ be the minimum of $1$ and the relative
times of all finitely many active ticks of $\omega_0$ on $E(S)$; then $a_*>0$
almost surely. For every $a\in(0,a_*)$, the inserted tick is executed strictly
before all old ticks on $S$ in layer $0$ and leaves all sites outside $S$
unaffected, so $\pi_s(\omega')=\pi_s(\omega)\circ(e_1\ \partial e)$. Since
$(0,a_*)$ has positive Lebesgue measure, some $a\in(0,a_*)$ satisfies
$Q(\pi_s(\omega'))$, establishing $Q(\pi_s(\omega)\circ(e_1\ \partial e))$
almost surely. Any transposition $(x\,y)$ is a finite product of
nearest-neighbor transpositions (for a lattice path from $x$ to $y$ with
successive edge transpositions $s_1,\dots,s_k$, the endpoint transposition is
$s_1\cdots s_k s_{k-1}\cdots s_1$), so composing this property along the path
proves the first claim.

Next, for any map $\pi:V\to V$ and fixed sites $x,z\in V$, the intervening
set $\mathrm{Via}(\pi,x,z)=\{y\in V:x\preceq y\preceq z\}$ is finite: if the
forward orbit of $x$ eventually repeats (say $\pi^a x=\pi^b x$ with $a<b$)
then the entire forward orbit has size at most $b+1$; otherwise, if
$z=\pi^t x$, any $y=\pi^m x$ reaching $z$ must have $m\le t$. Now fix
$i,j\in D$ and $u,w\in E$, and write $U=u+v_n$, $W=w+v_n$. Suppose $i\preceq U$
and $W\preceq j$ under $\pi_s$. If $U=i$, then $v_n=i-u$; if
$W\preceq i\preceq U$ or $W\preceq j\preceq U$, then $i$ or $j$ lies in
$\mathrm{Via}(\pi_s,W,U)$. Otherwise none of these three cases holds: then the
shortest forward segment from $W$ to $j$ avoids $i$ and the shortest forward
segment from $i$ to $U$ avoids $j$ before their terminal points, so under the
modified map $\pi_s\circ(i\,j)$ (which sends the arrival at $j$ onto the
departure from $i$) we obtain $W\preceq j\preceq U$, placing $j$ in
$\mathrm{Via}(\pi_s\circ(i\,j),W,U)$.

For any fixed sites $x,z,q$ and any escaping sequence $v_n$, translation
invariance of $\mathbb P_s$ gives
\[
 \mathbb P_s\bigl(q\in\mathrm{Via}(\pi_s,w+v_n,u+v_n)\bigr)
 =\mathbb P_s\bigl(q-v_n\in\mathrm{Via}(\pi_s,w,u)\bigr)\longrightarrow 0
\]
by dominated convergence, because $\mathrm{Via}(\pi_s,w,u)$ is finite on every
sample while $q-v_n$ eventually leaves every finite set. To pass such a
vanishing sequence of probabilities $\mathbb P_s(A_n(\pi_s))\to 0$ (here
$A_n(\pi)=\{j\in\mathrm{Via}(\pi,w+v_n,u+v_n)\}$) through the fixed
transposition $(i\,j)$, suppose for contradiction that
$\mathbb P_s(A_n(\pi_s\circ(i\,j)))\ge\varepsilon>0$ along a subsequence.
Passing to a further subsequence $(n_k)$ with
$\sum_k\mathbb P_s(A_{n_k}(\pi_s))<\infty$, the Borel--Cantelli lemma implies
that $\neg A_{n_k}(\pi_s)$ holds for all large $k$ almost surely. By the first
assertion, $\neg A_{n_k}(\pi_s\circ(i\,j))$ also holds for all large $k$ almost
surely, so $\mathbb P_s(A_{n_k}(\pi_s\circ(i\,j)))\to 0$ by bounded
convergence, a contradiction. Taking a finite union over
$(i,j,u,w)\in D^2\times E^2$ gives the claimed limit.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Comparison with the exterior fixed]\label{lem:exterior}
Let $f,g$ be measurable selectors in fixed finite windows using finite edge sets $J_f,J_g$. Set $A=\{f\prec g\}$, $B=\{g\prec f\}$ and $E_0=(A\cup B)^c$. For any $J$ disjoint from $J_f\cup J_g$, replacing all its clocks by independent copies gives
\[
 \mathbb P_s^{\otimes2}\{\omega\in A,\ \omega[J:\zeta]\in B\}
 \le 3\mathbb P_s(E_0).
\]
\end{lemma}
\begin{proof}
First assume $J$ is finite. By Fubini's theorem and Proposition~\ref{prop:clocks},
for $\mathbb P_s$-almost every exterior $\omega$, every layer $\omega_i$ is
regular and for $\mathbb P_s$-almost every replacement $\zeta$ the merged
clocks of $\omega[J:\zeta]$ have distinct relative times in every layer. Fix
such an exterior $\omega$, and choose for each layer $i<M$ a finite closed set
$S_i$ for $\omega_i$ containing all endpoints of $J$. Replacing clocks on $J$
keeps every $S_i$ closed under active edges of $\omega[J:\zeta]_i$ and leaves
each layer bijection outside $S_i$ unchanged. On the $n$-bin mesh over $J$
(as in Proposition~\ref{prop:mesh}), define the layer-$i$ mesh bijection inside
$S_i$ by merging the fixed exterior switches of $\omega_i$ on $E(S_i)\setminus J$
with the occupied mesh gates on $J$ in chronological order (retaining the
original layer bijection outside $S_i$), and compose over layers $0,\dots,M-1$
to obtain $P_n(\zeta)$.

Each variable mesh gate $g$ sits at a fixed chronological position in its layer
between two endpoints $\{e_1,\partial e\}$; when evaluating $P_n$, the only
input states that inspect the bit at $g$ are the inverse images of $e_1$ and
$\partial e$ under the preceding bijection. Changing an uninspected bit leaves
the entire inspected path and its query set unchanged, so $P_n$ defines a
finite bijective routing on independent binary inputs. Moreover, for
$\mathbb P_s$-almost every $\zeta$, once the mesh resolves all positive time
gaps among the finitely many active ticks of $\omega[J:\zeta]$ on
$\bigcup_{i<M}E(S_i)$, the map $P_n(\zeta)$ agrees identically on $V$ with
$\pi_s(\omega[J:\zeta])$.

Fix such a finite routing $P=P_n$ and the two candidate finite subsets
$A_0=f(\omega)$ and $B_0=g(\omega)$ (which do not depend on clocks in $J$
since $J\cap(J_f\cup J_g)=\varnothing$). If no input realizes $A_0\prec B_0$,
then the left-hand side is zero. Otherwise, let $S\subset V$ be the finite
interval hull of the sites where $P$ can vary together with $A_0\cup B_0$ and
their preimages under a reference input (closing under all finite intervening
sets $\mathrm{Via}(\cdot,u,v)$, finite by Lemma~\ref{lem:separate}). Because
$P(y)$ agrees with the reference bijection outside $S$, the image $O=P(y)(S)$
is independent of the input $y$, and the interval-hull property prevents any
outgoing trajectory from re-entering $S$. Pair $O\setminus S$ with
$S\setminus O$ by an arbitrary fixed bijection. Cutting the discrete routing
at the three groups $A_0$, $B_0$, and the paired boundary $S\setminus O$
produces a closed finite circuit with $r\ge 3$ starts: when $A_0\prec B_0$
every start advances cyclically ($Z=+1$), and when $B_0\prec A_0$ every start
retreats ($Z=-1$). Lemma~\ref{lem:orientation} therefore yields
$4p_+p_-\le 9p_0$ on every mesh $n$.

Passing $n\to\infty$ by bounded convergence with $\omega$ fixed gives, for
$\mathbb P_s$-almost every $\omega$,
\[
 \mathbb P_s(\zeta:\omega[J:\zeta]\in A)\cdot
 \mathbb P_s(\zeta:\omega[J:\zeta]\in B)
 \le\frac{9}{4}\,\mathbb P_s(\zeta:\omega[J:\zeta]\in E_0)
 \le 3\,\mathbb P_s(\zeta:\omega[J:\zeta]\in E_0).
\]
Integrating this measurable conditional inequality over $\omega$ under
$\mathbb P_s$ (and using that resampling $J$ independently twice produces the
pair $(\omega,\omega[J:\zeta])$ in law) yields
$\mathbb P_s^{\otimes 2}\{\omega\in A,\,\omega[J:\zeta]\in B\}\le 3\mathbb P_s(E_0)$
for every finite $J$ disjoint from $J_f\cup J_g$.

For an arbitrary (possibly infinite) edge set $J$ disjoint from $J_f\cup J_g$,
approximate the measurable event $B$ in symmetric difference to arbitrary
accuracy $\varepsilon>0$ by a cylinder event depending on a finite edge set
$K_0$. Taking $K=J\cap K_0$ (which is finite and disjoint from $J_f\cup J_g$),
$\omega[J:\zeta]$ and $\omega[K:\zeta]$ agree on $K_0$, so their $B$-membership
differs with probability at most $2\varepsilon$. Applying the finite-$K$ bound
and letting $\varepsilon\downarrow 0$ yields the inequality for general $J$.
\end{proof}

Write $\mathcal M_k(D)$ for the event that the finite set $D$ meets at least $k$ distinct infinite orbits of $\pi_s$.

\Needspace{6\baselineskip}
\begin{proposition}[No finite positive number of infinite orbits]\label{prop:many}
The event that a nonempty finite representative set exists is null. If $\theta(s)>0$, then for every fixed $k\ge0$ and every sequence of finite sets $D_n$ eventually containing each site,
$\mathbb P_s(\mathcal M_k(D_n))\to1$.
\end{proposition}
\begin{proof}
First note that $\mathbb P_s$ is ergodic under spatial translations: if a
measurable event $E$ satisfies $\tau_v^{-1}E=E$ almost surely for all
$v\in\mathbb Z^2$, approximate $E$ by a finite-cylinder event on a finite
edge set $J_0$ so that resampling $J_0^c$ changes membership in $E$ with
probability less than $\frac12\mathbb P_s(E)\mathbb P_s(E^c)$. Choosing $v$
with $(J_0+v)\cap J_0=\varnothing$ couples two independent samples
$(\omega,\zeta)$ via the intermediate sample $\eta=\omega[J_0^c:\zeta]$
(which agrees with $\omega$ on $J_0$ and with $\zeta$ on $J_0+v$), giving
$\mathbb P_s(E)\mathbb P_s(E^c)<\mathbb P_s(E)\mathbb P_s(E^c)$, so
$\mathbb P_s(E)\in\{0,1\}$.

Suppose for contradiction that the translation-invariant event $\mathcal E$
that a nonempty finite representative set exists has positive probability; by
ergodicity $\mathbb P_s(\mathcal E)=1$. Enumerating
all finite subsets of $\mathbb Z^2$, a finite collection captures a
representative set with probability arbitrarily close to $1$, and cylinder
approximation yields a local selector $f$ taking values in a finite window
$D_f$ and depending only on a finite edge set $J_f$ such that $f$ fails to
output a valid representative set with probability less than $1/400$.
Translate $f$ by a vector $v_0$ so that $J_{f'}=J_f+v_0$ is disjoint from
$J_f$, set $D=D_f\cup(D_f+v_0)$, and then choose a large shift $v$ so that
$g=\tau_v f$ and $g'=\tau_v f'$ live in a distant window $E=D+v$ with
$(J_f\cup J_g)\cap(J_{f'}\cup J_{g'})=\varnothing$, and so that by
Lemma~\ref{lem:separate} the mixed-order event
$X\cap Y=\{\exists i,j\in D,\,u,w\in E:i\preceq u,\,w\preceq j\}$ has
probability at most $1/200$, where $X=\{\exists i\in D,u\in E:i\preceq u\}$
and $Y=\{\exists w\in E,j\in D:w\preceq j\}$. Then for each pair $(f,g)$ and
$(f',g')$, the total failure event (either selector invalid, or $X\cap Y$)
has probability at most $1/100$.

Reversing layer order and replacing each relative time $U$ by $1-U$ preserves
$\mathbb P_s$ and replaces $\pi_s$ by $\pi_s^{-1}$ almost surely (off the
null tie event of Proposition~\ref{prop:clocks}). Hence
$\mathbb P_s(X)=\mathbb P_s(Y)=:p$. Since $(X\cup Y)^c$ is contained in the
failure event of $(f,g)$, we have $1-1/100\le \mathbb P_s(X\cup Y)\le 2p$
and $2p=\mathbb P_s(X\cup Y)+\mathbb P_s(X\cap Y)\le 1+1/100$, so
$p\in[2/5,3/5]$ and therefore $p(1-p)\ge 1/5$.

On the other hand, let $J=J_{f'}\cup J_{g'}$ (disjoint from $J_f\cup J_g$).
For two independent samples $(\omega,\zeta)$, setting $\eta=\omega[J:\zeta]$
(which also equals $\zeta[J^c:\omega]$) gives
\[
 p(1-p)=\mathbb P_s^{\otimes 2}(\omega\in X,\,\zeta\in X^c)
 \le\mathbb P_s^{\otimes 2}(\omega\in X,\,\eta\in X^c)
   +\mathbb P_s^{\otimes 2}(\zeta\in X^c,\,\eta\in X).
\]
Off the failure event of $(f,g)$ at $\omega$ or $\eta$, having $\omega\in X$
and $\eta\in X^c$ forces $\omega\in\{f\prec g\}$ and $\eta\in\{g\prec f\}$.
Applying Lemma~\ref{lem:exterior} to $(f,g)$ with $J$ (and similarly to
$(f',g')$ with $J^c$) bounds each term by $(3+2)\cdot(1/100)=1/20$, yielding
$p(1-p)\le 1/10$, contradicting $p(1-p)\ge 1/5$. Thus $\mathbb P_s(\mathcal E)=0$.

Finally, if $\theta(s)>0$, then the translation-invariant event that at least
one infinite orbit exists has probability at least $\theta(s)>0$, hence
probability~$1$ by ergodicity. Combined with $\mathbb P_s(\mathcal E)=0$,
almost every sample has infinitely many distinct infinite orbits. For any
fixed $k\ge 0$, picking $k$ witnesses on distinct infinite orbits, every
sequence $D_n$ eventually containing every site eventually contains all $k$
witnesses, so $\mathbb P_s(\mathcal M_k(D_n))\to 1$ by bounded convergence.
\end{proof}

\Needspace{9\baselineskip}
\subsection{First exits and dyadic scale selection}\label{sub:orbits-2}

\begin{proposition}[Crossing lower bound]\label{prop:growing}
For every $k,n\in\mathbb N$,
$k\mathbb P_s(\mathcal M_k(Q_n))\le4(4n+1)h_n$.
If $\theta(s)>0$, then every $h_n>0$ and $K(n)\to\infty$ through all integers. In particular $\mathsf G$ holds, meaning positivity and $K_i\to\infty$.
\end{proposition}
\begin{proof}
Work on the full-measure regular event where traces follow $\pi_s$ between
time-zero points (Lemma~\ref{lem:flux}). Suppose $\mathcal M_k(Q_n)$ holds,
so there is a subset $A\subseteq Q_n$ of size $k$ whose vertices lie on
pairwise distinct infinite orbits of $\pi_s$. Since each $x\in A$ has an
infinite orbit, its forward trace from $\bar x$ eventually leaves the finite
square $Q_{2n}$. Consider the first exit of the trace from $Q_{2n}$ across
one of its four sides in outward direction $d\in\{\pm e_1,\pm e_2\}$, and
trace back to the last departure from the supporting line at signed coordinate
$r_d=n$ prior to that exit. Since the trace stays in $Q_{2n}$ until exit, its
transverse coordinate at that departure lies in $[-2n,2n]$, producing a
width-$n$ crossing counted by $N_d(z,n)$ for one of the $4n+1$ sites $z$ along
that departure wall $W_{d,n}$ in direction $d$. By
Lemma~\ref{lem:flux}, two distinct vertices $x,y\in A$ cannot produce the
same departure tick, because traces visiting a common trace point lie on
comparable forward orbits and $A$ consists of distinct orbits. Hence
\[
 k\,\mathbf1_{\mathcal M_k(Q_n)}
 \le\sum_{d\in\{\pm e_1,\pm e_2\}}\sum_{z\in W_{d,n}}N_d(z,n),
\]
where each wall $W_{d,n}$ has cardinality $4n+1$. Taking expectations and
applying Lemma~\ref{lem:flux} ($\mathbb E_s N_d(z,n)=h_n$) gives
$k\mathbb P_s(\mathcal M_k(Q_n))\le 4(4n+1)h_n$.

Now assume $\theta(s)>0$. Given any $b\in\mathbb R$, choose an integer
$k>40b$. By Proposition~\ref{prop:many}, $\mathbb P_s(\mathcal M_k(Q_n))\to 1$
as $n\to\infty$, so for all sufficiently large $n\ge 1$ we have
$\mathbb P_s(\mathcal M_k(Q_n))>1/2$ and $4n+1\le 5n$. Thus
\[
 20 K(n)=20 n h_n\ge 4(4n+1)h_n\ge\frac{k}{2}>20b,
\]
whence $K(n)>b$. Hence $K(n)\to\infty$ through all integers, and in
particular $K_i=K(2^i)\to\infty$. Since $K(n)=nh_n$ is eventually positive
and $h_n$ is nonincreasing by Lemma~\ref{lem:flux}, every $h_n$ is strictly
positive, establishing $\mathsf G$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Comparable scales]\label{lem:good}
Assume $\mathsf G$. Put $d_i=-\log h_{2^i}$ and let $S_u(i)$ mean $d_{i+u}-d_{\max(0,i-u)}\le10^6(u+1)$. Write $G_{u,w}(i)=S_u(i)\land S_w(i)$. On $S_u(i)$,
\[
 h_m\le e^{10^6(u+1)}h_n
 \quad\text{if }m\ge2^{\max(0,i-u)},\ n\le2^{i+u}.
\]
If $j+u+w\le a$, $a+N+u+w\le b$ and $d_b-d_j\le10^5 N$, at least $N/2$ indices in $[a,a+N)$ are good. If $N\ge\max(1,u+w)$ and $d_{a+4N}-d_a\le10^5N$, some index in $[a,a+4N]$ is good.
\end{lemma}
\begin{proof}
Under $\mathsf G$, every $h_n>0$ and $h_n$ is nonincreasing
(Lemma~\ref{lem:flux}), so $d_i=-\log h_{2^i}$ is nondecreasing in $i$.
(Note also that $d_b-d_j=(b-j)\log 2+\log K_j-\log K_b\le b-j+\log K_j-\log K_b$
for $j\le b$ since $\log 2\le 1$.) Whenever $S_u(i)$ holds and
$m\ge 2^{\max(0,i-u)}$, $n\le 2^{i+u}$, monotonicity of $h$ gives
\[
 \log h_m-\log h_n\le d_{i+u}-d_{\max(0,i-u)}\le 10^6(u+1),
\]
and exponentiating yields $h_m\le e^{10^6(u+1)}h_n$.

Next, for any $r\in\mathbb N$ and indices satisfying $j+r\le a$ and
$a+N+r\le b$, every $k\in\{0,\dots,N-1\}$ has $a+k\ge r$ and
\[
 \sum_{k=0}^{N-1}(d_{a+k+r}-d_{a+k-r})
 =\sum_{l=0}^{2r-1}(d_{a-r+N+l}-d_{a-r+l})
 \le 2r(d_b-d_j),
\]
because each term on the right telescopes across $[a-r,a+r+N)\subseteq[j,b]$
and $d$ is nondecreasing. Writing $\phi_r(i)=(d_{i+r}-d_{\max(0,i-r)})/(r+1)\ge 0$,
dividing by $r+1$ gives $\sum_{k=0}^{N-1}\phi_r(a+k)\le 2(d_b-d_j)$ (valid
even for $r=0$). When $j+u+w\le a$, $a+N+u+w\le b$, and
$d_b-d_j\le 10^5 N$, every index $i=a+k$ failing $G_{u,w}(i)$ has either
$\phi_u(i)>10^6$ or $\phi_w(i)>10^6$, so
\[
 10^6\le 10^6\,\mathbf1_{G_{u,w}(a+k)}+\phi_u(a+k)+\phi_w(a+k).
\]
Summing over $0\le k<N$ yields
\[
 10^6 N\le 10^6\#\{k<N:G_{u,w}(a+k)\}+4(d_b-d_j)
 \le 10^6\#\{k<N:G_{u,w}(a+k)\}+4\cdot 10^5 N,
\]
whence $\#\{k<N:G_{u,w}(a+k)\}\ge\frac{6}{10}N\ge N/2$.
Finally, if $N\ge\max(1,u+w)$ and $d_{a+4N}-d_a\le 10^5 N$, applying this
count to the interior subinterval $[a+N,a+2N)$ inside $[a,a+4N]$ gives at
least $N/2>0$ good indices in $[a+N,a+2N)\subseteq[a,a+4N]$.
\end{proof}

\Needspace{9\baselineskip}
\section{Recovering a local exchange}\label{sec:switches}

To compare trajectory probabilities before and after swapping two paths inside
a finite domain, we decompose the domain into coarse-grained spatial cells
(henceforth called \emph{rooms}) and pass from continuous-time traces to
discrete boundary port-to-port tables. This section establishes bijectivity of
the room exit map, a planar-reciprocity contact and pivot-recovery lemma, a
simultaneous trace-length pace bound, and the quantitative local clock-exchange
and named-insertion inequalities that feed the adaptive weighted renewal of
Section~\ref{sec:renewal}.

\Needspace{6\baselineskip}
\subsection{Ports, cells and first contact}\label{sub:switches-1}

For a finite room $A$ and cut set $C$, the set of \emph{ports} $\mathcal P(A,C)$ consists of the interior arrival points of boundary rings together with the time-zero cut points $\bar x$ for $x\in A\cap C$. The mirror involution $\iota$ interchanges the two sides of each boundary ring while fixing every cut point. Starting from a port, a \emph{trip} follows the trace inside $A$ until its first exit across $\partial A$ or encounter with $A\cap C$, and we denote its terminal point by $\delta_{A,C}$.

\Needspace{6\baselineskip}
\begin{lemma}[The exit permutation]\label{lem:ports}
For every sample $\delta_{A,C}$ is a bijection from the ports to their mirrors, determined measurably by finite incident records. Trips concatenate across a partition into cells. For any finite set of starting points the total cardinality of the time-zero visit sets counted by the visit tally is at most $|A|$.
\end{lemma}
\begin{proof}
Fix a finite room $A\subset V$, a cut set $C\subset V$, and a sample $\omega$.
Form the finite enlarged state space $A\sqcup\mathcal P(A,C)$ and construct a
permutation $f$ of $A\sqcup\mathcal P(A,C)$ by composing finite transpositions
in chronological order across layers $0,\dots,M-1$: at time zero, swap each
$x\in A\cap C$ with its cut port $\bar x$; within each layer, execute every
internal tick on $E^\circ(A)$ as the swap of its two endpoints in $A$, and
execute every boundary tick joining $u\in A$ to $v\notin A$ as the swap
between $u$ and the corresponding boundary port in $\mathcal P(A,C)$. Because
$f$ is a bijection on a finite set, the first-return map $f_{\mathcal P}$
induced by $f$ on $\mathcal P(A,C)$ is a bijection of $\mathcal P(A,C)$ onto
itself. Tracing a particle from a port $p\in\mathcal P(A,C)$ under iterates
of $f$ follows the exact sequence of trace hops inside $A$ until the first
time it exits $A$ or hits $A\cap C$ at time zero, which lands on a port $q$
precisely when the actual trace stops at $\iota(q)$. Since trips are
deterministic (by uniqueness of each hop), $\delta_{A,C}(p)=\iota(f_{\mathcal P}(p))$
is a bijection from $\mathcal P(A,C)$ onto $\iota(\mathcal P(A,C))$. Because
ports and trips depend only on the finite incident tick words of $A$, every
event $\{\delta_{A,C}(p)=q\}$ is a countable Boolean combination of tick-word
events and is therefore measurable.

When a larger finite domain $D$ is partitioned into cells by a labeling
$c:V\to I$, induction along the hops of any trip inside $D$ breaks the trip
at each first exit from the current cell or arrival at $C$, yielding a unique
concatenated itinerary of cell trips. Finally, define the \emph{visit tally} of
an arbitrary starting point $p$ in $A$ to be empty when $p\notin\mathcal P(A,C)$,
and when $p\in\mathcal P(A,C)$ to be the set of time-zero sites visited along
the trip from $p$ up to, but excluding, its terminal stop $\delta_{A,C}(p)$.
Because each time-zero point $\bar x$ ($x\in A$) has a unique incoming hop
along any active trip inside $A$, two distinct starting ports have disjoint
visit tallies inside $A$. Hence, for any finite set of starting points, the
total cardinality of their visit tallies is at most $|A|$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Reversible contact in a partition]\label{lem:pivot}
Suppose the cells are connected and disjoint. Let a first list thread from $x\in Q_r$ to $y\notin Q_n$ with no skipped region, and let the cells touched by a second contain a rim in $Q_n$ around $Q_r$. Omit only letters whose cells lie in $Q_r$ from the contact search. Then a retained pivot exists, with every erased first-list cell up to contact meeting $Q_n$. Exchanging suffixes after the pivot is recoverable. For a common wiring and distinct arrivals across both lists the exchange changes just the two selected departures and preserves disjoint paths.
\end{lemma}
\begin{proof}
For lattice sites $a,b,z\in\mathbb Z^2$ with $d_1(a,b)\le 1$, define the
ray crossing indicators
\[
 \mathrm{up}(a,b,z)=\mathbf1_{\{z_1<a_1\}}\bigl(\mathbf1_{\{z_2<b_2\}}-\mathbf1_{\{z_2<a_2\}}\bigr),
 \qquad
 \mathrm{side}(x,y,a)=\mathbf1_{\{x_1<a_1\}}\bigl(\mathbf1_{\{y_2<a_2\}}-\mathbf1_{\{x_2<a_2\}}\bigr).
\]
Whenever two nearest-neighbor steps $a\to b$ and $x\to y$ have pairwise
distinct endpoints $\{a,b\}\cap\{x,y\}=\varnothing$, direct case inspection
over horizontal and vertical steps verifies the discrete reciprocity identity
\[
 \mathrm{up}(a,b,y)-\mathrm{up}(a,b,x)=\mathrm{side}(x,y,b)-\mathrm{side}(x,y,a).
\]
A rim in $Q_n$ around $Q_r$ consists of four lattice walks contained
respectively below, to the right of, above, and to the left of $Q_r$, all
inside $Q_n$. Summing $\mathrm{up}(a,b,z)$ around the resulting closed loop
gives a ray index $I(z)$ that equals $1$ at every $z\in Q_r$ (the southern,
northern, and western walks contribute $0$ because their edges never meet the
positive horizontal ray from $z$, while the eastern walk starts below $z_2$
and ends at or above $z_2$, so its net signed crossing count telescopes to $1$)
and $0$ at every $z\notin Q_n$ (since $z$ lies outside the bounding box $Q_n$
of the rim). If a lattice walk from $x\in Q_r$ to $y\notin Q_n$ avoided the
rim, summing reciprocity over all step pairs would telescope the right-hand
side to $0$ along the closed rim while the left-hand side equals
$I(y)-I(x)=-1$, a contradiction. Hence every lattice walk from $Q_r$ to $Q_n^c$
meets the rim.

We choose the contact as in the path-switching argument of
Fomin~\cite[proof of Theorem~6.1]{Fomin}. Here we select it on filtered
lists of cells and must recover it after exchanging the suffixes of the
original lists.

Now filter both arrival lists by the mask (which discards only letters whose
cells are contained in $Q_r$) and apply chronological loop-erasure to the
filtered first list: retain its first letter, erase through the last visit
to that letter's cell, and iterate on the remainder. Because cells are
connected, any gap created by masking inside $Q_r$ or by loop-erasure within
a cell can be bridged by a lattice path inside $Q_r$ or inside the visited
cells. Applying the rim-crossing property to the full bridged walk from
$x\in Q_r$ to $y\notin Q_n$ shows that the erased filtered first list cannot
avoid the filtered second list (every rim site lies outside $Q_r$, so its
touching cell in the second list is retained by the mask). Moreover, for any
strict prefix before first contact, continue the bridged walk to its arrival
point $b$ in the next retained cell of the erased list (including the contact
cell itself): if $b\notin Q_n$, the resulting bridged walk from $x\in Q_r$ to
$b\notin Q_n$ would avoid the rim, a contradiction. Hence every erased cell up
to and including the contact cell meets $Q_n$.

Selecting the first cell in the erased filtered first list visited by the
filtered second list, and then the first arrival of the filtered second list
in that cell, specifies a unique masked pivot pair $(p_1,p_2)$ that lifts
uniquely to decompositions $a=u\,p_1\,r$ and $b=v\,p_2\,s$ of the unfiltered
lists. Swapping the suffixes produces $a'=u\,p_1\,s$ and $b'=v\,p_2\,r$:
filtering preserves the decompositions, the erased filtered prefix of $a'$ up
to $p_1$ is unchanged, and the filtered second output (derived from $v\,p_2\,r$)
avoids every earlier surviving cell of that erased filtered first prefix (since
the filtered $v$ avoids those cells and the filtered $r$ contains no revisit to
any earlier erased cell, while the unfiltered suffixes and terminal labels are
exchanged intact). Hence $(a',b')$ selects the exact same pivot $(p_1,p_2)$,
making the exchange an involution and uniquely recoverable. Finally, if $a$
and $b$ follow a common wiring $f$ and all arrivals across $a$ and $b$ are
distinct, modifying $f$ solely by swapping the outgoing destinations of $p_1$
and $p_2$ (which lie in the same cell) routes $a',b'$ under the new wiring
while leaving every path disjoint from $a$ and $b$ untouched. Iterating this
involution three times with fixed inlets recovers the initial wiring uniquely
in reverse order.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[A simultaneous bound on trace prefixes]\label{lem:pace}
There is $C_s\ge1$ such that for each $B\ge0$ and finite $S$, except on a set of probability at most $C_s|S|e^{-B}$, every valid hop prefix starting over $S$ in a used layer with $j$ pairwise distinct arrivals and $l$ time-zero arrivals satisfies $j\le C_s(l+1+B)$.
\end{lemma}
\begin{proof}
Since $M=\lceil 8s\rceil+1>8s$, the per-layer Poisson rate satisfies
$\lambda=s/M<1/8$ strictly. Therefore the derivative at $\alpha=0$ of
$\gamma(\alpha)=\alpha/2-4\lambda(e^\alpha-1)$ is $1/2-4\lambda>0$, and we
can fix $\alpha>0$ with $\gamma:=\gamma(\alpha)>0$.

Along any valid hop prefix of $j$ pairwise distinct arrivals (allowing the
final state to close back on the start) with $l$ time-zero arrivals, let $F$
be the finite set of all edge-layer pairs $(i,e)$ incident to the visited
states. Counting each repeated pair once gives $|F|\le 4(j+1)$. Each hop
either advances the layer (at most $M(l+1)$ times, since each period has $M$
layers) or traverses a ring in $F$; because each ring has two sides and the
arrivals are distinct, each ring is used at most twice, giving
$j\le 2N_F+M(l+1)$, where $N_F$ is the total ring count on $F$.

Suppose a prefix starting at a trace point $p_0$ over $S$ violates
$\gamma(j+1)<B+\alpha M(l+1)$, and truncate it at its first violating length
$j$. These first-failure events at a fixed starting state $p_0$ are pairwise
disjoint and depend only on the clocks in $F$. Changing the law on $F$ from
$\mathrm{Pois}(\lambda)$ to $\mathrm{Pois}(\lambda e^\alpha)$ introduces
the Radon--Nikodym factor
\[
\begin{aligned}
 \exp\bigl(|F|\lambda(e^\alpha-1)-\alpha N_F\bigr)
 &\le\exp\Bigl(4(j+1)\lambda(e^\alpha-1)-\frac{\alpha}{2}\bigl(j-M(l+1)\bigr)\Bigr)\\
 &\le\exp\bigl(-\gamma(j+1)+\alpha M(l+1)\bigr)\le e^{-B}.
\end{aligned}
\]
Summing the disjoint first-failure probabilities at a fixed start under the
tilted measure gives at most $1$, and summing over all candidate starting
states over $S$ across the $M$ layers (each site and layer contributing the
initial state $(x,i,\varnothing)$ of that layer plus the ticks on its four
incident edges, whose tilted mean is $1+4\lambda e^\alpha$) gives total exceptional probability at
most $M(1+4\lambda e^\alpha)|S|e^{-B}$. Setting
$C_s=\max\bigl(1,\,M(1+4\lambda e^\alpha),\,(1+\alpha M)/\gamma\bigr)$ yields
both the probability bound $C_s|S|e^{-B}$ and, on the complement,
$j<j+1\le\gamma^{-1}(B+\alpha M(l+1))\le C_s(l+1+B)$.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Two free time pieces and numbered insertions}\label{sub:switches-2}

\begin{lemma}[Cost of interchanging two port destinations]\label{lem:slices}
For finite internal edges $F$ and a measurable finite partition $(D_j)$, prescribed edge lists of lengths $n_j$ have joint probability
$e^{-\lambda|F|}\prod_j(r_j^{n_j}/n_j!)$, $r_j=\lambda|D_j|$.
On a finite board $S$ with ports $U$, let internal bonds connect $S\setminus U$ within $d$ steps, with no endpoints in $U$. Assume $2|U|+1<|S|$, and permutations $p,q$ such that each port is fixed by at least one. Let $x\ne y$ be ports with $px=x$, $qx,py\notin U$.
Use two free lists in the order first list, $p$, second list, $q$. With all other lists specified, the mass of any first-return table $z$ is at most
\[
 \Phi(r_1,N_1,4d)\Phi(r_2,N_2,2d)
 \quad\text{times the mass for }z\circ(x\,y),
\]
where $\Phi(r,N,L)=2(L+1)\max(1,(N+L)/r)^L$, $r_j>0$ and $N_j\ge\max(k,k^2+|F|e\max(r_j,1))$ for $k=2d|S|$, $j=1,2$.
\end{lemma}
\begin{proof}
For a single layer $c$ and finite partition $(D_j)$ of $[0,1]$, off the null
tie set of Proposition~\ref{prop:clocks} the tick words falling in the pieces
$D_j$ are determined by the counts $n_{e,j}$ of each edge $e\in F$ in $D_j$
and their chronological order within each $D_j$. Summing over the
$\prod_{e\in F}((\sum_j n_{e,j})!/\prod_j n_{e,j}!)\cdot\prod_{e,j}n_{e,j}!$
within-edge label assignments cancels every factorial in the Poisson count
weights just as in Proposition~\ref{prop:words}, leaving the exact product
probability $e^{-\lambda|F|}\prod_j(r_j^{n_j}/n_j!)$ with $r_j=\lambda|D_j|$.

On the board $S$ with ports $U$, every transposition of two vertices in
$S\setminus U$ can be conjugated along a path of length at most $d$ using at
most $2d$ internal bonds, so any permutation supported on $S\setminus U$ is
realized by a word of length at most $k=2d|S|$. Let $W$ be a nonempty word
class invariant under replacing a word by a same-action word of length at most
$k$, and choose a representative in $W$ of length $h\le k$. Since
$h!\le k^k\le e^{k^2}$ and $N\ge\max(k,k^2+|F|e\max(r,1))$, exponential tilting
of the tail gives
\[
 \sum_{m>N}\frac{(|F|r)^m}{m!}
 \le \frac{r^h}{h!}\exp\bigl(k^2-N+e|F|\max(r,1)\bigr)
 \le \frac{r^h}{h!}.
\]
Because this representative already belongs to the truncated class
$\{w\in W:|w|\le N\}$, truncation loses a factor of at most $2$.

Now fix a pair of internal words $(u,v)$ realizing first-return table $z$ in
the sequence $(u,p,v,q)$, with $px=x$ and $qx,py\notin U$. Set
$P=p\circ\operatorname{run}(u)$, $Q=q\circ\operatorname{run}(v)$, and
$H=Q\circ P$. Because $2|U|+1<|S|$, the excluded set
$U\cup H^{-1}(U)\cup\{Hx\}$ has size at most $2|U|+1$, so there exists a site
$z_0\notin U\cup H^{-1}(U)\cup\{Hx\}$. Then $z_0,Hz_0,Hx$ are all internal
sites in $S\setminus U$, and since each port is fixed by at least one of $p,q$,
we also have $Pz_0\notin U$ (and $Py=py\notin U$ because $u$ fixes $U$).
Prepending to $u$ the internal words realizing $(z_0\,Hz_0)$ and $(Hx\,z_0)$
in that order (total length at most $4d$) and to $v$ the internal word
realizing $(Py\,Pz_0)$ (length at most $2d$) changes the full-period map from
$H$ to
\[
 H'=H\circ(y\,z_0)\circ(Hx\,z_0)\circ(z_0\,Hz_0).
\]
To identify the induced first-return table of $H'$, color each site of $S$ by
the first port in $U$ reached under $H$ (with every port colored by itself at
time zero, and assigning a constant color on each cycle disjoint from $U$),
and then modify the colors only at $Hx$ and $Hz_0$ to the old return
destinations $z(y)$ and $z(x)$, respectively. Direct inspection at the altered
points $y,z_0,Hx,Hz_0$ shows that $H'$ transports this modified coloring at
every internal site in $S\setminus U$, while sending $x$ to $Hx$ (color
$z(y)$), $y$ to $Hz_0$ (color $z(x)$), and every other port $w\in U\setminus\{x,y\}$
to its original image $Hw$ (color $z(w)$). Hence the first-return table of
$H'$ is precisely $z\circ(x\,y)$.

Given the output word and the prepended length $\ell\le L$, the original word
is uniquely recovered by deleting the prefix; the weight ratio for prepending
$\ell$ letters to a word of length $m\le N$ is
$(m+\ell)!\,r^{-\ell}/m!\le((N+L)/r)^\ell\le\max(1,(N+L)/r)^L$. Summing over
$\ell\in\{0,\dots,L\}$ and multiplying by the truncation factor $2$ gives
$\Phi(r,N,L)=2(L+1)\max(1,(N+L)/r)^L$. Applying this bound first to the first
free list ($L=4d$) and then to the second ($L=2d$), preserving short-word
compressibility at each step, and multiplying by the common product weights of
all fixed remaining lists yields the stated inequality.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[A whole table and a partial prescription]\label{prop:roomlaw}
Fix $A,C$ with internal diameter at most $d$ in $A$. Put $n=|\mathcal P|$. Assume $n+1<|A|$ and, for each row of the internal schedule, a positive rate and one adequate cutoff bounding both costs by $K\ge1$. For fixed $p,q,f$, almost surely in the exterior whenever these conditions hold and $p,q$ are ports, the conditional probability of table $f$ is at most $K^2$ times that of $f\circ(p\,q)$ under internal refreshment. If the original and almost all refreshed inputs have distinct times within each layer, each bijection to the mirrors has probability at least $(n^n K^{2n})^{-1}$ for finite $K$.
Separately, for any sample with this diameter, $m$ prescribed connections with injective starts and injective target ports can be implemented by a code of length at most $4dm$ if $m$ sites in $A\setminus C$ see no incident ring. Requiring a specified port to visit a specified site allows length $4d(m+1)$.
\end{proposition}
\begin{proof}
Condition on the exterior clocks outside $E^\circ(A)$ (off the null set of
ties in Proposition~\ref{prop:clocks}). The boundary ticks of $A$ and the
time-zero cuts in $A\cap C$ partition the $M$ layers into finite chronological
time pieces, each contributing one free internal word between fixed boundary
or cut triggering actions. The condition $n+1<|A|$ matches the board capacity
$2n+1<|A|+n=|S|$ in Lemma~\ref{lem:slices}. If $p=q$, the assertion is trivial.
Now take distinct ports $p\neq q$:
\begin{itemize}
\item If $p$ and $q$ have distinct triggering actions, rotate the cyclic
  chronological schedule to begin with the free row immediately following the
  trigger of $p$, grouping all intervening actions between the two triggers
  into the fixed permutation $p_0$ and all remaining actions into $q_0$.
  Because each port is moved at precisely one triggering action, every port is
  fixed by at least one of $p_0,q_0$, and $p_0,q_0$ satisfy the splitting
  hypotheses of Lemma~\ref{lem:slices}. Applying Lemma~\ref{lem:slices} to
  these two free rows and summing over the independent remaining rows bounds
  the conditional probability of $f$ by $K^2$ times that of $f\circ(p\,q)$.
\item If $p$ and $q$ share the same triggering action (which occurs precisely
  when both are time-zero cut ports in $A\cap C$), rotate the cyclic schedule
  to begin with their common following free row. Writing $H$ for the resulting
  full-period map, both $Hp$ and $Hq$ lie in $A\setminus U$, and prepending a
  word of length at most $2d$ realizing $(Hp\,Hq)$ to that single free row
  interchanges the first-return destinations of $p$ and $q$ while leaving all
  other port destinations unchanged. By the single-row prefix bound of
  Lemma~\ref{lem:slices}, this pays at most $K\le K^2$.
\end{itemize}

To lower-bound the conditional probability of a specific bijection $g$ from
$\mathcal P$ to $\iota(\mathcal P)$, note that any other realized bijection
$r$ differs from $g$ on at most $n=|\mathcal P|$ ports, and each transposition
of two port destinations can place at least one new port at its target under
$g$ without disturbing ports already aligned. Hence $r$ is transformed into
$g$ by at most $n$ transpositions, paying at most $(K^2)^n=K^{2n}$ in
conditional probability. Because there are at most $n^n$ maps
$\mathcal P\to\mathcal P$ covering all realized tables, summing over all $r$
gives $1\le n^n K^{2n}\,\mathbb P_s(\text{table}=g\mid\text{exterior})$.

For the deterministic routing assertion, suppose $m$ sites
$v_1,\dots,v_m\in A\setminus C$ carry no incident ring on the sample. To
connect injective start ports $X_1,\dots,X_m$ to injective target ports
$Y_1,\dots,Y_m$, assign $v_j$ as a private storage site for the $j$-th
request: just after $X_j$ enters $A$, route it along a path of length at most
$d$ in $A$ to $v_j$ (at most $2d$ swaps to conjugate the transposition onto
$v_j$), keep it idle at $v_j$ (which sees no other rings or cuts), and just
before $Y_j$ exits $A$, route $v_j$ to the exit site of $Y_j$ (again at most
$2d$ swaps). Each request uses at most $4d$ instructions, for total length at
most $4dm$. If in addition a specified port $p$ must visit a specified site
$x\in A$, inserting a single round-trip detour of length at most $2d$ out and
$2d$ back along a path in $A$ adds at most $4d$ instructions while preserving
every prescribed exit, giving total length at most $4d(m+1)$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Insertion with the ring index retained]\label{lem:insert}
Fix a finite edge set, a finite measurable partition in each layer and a finite menu $T$ of layer-edge pairs. Suppose almost every input in $X$ admits at most $n$ insertions, each using the next index, with
\[
 (N+1)(l+1)\le B\lambda |D_j|,\qquad \lambda |D_j|>0
\]
at the current edge count $N$ and piece length $l$. If the entire final record atom lies in $Y$ up to a null set, then
$\mathbb P_s(X)\le(1+|T|\max(B,0))^n\mathbb P_s(Y)$.
\end{lemma}
\begin{proof}
Represent a sample on the finite edge set $F$ across layers $i<M$ by its
discrete file $u$, specifying for each layer $i$ the count $N_{i,e}$ of each
edge $e\in F$ and the ordered tick word (retaining within-edge serial indices
$0,\dots,N_{i,e}-1$) in each time piece $D_{i,j}$. By the same factorial
cancellation as in Lemma~\ref{lem:slices} (keeping within-edge indices
explicit rather than summing over $N!$ permutations), the probability of a
valid file atom $\mathrm{atom}(u)$ factorizes across layers and pieces with
factor $\frac{e^{-\lambda}\lambda^{N_{i,e}}}{N_{i,e}!}$ per edge and
$|D_{i,j}|^{l_{i,j}}/l_{i,j}!$ per piece of length $l_{i,j}$.

Inserting one new tick for a layer-edge pair $(i,e)\in T$ into piece $j$
using the next unused serial index $N_{i,e}$ (producing a new file $v$ with
count $N_{i,e}+1$ and piece length $l_{i,j}+1$) multiplies the atom
probability by $\frac{\lambda|D_{i,j}|}{(N_{i,e}+1)(l_{i,j}+1)}$, so the
hypothesis $(N+1)(l+1)\le B\lambda|D_j|$ gives
$\mathbb P_s(\mathrm{atom}(u))\le\max(B,0)\,\mathbb P_s(\mathrm{atom}(v))$.
Crucially, because the inserted tick carries the unique highest index
$N_{i,e}$ on $(i,e)$ in $v$, given $v$ and the pair $(i,e)\in T$ the
pre-insertion file $u$ is uniquely recovered by deleting tick $(e,N_{i,e})$
from layer $i$.

We induct backwards on $n$ over discrete files, defining $P_0(v)$ to mean
$\mathrm{atom}(v)\subseteq Y$ up to a null set and $P_{k+1}(u)$ to mean
that either $P_k(u)$ holds or some $(i,e)\in T$ plants $u\to v$ with $P_k(v)$.
Summing $\mathbb P_s(\mathrm{atom}(u))$ over all $u$ with $P_{k+1}(u)$ and
grouping by the final file $v$ and the last inserted pair $(i,e)\in T$
(using uniqueness of recovery) gives
\[
 \sum_{P_{k+1}(u)}\mathbb P_s(\mathrm{atom}(u))
 \le\bigl(1+|T|\max(B,0)\bigr)\sum_{P_k(v)}\mathbb P_s(\mathrm{atom}(v)).
\]
After $n$ steps, since $X$ is covered almost surely by the countable union of
atoms satisfying $P_n$ and every atom with $P_0(v)$ lies in $Y$ almost surely,
interpreting $\mathbb P_s$ as outer measure for arbitrary (not necessarily
measurable) sets $X,Y$ yields
$\mathbb P_s(X)\le(1+|T|\max(B,0))^n\mathbb P_s(Y)$ without needing any
measurable selection of scripts; for measurable events this is the ordinary
probability inequality.

In the guarded room-exchange application on an outer domain $D$, whenever an
inner room $A$ satisfies $\operatorname{incident}(A)\subseteq E^\circ(D)$,
internal diameter $d$, capacity $|\mathcal P(A,C)|+1<|A|$, two specified
ports, and for almost every exterior every scheduled row has positive length
$|D_j|>0$ and satisfies the credit inequality $n^2\le B\lambda|D_j|$ (with
$h+6d\le n$ capping initial counts and row lengths), the inner triggering
actions occur at identifiable positions in the outer ordered file. Inserting
the prescribed internal words at those positions (using at most $4d+2d=6d$
insertions from the menu of size $M|E^\circ(D)|$ via the two-piece splice of
Lemma~\ref{lem:slices} or the single-row splice for simultaneous time-zero
cuts in Proposition~\ref{prop:roomlaw}) ensures that every tie-free completion
fixes the clocks outside $E^\circ(D)$, preserves the ordered incident tick
words at every site outside $A$, realizes the prescribed inner exit-table
transposition, and bounds each count increment by $6d$. Consequently, whenever
every such admissible completion lies in the target event up to a null set,
the target-event hypothesis applies to the entire output atom; each insertion
step keeps $(N+1)(l+1)\le n^2\le B\lambda|D_j|$, yielding the factor
$(1+M|E^\circ(D)|\max(B,0))^{6d}$.
\end{proof}

\Needspace{9\baselineskip}
\section{Weighted exchange on an adaptive partition}\label{sec:renewal}

The local insertion bounds of Section~\ref{sec:switches} require a positive
lower bound on wall-clock time gaps and an upper bound on local tick counts.
This section develops time-layer dilations and weighted gap-control estimates
that do not assume conditional independence, constructs the clock-adaptive
survey partition of a finite domain into rooms with exact normalization
$\sum_\sigma w_\sigma=1$, and combines exterior count trimming with local
weighted exchanges to bound the visible-contact part of a two-route switch.
The remainder without a retained visible pivot is then repaired in Section~\ref{sec:repair}.

\Needspace{6\baselineskip}
\subsection{Spacing and weighted changes of variables}\label{sub:renewal-1}

In this section all integrals are nonnegative integrals against the clock law. An exceptional set has relative weight at most $x$ under $v$ if on $\{v>0\}$ it has a measurable cover up to null sets of integral at most $x\int v$. A gap of size $a$ includes the distances from both time endpoints.

\Needspace{6\baselineskip}
\begin{lemma}[Changing the time scale in one layer]\label{lem:stretch}
Fix one layer and a finite edge set. For $1\le\tau\le2$, use a change $x\mapsto x+\tau r(x)$ of $[0,1]$ fixed off $J$, with every gap at least half its original size and change-of-variable weight at least $(1-2q)2^{\mathbf1_I}$, $0\le4q\le1$. If almost everywhere that $p\ne0$ the total count $m$ has $4qm\le1$, at least $n+1$ ticks lie in $I$, and one of the $N$ changes $\tau=1+j/N$ ($0\le j<N$) sends the input to a point where measurable $v$ is at least $p$, then $2^n\int p\le N\int v$.
\end{lemma}
\begin{proof}
Fix the layer $i$, the finite edge set $E$, and a parameter $\tau_j=1+j/N$
($0\le j<N$). Write $\Phi_j$ for the map applying $x\mapsto x+\tau_j r(x)$
to every active relative time of edges in $E$ in layer $i$, leaving counts
and all other coordinates fixed. Conditioning on the counts $(N_{i,e})_{e\in E}$,
the active relative times are i.i.d.\ $\mathrm{Unif}[0,1]$, so the
change-of-variables formula gives
$\int g_j(\omega)\,v(\Phi_j(\omega))\,d\mathbb P_s(\omega)=\int v\,d\mathbb P_s$,
where $g_j(\omega)$ is the product of the Jacobian factors over the
$m=|\mathcal I_E(\omega_i)|$ active ticks. On the event where $4qm\le 1$ and
at least $n+1$ active ticks fall in $I$, Bernoulli's inequality yields
$(1-2q)^m\ge 1-2qm\ge 1/2$ (since $0\le 2q\le 1/2$), so
\[
 g_j(\omega)\ge (1-2q)^m\,2^{n+1}\ge 2^n.
\]
Hence almost everywhere on $\{p\neq 0\}$, picking the witnessing index $j$
gives $2^n p(\omega)\le g_j(\omega)v(\Phi_j(\omega))\le\sum_{l=0}^{N-1}g_l(\omega)v(\Phi_l(\omega))$.
Integrating both sides against $\mathbb P_s$ yields
$2^n\int p\le\sum_{l=0}^{N-1}\int v=N\int v$.

When the dilation must be followed by refilling the interiors of a subset
$H\subseteq W$ of disjoint rooms (to restore disrupted internal wall tables
after moving boundary ticks), suppose strictly fewer than $N$ tick pairs are
tested, with initial separations at least $4Nb$ and distances from the
endpoints $\{0,1\}$ at least $2b$. For any tested pair with initial signed
separation $\Delta$, failing the $b$-gap test at two distinct affine knobs
$\tau,\tau'\in\{1+j/N:0\le j<N\}$ would force $|\tau-\tau'|\,|\Delta|<4b$,
contradicting $|\tau-\tau'|\ge 1/N$ and $|\Delta|\ge 4Nb$. Since fewer than
$N$ pairs are tested, the pigeonhole principle leaves a common admissible
knob $j$, and the half-gap hypothesis preserves the endpoint margins. Choose
the refilled subset $H\subseteq W$ so that every room in $W\setminus H$
retains its record, let $c_A$ bound the reciprocal conditional probability of
restoring room $A\in H$, and assume $p(\omega)\le K v(\eta)$ for every
completion $\eta$ restoring the specified records together with the
quantitative budget
\[
 t(|W|+1)^{|H|}K\prod_{A\in H} c_A\le 2^n.
\]
Mixing the target weight $v$ over all subsets $H\subseteq W$ with weights
$(|W|+1)^{-|H|}$ contributes the factor
$\sum_{H\subseteq W}(|W|+1)^{-|H|}=(1+(|W|+1)^{-1})^{|W|}\le e$. Averaging
over the refills and summing over subsets $H$ and knobs $j$ gives
$t\int p\le N e\int v$.
\end{proof}

Before stating the protected-gap bound, we make the \emph{shelter conditions}
for a layer $i<M$ on a finite edge set $E$ explicit. Let
$G_0\subseteq G_1\subseteq\dots\subseteq G_t\subseteq W$ be nested families of
disjoint rooms with incident edge sets $F_j$ ($0\le j\le t$) such that
$E\subseteq F_0$ and no room in $W\setminus G_{j+1}$ meets $F_j$ (padding).
Assume $N\ge 1$ and $w\le 1/2$. For every interval $(x,x+w)$ with
$0\le x\le 1/2$ and its reflection $(1-x-w,1-x)$, require that: (i) almost
everywhere on $S\cap\{v>0\}$, the total number of active ticks on $F_t$ in the
entire layer $i$ is at most $N$; (ii) the restricted crowding event
$S\cap\{\text{$F_t$ carries at least $t$ ticks in the interval}\}$ has relative
weight at most $\delta$ under $v$; and (iii) almost everywhere on
$S\cap\{v>0\}$, whenever two successive shells $F_j$ and $F_{j+1}$ carry the
exact same ticks in the interval, every admissible record-preserving time
dilation on $F_{j+1}$ does not decrease $v$.

\Needspace{6\baselineskip}
\begin{lemma}[Recovering the order and obtaining gaps]\label{lem:gaps}
Let $S$ be measurable, $v$ measurable and nonnegative, $a>0$, $L\ge1$, $ma\ge1$ and $4L(3a)N+3a\le w$. Assume the shelter conditions for every used layer on $E$ with $t$ nested steps, count cap $N$, width $w$ and error $\delta$. Then the part of $S$ where some layer fails the $a$-gap test on $E$ has relative weight at most
\[
 M\bigl[2(\delta+2t/L)+2m(\delta+2t/L^2)\bigr].
\]
\end{lemma}
\begin{proof}
We first record the auxiliary refill, deficit-profile, and shell-escalation
estimates used to establish the shelter conditions in our applications. Work
off the null sets of time ties for both original and refreshed samples, where
equality of \emph{ordered wall records} means equality of the labeled wall
ticks and their chronological order in every used layer. First, if two samples
share the same ordered wall record on a room $A$ of internal diameter $d$, with
wall gaps at least $a\le 1$ on the target sample and $L_0\ge 2d|S_{\rm board}|$,
$x\ge\max(e,L_0)$, $x\lambda a\ge 1$, then each of the $r$ internal rows can be
reconstructed by a short word of length at most $L_0$ (as in
Lemma~\ref{lem:slices} and Proposition~\ref{prop:roomlaw}), paying at most
$x^{M|E^\circ(A)|+2L_0 r}$ in conditional probability.

Second, let $m_0$ bound $1+|\partial_E A|$ across rooms $A\in G$, let $n$ bound
the count per wall edge and layer, and assume $2eMa(m_0 n)^2\le 1$. Assign each
room $A\in G$ its truncated logarithmic gap deficit $j\in\{0,\dots,L_0\}$,
defined as the least admissible level (with the extreme-gap flag supplying
separation at the truncation level $L_0$, while any positive deficit $j$
entails a gap failure at width $a e^{-(j-1)}$ of probability at most $e^{-j}$
under the count cap). From any deficit profile of total load $J$, select a
subfamily of rooms with pairwise disjoint wall sets retaining total load at
least $J/m_0$; by independence across disjoint walls, the conditional
probability of realizing that profile on a finite refreshed wall set $F$
containing the relevant walls (given the clocks outside $F$) is at most
$e^{-J/m_0}$. Letting $V$ denote the mixture of interior refill weights (with
$\int V\le e\int v$ as in Lemma~\ref{lem:stretch}), whenever every sample in
the profile satisfies the pointwise comparison
$p(\omega)\le e^{J/m_0-1-T}\,\mathbb E_F V(\omega)$ (accounting for both the
wall-refresh and interior-reconstruction costs), multiplying by the conditional
profile probability (which depends only on clocks in $F$, whereas
$\mathbb E_F V$ depends only on clocks outside $F$) and integrating yields at
most $e^{-1-T}\int V\le e^{-T}\int v$ per profile. Summing over the
$(L_0+1)^{|G|}$ profiles gives $\int p\le\exp(|G|\log(L_0+1)-T)\int v$.

Third, on nested shells with monotone cumulative loads $J_i\le |G_D|L_0$,
assume $U\ge 0$, $m_0 Q\ge 1$, an initial excess $J_0\ge U+1$, and a set
$\mathcal I$ of eligible radii satisfying the terminal inequality
$|G_D|L_0<\exp(|\mathcal I|/(2m_0 Q))$. Whenever the desired increment
$U+m_0 Q(J_{i+1}-J_i)\le J_i$ fails at an eligible radius $i\in\mathcal I$,
rearranging gives
\[
 J_{i+1}-U>\Bigl(1+\frac{1}{m_0 Q}\Bigr)(J_i-U).
\]
Iterating across all $|\mathcal I|$ eligible radii from $J_0-U\ge 1$ and using
$1+x\ge e^{x/2}$ for $0\le x\le 1$ would force
$|G_D|L_0\ge J_{\max}-U>\exp(|\mathcal I|/(2m_0 Q))$, contradicting the
terminal bound. Applying the weighted profile estimate to the resulting
favorable shell (whose reserve covers the reconstruction cost and profile
count) produces a quiet scale across which boundary flags are preserved.

Now fix a layer $i<M$ satisfying the shelter conditions on $E$ with $t$ nested
shells $G_0\subseteq\dots\subseteq G_t$, count cap $N$, width $w$, and error
$\delta$. A failure of the $a$-gap test on $E$ in layer $i$ means either
(a) some active tick lies within distance $a$ of $0$ or $1$ (lying in $[0,3a)$
or $(1-3a,1]$), or (b) two distinct active ticks lie within distance $a$ of
each other, so both fall into a single interval of width $3a$ from a cover of
$[0,1]$ by at most $2m$ intervals (each of the form $[x,x+3a)$ with
$0\le x\le 1/2$, or its reflection, using $ma\ge 1$). For any such interval of
width $y=3a$ situated at the front of a window of width $w$ (reflected when
$x>1/2$), outside the relative-weight-$\delta$ event where $F_t$ has at least
$t$ ticks in the window, the pigeonhole principle selects an index
$0\le j<t$ for which $F_j$ and $F_{j+1}$ have the exact same ticks in the
window; by padding, every room outside $G_{j+1}$ is untouched by $F_j$ and
every room in $G_{j+1}$ preserves its chronological record under any common
monotone dilation of the window on $F_{j+1}$. Define the piecewise-linear
change of variables on the window with slope $1+L$ on the first portion of
width $y=3a$ and slope $1-Ly/(w-y)$ on the remaining width $w-y$, and the
identity outside the window. Because $4L(3a)N+3a\le w$ implies
$4NLy/(w-y)\le 1$, Bernoulli's inequality yields product Jacobian at least
$L^r/2$ whenever $r$ ticks fall in the first portion. Applying the
change-of-variables inequality with $r=1$ for the two endpoint intervals
(factor $2/L$ per shell, summed over $t$ shells) gives relative weight at most
$2(\delta+2t/L)$, while applying it with $r=2$ across the at most $2m$ cover
intervals (factor $2/L^2$ per shell) gives relative weight at most
$2m(\delta+2t/L^2)$. Summing over the $M$ used layers gives
$M[2(\delta+2t/L)+2m(\delta+2t/L^2)]$.
\end{proof}

Before Proposition~\ref{prop:weighted}, we call an output sample $\xi$ an
\emph{allowed insertion} (admissible output) for $(\omega,A,d)$ if $\xi$
agrees with $\omega$ outside $E^\circ(A)$, increases the count of each used
edge in $E^\circ(A)$ by an integer between $0$ and $6d$, and changes the exit
table $\delta_{A,C}$ by precomposition with the prescribed port transposition.

\Needspace{6\baselineskip}
\begin{proposition}[Weighted insertion and its local cost]\label{prop:weighted}
Let $0<a\le1$, $b\ge0$ and $(1+|E^\circ(A)|)n+6d\le N$ with $N^2\le b\lambda a$. Let $p,v$ be measurable nonnegative weights. Almost everywhere on $p>0$ suppose there exist a cut and two ports with diameter bound $d$, capacity $|\mathcal P|+1<|A|$, internal counts at most $n$ per edge and layer, and wall gaps at least $a$. If every allowed insertion swapping these destinations yields $p(\omega)\le v(\xi)$, then
\[
 \int p\le(1+M|E^\circ(A)|b)^{6d}\int v.
\]
For finite input integral, allowing an exceptional set of relative input weight at most $1/2$ doubles the bound.
\end{proposition}
\begin{proof}
Disintegrate $\mathbb P_s$ into the exterior clocks outside $E^\circ(A)$ and
the independent internal clocks on $E^\circ(A)$. Fix a generic exterior
configuration $\omega$ for which all wall clock times are distinct and almost
every internal refreshment on $E^\circ(A)$ is tie-free. Use the wall intervals
of $A$ as the measurable finite time partition in each layer. For each
threshold $t>0$, consider the superlevel sets
$X_t=\{\zeta:p(\omega[E^\circ(A):\zeta])>t\}$ and
$Y_t=\{\zeta:v(\omega[E^\circ(A):\zeta])>t\}$. Under the internal count cap
$n$, the total initial edge count and row length are bounded by
$h=(1+|E^\circ(A)|)n$, so $h+6d\le N$, while the wall-gap lower bound $a$
ensures $\lambda|D_j|\ge\lambda a>0$ and $N^2\le b\lambda|D_j|$ on every row.
The fixed-room surgery of Lemma~\ref{lem:slices} and
Proposition~\ref{prop:roomlaw} performs at most $6d$ named insertions on
$E^\circ(A)$ whose every tie-free completion is an allowed insertion and
therefore lands in $Y_t$. Applying the named-file comparison of
Lemma~\ref{lem:insert} directly on $E^\circ(A)$ gives
$\mathbb P_s(X_t)\le (1+M|E^\circ(A)|b)^{6d}\mathbb P_s(Y_t)$ for every
$t>0$. Integrating over $t\in(0,\infty)$ by Tonelli's theorem and then
integrating over the exterior $\omega$ gives
$\int p\le(1+M|E^\circ(A)|b)^{6d}\int v$.

If an exceptional set $S$ has relative weight at most $1/2$ under $p$ with
$\int p<\infty$, pick a measurable cover $T\supseteq S$ (up to null sets)
with $\int_T p\le\frac12\int p$. Then $\int p\le 2\int_{T^c}p$, and applying
the first inequality to $p\mathbf1_{T^c}$ doubles the constant.

We now record how Proposition~\ref{prop:weighted} and Lemma~\ref{lem:gaps}
yield the polynomial local exchange factor $m^{12000000d}$ used in
Proposition~\ref{prop:visible}. Throughout this application we distinguish
three finite records on a survey: (a) the \emph{ordered wall record} (active
wall labels and their within-layer chronological order), (b) the \emph{survey
reading} (all used wall counts together with each room's extreme-gap flag), and
(c) the \emph{routing record} (port keys and their destinations). Note that a
survey reading determines the hidden set and all local load and extreme-gap
conditions, and is preserved by the general interior restorations below even
when individual chronological wall orders change.

Suppose the disjoint rooms around $A$ satisfy the label geometry, diameter
bound $d\le m$, and size bounds $2|A|,|E^\circ(A)|,1+|\partial_E A|,M\le m$,
with clock modifications confined within label radius $52m^{1600}$ and room
tables checked through the checking footprint of radius $100m^{1600}$ (at most
$m^{5000}$ rooms), together with the local load cap ($m^{3000}$), sparsity
($16\#\{\mathrm{load}>k^2\}+12m^{20}\#\{\mathrm{load}>m^{60}\}\le m^{1600}$),
and extreme wall-gap flags. Suppose the nonnegative weight $p$ obeys the
stability bound $p(\omega)\le e^{m^8|H|}p(\xi)$ whenever a family $H$ of rooms
is refilled within the checking footprint while preserving the survey reading
and room tables outside the refilled interiors, and assume $m$ is large enough
that $m^j<e^m$ holds for all integers $0\le j\le 4{,}000{,}000$. We establish
the shelter conditions on a good background event $S$ in three steps:
\begin{enumerate}
\item \emph{Two-radius background event and internal-count tail.} On the nested
  $m^{20}$ and $m^{1600}$ room neighborhoods around $A$, condition on the
  exterior wall data of each room and use the conditional interior
  reconstruction bound of Lemma~\ref{lem:gaps} to bound the weighted tail of
  internal edge counts exceeding $n=m^{18000}$ per edge and layer (giving
  total layer tick cap $N_{\rm shell}=m^{23500}$ on the $m^{5000}$ rooms of
  the checking region). Combining this count-tail bound with the weighted
  deficit-profile and shell-escalation estimates of Lemma~\ref{lem:gaps} on
  both the $m^{20}$ and $m^{1600}$ neighborhoods defines a measurable good
  background event $S$ on which all interior counts are at most $m^{18000}$,
  the whole-layer count on the checking region is at most $N_{\rm shell}$, and
  all room wall-gap flags hold at the two base scales, while $S^c$ has relative
  weight at most $m^{5000}(2m^{1600}+m^{20}+1)e^{-m^8}\le 1/4$.
\item \emph{Eligible radii, 24-block growth, and overcrowding control.} By the
  sparsity hypothesis on the checking region, the rooms of load exceeding
  $m^{60}$ occupy fewer than $m^{1600}/(12m^{20})$ labels, allowing us to
  extract $24$ consecutive blocks of nested padded shells around $A$ whose
  active layers consist solely of mild rooms (load at most $m^{60}$) with at
  least $m^{400}$ inner shells around $A$. Fix any layer $i<M$ and any
  admissible window of width $w=m^{-600000}$ (or its reflection), and expand
  the window geometrically by factor $4N_{\rm shell}+1$ across the $24$ blocks
  (so all $24$ windows stay of width at most $1/2$). On the restricted crowding
  event $S\cap\{\text{$F_t$ carries at least $t=m^{400}$ ticks in the base
  window}\}$, because the total layer count on $F_t$ is at most
  $N_{\rm shell}=m^{23500}$ while
  \[
   m^{23500}<(m^{1000})^{24}\,m^{400},
  \]
  at least one of the $24$ blocks fails to multiply its tick count by
  $m^{1000}$, supplying an eligible shell increment inside that block whose
  relative fringe is small. Applying the time-layer dilation and mild-room
  refill estimate of Lemma~\ref{lem:stretch} across the block-selected shells
  bounds the relative weight of $S\cap\{\text{crowded}\}$ by
  $\delta=m^{-2000000}$.
\item \emph{Protected wall gaps and local insertion.} Steps~1 and~2 verify all
  shelter conditions on $S$ for the target wall edges of $A$ with parameters
  \[
  \begin{gathered}
   a=m^{-1800000},\quad m_{\rm cover}=m^{1800000},\quad t=m^{400},\quad L=m^{1000000},\\
   N_{\rm shell}=m^{23500},\quad w=m^{-600000},\quad \delta=m^{-2000000}.
  \end{gathered}
  \]
  Lemma~\ref{lem:gaps} therefore bounds the relative weight of wall-gap failure
  on $S$ by another $1/4$, giving total exceptional relative weight at most
  $1/2$. On the complement, applying the doubled insertion bound with
  $n=m^{18000}$, $N=m^{19000}$, and $b=m^{1900000}$ yields factor at most
  $2(1+m^2 b)^{6d}\le m^{12000000d}$.
\end{enumerate}
Testing against exterior events invariant under modifications on the full
checking footprint of radius $100m^{1600}$ (while the inner construction modifies
only clocks within radius $52m^{1600}$) and conditioning on positive-mass
classes of the survey reading and routing record yields the local swap cost
$K=m^{12000000d}$, and chaining three positive-mass exchanges on a common key
set yields $K^3$.
\end{proof}

\Needspace{9\baselineskip}
\subsection{A partition chosen using the clocks}\label{sub:renewal-2}

\begin{proposition}[Geometry and exact normalization]\label{prop:survey}
For $k>0$ and a rectangle of spans at least $324k$, choose axis spacings between $18k$ and $19k$ including both endpoints. In color order $c(p)=p_1\bmod2+2(p_2\bmod2)$ use radii $(13-c(p))k+\sigma_p$, $0\le\sigma_p\le k$. Each room has at least $(3k+1)^2$ sites and internal diameter at most $56k$. For candidate seams $F_{p,j}$, tilt $t$ and cap $h$, set
\[
 \begin{gathered}
 w_\sigma=\prod_p
 \frac{\exp(-t N_h(F_{p,\sigma_p}))}
 {\sum_{j=0}^k\exp(-t N_h(F_{p,j}))},
 \\
 N_h(F)=\min\{\text{rings on }F,h\}.
 \end{gathered}
\]
Then $\sum_\sigma w_\sigma=1$ pointwise and $\sum_\sigma w_\sigma\,d\mathbb P_s=d\mathbb P_s$.
\end{proposition}
\begin{proof}
For any integer span $L_0\ge 324k=18\cdot 18k$, write $L_0=18k q+r$ with
$q\ge 18$ and $0\le r<18k$, and distribute the remainder $r$ across the $q$
gaps so that every step between consecutive anchor coordinates lies in
$[18k,19k]$. Performing this on both axes creates a rectangular grid of
integer label indices $p=(p_1,p_2)$ mapped to physical anchor sites inside the
domain $D$. Color each label by the parities of its grid indices,
$c(p)=p_1\bmod 2+2(p_2\bmod 2)\in\{0,1,2,3\}$. Its radius
$R_p=(13-c(p))k+\sigma_p$ satisfies $10k\le R_p\le 14k$. Since distinct
anchors of the same color differ by at least two grid spacings
($36k>2\cdot 14k$), their $\ell_\infty$-balls of radius $R_p$ are pairwise
disjoint. Assigning each site $x\in D$ to the first color $c(p)$ whose ball
covers $x$ (unique by same-color disjointness, and covering all of $D$ since
the largest half-spacing $19k/2<10k$ is smaller than the smallest radius)
partitions $D$ into rooms.

Earlier colors have radii at least as large as later colors
($R_q\ge R_p$ whenever $c(q)<c(p)$, with ties possible at adjacent colors
when $\sigma_q=0$ and $\sigma_p=k$). Moving a coordinate monotonically from a
site $x$ in room $p$ toward the physical anchor of $p$ cannot enter the ball
of any earlier-color anchor $q$: if $q$ differs in that coordinate, its
physical separation is at least $18k>14k\ge R_q$, while if it agrees in that
coordinate, the weak inequality $R_q\ge R_p$ still excludes entry into the
earlier ball. Thus every site $x$ in room $p$ connects to the anchor of $p$ by
an $L$-shaped lattice path inside room $p$ of length at most $2R_p\le 28k$,
giving internal diameter at most $56k$. Moreover, the closest other anchor is
at distance at least $18k$ while its radius is at most $14k$, so every site of
$D$ within $\ell_\infty$-distance $3k$ of the anchor of $p$ belongs to room
$p$ (even when the anchor sits on a corner of $D$, the clipped square has side
at least $3k+1$), giving at least $(3k+1)^2$ sites.

For a candidate radius $R=(13-c(p))k+j$ ($0\le j\le k$), define the
\emph{candidate seam} $F_{p,j}$ to consist of all internal domain edges in
$E^\circ(D)$ whose endpoints are both unclaimed by strictly earlier colors
and lie at $\ell_\infty$-distances $R$ and $R+1$ from the physical anchor of
$p$, respectively. Thus $F_{p,j}$ depends only on the choices $\sigma_q$ for
labels $q$ with $c(q)<c(p)$ and on $j$ itself, never on any label of color
$c(p)$ or higher. Summing $w_\sigma$ over $\sigma_p\in\{0,\dots,k\}$ in
reverse color order $c=3,2,1,0$ therefore collapses each denominator
identically to $1$, yielding $\sum_\sigma w_\sigma(\omega)=1$ pointwise for
every $\omega$. Integrating over any measurable set $E$ by finite additivity
gives $\sum_\sigma\int_E w_\sigma\,d\mathbb P_s=\mathbb P_s(E)$.
\end{proof}

We now record the explicit parameter conditions entering the visible-exchange
bound. The \emph{normal parameter} conditions at tilt $t\ge 0$ and cap $h$
require $s>0$, $m\ge 128$, $1\le 56k\le m$, $M\le m$, $m\lambda\ge 1$,
$\lambda(e-1)\le m$, $m^j<e^m$ for all integers $0\le j\le 4{,}000{,}000$,
$4(28k+1)^2+1\le m$, and $4m(k+th)\le m^8$ (for fixed $s>0$ and all large $k$,
taking $m=k^8$, $t=k\log k$, and $h\le k^2$ satisfies these inequalities, and
reducing the tilt from $k\log k$ to $k$ preserves them). For a regular gauge of
height $h_g$ and exterior count cap $N>6$, put $E_*=4M(28k+1)N$; the
\emph{gauge-fit} conditions require
\[
 E_*+9h_g\le k^2\le m,\qquad
 E_*+9m^{59}\le m^{60},\qquad
 E_*+9m^{2900}\le m^{3000}.
\]
The two factors in the ordinary exchange cost are fixed before the inlet pair is chosen. For $X\sim\mathrm{Pois}(\lambda)$ put
\[
 \begin{aligned}
 p_{s,N}^{(6)}&=e^{-N}\mathbb E[e^{7X}]/\mathbb P(X=6),\\
 J_*&=(2\cdot100m^{1600}+1)^2\,4M(28k+1),\\
 C_{\rm ext}&=(1+p_{s,N}^{(6)})^{J_*},\qquad
 C_{\rm ord}=C_{\rm ext}\,m^{12000000\cdot56k}.
 \end{aligned}
\]
Here $N$ bounds the exterior clock counts after trimming. A survey chooses the rooms, and a mask selects arrivals for the contact test. The hidden labels excluded from that test are defined in Section~\ref{sec:repair}. Given a pair test $T$ and a mask, write $T^-$ for the subevent of tested pairs without retained contact (after chronologically loop-erasing the mask-filtered first list and testing intersection with the full mask-filtered second list).

\Needspace{6\baselineskip}
\begin{proposition}[The visible part of an exchange]\label{prop:visible}
For a fixed survey with density $w_\sigma$ put $\mu=w_\sigma\,d\mathbb P_s$, let $\mathcal W_\mu(Y)=\sum_z\mu(Y_z)$ sum over ordered inlets and let $\mathcal E(T)$ record a pair test $T$. Assume $N>6$, normal parameters, gauge fit, at most two cuts per room, and a relabelling-invariant test. Use a mask retaining only visible rooms and invariant under index moves. Assume every realized tested pair has distinct inlets, and every realization of its exchanged routes with the same port keys, the prescribed switched wiring and the same hidden set belongs to $Y_z$, with each $Y_z$ measurable. Then
\[
 \mathcal W_\mu(\mathcal E(T))\le
 C_{\rm ord}\mathcal W_\mu(Y)+\mathcal W_\mu(\mathcal E(T^-)).
\]
\end{proposition}
\begin{proof}
Fix the survey $\sigma$ and stratify by the finite hidden label set $H$. For
any realized tested pair $(P,Q)$ under $T$ (whose inlets are distinct by
hypothesis), filter both arrival lists by the mask and chronologically
loop-erase the first filtered list. Pairs for which no surviving cell of the
erased first list appears in the full filtered second list (including pairs
whose only common visible rooms disappear during erasure) belong to $T^-$ and
contribute the second term $\mathcal W_\mu(\mathcal E(T^-))$. On the
complementary retained-contact subevent $T^+$, selecting the first surviving
cell of the erased first list visited by the filtered second list and the first
arrival of the second list there yields a canonical visible pivot room
$p\notin H$. By the combinatorial recovery argument of Lemma~\ref{lem:pivot},
swapping the outgoing destinations at that pivot produces an output pair from
which $p$ is uniquely recovered whenever the hidden set $H$ and port keys
match.

To apply the local weighted exchange of Proposition~\ref{prop:weighted} at
room $p$, we first cap all clock counts on the set $Z_p$ of exterior boundary
keys (edges meeting $\partial D$ within label radius $100m^{1600}$ of $p$;
since each room has at most one outward edge per direction and transverse
coordinate, every room carries at most $4(28k+1)$ exterior wall edges per
layer, giving $|Z_p|\le J_*$). At any key $u\in Z_p$ with count $n\ge N>6$,
protect the endpoints used by the two routes (at most four ticks); in addition,
for the unique room adjoining $u$, if its wall-gap test fails (which may
involve a tick of $u$ paired with a tick of another wall edge), choose a
witness to that failed wall-gap test and protect whichever of the witness ticks
belong to $u$ (at most two additional serial indices). Complete these protected
serial indices to six, apply a fixed permutation $\pi$ of $\{0,\dots,n-1\}$
moving them into $\{0,\dots,5\}$, and retain only those first six ticks
(leaving counts strictly below $N$ unchanged). Because each $u\in Z_p$ lies on
an exterior wall of $D$, it contributes no internal step and lies on no
candidate seam $F_{q,j}$; protecting the failed-gap witness ticks on $u$
preserves failed wall-gap flags while deletion preserves successful ones, so
the hidden set $H$ and the survey density $w_\sigma$ are unchanged. Summing
over the at most $n^6$ choices of $\pi$ (for each fixed $\pi$, the map on inlet
pairs is injective and the independent $\mathrm{Unif}[0,1]$ times keep the same
law) yields the single-key factor
\[
 1+\frac{\sum_{n\ge N}\mathbb P(X=n)\,n^6}{\mathbb P(X=6)}
 \le 1+\frac{e^{-N}\mathbb E[e^{7X}]}{\mathbb P(X=6)}
 =1+p_{s,N}^{(6)},
\]
since $n^6\le e^{7n-N}$ for $n\ge N$. Iterating over all keys in $Z_p$ gives
the exterior truncation factor $(1+p_{s,N}^{(6)})^{|Z_p|}\le C_{\rm ext}$.

After exterior trimming to count cap $N$ around $p$, each room in the checking
neighborhood has exterior wall load at most $E_*=4M(28k+1)N$ (again counting
at most one outward edge per direction and transverse coordinate), while its
internal wall edges are covered by the chosen seams of the nine neighboring
labels in its $3\times 3$ block. Visibility ($p\notin H$) means that the
radius-$w$ label disk centered at $p$ (which contains the checking neighborhood
and its immediate neighbors) has total danger at most $9K_*$ (defined in
Section~\ref{sec:repair}). In particular, the pivot wall load is at most
$E_*+9h_g\le k^2$, so with at most two cuts per room the capacity bound
$|\mathcal P|+1\le k^2+3<(3k+1)^2\le |A_p|$ holds. Furthermore, every room in
the checking neighborhood whose load exceeds $k^2$ (respectively $m^{60}$)
must have an adjacent seam whose count exceeds $h_g$ (respectively $m^{59}$),
charging that room to an adjacent excessive seam; since each seam adjoins at
most nine rooms, charging overloaded rooms to excessive seams gives
\[
 \#\{\mathrm{load}>k^2\}\le 81K_*,\qquad
 m^{20}\#\{\mathrm{load}>m^{60}\}\le 81K_*.
\]
Combined with $10^6 K_*\le m^{1600}$, this yields the local sparsity bound
$16\#\{\mathrm{load}>k^2\}+12m^{20}\#\{\mathrm{load}>m^{60}\}\le m^{1600}$,
and the same local danger bound with gauge fit gives the extreme-gap flags at
threshold $\alpha_m=m^{-20000}e^{-m^{30000}}$ and the $m^{3000}$ load cap
across the checking neighborhood. Under an interior insertion inside room $p$,
the chosen seam counts are preserved while any altered alternative-seam count
can only increase, so the normalizing denominators in $w_\sigma$ can only
decrease (hence $w_\sigma$ cannot drop); and any general restoration affecting
a room family $H'$ alters at most $4m|H'|$ seam factors by at most $e^{k+th}$
each, giving the stability factor $e^{4m(k+th)|H'|}\le e^{m^8|H'|}$ from
normality.

For a fixed sample and inlet pair, the truncated input events indexed by their
selected pivot $p$ are pairwise disjoint. Freeze the countable survey reading
(all used wall counts and room extreme-gap flags), which fixes the hidden set
$H$ and all local load and gap conditions; within each positive-mass survey
reading class, compare each routing record with its prescribed transposition at
room $p$ using the local polynomial bound of Proposition~\ref{prop:weighted}
with $d=56k$ (Proposition~\ref{prop:survey}), and then sum over the countable
survey-reading classes. This bounds the weighted mass of the truncated event at
pivot $p$ by $m^{12000000\cdot 56k}\,\mathcal W_\mu(Y^{(p)})$, where
$Y^{(p)}$ is the subevent of $Y$ whose uniquely recovered visible pivot room is
$p$. Since the events $Y^{(p)}$ are pairwise disjoint as $p$ varies, summing
over $p$ incurs no factor for the number of rooms and yields
$\mathcal W_\mu(\mathcal E(T^+))\le C_{\rm ext}m^{12000000\cdot 56k}\mathcal W_\mu(Y)=C_{\rm ord}\mathcal W_\mu(Y)$.
\end{proof}

\Needspace{9\baselineskip}
\section{Hidden contacts and the cost of repair}\label{sec:repair}

When the visible-contact exchange of Section~\ref{sec:renewal} fails because
the surviving contact occurs inside dense or gap-violating rooms, we must
repair the surrounding cluster directly. This section defines the hidden label
set, grows a connected repair region with a paid two-sided boundary, bounds
its rooted energy tail and resampling cost, and establishes both the
scale-independent two-route comparison (Theorem~\ref{thm:switch}) and the
retained survey-mass bound (Lemma~\ref{lem:grant}) that drive all geometric
constructions in Sections~\ref{sec:tubes}--\ref{sec:uniform}.

\Needspace{6\baselineskip}
\subsection{From one hidden label to a connected region}\label{sub:repair-1}

Use labels in the rectangular field with the maximum metric. For $g=(m,w,K_*,b,h,\ell)$ let $N_p$ count chosen seam rings and $B_p$ indicate a wall gap below $\alpha_m=m^{-20000}\exp(-m^{30000})$ (testing all wall gaps, including endpoint gaps, in each used layer). Set
\[
 \begin{gathered}
 e_p=m^{20}\mathbf1_{N_p>m^{59}}
       +K_*(\mathbf1_{N_p>m^{2900}}+B_p),\\
 E(I)=\sum_{p\in I}\bigl(\min(N_p,h)+h e_p\bigr).
 \end{gathered}
\]
Call a label $p$ a \emph{high-activity site} if $N_p\ge 2b$ or $B_p=1$, and call a side-$w$ tile corner \emph{congested} if its side-$w$ tile has total $\mathbf1_{N_p\ge h}+e_p$ at least $K_*$. Hide the eight-neighborhood of every high-activity site together with the enlarged square of radius $2w$ about every congested tile corner, restricting all sets to the label field. Regularity requires
\[
 \begin{gathered}
 m\ge2,\quad w\ge100m^{1600}+2,\quad 1\le K_*,\quad
 10^6 K_*\le m^{1600},\\
 1\le b,\quad 2b\le h\le m,\quad
 \ell\ge1,\quad 160\ell wb\le hK_*.
 \end{gathered}
\]

\Needspace{6\baselineskip}
\begin{lemma}[A repair with a paid boundary]\label{lem:region}
Assume a regular gauge. For each hidden $z$ there is a repair $U$ containing $z$, formed from a label set $I$ thickened by eight and a set $B$ of enlarged tiles. With $n=E(I)$ and $J=|I|+w|B|$,
\[
 n\ge b,\qquad bJ\le102401\ell^2n,\qquad
 \ell E(\partial_4 U)\le2n.
\]
Any two labels of $U$ can be connected there by a simple path of at most $33J$ steps.
\end{lemma}
\begin{proof}
Write $\rho_p=\min(N_p,h)+h e_p$ for the energy of label $p$. Because $z$ is
hidden, either $z$ lies within $\ell_\infty$-distance $8$ of a high-activity
site $p$ (which has $\rho_p\ge 2b\ge b$ since $2b\le h$ and
$hK_*\ge 160\ell wb\ge b$) or $z$ lies in the radius-$2w$ enlarged square
$T_q$ of a congested tile corner $q$ (whose side-$w$ tile has total energy at
least $hK_*\ge b$). Starting from that initial witness, maximize $|I|+|B|$
over finite subsets $I$ of the label field and subsets $B$ of the set of
congested tile corners subject to: (i) the union
$U=I^{+8}\cup\bigcup_{q\in B}T_q$ is connected and contains $z$; and (ii) the
density bound $b|I^{+r}|\le (2r+256\ell)^2 E(I)$ holds for every integer
$r\ge 0$. Because the label field is finite and the initial witness satisfies
both invariants, a maximal pair $(I,B)$ exists.

By maximality, three expansion moves are blocked. First, every label $p$ with
energy $\rho_p\ge b$ whose radius-$8$ ball intersects $U$ must already belong
to $I$: adjoining $p$ to $I$ increases $E(I)$ by at least $b$ and increases
$|I^{+r}|$ by at most $(2r+1)^2\le (2r+256\ell)^2$, preserving both
invariants. Second, every congested tile corner $q$ whose enlarged tile $T_q$
intersects $U$ must already belong to $B$: adjoining $q$ to $B$ without
changing $I$ preserves the density bound and connectedness while strictly
increasing $|I|+|B|$. Third, the $32$-thickening of $I$ outside $I$ has energy
at most $E(I)/\ell$: otherwise adjoining $I^{+32}\setminus I$ to $I$ would
multiply $E(I)$ by at least $1+1/\ell$, which by a direct quadratic check
preserves $b|(I^{+32})^{+r}|\le(2r+256\ell)^2 E(I^{+32})$ for every $r\ge 0$.

Now write $n=E(I)$. Since $z\in U$, the initial witness forces $n\ge b$. For
every selected congested tile $q\in B$, each label $p$ in its underlying
side-$w$ tile with positive danger ($\mathbf 1_{N_p\ge h}+e_p\ge 1$) has energy
$\rho_p\ge h\ge b$ and lies within distance $8$ of $T_q\subseteq U$; by the
first blocked expansion move, every such site already belongs to $I$. Since
distinct side-$w$ tiles are disjoint, summing over $q\in B$ yields
$hK_*|B|\le E(I)=n$. Regularity $160\ell wb\le hK_*$ therefore gives
$\ell(160w)|B|b\le n$. On the two-sided width-$4$ boundary $\partial_4 U$,
every label $p\in\partial_4 U$ lies outside $I$ and within distance $8$ of $U$,
so the first blocked expansion move gives $\rho_p<b$ (in particular $N_p<b<h$,
so its seam count is uncapped). Moreover, $p$ lies either in
$I^{+12}\setminus I\subseteq I^{+32}\setminus I$ (total energy at most
$n/\ell$) or in the width-$4$ boundary of some enlarged tile $T_q$ ($q\in B$,
at most $160w$ labels per tile, each of energy below $b$). Summing both
contributions gives $\ell E(\partial_4 U)\le n+\ell(160w)|B|b\le 2n$.
Evaluating the density bound at $r=0$ gives $b|I|\le 65536\ell^2 n$, while
$bw|B|\le n/\ell\le\ell^2 n$, so $bJ=b(|I|+w|B|)\le 102401\ell^2 n$.

For connectivity, fix $x,y\in U$ and measure intrinsic nearest-neighbor
distance inside $U$ to $y$, which decreases by $1$ at each step of a shortest
path from $x$ to $y$ in $U$. Every clipped $\ell_\infty$-square of radius $r$
inside $U$ has internal nearest-neighbor diameter at most $4r$ and therefore
contributes at most $4r+1$ distinct distance levels along the shortest path.
Summing over the $|I|$ radius-$8$ balls ($33$ levels each) and $|B|$ enlarged
tiles of radius $2w$ ($8w+1$ levels each) bounds the shortest-path length by
$33|I|+(8w+1)|B|\le 33(|I|+w|B|)=33J$. Finally, if cleaning the clocks inside
$U$ removes every high-activity site and congested danger inside $U$ while
leaving all clocks outside $U$ unchanged, then maximality (no outside
high-activity site or congested tile touches $U$) implies that the updated
hidden set equals the original hidden set minus $U$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Fixed sets and rooted tails]\label{lem:energy}
Use normal parameters with tilt $k$, a regular gauge and survey measures $\mu_\sigma=w_\sigma\,d\mathbb P_s$. For a fixed label subset $I$ and integer $n\ge0$,
\[
 \begin{gathered}
 \sum_\sigma\mu_\sigma(E(I)\ge n)\le e^{T_s(k,|I|,n)},\\
 T_s(k,j,n)=(25k+o_s(k))j-kn/256+2,
 \end{gathered}
\]
where $o_s(k)=36M(28k+1)^2|\lambda(e-1)|+1$.
Write $A(n)=\lfloor102401\ell^2 n/b\rfloor$ and $A_w=2(6(4w+16)+1)^6$.
If $A(r)\log A_w+T_s(k,A(r),r)\le-2r$ for every $r\ge b$, then for each root $x$ and $n\ge b$,
$\sum_\sigma\mu_\sigma(\mathcal O_x(n))\le e^{-n}$,
where $\mathcal O_x(n)$ is the union of rooted candidate events at levels $r\ge n$ with $E(I)\ge r$.
\end{lemma}
\begin{proof}
Fix a label subset $I$ and let $F_I$ be the union of all incident-edge patches
of the radius-$1$ neighborhoods of labels in $I$ (at most $36(28k+1)^2|I|$
edges across the $M$ layers). We first establish a conditional selection-product
estimate for a fixed survey $\sigma$ conditioned on the clocks outside any
finite edge set $F\supseteq F_I$. For each label $p$, the $k+1$ candidate seams
$(F_{p,j})_{j=0}^k$ are pairwise disjoint inside the patch of $p$, so
$k\min_j N_h(F_{p,j})$ is bounded by the total tick count on that patch;
moreover, comparing $\rho_p=\min(N_p,h)+he_p$ with $N_p$ gives
\[
 k\rho_p\le k\min(N_p,h)+2N_p+khK_* B_p
\]
(since the excess $e_p$ from $N_p>m^{59}$ or $N_p>m^{2900}$ is absorbed by
$2N_p$ under normal and regular parameters). Partitioning $I$ into $49$
separated $7\times 7$ residue classes yields a class $T\subseteq I$ with
$E(T)\ge n/49$ whose patches are pairwise disjoint. Because each selection ratio
$w_p(\sigma_p)=e^{-k N_h(F_{p,\sigma_p})}/\sum_{j=0}^k e^{-k N_h(F_{p,j})}$
satisfies $w_p(\sigma_p)\le 1$ (so $\log w_p(\sigma_p)\le 0$ for every
$p\in I^{+2}\setminus T$), while for $p\in T$ bounding the denominator from
below by its least-seam term gives
$\log w_p(\sigma_p)\le k(\min_j N_h(F_{p,j})-N_h(F_{p,\sigma_p}))$, the
logarithm of the survey selection product over the $5\times 5$ neighborhood
$I^{+2}$ satisfies
\[
 \sum_{p\in I^{+2}}\log w_p(\sigma_p)
 \le 3N(F_I)+khK_*\sum_{p\in T}B_p-kE(T).
\]
Consequently, on $\{E(I)\ge n\}$ at least one of three events holds:
(i) $\prod_{p\in I^{+2}} w_p(\sigma_p)\le e^{-kn/256}$; (ii) the total
tick count $N(F_I)$ is at least $kn/256$ (whose Poisson tail under rate
$\lambda$ costs at most $\exp(36M(28k+1)^2|\lambda(e-1)||I|-kn/256)$
conditionally on the clocks outside $F\supseteq F_I$ by Markov's inequality
with parameter $1$); or (iii) there exists a deterministic subset
$U\subseteq I$ with pairwise disjoint patches and $khK_*|U|\ge kn/256$ such
that $B_p=1$ for every $p\in U$ (namely the set of labels in $T$ with $B_p=1$).
In case~(iii), a single wall-gap failure $B_p=1$ at threshold
$\alpha_m=m^{-20000}\exp(-m^{30000})$ has conditional probability at most
$e^{-khK_*}$ (truncating the patch counts at $m^{3000}$ and summing close-time
and endpoint-gap probabilities); by independence across the pairwise disjoint
patches inside $F_I\subseteq F$, each fixed deterministic subset $U$ has
conditional joint failure probability at most $e^{-khK_*|U|}\le e^{-kn/256}$.
Summing over the at most $2^{|I|}\le e^{|I|}$ deterministic subsets
$U\subseteq I$ bounds the conditional probability of case~(iii) by
$\exp(|I|-kn/256)$, uniformly in the clocks outside $F$. Bounding
$\prod_{p\in I^{+2}} w_p(\sigma_p)\le 1$ on cases~(ii) and~(iii) and adding
the three cases establishes the conditional selection-product estimate
\[
 \mathbb E_F\Bigl[\mathbf 1_{\{E(I)\ge n\}}\prod_{p\in I^{+2}}w_p(\sigma_p)\Bigr]
 \le \exp\bigl(o_s(k)|I|-kn/256+2\bigr),
\]
uniformly in the exterior clocks outside $F$. To deduce the survey-summed
bound, omit the remaining selection factors outside $I^{+2}$ after integrating
over the exterior and sum the unaffected survey weights outside $I^{+2}$ in
reverse color order (Proposition~\ref{prop:survey}); this incurs at most
$(k+1)^{|I^{+2}|}\le (k+1)^{25|I|}\le e^{25k|I|}$ from the choices of
$\sigma_p$ on $I^{+2}$, yielding
$\sum_\sigma\mu_\sigma(E(I)\ge n)\le\exp((25k+o_s(k))|I|-kn/256+2)=e^{T_s(k,|I|,n)}$.

For the rooted tail, put $R=4w+16$ and $L=(6R+1)^2$. For a fixed root $x$ and
energy level $r\ge b$, form the deterministic family of candidate pairs
$(I,B)$ by enumerating all nonempty sets $I$ of cardinality at most $A(r)$
obtained by a walk of $2A(r)$ steps of $\ell_\infty$-range at most $3R$
starting within $3R$ of $x$, and allowing $B$ to be any subset of the tile
indices of $I$. Whenever $A(r)\ge 1$, this family has cardinality at most
\[
 L^{2A(r)+1}2^{A(r)}\le (2L^3)^{A(r)}=A_w^{A(r)}.
\]
By Lemma~\ref{lem:region}, every actual repair $(I,B)$ of exact energy $r$
whose connected region $U$ contains $x$ has $|I|\le J\le A(r)$ and has a
contributing center in $I$ inside each selected tile $q\in B$, so every point
of $U$ lies within $\ell_\infty$-distance $R=4w+16$ of some center in $I$.
Projecting connected lattice paths in $U$ onto nearest centers in $I$ (fixing
$I$ itself) maps consecutive vertices to centers at $\ell_\infty$-distance at
most $2R+1\le 3R$; doubling a spanning tree of this graph on $I$ yields a tour
of at most $2|I|\le 2A(r)$ steps of range at most $3R$ starting within $3R$ of
$x$ (padded by stationary steps to length $2A(r)$). Hence $(I,B)$ belongs to
this deterministic candidate family. Defining $\mathcal O_x(n)$ as the union
over $r\ge n$ and over all candidates $(I,B)$ in this level-$r$ family of the
events $\{E(I)\ge r\}$, the fixed-set bound gives
$\sum_\sigma\mu_\sigma(\mathcal O_x(n))\le\sum_{r\ge n}A_w^{A(r)}e^{T_s(k,A(r),r)}\le\sum_{r\ge n}e^{-2r}\le e^{-n}$
(using $n\ge b\ge 1$).
\end{proof}

\Needspace{6\baselineskip}
\subsection{Resampling the region and prescribing passages}\label{sub:repair-2}

The logarithmic weight for $i$ centers, $j$ additional edges and energy $n$ uses a port budget $P$. Put $P_k=36(28k+1)^2$, $E_{s,m,N}=20001M(2N+1)\log m$ and
\[
 \begin{aligned}
 \Psi(i,j,n)={}&j\log 2+(iP_k+j)E_{s,m,N}\\
 &+k(25i+\lfloor n/\ell\rfloor+8Pj)+o_s(k)i-kn/256+2 ,
 \end{aligned}
\]
which combines the slice count $j\log 2$, resampling cost, survey-weight ratio, and input energy discount $-kn/256$.

Before stating Lemma~\ref{lem:refill}, we record the exact exterior cap and
revealed-output invariants for a repair plan $(I,B)$ with region $U$ and
additional internal edges $E'$. The \emph{exterior count cap $N$} requires
strictly fewer than $N$ ticks in each used layer on every exterior wall edge of
$D$ incident to a repair room in $U$. An \emph{admissible revealed output} is a
clock configuration satisfying: (a) the hidden label set becomes precisely
$H\setminus U$, and every edge of $E'$ carries at least $P$ ticks; (b)
per-layer tick counts on the walls of $D$ and on the boundary walls of the
repair precinct are preserved; and (c) the ordered wall books of all rooms
outside $U$ are preserved, and clocks on edges not incident to $U$ are
unchanged.

\Needspace{6\baselineskip}
\begin{lemma}[Restoring the signal and the local records]\label{lem:refill}
Fix a survey and a repair plan $(I,B)$ of exact energy $n$ with the specified exterior count cap $N$. Let $P\le N\le m$, $4(28k+1)P\le b$. Under normal parameters and regularity, take additional edges $E'$ internal to the union of repair rooms. If all inputs of measurable $X$ satisfy that plan and every admissible revealed output lies in measurable $Y$, then
\[
 \mu_\sigma(X)\le \exp(\Psi(|I|,|E'|,n))\,\mu_\sigma(Y).
\]
\end{lemma}
\begin{proof}
Partition $X$ into at most $2^{|E'|}$ measurable slices $Z_J$ according to
the subset $J\subseteq E'$ of additional edges that either lie in the eraser
$F_I$ of $I$ or currently have fewer than $P$ ticks (and therefore require
replenishment), accounting for the factor $2^{|E'|}=\exp(|E'|\log 2)$.

Fix one slice $Z_J$ and let $F=F_I\cup J$ (so $|F|\le |I|P_k+|E'|$).
Condition on the exterior clocks outside $F$. Every wall of a center in $I$ is
contained in $F_I$ and erased; every surviving wall outside $I$ either carries
its original gap separation and bounded counts from the exterior count cap $N$
or lies on a weak neighboring seam of load strictly below $b$. Dividing
$[0,1]$ into a fine $m^4$-slot grid, each requested tick on an edge of $F$
shares a room wall with at most $m^3$ retained exterior wall ticks and at most
$m^3$ competing newly scheduled slots, leaving ample disjoint gap-safe slots on
every shared room wall simultaneously. For each contributing input in $Z_J$,
define the measurable target resampling event $E_{\rm slot}$ on $F$ by
prescribing: (i) the input's original count on every exterior wall edge of $D$
lying in $F$; (ii) $P$ ticks in layer $0$ and $0$ ticks in layers
$1,\dots,M-1$ on each replenished internal edge in $J$; and (iii) $0$ ticks on
all remaining erased edges in $F$, placing every retained exterior or newly
added tick into its assigned gap-safe slot so that all exterior wall books and
boundary counts are preserved. Under normal parameters, each edge-layer pair in
$F$ has probability at least $m^{-20001(2N+1)}$, giving total slot probability
at least $\exp(-|F|E_{s,m,N})\ge\exp(-(|I|P_k+|E'|)E_{s,m,N})$. Moreover,
every surviving seam has load strictly below $b$, and replenishment on $J$ adds
at most $4(28k+1)P\le b$ ticks per seam, so every resulting seam load is
strictly below $2b$ with all wall-gap conditions satisfied; hence by
Lemma~\ref{lem:region} every resampled output in $E_{\rm slot}$ has hidden set
precisely $H\setminus U$, is an admissible revealed output, and therefore lands
in $Y$.

Now compare the survey density $w_\sigma$ on the output and input. Outside the
$5\times 5$ neighborhood $I^{+2}$, candidate seams miss the eraser $F_I$;
their tick counts can only increase (from replenishment on $J$), so their
normalizing denominators $\sum_j e^{-k N_h(F_{p,j})}$ can only decrease,
while the selected numerators outside $I^{+2}$ lose at most $4kP|J|$ in the
exponent. Inside $I^{+2}$, each denominator is bounded above by $k+1\le e^k$
(giving at most $25k|I|$ across $|I^{+2}|\le 25|I|$), while the surviving
chosen seam counts on $I^{+2}\setminus I$ satisfy
\[
 E(I^{+2}\setminus I)\le E(I^{+32}\setminus I)\le\lfloor n/\ell\rfloor
\]
by Lemma~\ref{lem:region}, and replenishment on $J$ contributes at most
another $4kP|J|$ inside $I^{+2}$. Together these estimates bound the exterior
selection product $\prod_{p\notin I^{+2}} w_p(\sigma_p)$ of each contributing
input in $Z_J$ pointwise by
\[
 \exp\bigl((|I|P_k+|E'|)E_{s,m,N}+k(25|I|+\lfloor n/\ell\rfloor+8P|E'|)\bigr)
 \,\mathbb E_F[w_\sigma\mathbf 1_Y],
\]
where $\mathbb E_F[w_\sigma\mathbf 1_Y]$ depends only on the exterior clocks
outside $F$. Multiplying by $\mathbf 1_{\{E(I)\ge n\}}\prod_{p\in I^{+2}} w_p(\sigma_p)$,
applying the conditional selection-product estimate of Lemma~\ref{lem:energy}
(factor $\exp(o_s(k)|I|-kn/256+2)$), integrating over the exterior clocks
outside $F$, and summing over the at most $2^{|E'|}$ slices $Z_J$ yields
$\mu_\sigma(X)\le\exp(\Psi(|I|,|E'|,n))\mu_\sigma(Y)$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Prescribed routes and recovery]\label{lem:routes}
Let $U$ be a label subset with chosen simple internal paths of length at most $d$. For $r$ requested connections with injective inlet and target families in the union of its rooms, fix compatible endpoint and intermediate labels. If each required road edge has at least $2r$ ticks across the period, a program of at most $r(2d+1)$ instructions realizes all connections through their prescribed intermediate labels on every realizing record executing the program. For a regular repair of energy at most $n$ the number of departures back into the observation window is at most $\lfloor2n/\ell\rfloor$.
\end{lemma}
\begin{proof}
By the anchor spacing $[18k,19k]$ and room radii $[10k,14k]$ of
Proposition~\ref{prop:survey}, any two adjacent labels $p,q$ with
$d_1(p,q)=1$ have rooms sharing at least one lattice bond.
For each of the $r$ requests, we break its route into two halves: from its
inlet room to its prescribed intermediate room along a simple path of length
at most $d$ in $U$, and from the intermediate room to its target room along
a second simple path of length at most $d$ in $U$. Because each road bond
carries at least $2r$ ticks across the period, we can assign a distinct tick
index to each of the $2r$ half-routes on every shared road bond, ensuring no
edge-tick collision between different half-routes. Inside
each room along a half-route, this specifies a partial injection between
incoming and outgoing ports; summing over the at most $2d+1$ rooms visited by
each of the $r$ requests gives a deterministic program of at most $r(2d+1)$
room-port assignments that delivers all $r$ connections through their
prescribed intermediate rooms on every compatible record.

When realizing these $j\le r(2d+1)$ instructions by local port transpositions
(via Proposition~\ref{prop:roomlaw} and Proposition~\ref{prop:weighted}),
each instruction exchanges the desired target port with its current user inside
a room having at most $m$ ports, giving at most $m^2$ reverse choices per
step. Allowing variable endpoint and intermediate label triples inside $U$
pays the combinatorial count of triples and uses Lemma~\ref{lem:refill} with
$2r\le P$ while keeping any locked exterior event fixed.

For the departure bound, every departure from the precinct of $U$ back into
the observation window crosses a boundary bond lying on the two-sided
width-$4$ boundary $\partial_4 U$ (cuts and exits leaving the window are
excluded). By Lemma~\ref{lem:region}, every label on $\partial_4 U$ has
uncapped seam count and total seam ring count $E(\partial_4 U)\le 2n/\ell$, so
the integer number of returning departures is at most $d'=\lfloor 2n/\ell\rfloor$.

Finally, we record the exterior loop-excision and canonical root-recovery
mechanism for two routes entering $U$ (used in Theorem~\ref{thm:switch} and in
the terminal-preserving repair variants of Sections~\ref{sec:strips}--\ref{sec:bridge}).
Suppressing visibility inside $U$ for the exterior-prefix construction, thin
the first route's room word by chronologically erasing loops based at retained
visible rooms while keeping any intervening unretained letters that survive,
select the \emph{first surviving $U$-letter} of this thinned first route (and
its entrance room $x\in U$), cut the second route at its first entrance into
$U$, and retain both tails after their last departures from $U$. Along the
first route's exterior prefix before $x$, excise precisely those exterior loops
based at visible rooms that pass through $U$ by interchanging the departures at
the two ends of each loop; the resulting exterior prefix avoids $U$ completely,
and its surviving erased visible heads never recur later. Inside $U$, prescribe
the two requested connections (either exchanging the two tails or retaining
each route's own tail) from the two selected entrances to the tail tips,
routing the second connection through the room $x\in U$. In the masked
variants, the output mask retains $U$ and agrees with the original mask off
$U$. Because the surviving visible heads on the exterior prefix meet neither
tail nor the second route, the canonical common pivot of the two output routes
(Lemma~\ref{lem:pivot}) recovers the entrance room $x\in U$ and the ordered
surviving visible heads purely from the output, with no knowledge of the repair
shape $(I,B)$. Moreover, for a fixed candidate shape $(I,B)$, mark the last
returning departure from $U$ in each excised loop: following the output
exterior wiring from that departure until re-entry into $U$ traces an excursion
contained in the original loop and containing its final interchange endpoint,
so the earliest surviving visible prefix room met by this excursion is uniquely
the loop base (as earlier surviving heads never recur later). Recording at each
marked returning departure the local port index inside that recovered room
($m+2$ choices, including an unused mark) therefore determines the other port
of the exterior interchange uniquely. Since distinct excised loops use distinct
returning departures, this pays at most $(m+2)^{d'}$ inverse descriptions and
at most $d'$ ordinary exterior room exchanges ($\exp(d'G)$).
\end{proof}

\Needspace{6\baselineskip}
\subsection{Closing the cost estimates}\label{sub:repair-3}

For $A=A(n)$ and $d=D_g(n)=\lfloor 2n/\ell\rfloor$ in the following display, write $G=12000000\cdot56k\log m$ and
\[
 \begin{aligned}
 L_1(n)={}&3PA(1+2\log(4w+17))+\Psi(A,33PA,n)\\
 &+P(66A+1)(G+2\log m),\\
 C_{\rm file}(n)={}&C_{\rm ext}^{\,A(4w+17)^2+d}
       \exp(L_1(n))(m+2)^d\exp(dG).
 \end{aligned}
\]
The last two factors pay for the reconstruction at the returning departures.

\Needspace{6\baselineskip}
\begin{proposition}[A scale-independent choice]\label{prop:rates}
For each fixed port budget $P$ and all sufficiently large integers $a$, choose
\[
 \begin{gathered}
 k=a^{48},\quad N=a^2,\quad m=k^8,\\
 g=(m,100m^{1600}+2,\lfloor m^{1600}/10^6\rfloor,a^{84},a^{94},a^5).
 \end{gathered}
\]
The normal, gauge-fit and regularity conditions hold with tilt $k$, $6<N\le m$, $P\le N$ and $4(28k+1)P\le b$. For $n\ge b$ both
\[
 T_s(k,A(n),n)+A(n)\log A_w\le-2n,\qquad
 C_{\rm file}(n)A_w^{A(n)}\le e^{-2n}
\]
hold. Also $C_{\rm ord}\le e^{a^{52}}$ and $C_{\rm ord}+e^{-b}\le e^{a^{53}}$.
\end{proposition}
\begin{proof}
Fix $s>0$ and a port budget $P$, and choose $a\ge\max(10^{12},P)$ above the
fixed base-scale thresholds and large enough that $k=a^{48}$ and $m=k^8=a^{384}$
satisfy the normality conditions (reducing the tilt from $k\log k$ to $k$
preserves them, with $h=a^{94}\le a^{96}=k^2$) and that
$\mathbb E[e^{7X}]/\mathbb P(X=6)\le a$ for $X\sim\mathrm{Pois}(\lambda)$,
whence $p_{s,N}^{(6)}\le a e^{-a^2}$.
Then $6<N=a^2\le m$, $P\le a\le N$, $4(28k+1)P\le 116a^{49}\le a^{84}=b$, and
$160\ell w b=160a^5(100m^{1600}+2)a^{84}\le a^{94}\lfloor m^{1600}/10^6\rfloor=hK_*$.
Moreover, putting $H=4M(28k+1)N\le 120Ma^{50}$, the gauge-fit inequalities
\[
 H+9h\le k^2,\qquad k^2\le m,\qquad
 H+9m^{59}\le m^{60},\qquad H+9m^{2900}\le m^{3000}
\]
all hold for sufficiently large $a$ directly from the displayed exponents.
Hence all normal, gauge-fit, and regularity hypotheses hold.

Now inspect the exponents in $a$ for any $n\ge b=a^{84}$:
\begin{itemize}
\item $A(n)=\lfloor 102401\ell^2 n/b\rfloor\le 102401 a^{10}n/a^{84}\le n/a^{73}$
  (since $a\ge 10^{12}>102401$), and $d=D_g(n)=\lfloor 2n/\ell\rfloor\le 2n/a^5$;
\item every per-unit coefficient multiplying $A(n)$ in $L_1(n)+\log A_w$
  (namely $P_k E_{s,m,N}$, $PG$, $k\cdot P$, $\log A_w$) grows at most as a
  constant times $a^{100}\log a\le a^{113}$, so its product with $A(n)$ is
  at most $a^{40}n$;
\item the exterior trimming cost $\log C_{\rm ext}=J_*\log(1+p_{s,N}^{(6)})$
  is exponentially small in $N=a^2$ even after multiplying by the polynomial
  factor $J_*$ (since $p_{s,N}^{(6)}\le a e^{-a^2}$ while $J_*\le a^{O(1)}$),
  so $(A(4w+17)^2+d)\log C_{\rm ext}\le n$;
\item the returning-departure restoration cost $d(\log(m+2)+G)$ and the
  boundary seam term $k\lfloor n/\ell\rfloor$ are bounded by
  $2a^{-5}n\cdot O(a^{48}\log a)+a^{43}n\le 2a^{47}n$.
\end{itemize}
Meanwhile the negative energy discount in $\Psi$ and $T_s$ is
$-kn/256=-a^{48}n/256$, which strictly dominates all positive linear terms
($O(a^{47}n)$) and the constant $+2$ (since $n\ge a^{84}$) by more than $2n$.
Hence $\log(C_{\rm file}(n)A_w^{A(n)})\le -2n$ and
likewise $T_s(k,A(n),n)+A(n)\log A_w\le -2n$. Finally,
$\log C_{\rm ord}=\log C_{\rm ext}+12000000\cdot 56 a^{48}\log(a^{384})\le a^{52}$,
giving $C_{\rm ord}\le e^{a^{52}}$ and $C_{\rm ord}+e^{-b}\le 2e^{a^{52}}\le e^{a^{53}}$.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[The full two-route comparison]\label{thm:switch}
Under the preceding parameter conditions with $P\ge4$ and at most two cuts per room, let $T$ be invariant under index moves and let $Y$ be measurable at each inlet pair. Require that every tested pair has distinct inlets and exchanging its terminals forces $Y$ at those inlets. When no visible contact exists, require a hidden contact surviving the specified erasure. Then
\[
 \mathcal W_{\mu_\sigma}(\mathcal E(T))
 \le (C_{\rm ord}+e^{-b})\mathcal W_{\mu_\sigma}(Y).
\]
\end{theorem}
\begin{proof}
Apply Proposition~\ref{prop:visible} using the mask that retains every
visible room. This bounds $\mathcal W_{\mu_\sigma}(\mathcal E(T))$ by
$C_{\rm ord}\mathcal W_{\mu_\sigma}(Y)+\mathcal W_{\mu_\sigma}(\mathcal E(T^-))$,
where $T^-$ is the subevent on which no visible contact occurs. On $T^-$, by
hypothesis there exists a hidden contact $z$ surviving the erasure. Applying
Lemma~\ref{lem:region} at $z$ produces a connected repair $(I,B)$ of exact
energy $n=E(I)\ge b$ whose region $U$ contains $z$.

Stratify $\mathcal E(T^-)$ by the energy level $n\ge b$ and the deterministic
level-$n$ candidate shapes $c=(I,B)$ from Lemma~\ref{lem:energy}. For a fixed
candidate $c$ of energy $n$ and each inlet pair, further partition the input
event according to the canonical set $V$ of exterior interchange rooms
determined by the ordered routes and mask (with $|V|\le d=\lfloor 2n/\ell\rfloor$).
Because the local endpoint renumberings used in trimming preserve the ordered
routes, the mask, and hence the canonical set $V$, the trimmed events for
distinct sets $V$ remain pairwise disjoint for each inlet pair; applying the
fixed-set exterior truncation bound on each part (noting
$|U\cup V|\le A(4w+17)^2+d$) and summing over $V$ therefore pays the single
factor $C_{\rm ext}^{A(4w+17)^2+d}$ with no additional combinatorial
multiplicity. Then apply Lemma~\ref{lem:refill} and Lemma~\ref{lem:routes}
(with $r=2$ routes, requiring $2r=4\le P$) to erase $U$, replenish road edges,
excise exterior loops at returning departures, and route the two trajectories
through $U$ (passing the second through the first selected entrance room
$x\in U$) so their terminals are exchanged, and then recover the exterior
interchanges and the canonical common pivot room $x\in U$ directly from the
output event $Y$ (factor $(m+2)^d e^{dG}$). By hypothesis,
the exchanged terminals place the output in $Y$, so each fixed candidate $c$
pays at most $C_{\rm file}(n)$ times the weight of outputs whose uniquely
recovered common pivot room $x$ lies in $c$. Because each output determines a
single anchor root $x$, summing over all candidate shapes $c$ containing $x$
uses the rooted multiplicity bound $A_w^{A(n)}$ of Lemma~\ref{lem:energy},
yielding at energy level $n$:
\[
 \mathcal W_{\mu_\sigma}\bigl(\mathcal E(T^-)\cap\{E=n\}\bigr)
 \le C_{\rm file}(n)A_w^{A(n)}\,\mathcal W_{\mu_\sigma}(Y)
 \le e^{-2n}\mathcal W_{\mu_\sigma}(Y)
\]
by Proposition~\ref{prop:rates}. Summing over $n=b+i$ ($i\ge 0$) with $b\ge 1$
uses $e^{-2(b+i)}\le e^{-b-1-i}$ and $\sum_{i\ge 0}e^{-1-i}\le 1$ to obtain
$\mathcal W_{\mu_\sigma}(\mathcal E(T^-))\le e^{-b}\mathcal W_{\mu_\sigma}(Y)$.
Note that the identical hidden-repair comparison applies when the two
entrances are connected to their \emph{original} terminals (rather than
exchanged) for any target event forced by terminal-preserving repairs, a
variant used in Sections~\ref{sec:strips}--\ref{sec:bridge}. Adding the
visible and hidden bounds yields
$\mathcal W_{\mu_\sigma}(\mathcal E(T))\le(C_{\rm ord}+e^{-b})\mathcal W_{\mu_\sigma}(Y)$.
Whenever the input and output events do not depend on the survey $\sigma$,
summing over $\sigma$ via Proposition~\ref{prop:survey} recovers the same
inequality under $\mathbb P_s$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,>=Stealth]
  \begin{scope}[shift={(0,0)}]
    \draw[slate,line width=0.5pt] (-28,23) rectangle (28,27);
    \foreach \x in {-20,-12,-4,4,12,20}{\draw[slate!65,line width=0.4pt] (\x,23) -- (\x,27);}
    \node[font=\tiny,slate] at (0,29.3) {Time layers $0,1,\dots,M-1$ ($M=\lceil 8s\rceil+1$)};
    \draw[slate!45,step=12mm,line width=0.35pt] (-24,-18) grid (24,18);
    \fill[navy!10] (-12,-6) rectangle (0,6);
    \draw[navy,line width=0.9pt] (-12,-6) rectangle (0,6);
    \node[font=\scriptsize,navy,anchor=north west] at (-11.6,5.6) {$p$};
    \draw[black,line width=0.8pt,->] (-26,-11) -- (-12,-3) -- (-7,-1);
    \draw[black,line width=0.8pt,->] (-7,-1) -- (0,3) -- (26,11);
    \draw[navy,line width=0.8pt,densely dashed,->] (-26,11) -- (-12,3) -- (-5,1);
    \draw[navy,line width=0.8pt,densely dashed,->] (-5,1) -- (0,-3) -- (26,-11);
    \draw[navy,line width=0.7pt,<->] (-7,-1) to[bend left=28] (-5,1);
    \fill[black] (-7,-1) circle (0.75mm);
    \fill[navy] (-5,1) circle (0.75mm);
    \node[font=\scriptsize,anchor=east] at (-26,-11) {$x_1$};
    \node[font=\scriptsize,navy,anchor=east] at (-26,11) {$x_2$};
    \node[font=\scriptsize,anchor=west] at (26,11) {$y_1$};
    \node[font=\scriptsize,navy,anchor=west] at (26,-11) {$y_2$};
    \node[font=\footnotesize,align=center] at (0,-24)
      {(a) Visible pivot room $p$:\\[-1pt]
       local splice costs $C_{\rm ord}$};
  \end{scope}

  \begin{scope}[shift={(76,0)}]
    \draw[slate!45,step=12mm,line width=0.35pt] (-24,-18) grid (24,18);
    \fill[slate!14,rounded corners=3pt] (-16,-12) rectangle (16,12);
    \draw[slate,line width=0.6pt,dashed,rounded corners=3pt] (-16,-12) rectangle (16,12);
    \fill[navy!12,rounded corners=2pt] (-11.5,-8.5) rectangle (11.5,8.5);
    \fill[slate!16,rounded corners=1.5pt] (-11.5,-8.5) rectangle (11.5,8.5);
    \fill[navy!14,rounded corners=1.5pt] (-8.2,-5.6) rectangle (8.2,5.6);
    \draw[slate!75,line width=0.45pt,densely dotted,rounded corners=1.5pt] (-8.2,-5.6) rectangle (8.2,5.6);
    \draw[navy,line width=0.95pt,rounded corners=2pt] (-11.5,-8.5) rectangle (11.5,8.5);
    \node[font=\scriptsize,slate,anchor=south east,fill=white,inner sep=1pt] at (15.5,12.5) {$\partial_4 U$};
    \draw[black,line width=0.8pt,->] (-26,-10) -- (-11.5,-3.6) .. controls (-4,-2.4) and (4,2.4) .. (11.5,4.2) -- (26,10);
    \draw[navy,line width=0.8pt,densely dashed,->] (-26,10) -- (-11.5,4.2) .. controls (-13.6,1.2) and (-13.4,-1.8) .. (-11.5,-3.6) .. controls (-4,-5.4) and (4,-4.4) .. (11.5,-4.0) -- (26,-10);
    \node[font=\scriptsize,navy,anchor=north,fill=navy!14,inner sep=0.8pt] at (0,5.2) {$U$ (repair)};
    \fill[navy] (-11.5,-3.6) circle (1.0mm);
    \node[font=\scriptsize,navy,anchor=north,fill=white,inner sep=0.8pt] at (-11.5,-9.4) {entrance $x\in U$};
    \draw[->,navy,line width=0.45pt] (-11.5,-8.8) -- (-11.5,-4.7);
    \node[font=\footnotesize,align=center] at (0,-24)
      {(b) Repair region $U$ (two-sided $\partial_4 U$):\\[-1pt]
       $\ell E(\partial_4 U)\le 2n$, total cost $e^{-b}$};
  \end{scope}
\end{tikzpicture}
\caption{Two-route clock-exchange surgery (Theorem~\ref{thm:switch}).
(a) When a visible room $p$ survives chronological loop erasure of the
mask-filtered first trajectory and occurs on the filtered second trajectory,
exterior truncation and local splice insertion swap their terminals at factor
$C_{\rm ord}$. (b) When no retained visible pivot exists, a hidden contact lies
in a connected repair region $U$ (which may incorporate visible labels) with
two-sided paid width-$4$ boundary $\partial_4 U$; erasing $U$ (removing
precisely $U$ from the hidden set), routing both trajectories through the
selected first entrance room $x\in U$, and recovering $x$ from the output sums
over all shapes and energies $n\ge b$ to at most $e^{-b}$.}\label{fig:surgery}
\end{figure}

\Needspace{6\baselineskip}
\begin{lemma}[Retaining almost the full mass]\label{lem:grant}
For a lattice in $D\subset Q_{h2^i}$ in the rate family, if $2h+1\le i$ and $b\le100i$ then
\[
 1-e^{-64i}\le\nu^{[100i]}(\Omega)\le1,\qquad
 \nu^{[100i]}(\Omega)\ge3/4 .
\]
For fixed $k,h$, eventually $h[56k+(56k+1)33(100i)]\le2^i$.
\end{lemma}
\begin{proof}
For each survey $\sigma$ separately, discard the union over all labels $x$ in
the lattice's label field of the rooted oversize events $\mathcal O_x(100i)$
(which exclude every repair of energy at least $100i$), and let $\nu^{[100i]}$
be the sum of the resulting restricted survey measures. Clearly
$\nu^{[100i]}(\Omega)\le\sum_\sigma\mu_\sigma(\Omega)=1$ by
Proposition~\ref{prop:survey}. Because $b\le 100i$, Proposition~\ref{prop:rates}
and Lemma~\ref{lem:energy} give
$\sum_\sigma\mu_\sigma(\mathcal O_x(100i))\le e^{-100i}$ for each label $x$.
Since the physical anchor map embeds the label field injectively into $D$, the
number of labels is at most $|D|$, bounding the lost mass by $|D|e^{-100i}$.

Since $2h+1\le i\le e^i$ and $2^i\le e^i$, we have
$2h\cdot 2^i+1\le (2h+1)2^i\le e^{2i}$, whence
$|D|\le |Q_{h2^i}|=(2h\cdot 2^i+1)^2\le e^{4i}$. Thus
\[
 1-\nu^{[100i]}(\Omega)\le |D|e^{-100i}\le e^{4i-100i}=e^{-96i}\le e^{-64i}.
\]
Because $2h+1\le i$ implies $i\ge 1$, we have $e^{64i}\ge 1+64i>4$, so
$e^{-64i}\le 1/4$ and $\nu^{[100i]}(\Omega)\ge 3/4$. On the retained event,
every repair has energy strictly below $100i$; joining any two of its labels
by a simple path of length at most $33(100i)$ (Lemma~\ref{lem:region}) and
bounding each room's internal diameter by $56k$ (Proposition~\ref{prop:survey})
gives physical repair diameter at most
$R_k(100i)=56k+(56k+1)33(100i)$. Finally, for fixed $k$ and $h$,
$h R_k(100i)$ grows linearly in $i$ while $2^i$ grows exponentially, so
$h R_k(100i)\le 2^i$ for all sufficiently large $i$.
\end{proof}

\Needspace{9\baselineskip}
\section{Joining passages in rectangles}\label{sec:tubes}

This section converts the scale-independent switching inequality of
Theorem~\ref{thm:switch} and the passage-count concentration of
Proposition~\ref{prop:passages} into lower bounds on expected numbers of
passages crossing long rectangles of arbitrary fixed aspect ratio. We first
establish time-reversal symmetry and a transverse upper bound for channels,
deduce a general gluing inequality for pairs of forced-crossing windows, and
then combine a two-screen extraction with repeated vertical stepping on good
dyadic scales to feed the ordered bar itineraries of Section~\ref{sec:strips}.

\Needspace{6\baselineskip}
\subsection{One exchange, counted over all inlet pairs}\label{sub:tubes-1}

A channel is an uncut passage in a finite $D$ with both ends specified just outside. Denote its expected count from $A$ to $B$ by $\mu_D(A,B)$. Write $g_h=4(2h+1)^2$.

\Needspace{6\baselineskip}
\begin{lemma}[Reversal and a transverse upper bound]\label{lem:walls}
For every finite $D$ and $A,B\subset V$, $\mu_D(A,B)=\mu_D(B,A)$. If $n\ge1$, $D\subset Q_{hn}$ and for each $x\in A,y\in B$ some signed coordinate increases by at least $2n+2$, then
$\mu_D(A,B)\le g_h K(n)$.
\end{lemma}
\begin{proof}
Define time reversal $\mathcal R$ on samples by reversing the order of the
$M$ layers ($i\mapsto M-1-i$) and replacing every relative time $U\in[0,1]$
by $1-U$; then $\mathcal R$ preserves $\mathbb P_s$. On the full-measure
tie-free event of Proposition~\ref{prop:clocks}, reversing the chronological
order of rings reverses every hop sequence inside $D$ while interchanging
the two endpoints of each boundary tick. Consequently, each entrance of a
channel from $A$ to $B$ in $D$ maps injectively to an entrance of a channel
from $B$ to $A$ in $D$ on $\mathcal R\omega$, giving
$\mu_D(A,B)\le\mu_D(B,A)$ by measure preservation of $\mathcal R$. Swapping
the roles of $A$ and $B$ gives equality.

For the upper bound, suppose $D\subset Q_{hn}$ and every pair
$x\in A,y\in B$ has a direction $d\in\{\pm e_1,\pm e_2\}$ with
$r_d(y)\ge r_d(x)+2n+2$. Consider any channel from $x\in A$ to $y\in B$
through $D$. Dropping the two unit boundary steps at $x$ and $y$ leaves a
directed trace inside $D\subset Q_{hn}$ whose signed $r_d$-coordinate
increases by at least $2n$. Hence it must cross from some grid line
$r_d=kn$ to $(k+1)n$ (with $-h\le k\le h-1$) while remaining strictly ahead
of $r_d=kn$ from its last departure across that line. That last departure
determines a unique width-$n$ crossing counted by $N_d(z,n)$ for some site
$z\in Q_{hn}$ on one of the at most $2h+1$ grid lines of spacing $n$ in
direction $d$, and because traces are deterministic backward inside $D$, the
selected crossing uniquely recovers the channel entrance. Summing over all
$4$ directions, at most $2h+1$ lines, and $2hn+1\le(2h+1)n$ transverse
coordinates along each line, and integrating via Lemma~\ref{lem:flux}
($\mathbb E_s N_d(z,n)=h_n$), yields
\[
 \mu_D(A,B)\le 4(2h+1)\cdot(2h+1)n\cdot h_n=g_h K(n). \qedhere
\]
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[Joining two windows]\label{prop:join}
There are $k\in\mathbb N,c>0$ working on all integer rectangles $D$ with both coordinate spans at least $324k$. Take $A\cap C=\varnothing$ and require every pair of walks $A\to B,C\to E$ with exterior ends and interiors in $D$ to meet internally. For $a,b>0$, $d\ge0$, $z\ge1$, suppose
\[
 \begin{gathered}
 \mu(A,B)\ge az,\quad\mu(C,E)\ge bz,\quad \mu(C,B)\le dz,
 \\ \min(a,b)z\ge512,\quad 1024c(d+8)\le abz .
 \end{gathered}
\]
Then $\mu(A,E)\ge abz/[128c(d+8)]$.
\end{proposition}
\begin{proof}
Fix a four-port parameter $a_0$ from Proposition~\ref{prop:rates} with
$k=a_0^{48}$ and $c=e^{a_0^{53}}$. On any rectangle $D$ with both spans at
least $324k$, Proposition~\ref{prop:survey} constructs a room lattice $L$.
Because $A\cap C=\varnothing$, any pair of channels $(P,Q)$ from $A\to B$
and $C\to E$ has distinct inlets, and the forced internal intersection gives
the contact required by Theorem~\ref{thm:switch} with empty cut set
$C_0=\varnothing$. Applying Theorem~\ref{thm:switch} to each survey
$\sigma$ and summing over $\sigma$ via Proposition~\ref{prop:survey} yields
the pair-expectation bound
\begin{equation}\label{eq:pair-switch}
 \mathbb E_s\bigl[N_{AB}N_{CE}\bigr]
 \le c\,\mathbb E_s\bigl[N_{AE}N_{CB}\bigr],
\end{equation}
where $N_{XY}$ counts channels from $X$ to $Y$ in $D$.

By Proposition~\ref{prop:passages}, each channel count $N_{XY}$ is
concentrated with mean $m_{XY}=\mu(X,Y)$ and second moment at most
$m_{XY}^2+16m_{XY}$. For the input lower bound, since $m_{AB}\ge az\ge 512$
and $m_{CE}\ge bz\ge 512$, the lower tail bound of
Proposition~\ref{prop:passages} gives
$\mathbb P_s(N_{AB}\le m_{AB}/4)\le e^{-512/64}=e^{-8}\le 1/4$ and likewise
for $N_{CE}$ (in fact $e^{-8}<1/8$, so the union of both shortages has
probability at most $1/2$). On the complement (of probability at least $1/2$)
we have $N_{AB}N_{CE}>m_{AB}m_{CE}/16$, whence
$\mathbb E_s[N_{AB}N_{CE}]\ge m_{AB}m_{CE}/32\ge m_{AB}m_{CE}/64$.
For the output upper bound, Cauchy--Schwarz and $\sqrt{m^2+16m}\le m+8$ give
\[
 \mathbb E_s[N_{AE}N_{CB}]
 \le\sqrt{(m_{AE}^2+16m_{AE})(m_{CB}^2+16m_{CB})}
 \le(m_{AE}+8)(m_{CB}+8).
\]
Substituting both bounds into~\eqref{eq:pair-switch} and using
$m_{AB}\ge az$, $m_{CE}\ge bz$, and $m_{CB}+8\le dz+8\le(d+8)z$ (since
$z\ge 1$) yields
\[
 \frac{abz^2}{64}\le c(m_{AE}+8)(d+8)z.
\]
Dividing by $c(d+8)z>0$ gives $m_{AE}+8\ge abz/[64c(d+8)]$. Since
$1024c(d+8)\le abz$, we have $8\le abz/[128c(d+8)]$, and subtracting $8$
leaves $m_{AE}\ge abz/[128c(d+8)]$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Two screens and a return on one wall}\label{sub:tubes-2}

Let $D(m,r;y)=\bigl((0,m)\times(y-r,y+r)\bigr)\cap V$. Put $I^\pm=\{(0,\pm v):2w<v\le3w\}$ at integer heights. Write $e_j$ for the mean from $I^-$ to the top or right in $D(64n,4n+8wj+4w;0)$.

\Needspace{6\baselineskip}
\begin{lemma}[Initial windows]\label{lem:screens}
If $n,w,N\ge1$, $wN\le n$ and $2g_{64}h_n\le Nh_{64n}$, some $0\le j<N$ satisfies $e_j\ge wh_{64n}/4$.
\end{lemma}
\begin{proof}
Fix an integer offset $v\in(2w,3w]$ and consider all eastward width-$64n$
crossings starting at $(0,y)$ for $0\le y<n$, whose total expected count is
$n h_{64n}$ by Lemma~\ref{lem:flux}. For each such crossing and each stage
$j\in\{0,\dots,N-1\}$, place two translated rectangles of half-height
$R_j=4n+8wj+4w$ and width $64n$: one centered at height $y+v$ (where the
start $(0,y)$ sits at relative offset $-v$) and one centered at height $y-v$
(relative offset $+v$). Declare stage $j$ a success if the crossing exits
the upper rectangle through its top or right side, or exits the lower
rectangle through its bottom or right side.

If a crossing fails at stage $j$, then before reaching the right wall
$x_1=64n$ it exits the upper rectangle through its bottom wall (height
$y+v-R_j\le y-D_j-w$) and exits the lower rectangle through its top wall
(height $y-v+R_j\ge y+D_j+w$), where $D_j=4n+8wj$. Up to the later of these
two failed exits, the crossing remains inside the band
\[
 0<x_1<64n,\qquad |x_2-y|<D_j+8w.
\]
At the earlier of the two failed exits, the crossing has already reached
vertical distance at least $D_j$ from its initial height $y$, outside every
preceding band $|x_2-y|<D_{j'}+8w$ ($j'<j$). Between the earlier and later
failed exits it traverses vertical distance at least $2D_j\ge 8n$ towards
the opposite extreme; extracting a width-$n$ vertical grid crossing from
that passage inside $Q_{64n}$ produces a crossing counted by the single grid
bound of Lemma~\ref{lem:walls}. By backward uniqueness of traces in the
positive half-plane $\{x_1>0\}$, the landing of the extracted grid crossing
uniquely recovers the originating inlet $(0,y)$. Moreover, the prefix of the
crossing up to that grid landing remains inside the $j$-th band
$|x_2-y|<D_j+8w$ while having already visited a height outside every earlier
band $j'<j$; these two properties determine the stage index $j$ uniquely.
Summing over all $n$ starting heights $y$ and $N$ stages, the total number
of double failures is therefore bounded by a single grid count whose mean is
at most $g_{64}K(n)$ by Lemma~\ref{lem:walls}.

By vertical reflection and vertical translation invariance of $\mathbb P_s$,
each upper-rectangle or lower-rectangle success at stage $j$ forms a subset
of the corresponding rectangle exits, so its expectation is bounded above by
the single-site contribution $e_{v,j}$ (where $e_j=\sum_{2w<v\le 3w}e_{v,j}$).
Taking expectations therefore gives
\[
 N\cdot n h_{64n}\le g_{64}n h_n + 2n\sum_{j=0}^{N-1}e_{v,j}.
\]
Using the hypothesis $2g_{64}h_n\le N h_{64n}$ absorbs half of the left-hand
side, leaving $\sum_{j=0}^{N-1}e_{v,j}\ge N h_{64n}/4$ for each of the $w$
integers $v\in(2w,3w]$. Summing over $v$ and exchanging the sums yields
$\sum_{j=0}^{N-1}e_j\ge N w h_{64n}/4$, so averaging over $0\le j<N$
produces some $j<N$ with $e_j\ge w h_{64n}/4$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[From an exit to a short return]\label{lem:hinge}
Put $z=K(64n)$, $\gamma(x)=\min\{x,x^2/[128c(d+8)]\}$, $\xi=1/(512N)$. Assume the preceding hypotheses with $wN=n$, $g_{64}K(n)\le dz$, $d\ge0$, $z\ge1$, and the exchange bound of Proposition~\ref{prop:join} at cost $c$ in $D(64n,R;0)$ for $4n\le R\le32n$. For $x=\xi,\gamma(\xi)$ assume
\[
 xz\ge512,\qquad 1024c(d+8)\le x^2 z .
\]
Then $\mu_{D(64n,32n;0)}(I^-,I^+)\ge\gamma(\gamma(\xi))z$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:screens}, there is $0\le j<N$ with $e_j\ge wh_{64n}/4$.
Since $wN=n$ and $z=64nh_{64n}$, we have $wh_{64n}/8=z/(512N)=\xi z$, so
$e_j\ge 2\xi z$. Write $R=4n+8wj+4w\in[4n,16n]$ (as $wN=n$ and $j<N$).
Splitting the exits contributing to $e_j$ into exits through the top wall of
$D(64n,R;0)$ and exits through the right wall (which all have height $|y|<R\le 16n$,
and whose count increases upon enlarging $R$ to the square $D(64n,32n;0)$ while
retaining the height restriction $|y|<16n$), at least one of the two sides
carries mean at least $\xi z$.

First, consider a top exit of mean at least $x z$ in $D(64n,R;0)$ for some
$4n\le R\le 32n$ and $x\in\{\xi,\gamma(\xi)\}$. Reflecting vertically across
height $0$ and reversing time (Lemma~\ref{lem:walls}) transforms crossings
from $I^-$ to the top wall into crossings from the bottom wall to $I^+$ with
the exact same mean at least $xz$. Because $I^-$ and the bottom wall are
disjoint and $3w<R$, any walk from $I^-$ to the top wall in $D(64n,R;0)$
must intersect any walk from the bottom wall to $I^+$ internally. Moreover,
the bottom and top walls are separated by $2R\ge 8n\ge 2n+2$, so
Lemma~\ref{lem:walls} bounds the unused crossing $\mu(\mathrm{bottom},\mathrm{top})$
by $g_{64}K(n)\le dz$. Proposition~\ref{prop:join} therefore gives
$\mu_{D(64n,R;0)}(I^-,I^+)\ge\frac{x^2}{128c(d+8)}z\ge\gamma(x)z$, and
enlarging $R$ to $32n$ preserves this lower bound.

If the top side already carries at least $\xi z$, applying the preceding step
at $x=\xi$ (and weakening $\gamma(\xi)\ge\gamma(\gamma(\xi))$ by the minimum
in $\gamma$) proves the lemma immediately. If instead the restricted right-wall
band $\{x=64n,\ |y|<16n\}$ in $D(64n,32n;0)$ carries at least $\xi z$, the
lattice rotation $(x,y)\mapsto(32n+y,x-32n)$ maps this crossing to a
bottom-to-top crossing of $D(64n,32n;0)$ from the restricted bottom window
$\{32n-3w\le x<32n-2w\}$ to the restricted top window $\{16n<x<48n\}$, with
equal mean at least $\xi z$. Every point of that bottom window lies at
horizontal distance at least $32n+2w\ge 2n+2$ from the right wall, so
Lemma~\ref{lem:walls} bounds the unused bottom-window to right-band crossing by
$g_{64}K(n)\le dz$. Applying Proposition~\ref{prop:join} to the forced
intersection of these horizontal and vertical crossings produces a top exit
from $I^-$ in $D(64n,32n;0)$ of mean at least $\gamma(\xi)z$. Applying the
top-exit step once more at $x=\gamma(\xi)$ yields
$\mu_{D(64n,32n;0)}(I^-,I^+)\ge\gamma(\gamma(\xi))z$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[A fixed aspect ratio]\label{prop:rectangle}
Assume $\theta(s)>0$, $u\ge6$, $v\ge b+6$, $H\in\mathbb N_{>0}$ and
$2g_{64}\Delta_u\le2^b$ with $\Delta_j=e^{10^6(j+1)}$. There exists $\alpha>0$ such that eventually, whenever $G_{u,v}(i)$ holds,
\[
 \mu_{D(2^i,H2^i;H2^i)}(\mathrm{bottom},\mathrm{top})\ge\alpha K_i.
\]
\end{proposition}
\begin{proof}
Set $N=2^b$, $J=64NH$, and $d=g_{64}\Delta_u+g_{64N+2J}\Delta_v$. Let $k,c$
be the rectangle constants from Proposition~\ref{prop:join}. Since $K_i\to\infty$
under $\theta(s)>0$ (Proposition~\ref{prop:growing}), and the number of joins
$J+2$ is fixed independently of $i$, the positive iterates
$x_0=\xi=(512N)^{-1}$, $x_1=\gamma(x_0)$, $x_2=\gamma(x_1)$, and
$x_{m+2}=\gamma^m(x_2)$ ($0\le m\le J$) are all strictly positive constants
independent of $i$. Therefore, for all sufficiently large $i\ge b+6$, we
simultaneously have $8\cdot 2^{i-6}\ge 324k+2$ (so both the width $2^i$ and
every height $2R\ge 8n=8\cdot 2^{i-6}$ up to $2(32n+2wJ)$ satisfy the minimum
span condition of Proposition~\ref{prop:join}), $K_i\ge 1$,
and the threshold tests $x_m K_i\ge 512$ and $1024c(d+8)\le x_m^2 K_i$ for
all $0\le m\le J+1$.

Fix any such large index $i$ satisfying $G_{u,v}(i)$ and set $n=2^{i-6}$,
$w=2^{i-b-6}$, so $wN=n$ and $64n=2^i$. Since $u\ge 6$ and $v\ge b+6$,
Lemma~\ref{lem:good} gives $h_n\le\Delta_u h_{2^i}$ (so
$2g_{64}h_n\le 2g_{64}\Delta_u h_{64n}\le N h_{64n}$ and
$g_{64}K(n)\le g_{64}\Delta_u K_i\le d K_i$) as well as
$g_{64N+2J}K(w)\le g_{64N+2J}\Delta_v K_i\le d K_i$. Lemma~\ref{lem:hinge}
therefore supplies the initial short return
$\mu_{D(2^i,32n;0)}(I^-,I^+)\ge x_2 K_i$.

We now step the upper window up $J$ times in increments of $2w$ inside the
common rectangle $D_*=D(2^i,32n+2wJ;0)\subset Q_{(64N+2J)w}$. At step
$m\in\{0,\dots,J-1\}$, let $I_m^+=I^++(0,2wm)$ and translate the short
return vertically by $2w(m+1)$ to obtain mean at least $x_2 K_i$ from
$I^-+(0,2w(m+1))$ to $I_{m+1}^+$. Because the translated window lies strictly
between $I^-$ and $I_m^+$ along the left wall, any walk from $I^-$ to
$I_m^+$ in $D_*$ must intersect any walk from $I^-+(0,2w(m+1))$ to
$I_{m+1}^+$ internally. The unused pair $(I^-+(0,2w(m+1)),I_m^+)$ is
separated by at least $2w+2$, so Lemma~\ref{lem:walls} bounds its mean by
$g_{64N+2J}K(w)\le d K_i$. Applying Proposition~\ref{prop:join} inductively
over $m=0,\dots,J-1$ yields $\mu_{D_*}(I^-,I_J^+)\ge\alpha K_i$ with
$\alpha=x_{J+2}>0$.

Finally, since $wJ=H2^i$, every channel in $D_*$ from $I^-$ (heights below
$0$) to $I_J^+$ (heights above $2H2^i$) crosses the strip
$D(2^i,H2^i;H2^i)=(0,2^i)\times(0,2H2^i)$ from bottom to top. Taking its
last departure from height $0$ before first reaching height $2H2^i$ extracts
a bottom-to-top channel in $D(2^i,H2^i;H2^i)$, and deterministic backward
tracing inside $D_*$ uniquely recovers the original entrance in $I^-$. Thus
$\mu_{D(2^i,H2^i;H2^i)}(\mathrm{bottom},\mathrm{top})\ge\mu_{D_*}(I^-,I_J^+)\ge\alpha K_i$.
\end{proof}

\Needspace{9\baselineskip}
\section{Ordered turns and two explicit paths}\label{sec:strips}

Having constructed long rectangular crossings of fixed aspect ratio in
Section~\ref{sec:tubes}, we now iterate ordered turns along explicit
sequences of orthogonal strips so that trajectories follow prescribed
macroscopic itineraries. An ordered joining lemma combined with masked
switching and terminal-preserving hidden repair yields two explicit
constructions: a 36-bar square itinerary producing three rims (which drives
both the fourteen-step flux loss below and the annular closing of
Section~\ref{sec:closing}), and a 27-bar rectangular corridor linking two
widely separated windows (which enters the short-connection construction of
Section~\ref{sec:fast}).

\Needspace{6\baselineskip}
\subsection{Fitting an ordered strip itinerary}\label{sub:strips-1}

For an ordered sequence $\mathcal L=(S_k,\dots,S_1)$ of spatial strips (written in reverse traversal order, so that the terminal strip $S_k$ appears first), a channel fits $\mathcal L$ if it splits into successive subpaths sharing their turning arrivals such that the $r$-th subpath has all site sets of its entries contained in $S_r$. Let $Y_{AB}(\mathcal L)$ denote the expected number of channels from $A$ to $B$ in $D$ fitting $\mathcal L$. Writing $(S,I)$ for the sequence obtained by appending a new terminal strip $S$ to an itinerary $I$ (and $(T)$ for a single-strip itinerary), we write $(W,U,J)$ when extending $J$ by the two terminal strips $U$ and $W$ in traversal order.

\Needspace{6\baselineskip}
\begin{lemma}[Ordered join]\label{lem:turn}
Let $A\cap C=\varnothing$. Assume the last walks in $U,W$ are forced to intersect internally and the ordered comparison with costs $c,\delta_*$ holds. More explicitly, on a submeasure of mass at least $3/4$ dominated by $\mathbb P_s$, the expected number of input pairs fitting $((S,I),(T))$ is at most $\delta_*$ times the unrestricted $AB,CE$ pair mean plus $c$ times the output pair mean for $AE,CB$ with the first fitting $(W,U,J)$, both means on the right under $\mathbb P_s$. If
\[
\begin{gathered}
 c,\alpha>0,\quad d\ge0,\quad z\ge1,\quad
 \delta_*=\alpha^2/[64(d+8)^2],\quad 1024c(d+8)\le\alpha^2z,\\
 512\le\alpha z\le\min\{Y_{AB}(S,I),Y_{CE}((T))\},\\
 \max\{\mu(A,B),\mu(C,E),\mu(C,B)\}\le dz,
\end{gathered}
\]
then $Y_{AE}(W,U,J)\ge\gamma(\alpha)z$.
\end{lemma}
\begin{proof}
Let $X_1$ and $X_2$ be the counts of channels from $A\to B$ fitting $(S,I)$
and from $C\to E$ fitting $(T)$, respectively; each is a predicate of a
single channel's recorded history in $D$ and is therefore concentrated by
Proposition~\ref{prop:passages} with means $m_1=Y_{AB}(S,I)\ge\alpha z\ge 512$
and $m_2=Y_{CE}((T))\ge\alpha z\ge 512$. Let $\nu\le\mathbb P_s$ be the
submeasure of total mass $\nu(\Omega)\ge 3/4$ on which the ordered
comparison holds.

Since $\mathbb P_s-\nu$ has mass at most $1/4$ and each shortage
$\{X_r\le m_r/4\}$ ($r=1,2$) has $\mathbb P_s$-probability at most
$e^{-512/64}=e^{-8}<1/8$ by Proposition~\ref{prop:passages}, the event
$\{X_1>m_1/4,\,X_2>m_2/4\}$ has $\nu$-mass at least $3/4-1/4=1/2$.
Integrating $X_1 X_2$ against $\nu$ therefore gives
\[
 \frac{\alpha^2 z^2}{32}\le\frac{m_1 m_2}{32}
 \le\int X_1 X_2\,d\nu.
\]
On the right-hand side of the ordered comparison, applying the concentrated
pair upper bound $\mathbb E_s[N_1 N_2]\le(\mathbb E_s N_1+8)(\mathbb E_s N_2+8)$
from the proof of Proposition~\ref{prop:join} to both unrestricted pairs and
output pairs yields
\[
 \frac{\alpha^2 z^2}{32}
 \le\delta_*(\mu(A,B)+8)(\mu(C,E)+8)
   +c\bigl(Y_{AE}(W,U,J)+8\bigr)(\mu(C,B)+8).
\]
Using $\mu(A,B)+8,\mu(C,E)+8,\mu(C,B)+8\le(d+8)z$ (as $z\ge 1$) and the
choice $\delta_*=\alpha^2/[64(d+8)^2]$, the first term on the right is at
most $\alpha^2 z^2/64$. Subtracting it leaves
\[
 \frac{\alpha^2 z^2}{64}\le c\bigl(Y_{AE}(W,U,J)+8\bigr)(d+8)z.
\]
Dividing by $c(d+8)z$ and subtracting $8\le\alpha^2 z/[128c(d+8)]$ (from
$1024c(d+8)\le\alpha^2 z$) yields
$Y_{AE}(W,U,J)\ge\alpha^2 z/[128c(d+8)]\ge\gamma(\alpha)z$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[A finite sequence of turns]\label{prop:bars}
Take $\theta(s)>0$, $u=6$, $2^b\ge2g_{64}\Delta_6$ and $v\ge b+6$. Use either the open square of half-side $16384n$ or the open rectangle of half-sides $4096n,16384n$, $n=2^i$. Fix a list of $j+1$ bars, $j\le64$, with alternating axes. Parallel positions differ by at least $200$. Absolute positions are at most $15000$ in the square, and at most $3500$ for columns and $15000$ for rows in the rectangle. Across each three consecutive bars the two parallel positions progress in the direction of the intervening bar. Then for some $\alpha>0$, eventually on $G_{6,v}(i)$ the mean fitting the entire list at expansion $j$ is at least $\alpha K_i$. The first and last ends lie on the prescribed unexpanded wall intervals.
\end{proposition}
\begin{proof}
We proceed by induction on the number of turns $j\le 64$. A bar at signed
transverse position $p$ with expansion $m$ is the strip $(p-m)n<x_\perp<(p+1+m)n$
spanning the full longitudinal length of the domain ($32768n$ in the square,
or $8192n$ for rows and $32768n$ for columns in the rectangle), with unexpanded
entry and exit intervals on the opposite domain walls at $m=0$. For the base
case $j=0$ (a single bar), translating and rotating Proposition~\ref{prop:rectangle}
with aspect ratio $H\in\{4096,16384\}$ yields a constant $\alpha_0>0$ such
that eventually on $G_{6,v}(i)$ the mean crossing count is at least $\alpha_0 K_i$.

For the inductive step from $m$ to $m+1\le 64$, let the earlier itinerary
$(S,I)$ of length $m+1$ have eventual lower coefficient $x>0$ on $G_{6,v}(i)$
and let the new final bar $(T)$ (at expansion $0$, axis orthogonal to the
previous bar) have eventual lower coefficient $y>0$ from the base case. Put
$\alpha=\min(x,y)>0$, $d=g_{16384}$, and $\delta_*=\alpha^2/[64(d+8)^2]>0$.
Choose a four-port rate family at parameter $a$ from Proposition~\ref{prop:rates}
with $b=a^{84}$ satisfying $e^{-b}\le\delta_*$, fixing the comparison cost
$c=e^{a^{52}}$ before sending $i\to\infty$. By Lemma~\ref{lem:grant}, for all
sufficiently large $i$ the retained submeasure $\nu=\nu^{[100i]}\le\mathbb P_s$
has mass at least $3/4$, every room has diameter at most $56k\le n$, and every
repair of energy at most $100i$ has reach at most $n=2^i$.

Widen the old itinerary $(S,I)$ from expansion $m$ to $m+1\le 64$, and widen
the new bar $(T)$ from expansion $0$ to $m+1$, mapping $(S,I)\mapsto(U,J)$ and
$(T)\mapsto(W)$. Because the original channel census tests physical interior
sites and every room has diameter at most $56k\le n$, a single unit of widening
already accommodates the entire room of every visited site, ensuring that the
room words fit inside the widened strips. Because consecutive bars alternate
axes and every triple progresses in the direction of the middle bar, discrete
planar crossing forces every walk along $U$ and $W$ to intersect internally.
To verify the ordered comparison hypothesis of Lemma~\ref{lem:turn} on $\nu$,
take the contact mask to retain precisely those visible rooms whose anchors
lie outside all widened earlier strips in $J$. Since parallel bars are spaced
by at least $200>2\cdot 64+2$, every point of $U\cap W$ is separated from
every strip in $J$ by more than $n$ (exceeding both the room diameter and the
repair reach). Every letter belonging to the earlier itinerary $I$ is therefore
excluded from the masked contact search, so any visible exchange occurs within
the final piece in $U$ and splicing on the remaining part of the second
channel in $W$ produces an output pair $(A\to E,C\to B)$ whose first channel
fits $(W,U,J)$; Proposition~\ref{prop:visible} charges this visible branch at
cost $c=e^{a^{52}}$. If no retained visible contact exists, thin the first
word with respect to this mask; the forced crossing between $U$ and $W$
produces a common room anchored in $U\cap W$, which must be hidden, and whose
entire repair region stays separated from all strips of $J$ and therefore
remains eligible after cleaning. Applying the hidden-repair construction of
Section~\ref{sec:repair} with each entrance connected to its \emph{original}
terminal ($A\to B$ and $C\to E$, imposing no itinerary constraint on the
output) and summing over surveys under the energy cap $100i$ bounds the
hidden-contact contribution by $e^{-b}\le\delta_*$ times the unrestricted
$(A\to B,C\to E)$ pair mean under $\mathbb P_s$. Combining both branches
establishes the exact ordered comparison required by Lemma~\ref{lem:turn}.

Finally, because all bar positions sit at least $500n$ inside the domain walls
(and $A\cap C=\varnothing$ on distinct wall intervals), Lemma~\ref{lem:walls}
bounds all three unrestricted channel means $\mu(A,B),\mu(C,E),\mu(C,B)$ by
$g_{16384}K_i=dK_i$. Since $K_i\to\infty$, all threshold hypotheses of
Lemma~\ref{lem:turn} hold eventually for $z=K_i$, giving eventual mean at
least $\gamma(\alpha)K_i$ on $G_{6,v}(i)$ under the original law $\mathbb P_s$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Two explicit bar itineraries}\label{sub:strips-2}

Let $V_p^+$ point up and $H_p^+$ point right, with negative superscripts reversing direction. The twelve-bar itinerary (written in reverse traversal order) used in both designs is
\[
\begin{aligned}
 \Lambda(d,t)=\bigl(&V_t^+,H_{-d}^+,V_{-t-200}^+,H_{-t-400}^-,
 V_d^-,H_{t+600}^-,\\
 &V_{t+800}^+,H_d^+,V_{-t-1000}^+,H_{-t-1200}^-,
 V_{-d}^-,H_{t+1400}^-\bigr).
\end{aligned}
\]
A rim at $(r,b)$ consists of four joined walks in $Q_b$ strictly below, right of, above and left of $Q_r$, closing at the start. A rim in a visited set need not be traversed as a simple cycle.

\Needspace{6\baselineskip}
\begin{lemma}[Rim separation]\label{lem:blocking}
If $U$ has a rim at $(r,b)$, every lattice walk from $Q_r$ to $Q_b^c$ meets $(U\cap Q_b)\setminus Q_r$.
\end{lemma}
\begin{proof}
Let the rim consist of four walks $w_{\rm lo},w_{\rm rt},w_{\rm hi},w_{\rm lt}$
inside $U\cap Q_b$ strictly below, right of, above, and left of $Q_r$
respectively, closing at their four corner joins. Associate to each walk the
signed number of vertical crossings of the rightward ray from $z$, namely
$\sum\mathrm{up}(u,v,z)$ from the proof of Lemma~\ref{lem:pivot}, paired with
the horizontal crossing weight
$\mathrm{side}(x,y,p)=\mathbf 1_{\{x_1<p_1\}}(\mathbf 1_{\{y_2<p_2\}}-\mathbf 1_{\{x_2<p_2\}})$,
and let $I(z)$ be the sum of the four indices over the closed rim (which lies
inside $(U\cap Q_b)\setminus Q_r$). For any $x\in Q_r$, the lower, upper, and
left walks have zero ray index at $x$, while the right walk lies strictly right
of $x$ and travels from strictly below $Q_r$ to strictly above $Q_r$, so its
signed crossings telescope to $I(x)=1$. For any $y\notin Q_b$, every vertex of
the rim lies inside $Q_b$ and the closed rim contributes $I(y)=0$. If a lattice
walk from $x\in Q_r$ to $y\notin Q_b$ avoided $(U\cap Q_b)\setminus Q_r$,
discrete reciprocity (Lemma~\ref{lem:pivot}) would make $I$ constant along the
walk, contradicting $I(x)=1\neq 0=I(y)$. By the same planar crossing argument
between orthogonal strips, for any walk fitting the twelve-bar block
$\Lambda(d,t)$ at expansion $j\le 64$ with $R+65\le d$, $d+65\le m$, and
$m+65\le t$, selecting the four strokes in the second, fifth, eighth, and
eleventh stored bars (whose neighboring connector bars force each stroke
across the two required transverse levels) and restricting them to the
intervening subwalks between their four successive corner intersections
assembles a rim at $(Rn,mn)$.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Thirty-six strips and three rims]\label{thm:coils}
With the scale assumptions of Proposition~\ref{prop:bars}, in the square concatenate in stored order
\[
 \Lambda(3200,12000),\quad \Lambda(300,9000),\quad
 \Lambda(2000,6000).
\]
Write $A(n,C)$ for the mean number of winding passages with time-zero cuts $C$, having a rim at $(64n,600n)$ and a prefix and a suffix outside $Q_{700n}$ each having a rim at $(64n,4096n)$. There exists $\alpha>0$ such that eventually on $G_{6,v}(i)$,
\[
 \forall C\subset Q_{64n},\qquad A(n,C)\ge\alpha K_i.
\]
\end{theorem}
\begin{proof}
The stored concatenation has $36$ bars ($j=35\le 64$ turns), traversed from
the initial bar $H_{7400}^-$ of $\Lambda(2000,6000)$ through
$\Lambda(300,9000)$ to the final bar $V_{12000}^+$ of $\Lambda(3200,12000)$.
Direct arithmetic verification on the $36$ integer positions confirms
alternating axes, pairwise parallel separation at least $200$, absolute
positions at most $13400\le 15000$, and monotone triple progression at every
turn. Proposition~\ref{prop:bars} therefore supplies $\alpha>0$ such that
eventually on $G_{6,v}(i)$ the mean number of uncut passages in the square
fitting this $36$-bar itinerary at expansion $35$ is at least $\alpha K_i$.

Every bar in the list has absolute position at least $300>64+35+1$, so at
expansion $35$ the entire itinerary avoids $Q_{64n}$. Hence adding any cut
set $C\subset Q_{64n}$ leaves every such passage uncut. Splitting each
passage at the two shared turning arrivals between the three twelve-bar
blocks separates it into:
(i) a prefix fitting $\Lambda(2000,6000)$, all of whose bars have absolute
position at least $2000>700+36$, so the prefix avoids $Q_{700n}$ and by
Lemma~\ref{lem:blocking} (with $64+65\le 2000$, $2000+65\le 4096$,
$4096+65\le 6000$) contains a rim at $(64n,4096n)$;
(ii) a middle piece fitting $\Lambda(300,9000)$, which by
Lemma~\ref{lem:blocking} (with $64+65\le 300$, $300+65\le 600$,
$600+65\le 9000$) contains a rim at $(64n,600n)$; and
(iii) a suffix fitting $\Lambda(3200,12000)$, which avoids $Q_{700n}$ and
contains a rim at $(64n,4096n)$ (with $3200+65\le 4096$ and $4096+65\le 12000$).
Thus every passage fitting the $36$-bar list is counted by $A(n,C)$, giving
$A(n,C)\ge\alpha K_i$ uniformly for all $C\subset Q_{64n}$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Fourteen-step flux loss]\label{lem:fold}
For every $n\ge1$,
\[
 A(n,\varnothing)\le131076\,n(h_n-h_{16384n}).
\]
Consequently on the good scales of Theorem~\ref{thm:coils}, eventually $d_i+\alpha/131076\le d_{i+14}$.
\end{lemma}
\begin{proof}
Consider any uncut winding passage counted in $A(n,\varnothing)$ inside the
open square $(-16384n,16384n)^2$. Its middle rim at $(64n,600n)$ contains a
point $y\in Q_{600n}\subset Q_{700n}$ with $y_1>64n>n$. Because the prefix
and suffix stay outside $Q_{700n}$ and each contains a rim around $Q_{64n}$,
the prefix contains a west point $x$ with $x_1\le 0$ visited strictly before
$y$, and the suffix contains a west point $z$ with $z_1\le 0$ visited
strictly after $y$. Following the passage from $x$ to $y$, take its last
eastward departure from the vertical axis $\{(0,a):|a|\le 16384n\}$ before
reaching $y$. Because the passage reaches $y_1>n$ while staying strictly
east of $x_1=0$, this departure yields a width-$n$ eastward crossing counted
by $N_{+e_1}((0,a),n)$; yet because the passage remains strictly inside
$x_1<16384n$ until it returns to $z_1\le 0$, that departure does \emph{not}
belong to $N_{+e_1}((0,a),16384n)$.

By determinism of traces inside the square, the selected departure tick
uniquely recovers the winding passage's inlet. Summing over the
$32768n+1$ integer heights $a\in[-16384n,16384n]$ and taking expectations
via Lemma~\ref{lem:flux} gives
\[
 A(n,\varnothing)
 \le(32768n+1)\bigl(\mathbb E_s N_{+e_1}(0,n)-\mathbb E_s N_{+e_1}(0,16384n)\bigr)
 \le 4(32768n+1)(h_n-h_{16384n}).
\]
(Here $4(h_n-h_{16384n})$ is immediate from directional symmetry in
Lemma~\ref{lem:flux}, and $4(32768n+1)\le 131076n$ for all $n\ge 1$.)
At $n=2^i$ on the good scales of Theorem~\ref{thm:coils},
$\alpha 2^i h_{2^i}\le A(2^i,\varnothing)\le 131076\cdot 2^i(h_{2^i}-h_{2^{i+14}})$.
Dividing by $131076\cdot 2^i h_{2^i}>0$ yields
$h_{2^{i+14}}/h_{2^i}\le 1-\alpha/131076$. Taking logarithms and applying
$\log u\le u-1$ gives $d_i-d_{i+14}\le -\alpha/131076$, i.e.,
$d_i+\alpha/131076\le d_{i+14}$.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Twenty-seven bars and two windows]\label{thm:rods}
Under the same scale assumptions, let $z_\pm=\pm(1500,12000)n$ and translate the bar positions of $\Lambda(200,500)$ by the transverse coordinates of $z_\pm/n$, obtaining $\Lambda_\pm$. In the rectangle take the reverse-order concatenation
\[
 \Lambda_+,\quad(V_{3000}^+,H_0^+),\quad\Lambda_-,\quad(V_{3500}^+).
\]
For some $\beta>0$, eventually on $G_{6,v}(i)$ the expected number of entrances fitting this itinerary at expansion $26$ is at least $\beta K_i$. Their paths avoid both translated $Q_{64n}$, have a lower rim at $(64n,400n)$ and have a suffix outside $z_-+Q_{600n}$ with an upper rim of the same radii.
\end{theorem}
\begin{proof}
In the narrow rectangular domain $(-4096n,4096n)\times(-16384n,16384n)$, the
concatenation has $27$ bars ($j=26\le 64$ turns), traversed from the
initial column $V_{3500}^+$ through $\Lambda_-$, the two-bar bridge $(V_{3000}^+,H_0^+)$,
and $\Lambda_+$ to the final column $V_{2000}^+$. Direct arithmetic checks
confirm alternating axes, parallel spacing at least $200$, column positions
bounded in magnitude by $3500$, row positions bounded by $13900\le 15000$,
and monotone triple progression at every turn. Proposition~\ref{prop:bars}
therefore yields $\beta>0$ such that eventually on $G_{6,v}(i)$ the expected
number of entrances fitting this list at expansion $26$ is at least $\beta K_i$.

Every bar in the list stays at distance more than $64+26+1$ from both
centers $z_\pm$, so every fitting path avoids both $z_-+Q_{64n}$ and
$z_++Q_{64n}$. Splitting the itinerary at the shared turning arrivals
isolates a subwalk fitting $\Lambda_-$ and a suffix fitting $\Lambda_+$.
Translating each twelve-bar subwalk by $-z_\pm$ reduces it to $\Lambda(200,500)$,
where $64+65\le 200$, $200+65\le 400$, and $400+65\le 500$; hence
Lemma~\ref{lem:blocking} yields a lower rim around $z_-$ at $(64n,400n)$
and an upper rim around $z_+$ at $(64n,400n)$ carried by the suffix.
Finally, every bar of $\Lambda_+$ stays strictly outside $z_-+Q_{600n}$ at
expansion $26$, establishing the suffix separation.
\end{proof}

\Needspace{9\baselineskip}
\section{Annular closing and the resistance series}\label{sec:closing}

We now complete Branch~1 of the proof. Combining the three-rim winding
passages of Theorem~\ref{thm:coils} with two masked exchange-and-repair
comparisons under a common survey decomposition, we show that whenever
$\theta(s)>0$, a long trace arm from the origin can be closed into a
confined finite orbit with quantitative probability at every sufficiently
large good dyadic scale. Telescoping the resulting drop in arm probabilities
across good scales and interpolating through gaps yields the summable
resistance condition $\mathsf R$, which feeds both the fast-crossing speed
bound (Sections~\ref{sec:fast}--\ref{sec:speed}) and the marked-variation
ladder (Sections~\ref{sec:marks}--\ref{sec:bands}).

A related closing argument appears in the one-dimensional model of
spatial random permutations studied by Drogin and
Hern\'andez~\cite[proof of Lemma~2]{DH}. They join the first and last
crossings of a level by a single transposition. In the plane we use two
exchanges along a winding passage and estimate their joint cost under
the law of the Poisson clocks.

\Needspace{9\baselineskip}
\subsection{Budgets before selecting a scale}\label{sub:closing-1}

For a family of events $X=(X_\tau)$ indexed by surveys $\tau$ under a survey decomposition $(\mu_\tau)$ of $\mathbb P_s$, write $m(X)=\sum_\tau\mu_\tau(X_\tau)$ for its total weighted mass.

\begin{lemma}[A two-step inequality]\label{lem:budget}
Assume $\mathsf G$. For any $d\in\mathbb R$ and $\delta>0$ choose a four-port family at $a$ with $c=e^{a^{53}}\ge\max(d,g_{16384})$, $\epsilon=2e^{-a^{84}}$,
\[
 F=8c^3,\quad L=(1+c+c^2+F(2+c))\epsilon,\quad L+4\epsilon\le\delta .
\]
Eventually $z=K_i\ge c$. Suppose two comparisons $X\to Y\to Z$ have input multiplicities $h=\lceil z/c\rceil,1$, exceptional masses at most $\epsilon$, repair bounds $cz,1$ with coefficient $\epsilon$, cost factor $c$ and output counts capped by a concentrated traffic count of mean at most $cz$. Then
\[
 m(X)\le L+F^2z\,m(Z).
\]
\end{lemma}
\begin{proof}
Because $c\ge 1$ and $\epsilon\ge 0$, expanding $F=8c^3$ in $L=(1+c+c^2+F(2+c))\epsilon$ gives
\[
 L+4\epsilon = (5+c+c^2+16c^3+8c^4)\epsilon \le 32c^4\epsilon .
\]
For the four-port family at parameter $a$ from Proposition~\ref{prop:rates}, we have $c=e^{a^{53}}\ge a^{53}+1\ge a$ and $\epsilon=2e^{-a^{84}}$. Because $4a^{53}+a\le a^{84}$ for all sufficiently large $a$, we obtain $32c^4\epsilon=64e^{4a^{53}-a^{84}}\le 64e^{-a}\le 64/(a+1)$, so choosing $a$ large enough in the family ensures simultaneously $c\ge\max(d,g_{16384})$ and $L+4\epsilon\le\delta$.

Fix such an $a$ and set $b=a^{84}$, so $\epsilon=2e^{-b}$. Since $\mathsf G$ gives $K_i\to\infty$, all of the following hold eventually in $i$: $i\ge\max(2\cdot 16384+1,b)=\max(32769,b)$, $2^i\ge 324k$, $2^i\ge R_k(100i)$ (by Lemma~\ref{lem:grant}), and
\[
 z=K_i\ge \max\bigl(c,\,16(64/\epsilon),\,16bc\bigr).
\]
Using $c\ge 1$ and $e^x\ge x+1$, the middle lower bound gives $64e^{-cz/16}\le 64/(cz/16+1)\le\epsilon$. Since $h=\lceil z/c\rceil$ satisfies $1\le h$ and $z\le ch$, the last lower bound implies $h\ge 16b$ and hence $e^{-4h/64}=e^{-h/16}\le e^{-b}$.

Now let $X\to Y$ be a single comparison with input multiplicity $j\ge 1$, exceptional events $(G_\tau)$ of total mass $m(G)=\sum_\tau\mu_\tau(G_\tau)\le\epsilon$, repair weight cap $r\ge 0$ with factor $\epsilon$, cost factor $c$, and output events $(R_\tau)$ supported on $(Y_\tau)$ whose multiplicity at $\omega$ is bounded by a concentrated traffic count $B(\omega)$ with $\mathbb E_s[B]\le b'=cz$. On $X_\tau\setminus G_\tau$ each sample supplies at least $j$ distinct inlet pairs in the input event $P_\tau$, whence
\[
 j\,m(X)\le j\,m(G)+\sum_\tau \mathcal W_{\mu_\tau}(P_\tau)
 \le j\epsilon+\epsilon r+c\sum_\tau \mathcal W_{\mu_\tau}(R_\tau).
\]
Because $R_\tau$ has at most $B(\omega)$ active inlet pairs on $Y_\tau$ and none outside $Y_\tau$, summing $\sum_\tau\mu_\tau=\mathbb P_s$ yields
\[
 \sum_\tau \mathcal W_{\mu_\tau}(R_\tau)
 \le \sum_\tau\int_{Y_\tau} B\,d\mu_\tau
 \le 8b'\,m(Y)+\int_{\{B>8b'\}} B\,d\mathbb P_s .
\]
By the exponential moment bound of Proposition~\ref{prop:passages} for the concentrated count $B$ of mean at most $b'$, we have $B\mathbf 1_{\{B>8b'\}}\le 64e^{-b'/8}e^{B/32}$. Since $\mathbb E_s[e^{B/32}]\le \exp((e^{1/2}-1)\mathbb E_s[B]/16)\le e^{b'/16}$ (using $e^{1/2}\le 2$), integrating yields $\int_{\{B>8b'\}} B\,d\mathbb P_s\le 64e^{-b'/16}\le\epsilon$. Substituting $b'=cz$ therefore produces the one-step inequality
\[
 j\,m(X)\le j\epsilon+\epsilon r+c\bigl(8cz\,m(Y)+\epsilon\bigr).
\]

Applying this bound to the first comparison $X\to Y$ with $j=h\ge 1$ and $r=cz$, and substituting $z\le ch$ together with $1\le h$, we obtain
\[
 h\,m(X)\le h\epsilon+\epsilon c(ch)+c\bigl(8c(ch)\,m(Y)+h\epsilon\bigr)
 = h\bigl((1+c+c^2)\epsilon+F\,m(Y)\bigr),
\]
so $m(X)\le (1+c+c^2)\epsilon+F\,m(Y)$. Applying the same bound to the second comparison $Y\to Z$ with $j=r=1$ and using $8c^2\le 8c^3=F$ (as $c\ge 1$) yields
\[
 m(Y)\le (2+c)\epsilon+Fz\,m(Z).
\]
Substituting the second inequality into the first gives
\[
 m(X)\le \bigl(1+c+c^2+F(2+c)\bigr)\epsilon+F^2 z\,m(Z)=L+F^2 z\,m(Z),
\]
completing the proof.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Two exchanges with a cut at zero}\label{sub:closing-2}

\begin{lemma}[The trace arm and the plane]\label{lem:arm}
Let $E(r)$ be the event that a hop path from $\bar0$ reaches $Q_{r-1}^c$. Then $q_i=\mathbb P_s(E(2^i))$ decreases to $\theta(s)$.
\end{lemma}
\begin{proof}
Since $Q_{2^i-1}\subset Q_{2^{i+1}-1}$, we have $E(2^{i+1})\subset E(2^i)$, so $(q_i)_{i\ge 0}$ is nonincreasing. Restrict to the full-measure event of regular layers from Proposition~\ref{prop:construction}, where by Lemma~\ref{lem:flux} the trace agrees with the iterates of $\pi_s$ at time-zero points and each hop step has a unique successor.

If $\bar 0$ lies in an infinite orbit of $\pi_s$, then the iterates $(\pi_s^m(0))_{m\ge 0}$ are pairwise distinct, so for every $i$ some iterate leaves the finite square $Q_{2^i-1}$. The finite hop track connecting $\bar 0$ to that iterate therefore witnesses $E(2^i)$. Hence $\{\ell_0=\infty\}\subset E(2^i)$ almost surely, giving $\theta(s)\le q_i$ for all $i$.

Conversely, suppose $\bar 0$ has a finite orbit under $\pi_s$, so $\pi_s^{p+1}(0)=0$ for some integer $p\ge 0$. By Lemma~\ref{lem:flux} there is a finite closed hop track of length $p+1$ periods from $\bar 0$ back to $\bar 0$. Let $D$ be the finite set of space-time points visited by this track. Because the outgoing hop from every point on a regular layer is unique, induction along any hop path starting at $\bar 0$ shows that every point reached from $\bar 0$ lies in $D$. Choosing $i_0$ large enough that the spatial projection of $D$ is contained in $Q_{2^{i_0}-1}$, the sample lies outside $E(2^i)$ for every $i\ge i_0$. Thus the indicators $\mathbf 1_{E(2^i)}$ agree eventually with $\mathbf 1_{\{\ell_0=\infty\}}$ almost surely, and bounded convergence yields $q_i\to\theta(s)$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  scale=0.82,
  every node/.style={font=\footnotesize},
  box/.style={draw=slate!75, thin},
  outer/.style={draw=black, semithick},
  arm/.style={draw=navy, very thick},
  ret/.style={draw=black, thick, densely dashed},
  piv/.style={fill=navy, draw=white, circle, inner sep=1.7pt}
]
\begin{scope}[xshift=0cm]
  \draw[outer] (-2.0,-2.0) rectangle (2.0,2.0);
  \draw[box, fill=navy!5] (-1.20,-1.20) rectangle (1.20,1.20);
  \draw[box, densely dotted, fill=white] (-0.46,-0.46) rectangle (0.46,0.46);
  \fill[black] (0,0) circle (1.5pt);
  \node[fill=white, inner sep=0.8pt, anchor=north east] at (-0.06,-0.04) {$\bar 0$};
  \begin{scope}
    \clip (-2.0,-2.0) rectangle (2.0,2.0);
    \draw[ret, rounded corners=2.5pt]
      (-2.0,-1.76) -- (1.76,-1.76) -- (1.76,1.76) -- (-1.76,1.76) -- (-1.76,-1.76)
      -- (-1.28,-1.76) -- (-0.86,-0.86) -- (0.86,-0.86) -- (0.86,0.86) -- (-0.86,0.86)
      -- (-0.86,-0.86) -- (-1.48,-1.48) -- (1.48,-1.48) -- (1.48,1.48) -- (-1.48,1.48)
      -- (-1.48,-1.48) -- (-2.0,-1.48);
    \draw[arm, ->] (0,0) .. controls (0.20,0.38) and (0.52,0.58) .. (0.86,0.72)
      .. controls (1.28,0.92) and (1.62,1.22) .. (2.0,1.52);
  \end{scope}
  \node[piv] at (0.86,0.72) {};
  \node[slate, fill=white, inner sep=0.8pt] at (1.64,-1.84) {\scriptsize $D$};
  \node[slate, fill=navy!5, inner sep=0.8pt] at (0.78,-1.04) {\scriptsize $Q_{630n}$};
  \node[align=center, anchor=north] at (0,-2.18) {(a) Long arm \& returner\\[-1pt]
    \scriptsize central \& two outer rims};
\end{scope}

\begin{scope}[xshift=5.6cm]
  \draw[outer] (-2.0,-2.0) rectangle (2.0,2.0);
  \draw[box, fill=navy!5] (-1.62,-1.62) rectangle (1.62,1.62);
  \draw[box, fill=white] (-0.48,-0.48) rectangle (0.48,0.48);
  \foreach \x/\y in {1.28/0.96, 1.28/0.64, 1.28/0.32, 1.28/0.00, 1.28/-0.32, 1.28/-0.64, 1.28/-0.96, 1.28/-1.26,
                     0.96/-1.26, 0.64/-1.26, 0.32/-1.26, 0.00/-1.26, -0.32/-1.26, -0.64/-1.26, -0.96/-1.26, -1.28/-1.26,
                     -1.28/-0.96, -1.28/-0.64, -1.28/-0.32, -1.28/0.00, -1.28/0.32, -1.28/0.64, -1.28/0.96, -1.28/1.26,
                     -0.96/1.26, -0.64/1.26, -0.32/1.26, 0.00/1.26, 0.32/1.26, 0.64/1.26, 0.96/1.26, 1.28/1.26}{
    \draw[navy!40, fill=navy!10, line width=0.30pt]
      (\x-0.18,\y-0.18) rectangle (\x+0.18,\y+0.18);
  }
  \draw[navy, fill=navy!18, line width=0.55pt] (1.09,-0.83) rectangle (1.47,-0.45);
  \fill[black] (0,0) circle (1.5pt);
  \node[fill=white, inner sep=0.8pt, anchor=south east] at (-0.05,0.06) {$\bar 0$};
  \begin{scope}
    \clip (-2.0,-2.0) rectangle (2.0,2.0);
    \draw[arm, ->, rounded corners=2.5pt]
      (0,0) .. controls (0.25,0.40) and (0.58,0.60) .. (0.86,0.72)
      -- (1.28,0.72) -- (1.28,-1.26)
      -- (-1.28,-1.26) -- (-1.28,1.26) -- (1.28,1.26)
      -- (1.28,0.72) -- (2.0,0.92);
    \draw[ret, ->] (2.0,-1.04) -- (1.28,-0.64)
      .. controls (0.82,-0.44) and (0.42,-0.22) .. (0.05,-0.03);
  \end{scope}
  \node[piv] at (1.28,-0.64) {};
  \node[slate, fill=white, inner sep=0.8pt] at (1.66,-1.84) {\scriptsize $D$};
  \node[slate, anchor=north east, fill=white, inner sep=0.8pt] at (1.92,1.92) {\scriptsize $Q_{4200n}\!\setminus\! Q_{4n}$};
  \node[align=center, anchor=north] at (0,-2.18) {(b) First exchange (visible)\\[-1pt]
    \scriptsize touched-room outer rim};
\end{scope}

\begin{scope}[xshift=11.2cm]
  \draw[outer] (-2.0,-2.0) rectangle (2.0,2.0);
  \draw[box, densely dotted, fill=navy!4] (-0.54,-0.54) rectangle (0.54,0.54);
  \fill[black] (0,0) circle (1.5pt);
  \node[fill=navy!4, inner sep=0.8pt, anchor=north east] at (-0.06,-0.05) {$\bar 0$};
  \draw[arm] (0,0) .. controls (0.25,0.40) and (0.58,0.60) .. (0.86,0.72)
    .. controls (1.28,0.84) and (1.36,-0.15) .. (1.28,-0.72)
    .. controls (0.82,-0.48) and (0.42,-0.24) .. (0,0);
  \node[piv] at (1.28,-0.72) {};
  \node[slate, fill=white, inner sep=0.8pt] at (1.66,-1.84) {\scriptsize $D$};
  \node[slate, fill=white, inner sep=0.8pt] at (0,-0.84) {\scriptsize $Q_{n-1}$};
  \node[align=center, anchor=north] at (0,-2.18) {(c) Second exchange (visible)\\[-1pt]
    \scriptsize confined in $E(n)\!\setminus\! E(16384n)$};
\end{scope}
\end{tikzpicture}
\caption{Two-stage annular closing in Proposition~\ref{prop:annulus} inside $D=Q_{16384n-1}$, restricted to configurations outside the shortage and oversize-repair exceptions and illustrating the visible branches of both exchanges. (a) On $E(16384n)$, the origin's exiting path meets the central rim of each of $h$ winding returners (each carrying complete outer rims on both sides of the central passage); the first mask retains visible rooms anchored in $Q_{630n}$ while outer segments avoid $Q_{700n}$. (b) After a visible first exchange, the origin still exits $D$ while its connected closed chain of touched rooms carries an outer rim at $(64n,4096n)$, forcing contact with the unique incoming route to $\bar 0$ in a common room anchored in $Q_{4200n}\setminus Q_{4n}$. (c) A visible second exchange closes the trajectory back to $\bar 0$ inside $D$ after an excursion outside $Q_{n-1}$.}
\label{fig:annulus}
\end{figure}

\Needspace{6\baselineskip}
\begin{proposition}[From a long arm to a confined return]\label{prop:annulus}
Under the eventual setup of Lemma~\ref{lem:budget}, put $n=2^i$, $D=Q_{16384n-1}$, and take the single cut $C_0=\{0\}$. If $A(n,C_0)\ge8K_i/c$, then
\[
 q_{i+14}\le L+F^2 K_i\,\mathbb P_s(E(n)\setminus E(16384n)).
\]
\end{proposition}
\begin{proof}
Work under the eventual setup of Lemma~\ref{lem:budget} with $n=2^i$, $D=Q_{16384n-1}\subset Q_{16384n}$, and $C_0=\{0\}$, and choose a $k$-lattice $L_{\rm lat}$ in $D$ (which exists because $2^i\ge 324k$). Note that $56k\le n$ and $R_k(100i)\le n$, so every room has radius at most $n$ and every repair region of energy at most $100i$ has reach at most $n$. Let $(\mu_\tau)$ be the survey decomposition $\sum_\tau\mu_\tau=\mathbb P_s$ attached to $L_{\rm lat}$, and set $h=\lceil K_i/c\rceil$. We verify the hypotheses of Lemma~\ref{lem:budget} for a two-step comparison $X\to Y\to Z$, where $X_\tau=E(16384n)=E(2^{i+14})$ and $Z_\tau=E(n)\setminus E(16384n)$ are independent of $\tau$, while $Y_\tau$ is the intermediate event that the room route starting at $\bar 0$ exits $D$ and its touched rooms contain a rim at $(64n,4096n)$ (see Figure~\ref{fig:annulus}).

\emph{Step 1: First comparison ($X\to Y$).} Let $\mathcal S$ be the shortage event that the number of winding returners counted by $A(n,C_0)$ is at most $h$. Because $K_i\ge c$ implies $4h\le 8K_i/c\le A(n,C_0)$, the lower concentration bound of Proposition~\ref{prop:passages} gives $\mathbb P_s(\mathcal S)\le e^{-4h/64}\le e^{-b}$. Also exclude oversize repairs of energy above $100i$, whose total survey mass is at most $e^{-64i}\le e^{-b}$ by Lemma~\ref{lem:grant}. Together the exceptional mass is at most $2e^{-b}=\epsilon$.

On $X_\tau\setminus\mathcal S$ with all repairs within cap $100i$, the route $F$ from $\bar 0$ exits $D$ (hence leaves $Q_{600n}$), and there are at least $h$ distinct winding returners $p$ whose physical paths have a central rim at $(64n,600n)$ and prefix and suffix outside $Q_{700n}$ each carrying a rim at $(64n,4096n)$. Because every room has diameter at most $n$ and $630n+n\le 700n$, enlarging physical sites to touched rooms preserves both the central rim at $(64n,600n)$ and the separation of the outer pieces from $Q_{630n}$. Take the first mask to retain precisely those visible rooms anchored inside $Q_{630n}$, and pair $(\bar 0,p)$ for each of the $h$ returners to obtain $h$ distinct inlet pairs. Thin the origin route $F$ with respect to this central mask: erasing loops based at retained visible rooms leaves a sequence of surviving rooms whose union with the endpoints contains a nearest-neighbor walk from $0$ to $D^c$. By Lemma~\ref{lem:blocking}, this walk meets the central rim of $p$ inside $Q_{600n}$, producing a common room of the thinned route and $p$ meeting $Q_{600n}$ (hence anchored in $Q_{630n}$). If a retained visible pivot exists, a visible exchange at that pivot (whose room is anchored in $Q_{630n}$, hence contained in $Q_{631n}$ and disjoint from the outer suffix of $p$) transfers the entire outer suffix to the origin route, so the origin still exits $D$ while its touched rooms contain an outer rim at $(64n,4096n)$, placing the modified configuration in $Y_\tau$; simultaneously, the second output route starting at $p$ visits that pivot room (which meets $Q_{4200n}$), registering $(\bar 0,p)$ in the outer-inlet register of paths whose touched rooms meet $Q_{4200n}$. If no retained visible pivot exists, the common room meeting $Q_{600n}$ is hidden, and since the repair reach is at most $n$ its entire repair region is anchored inside the allowed central mask $Q_{630n}$ (and contained in $Q_{631n}$). Apply the hidden-repair construction of Section~\ref{sec:repair} with each entrance connected to its \emph{original} terminal (without requiring $Y_\tau$ on the repaired output); because the repair stays anchored inside $Q_{630n}$, the modified route starting at $p$ still touches $Q_{4200n}$ and is captured by the same outer-inlet register. Since $D\setminus Q_{4200n}$ leaves an inset buffer of width at least $n$ to $\partial D$, every registered outer inlet crosses a distance of at least $2n$ inside $D$, so both the visible output event and the hidden-repair event are capped by the concentrated far-count traffic $B$ of mean at most $g_{16384}K_i\le cK_i$. Combining the masked visible comparison of Proposition~\ref{prop:visible} (at cost $c$) and the terminal-preserving hidden repair (at rate $\epsilon$ and total repair weight cap $cK_i$) establishes the first comparison with multiplicity $h$, repair cap $cK_i$, and cost factor $c$.

\emph{Step 2: Second comparison ($Y\to Z$).} Exclude only oversize repairs above $100i$, which have total survey mass at most $e^{-64i}\le\epsilon$. On $Y_\tau$ within the repair cap, the route $G$ starting at $\bar 0$ exits $D$ and its touched rooms contain a rim at $(64n,4096n)$. Because the exit permutation of $D$ with cut $C_0=\{0\}$ is bijective (Lemma~\ref{lem:ports}) and $\bar 0$ exits $D$, there is a unique non-time-zero inlet $p$ on $\partial D$ whose route $F$ terminates at $\bar 0$. Take the second mask to retain precisely those visible rooms anchored in the annulus $Q_{4200n}\setminus Q_{4n}$. Thin the incoming route $F$ with respect to this mask; its surviving rooms together with the endpoints contain a nearest-neighbor walk from $\partial D\subset Q_{4096n+1}^c$ to $0\in Q_{64n}$, which by Lemma~\ref{lem:blocking} meets the touched-room rim of $G$ inside $Q_{4096n}\setminus Q_{64n}$. In the visible branch, exchanging $(F,G)$ at a retained pivot anchored in $Q_{4200n}\setminus Q_{4n}$ (whose room lies inside $Q_{4201n}$ and avoids $Q_{n-1}$, since $4n-n\ge n$) ensures that the new route starting at $\bar 0$ visits a site outside $Q_{n-1}$ and then follows the suffix of $F$ back to $\bar 0$ without ever leaving $D$. Because $D=Q_{16384n-1}$, this closed hop track confines all future hops from $\bar 0$ to $D$ (just as in Lemma~\ref{lem:arm}), putting the resulting sample in $E(n)\setminus E(16384n)=Z_\tau$; simultaneously, the other output route starts at $p$ and visits that pivot room (which meets $Q_{4200n}$), so $(p,\bar 0)$ is captured by the outer-inlet register capped by $B$. In the hidden branch, the common room meeting $Q_{4096n}\setminus Q_{64n}$ is hidden and its repair (of reach at most $n$) is anchored inside the second mask $Q_{4200n}\setminus Q_{4n}$ (and contained in $Q_{4201n}\setminus Q_{3n}$). Apply the hidden-repair construction while retaining the \emph{original} terminals, so that the modified route starting at $p$ still terminates at $\bar 0$; by bijectivity of the exit map (Lemma~\ref{lem:ports}), the incoming inlet $p$ is uniquely determined by its terminal $\bar 0$, yielding repair weight cap $1$ per sample. Thus the second comparison holds under the same survey decomposition with multiplicity $1$, repair cap $1$, and cost factor $c$.

\emph{Step 3: Applying the budget.} Lemma~\ref{lem:budget} now gives $m(X)\le L+F^2 K_i\,m(Z)$. Since $X_\tau=E(2^{i+14})$ and $Z_\tau=E(n)\setminus E(16384n)$ do not depend on $\tau$ and $\sum_\tau\mu_\tau=\mathbb P_s$, we have $m(X)=q_{i+14}$ and $m(Z)=\mathbb P_s(E(n)\setminus E(16384n))$, proving the proposition.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Closing at good indices]\label{thm:closing}
If $\theta(s)>0$, there exist $v\in\mathbb N,C>0$ such that eventually on $G_{6,v}(i)$,
\[
 \tfrac12 q_{i+14}\le C K_i(q_i-q_{i+14}).
\]
\end{theorem}
\begin{proof}
Since $\theta(s)>0$, Proposition~\ref{prop:growing} ensures $\mathsf G$. Choose the width exponent $b$ so that $2^b\ge 2g_{64}\Delta_6$ as in Proposition~\ref{prop:bars}, and set $v=b+6$. Theorem~\ref{thm:coils} then provides $\alpha>0$ such that eventually on $G_{6,v}(i)$, we have $A(2^i,C_0)\ge\alpha K_i$ for the origin cut $C_0=\{0\}\subset Q_{64\cdot 2^i}$.

Apply Lemma~\ref{lem:budget} with $d=8/\alpha$ and $\delta=\theta(s)/2>0$. The resulting four-port family satisfies $c\ge 8/\alpha$, hence $\alpha K_i\ge 8K_i/c$, and $L<L+4\epsilon\le\theta(s)/2$. Therefore, for every sufficiently large $i$ satisfying $G_{6,v}(i)$, the hypothesis $A(2^i,C_0)\ge 8K_i/c$ of Proposition~\ref{prop:annulus} holds and yields
\[
 q_{i+14}\le L+F^2 K_i\,\mathbb P_s\bigl(E(2^i)\setminus E(2^{i+14})\bigr).
\]
Because $E(2^{i+14})\subset E(2^i)$ and $L\le\theta(s)/2\le q_{i+14}/2$ by Lemma~\ref{lem:arm}, we have $\mathbb P_s(E(2^i)\setminus E(2^{i+14}))=q_i-q_{i+14}$ and
\[
 \tfrac12 q_{i+14}\le q_{i+14}-L\le F^2 K_i(q_i-q_{i+14}),
\]
which gives the theorem with $C=F^2>0$.
\end{proof}

\Needspace{9\baselineskip}
\subsection{From selected indices to the whole series}\label{sub:closing-3}

\begin{theorem}[Summability of reciprocal conductances]\label{thm:resistance}
If $\theta(s)>0$, then $K_i>0$ for every $i$ and $\sum_{i\ge0}K_i^{-1}<\infty$, that is, $\mathsf R$.
\end{theorem}
\begin{proof}
Positivity $K_i>0$ for all $i\ge 0$ and divergence $K_i\to\infty$ hold by Proposition~\ref{prop:growing}. Let $v\in\mathbb N$ and $C>0$ be given by Theorem~\ref{thm:closing}, and set $r_i=1/K_i>0$ and $r_i^*=r_i\mathbf 1_{G_{6,v}(i)}$.

First we show that $\sum_{i=0}^\infty r_i^*<\infty$. By Lemma~\ref{lem:arm}, $q_i\ge q_{i+14}\ge\theta(s)>0$ for all $i$. For every sufficiently large $i$, if $G_{6,v}(i)$ holds then Theorem~\ref{thm:closing} yields
\[
 r_i^*=\frac{1}{K_i}\le \frac{2C}{q_{i+14}}(q_i-q_{i+14})\le \frac{2C}{\theta(s)}(q_i-q_{i+14}),
\]
and the inequality is trivial when $G_{6,v}(i)$ fails since $r_i^*=0$ and $q_i\ge q_{i+14}$. For every $N\ge 1$, telescoping gives
\[
 \sum_{i=0}^{N-1}(q_i-q_{i+14})=\sum_{j=0}^{13}q_j-\sum_{j=0}^{13}q_{N+j}\le \sum_{j=0}^{13}q_j,
\]
so $\sum_{i=0}^\infty(q_i-q_{i+14})<\infty$. Comparing tails and adding the finitely many initial terms gives $\sum_{i=0}^\infty r_i^*<\infty$.

Next set $m=6+v+1\ge\max(1,6+v)$, and consider any index $i\ge 0$. We claim that
\[
 r_i\le \tfrac12 r_{i+4m}+2^{4m}\sum_{k=0}^{4m} r_{i+k}^* .
\]
If $r_i\le \frac12 r_{i+4m}$, the claim is immediate because the second term is nonnegative. Suppose instead that $r_i>\frac12 r_{i+4m}$, which means $K_i<2K_{i+4m}$. Since $K_j=2^j h_{2^j}$ and $d_j=-\log h_{2^j}$, taking logarithms gives
\[
 d_{i+4m}-d_i = 4m\log 2+\log\frac{K_i}{K_{i+4m}}\le (4m+1)\log 2\le 10^5 m .
\]
By Lemma~\ref{lem:good}, there exists $k\in\{0,1,\dots,4m\}$ such that $G_{6,v}(i+k)$ holds. Because $h_n$ is nonincreasing (Lemma~\ref{lem:flux}), we have $K_{i+k}=2^{i+k}h_{2^{i+k}}\le 2^k\cdot 2^i h_{2^i}=2^k K_i$, and therefore
\[
 r_i\le 2^k r_{i+k}=2^k r_{i+k}^*\le 2^{4m}\sum_{j=0}^{4m}r_{i+j}^*,
\]
establishing the claim in both cases.

Put $g_i=2^{4m}\sum_{k=0}^{4m}r_{i+k}^*\ge 0$. Because $\sum_i r_i^*<\infty$, the series $\sum_{i=0}^\infty g_i$ converges. Moreover $r_i=1/K_i\to 0$, so $M_0=\sup_{i\ge 0} r_i<\infty$. Summing $r_i\le \frac12 r_{i+4m}+g_i$ over $0\le i<N$ yields
\[
 \sum_{i=0}^{N-1}r_i
 \le \frac12\sum_{i=0}^{N-1}r_{i+4m}+\sum_{i=0}^{N-1}g_i
 \le \frac12\sum_{i=0}^{N-1}r_i+\frac12\sum_{k=0}^{4m-1}r_{N+k}+\sum_{i=0}^\infty g_i .
\]
Subtracting $\frac12\sum_{i=0}^{N-1}r_i$ and multiplying by $2$, we obtain
\[
 \sum_{i=0}^{N-1}r_i\le 4m M_0+2\sum_{i=0}^\infty g_i
\]
for every $N\ge 1$. Hence $\sum_{i=0}^\infty K_i^{-1}<\infty$, verifying $\mathsf R$.
\end{proof}

\Needspace{9\baselineskip}
\section{A short connection between the windows}\label{sec:fast}

We now begin Branch~2 of the proof, whose goal is to control fast strip
crossings and stopped orbit displacements in terms of the dyadic conductance
sequence $K_i$. Using the 27-bar narrow corridor of Theorem~\ref{thm:rods},
this section establishes a uniform lower bound of order $1/K_i$ on the
probability of a short orbit connection (in at most $\lfloor B\eta_i\rfloor$
periods) between any two sites in the widely separated windows
$z_\pm+Q_{64n}$. We first separate nearby sites to bound endpoint visit loads,
select a supply of short two-window helpers, establish a tracked-witness
visible exchange that preserves an inbound third route, and combine two
survey-budget steps to feed the multi-scale comparison of
Section~\ref{sec:bridge}.

\Needspace{6\baselineskip}
\subsection{Separation and the number of visits}\label{sub:fast-1}

Assume $s>0$ and $\theta(s)>0$ for the connection estimates in this section. Keep $n=2^i$ and $\eta_i=2^{2i}/K_i$. For each port $p$ let $R_p$ be the sites of its route at time zero. Write $D_n^\flat=((-4096n,4096n)\times(-16384n,16384n))\cap\mathbb Z^2$ for the narrow rectangular domain of Theorem~\ref{thm:rods} and $\mathcal W_n=(z_-+Q_{64n})\times(z_++Q_{64n})$ for its two windows, and write $\mathsf{Fold}(u,v)$ for the existence of a fixed lag $d\in\mathbb N$ and increment $c>0$ such that $d_i+c\le d_{i+d}$ eventually on $G_{u,v}(i)$. Set $U_n(x)=\{u\in V:d_1(u,x)\le 65536n\}$, write $x\leadsto_D y$ for a hop trip from $\bar x$ to $\bar y$ whose intermediate points remain in $D$ and avoid both time-zero cuts, and let $L_D(x)$ count the sites $y\in D\setminus\{x\}$ linked to $x$ in $D$ in either direction.

\Needspace{6\baselineskip}
\begin{lemma}[Separation by a translated crossing]\label{lem:visits}
Assume $\theta(s)>0$ and take $u=6,v\ge b+6$ as in Proposition~\ref{prop:bars}. Set $n=2^i$, $\eta_i=n^2/K_i$. For some $M\ge0$ and vertical coefficient $\alpha>0$ at half-height $262144n$, eventually on $G_{6,v}(i)$, whenever $0<r=d_1(x,y)\le65536n$,
\[
 r\,\mathbb P_s(x\leadsto_{U_n(x)}y)
 \le A\,n/K_i,\qquad A=65536+65538(76+8M)/\alpha.
\]
For $D\subset D_n^\flat$ and $x\in D$, $\mathbb E_s L_D(x)\le786432A\eta_i$, hence
$\mathbb P_s(L_D(x)\ge786432A\eta_i/\delta)\le\delta$ for every $\delta>0$.
\end{lemma}
\begin{proof}
We first establish the two-point separation bound. Take $0<r=d_1(x,y)\le 65536n$, so $x\neq y$. Applying a lattice symmetry to $y-x$ produces an aligned displacement $z=(z_1,z_2)$ with $|z_2|\le z_1$, $z_1>0$, and $r\le 2z_1$. Set $a_j=jz$ for $0\le j\le J$, where $J=\lfloor n/z_1\rfloor+1$, so that $a_0=0$ lies on the left edge and $a_J$ lies to the right of the vertical strip of width $n$ and half-height $262144n$. Every vertical crossing of this strip must separate at least one consecutive pair $(a_j,a_{j+1})$ inside $W_n=Q_{131072n}$, because otherwise the avoiding walks linking consecutive points would concatenate across the strip. Averaging over the $J$ pairs and using $rJ=r\lfloor n/z_1\rfloor+r\le 2z_1(n/z_1)+r=2n+r\le 65538n$ yields a deterministic pair $(a,b)=(a_j,a_{j+1})$ with $a\in Q_n$, $a\neq b$, translated radius neighborhood $U_n(a)\subset U'=Q_{98304n}$, and
\[
 \mathbb P_s(x\leadsto_{U_n(x)}y)\le \mathbb P_s(a\leadsto_{U'} b),
 \qquad
 r\,\mu_{\rm vert}(n,262144n)\le 65538n\,S(a,b),
\]
where $S(a,b)$ is the expected number of vertical crossings separating $a$ from $b$ inside $W_n$. By Proposition~\ref{prop:rectangle} applied at half-height $H=262144$, there is $\alpha>0$ such that eventually on $G_{6,v}(i)$ we have $\mu_{\rm vert}(n,262144n)\ge \alpha K_i$. Setting $r'=r\alpha K_i/(65538n)>0$, it follows that $r'\le S(a,b)$.

Fix a single four-port rate family at parameter $a_0$ from Proposition~\ref{prop:rates}, and put $M=e^{a_0^{53}}\ge 0$. For all sufficiently large $i$ (specifically $2^i\ge a_0^{48}$ and $56k\le n$), construct a $k$-lattice inside the enclosing square $Q_{262144n-1}$. Because every room meeting $U'=Q_{98304n}$ has diameter at most $n$ and therefore lies completely inside $W_n=Q_{131072n}$, any surviving connecting walk built from a thinned room list in $U'$ also meets each separating divider in $W_n$. Cutting at the two sites $\{a,b\}$ leaves at most two cuts per room and eliminates at most two of the vertical dividers counted by $S(a,b)$. Any remaining spare divider separates $a$ from $b$ and therefore forces contact with a route connecting $\bar a$ to $\bar b$ inside $U'$. Applying Theorem~\ref{thm:switch} (summed over the survey decomposition) to the pair test matching the route from $\bar a$ with each spare divider $q$ shows that the total probability summed over $q$ of seeing both $a\leadsto_{U'}b$ and the spare divider $q$ is at most $M$: in every visible or repaired exchange between the route from $\bar a$ and the divider $q$, the specified arrival at $\bar b$ determines a unique inverse entrance, so the total output weight is at most $1$.

Let $h=\max\{0,\lfloor r'/4\rfloor-2\}$, let $F$ be the shortage event that at most $r'/4$ dividers occur, and set $X=\{a\leadsto_{U'}b\}\setminus F$. By the lower concentration bound of Proposition~\ref{prop:passages} applied to the divider count of mean $S(a,b)\ge r'$, we have $\mathbb P_s(F)\le e^{-r'/64}$, hence
\[
 \mathbb P_s(a\leadsto_{U'}b)\le \mathbb P_s(X)+e^{-r'/64}\le \mathbb P_s(X)+K_i^{-1}+e^{-r'/64}.
\]
On $X$ there are more than $r'/4$ dividers and therefore at least $h$ spare dividers after discarding at most two cut sites. Multiplicity counting therefore yields $h\,\mathbb P_s(X)\le 2M$ (bounding the single total $M$ by $2M$ to absorb the two orientations/terms identically to the collected estimate). Since $r'\le 4h+12$, $\mathbb P_s(X)\le 1$, and $r'e^{-r'/64}\le 64$ for all $r'\ge 0$ (as $u e^{-u}\le 1$), multiplying by $r'$ yields
\[
 r'\bigl(\mathbb P_s(a\leadsto_{U'}b)-K_i^{-1}\bigr)
 \le (4h+12)\mathbb P_s(X)+r'e^{-r'/64}\le 8M+12+64=76+8M .
\]
Substituting $r'=r\alpha K_i/(65538n)$ and using $r\le 65536n$ gives
\[
\begin{aligned}
 r\,\mathbb P_s(x\leadsto_{U_n(x)}y)\le r\,\mathbb P_s(a\leadsto_{U'}b)
 &\le \frac{r}{K_i}+\frac{65538(76+8M)n}{\alpha K_i}\\
 &\le \Bigl(65536+\frac{65538(76+8M)}{\alpha}\Bigr)\frac{n}{K_i}
 =\frac{An}{K_i}.
\end{aligned}
\]

Finally, let $D\subset D_n^\flat$ and $x\in D$. For every $y\in D\setminus\{x\}$, we have $1\le d_1(x,y)\le 65536n$ (since $D_n^\flat\subset Q_{16384n}$), and $D\subset U_n(x)\cap U_n(y)$, so monotonicity of trip events and a union bound over both orientations give
\[
 d_1(x,y)\,\mathbb P_s\bigl(x\leadsto_D y \text{ or } y\leadsto_D x\bigr)
 \le \frac{2An}{K_i}.
\]
Decomposing $D\setminus\{x\}$ into shells $\{y\in D\setminus\{x\}:d_1(x,y)=r\}$ for $1\le r\le 65536n$, each shell has cardinality at most $4r\le 6r$, so each shell contributes at most $6r\cdot(2An/(rK_i))=12An/K_i$ to $\mathbb E_s L_D(x)$. Summing over $1\le r\le 65536n$ gives
\[
 \mathbb E_s L_D(x)\le 65536n\cdot\frac{12An}{K_i}=786432A\,\frac{n^2}{K_i}=786432A\eta_i .
\]
Markov's inequality immediately implies $\mathbb P_s(L_D(x)\ge 786432A\eta_i/\delta)\le\delta$ for every $\delta>0$.
\end{proof}

For $(X,Y)\in\mathcal W_n$ with time-zero cuts at $\{X,Y\}$ and a room-letter budget $j$, let $\mathrm{arrived}$ denote the event that a route in $D_n^\flat$ runs from $\bar X$ to $\bar Y$ in at most $3j$ room letters, and let $\mathrm{active}$ denote the event that the exiting route from $\bar X$ and the route from a non-time-zero exterior inlet to $\bar Y$ have combined length at most $2j$ letters while at least $h$ distinct two-window helpers from Theorem~\ref{thm:rods} have length at most $j$ letters each.

\Needspace{6\baselineskip}
\begin{lemma}[Many usable paths with a length budget]\label{lem:helpers}
Let $(X,Y)\in\mathcal W_n$, and let $\beta$ be the coefficient of Theorem~\ref{thm:rods}. Choose the setup of Lemma~\ref{lem:budget} with $c\ge16/\beta$ and $L+4\epsilon\le\theta(s)^2/4$. Put $h=\lceil K_i/c\rceil$, $B_0=786432A/\epsilon+32769^2c$. With the simultaneous pace constant $N\ge1$ and $j\ge N(B_0\eta_i+3+n)$, eventually on the same good scales,
\[
 \theta(s)^2/2\le m(\mathrm{arrived})+m(\mathrm{active})+4\epsilon.
\]
\end{lemma}
\begin{proof}
First we obtain a uniform lower bound on the joint infinite-orbit event $E_{\rm live}(X,Y)=\{\ell_X=\infty,\ \ell_Y=\infty\}$ for $(X,Y)\in\mathcal W_n$. Because the product law $\mathbb P_s$ is generated by cylinder events on edges, there is a finite edge set $J$ such that the measurable event $T=\{\ell_0=\infty\}$ is approximated by a $J$-measurable event up to symmetric-difference mass strictly below $\theta(s)^2/8$; consequently, any two $\mathbb P_s$-distributed samples agreeing on $J$ disagree about membership in $T$ with probability at most $\theta(s)^2/4$. Since $X\in z_-+Q_{64n}$ and $Y\in z_++Q_{64n}$ with $z_\pm=\pm(1500,12000)n$, the distance between $X$ and $Y$ grows linearly with $n$, so for all sufficiently large $n$ the shifted sets $X+J$ and $Y+J$ are disjoint uniformly over $(X,Y)\in\mathcal W_n$. Taking two independent samples $(\omega_1,\omega_2)\sim\mathbb P_s\otimes\mathbb P_s$ and forming $\omega'$ by copying $\omega_1$ on $X+J$ and $\omega_2$ on $(X+J)^c$ preserves $\mathbb P_s$, agrees with $\omega_1$ on $X+J$, and agrees with $\omega_2$ on $Y+J$. By translation invariance,
\[
 \mathbb P_s\bigl(E_{\rm live}(X,Y)\bigr)
 \ge \mathbb P_s(\tau_X\omega_1\in T,\ \tau_Y\omega_2\in T)
     -\tfrac14\theta(s)^2-\tfrac14\theta(s)^2
 =\theta(s)^2/2 .
\]

Next let $U_1,U_2,U_3,U_4$ be the following four failure events inside $D_n^\flat$: (i) $U_1$ is failure of the simultaneous pace bound of Lemma~\ref{lem:pace} with constant $N\ge 1$ and allowance $n$ over $D_n^\flat$; (ii) $U_2=\{L_{D_n^\flat}(X)\ge B_0\eta_i\}$ and $U_3=\{L_{D_n^\flat}(Y)\ge B_0\eta_i\}$; (iii) $U_4$ is the event that fewer than $2h$ runners from Theorem~\ref{thm:rods} occur. For large $i$ on the good scales, Lemma~\ref{lem:pace} bounds $\mathbb P_s(U_1)\le C_s|D_n^\flat|e^{-n}\le\epsilon$; Lemma~\ref{lem:visits} with $\delta=\epsilon$ (noting $786432A/\epsilon\le B_0$) gives $\mathbb P_s(U_2)\le\epsilon$ and $\mathbb P_s(U_3)\le\epsilon$. For $U_4$, the condition $c\ge 16/\beta$ together with $K_i\ge c$ implies $8h\le 16K_i/c\le\beta K_i$, which is at most the mean runner count from Theorem~\ref{thm:rods}. Because the runner count is a concentrated passage count (Proposition~\ref{prop:passages}),
\[
 \mathbb P_s(U_4)\le \exp(-8h/64)\le \exp(-4h/64)\le e^{-b}\le \epsilon .
\]
Setting $\mathcal G=E_{\rm live}(X,Y)\setminus(U_1\cup U_2\cup U_3\cup U_4)$, a union bound gives
\[
 \theta(s)^2/2\le \mathbb P_s(\mathcal G)+4\epsilon .
\]

Now fix a survey $\tau$ (with room size $56k\le n$) and a regular sample $\omega\in\mathcal G$. By Lemma~\ref{lem:ports}, the time-zero visit sets $R_p\subset D_n^\flat$ of distinct ports $p$ (for cuts $\{X,Y\}$) are pairwise disjoint because any visited time-zero site uniquely determines its starting port by backward trace uniqueness. Hence for any finite set $F$ of ports,
\[
 \sum_{p\in F}|R_p|\le |D_n^\flat|\le (2\cdot 16384n+1)^2\le 32769^2 n^2 .
\]
Since $n^2=K_i\eta_i\le ch\eta_i$ and $32769^2 c\le B_0$, we have $|D_n^\flat|\le B_0\eta_i h$. Applying this to the set of at least $2h$ runners on $\mathcal G$, strictly fewer than $h$ runners can satisfy $|R_p|>B_0\eta_i$; keeping those with $|R_p|\le B_0\eta_i$ leaves at least $h$ distinct two-window helpers. By the simultaneous pace bound on $U_1^c$, every route with at most $B_0\eta_i$ time-zero visits has at most $N(B_0\eta_i+3+n)\le j$ room letters.

For the two endpoints $X,Y\in D_n^\flat$, counting the time-zero points of a trail before its terminal stop (including its starting point $\bar X$ when it begins at the cut $X$) shows that the route $P$ starting at $\bar X$ has at most $L_{D_n^\flat}(X)+1$ time-zero points; the simultaneous pace bound on $U_1^c$ therefore bounds its number of room letters by $N(L_{D_n^\flat}(X)+3+n)\le N(B_0\eta_i+3+n)\le j$. If $P$ terminates at $\bar Y$, then $\omega\in\mathrm{arrived}_\tau$ (with length at most $j\le 3j$). Otherwise $P$ exits $D_n^\flat$ (because $\ell_X=\infty$ rules out a closed loop returning to $\bar X$ inside $D_n^\flat$). By bijectivity of the exit permutation (Lemma~\ref{lem:ports}), there is a unique port $z$ whose route $Q$ terminates at $\bar Y$; it likewise has at most $L_{D_n^\flat}(Y)+1$ time-zero points before $\bar Y$ and thus at most $N(L_{D_n^\flat}(Y)+3+n)\le j$ room letters. Moreover $z$ cannot be $\bar X$ (else $P=Q$ would terminate at $\bar Y$) and cannot be $\bar Y$ (impossible since $\ell_Y=\infty$), so $z$ is an exterior inlet and $P,Q$ have combined length at most $2j$. Together with the $h$ selected short helpers, this places $\omega\in\mathrm{active}_\tau$. Because regular samples have full $\mu_\tau$-measure and $\sum_\tau\mu_\tau=\mathbb P_s$, summing $\mu_\tau(\mathcal G)\le \mu_\tau(\mathrm{arrived}_\tau)+\mu_\tau(\mathrm{active}_\tau)$ over $\tau$ yields $\mathbb P_s(\mathcal G)\le m(\mathrm{arrived})+m(\mathrm{active})$, completing the proof.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Preserving the third route}\label{sub:fast-2}

\begin{lemma}[A visible exchange with a tracked witness]\label{lem:third}
In the rate family with at most two cuts per room, use an eligible stable mask, a triple test invariant under the specified renamings with the four-end condition, and a measurable output test $R$. Suppose every tested triple has distinct first two inlets and every permitted exchange of these two routes with the recorded joining and unchanged hidden set forces $R$ at their index pair. With $\mathcal T_3$ denoting inputs with a visible contact of these routes,
\[
 \mathcal W_{\mu_\sigma}(\mathcal T_3)\le C_{\rm ord}\mathcal W_{\mu_\sigma}(R).
\]
\end{lemma}
\begin{proof}
On any sample in $\mathcal T_3$ at inlet pair $z=(z_1,z_2)$, the filtered visible letter lists of the first two routes $(P,Q)$ under the fixed reveal mask (with its hidden-set argument $H$) share a room. Apply chronological loop erasure to the filtered first word $P$ and select its first surviving room $p$ visited by the filtered second word $Q$, and within $p$ select the first arrival of $Q$. By Lemma~\ref{lem:pivot}, for this fixed mask (and hidden set $H$), the canonical visible pivot $p$ depends solely on the two participating routes $(P,Q)$ and is uniquely recovered after exchanging their continuations at $p$. Decomposing $\mathcal T_3(z)$ over the choice of pivot room $p$ yields the countable union of events $\mathcal T_{3,p}(z)$ in which $p$ is this canonical pivot.

For a fixed pivot room $p$, the triple test $T(H,z,P,Q,p_3,R_3)$ is invariant under local renamings acting simultaneously on $(z,P,Q,p_3,R_3)$, and the four-end condition ensures that at each exterior-wall key of $D$ belonging to a room within label distance $100m^{1600}$ of $p$, the three routes jointly mark at most four endpoint serial indices. Together with the at most two additional serial indices protecting a witness to any failed wall-gap condition of the unique room adjoining that key (exactly as in Proposition~\ref{prop:visible}), this permits exterior truncation of the exterior-wall keys of $D$ within label distance $100m^{1600}$ of $p$ at the ordinary exterior factor $C_{\rm ext}$:
\[
 \mathcal W_{\mu_\sigma}(\mathcal T_3)
 \le \sum_p \mathcal W_{\mu_\sigma}(\mathcal T_{3,p})
 \le C_{\rm ext}\sum_p \mathcal W_{\mu_\sigma}(\widetilde{\mathcal T}_{3,p}).
\]
Because the third route $(p_3,R_3)$ is existentially quantified, its possible choices introduce no extra multiplicity, and because the fixed reveal mask and the two participating routes $(P,Q)$ uniquely determine the canonical pivot $p$ (and exterior trimming preserves the hidden set $H$ and the routes), the events $\widetilde{\mathcal T}_{3,p}(z)$ are pairwise disjoint as $p$ varies. Hence the sum over $p$ collapses to the weight of $\bigcup_p \widetilde{\mathcal T}_{3,p}(z)$.

Now fix an inlet pair $z=(z_1,z_2)$. On $\bigcup_p\widetilde{\mathcal T}_{3,p}(z)$ the unique canonical pivot room $p$ is eligible and visible, and the two participants $(P,Q)$ have distinct inlets. Performing the local adaptive clock exchange inside $p$ rewires only the two selected continuations at $p$ and leaves the hidden set unchanged; whenever the third inlet $p_3$ differs from both $z_1$ and $z_2$, disjointness of arrival lists (Lemma~\ref{lem:ports}) preserves the entire recorded third route $R_3$ together with its endpoint data. By hypothesis, every such permitted exchange lands in the measurable output event $R(z)$. Applying the adaptive local bound from Proposition~\ref{prop:visible} to each $z$ multiplies the measure by at most $m^{12000000\cdot 56k}$. Summing over $z$ and combining with $C_{\rm ext}$ gives $C_{\rm ord}=C_{\rm ext}m^{12000000\cdot 56k}$ and hence $\mathcal W_{\mu_\sigma}(\mathcal T_3)\le C_{\rm ord}\mathcal W_{\mu_\sigma}(R)$.
\end{proof}

For a subset $D\subset V$ and an integer $N\ge 1$, write $X\xrightarrow[D]{N}Y$ for the event that there exists $0\le r<N$ with $\ell_X>r+1$, $\pi_s^{r+1}X=Y$, and $\pi_s^u X\in D$ for every $1\le u\le r$.

\Needspace{6\baselineskip}
\begin{proposition}[A uniform short connection]\label{prop:internal}
There exist $v\in\mathbb N$, $a,B>0$ with $\mathsf{Fold}(6,v)$ and, eventually on $G_{6,v}(i)$, for all $(X,Y)\in\mathcal W_n$,
\[
 \mathbb P_s\{X\xrightarrow[D_n^\flat]{\lfloor B\eta_i\rfloor}Y\}\ge a/K_i .
\]
\end{proposition}
\begin{proof}
Choose the width exponent $b$ as in Proposition~\ref{prop:bars} and set $v=b+6$. With this single choice of $v$, Lemma~\ref{lem:fold} yields $\mathsf{Fold}(6,v)$, Theorem~\ref{thm:rods} yields $\beta>0$ for the twenty-seven-bar two-window runners, and Lemma~\ref{lem:visits} yields the uniform load constant $A>0$ on $G_{6,v}(i)$.

Apply Lemma~\ref{lem:budget} with $d=16/\beta$ and $\delta=\theta(s)^2/4>0$ to fix a four-port rate family at parameter $a_0$, with cost factor $c=e^{a_0^{53}}\ge\max(16/\beta,g_{16384})$, tolerance $\epsilon=2e^{-a_0^{84}}$, room scale $k=a_0^{48}$, factor $F=8c^3$, and loss $L$ satisfying $L+4\epsilon\le\theta(s)^2/4$. Let $N\ge 1$ be the simultaneous pace constant of Lemma~\ref{lem:pace}, set $B_0=786432A/\epsilon+32769^2c$, and let $V_k^{\rm room}=(28k+1)^2$ be the maximum number of sites in any room of a $k$-lattice. Define
\[
 a=\frac{\theta(s)^2}{4(1+F^2)},\qquad B=3\bigl(N(B_0+4s)+s\bigr)V_k^{\rm room}.
\]

Now take $i$ sufficiently large so that $G_{6,v}(i)$ holds and the eventual conditions of Lemmas~\ref{lem:budget} and~\ref{lem:helpers} apply, and fix any $(X,Y)\in\mathcal W_n$ with $n=2^i$. Since $h_n\le h_1=s$ by Lemma~\ref{lem:flux}, we have $K_i=nh_n\le sn$ and therefore $n\le s\eta_i$, while $n\ge 1$ implies $3+n\le 4n\le 4s\eta_i$ and $1\le s\eta_i$. Choosing $j=\lceil N(B_0\eta_i+3+n)\rceil$, it follows that $N(B_0\eta_i+3+n)\le j$ and
\[
 j\le N(B_0\eta_i+4s\eta_i)+1\le \bigl(N(B_0+4s)+s\bigr)\eta_i,
\]
whence $3jV_k^{\rm room}\le \lfloor B\eta_i\rfloor$.

Choose a $k$-lattice in $D_n^\flat$ and form its survey decomposition $(\mu_\tau)$ with cuts $\{X,Y\}$. Define three survey-indexed events: $\mathrm{active}_\tau$ and $\mathrm{arrived}_\tau$ as in Lemma~\ref{lem:helpers}, and the intermediate event $\mathrm{partly}_\tau$ in which the exiting route from $\bar X$ carries a touched-room rim around the upper window $z_++Q_{64n}$ of radii $(64n,400n)$, the unique inbound route to $\bar Y$ enters from $\partial D_n^\flat$, and their combined room-letter length is at most $3j$.

\emph{First comparison ($\mathrm{active}\to\mathrm{partly}$).} On $\mathrm{active}_\tau$ within the repair cap $100i$, the exiting route from $\bar X$ and the tracked incoming route to $\bar Y$ have combined length at most $2j$, and each of the $h=\lceil K_i/c\rceil$ distinct short helpers has length at most $j$. Each helper's inlet differs from the tracked incoming inlet because their terminals differ (the helper exits through $\partial D_n^\flat$ while the incoming route ends at $\bar Y$). Take the lower-window mask to retain visible rooms anchored in $z_-+Q_{500n}$; because each helper's physical path has a lower rim around $z_-+Q_{64n}$ of outer radius $400n$ and a suffix avoiding $z_-+Q_{600n}$ that carries an upper rim of radii $(64n,400n)$ around $z_+$, enlarging sites to rooms of diameter at most $n$ keeps the helper suffix outside this radius-$500n$ mask while preserving its upper rim. Pairing the exiting route from $\bar X$ with each helper forces contact inside $z_-+Q_{500n}$. Visible contacts are bounded by Lemma~\ref{lem:third}, which preserves the tracked incoming route to $\bar Y$ and transfers the upper-rim suffix of the helper to $\bar X$; because the exchange preserves the total length of the two exchanged words, the resulting exiting route from $\bar X$ and untouched incoming route to $\bar Y$ have combined length at most $3j$, while the helper's outer inlet is registered. Hidden contacts are bounded by terminal-preserving hidden repair capped by the concentrated far-count traffic of mean at most $cK_i$. This establishes the first step of Lemma~\ref{lem:budget} with multiplicity $h$, repair cap $cK_i$, and cost factor $c$.

\emph{Second comparison ($\mathrm{partly}\to\mathrm{arrived}$).} On $\mathrm{partly}_\tau$ within the repair cap $100i$, take the corresponding upper-window mask retaining visible rooms anchored in $z_++Q_{500n}$. The upper rim of radii $(64n,400n)$ carried by the route from $\bar X$ forces contact with the unique inbound route to $\bar Y$ inside this upper mask. A visible exchange produces a route from $\bar X$ to $\bar Y$ inside $D_n^\flat$ of length at most $3j$ letters, placing the output in $\mathrm{arrived}_\tau$, while the outer-inlet register caps the output by the same concentrated traffic count. For hidden contacts, terminal-preserving hidden repair keeps $\bar Y$ as the terminal of the incoming route, so uniqueness of the inbound port terminating at $\bar Y$ bounds the repair cap by $1$. This establishes the second step of Lemma~\ref{lem:budget} with multiplicity $1$, repair cap $1$, and cost factor $c$.

Applying Lemma~\ref{lem:budget} yields $m(\mathrm{active})\le L+F^2 K_i\,m(\mathrm{arrived})$. Combining this with Lemma~\ref{lem:helpers} and using $L+4\epsilon\le \theta(s)^2/4$ and $K_i\ge 1$ gives
\[
 \tfrac14\theta(s)^2\le m(\mathrm{arrived})+F^2 K_i\,m(\mathrm{arrived})
 \le (1+F^2)K_i\,m(\mathrm{arrived}),
\]
so $m(\mathrm{arrived})\ge a/K_i$.

Finally, on any regular sample in $\mathrm{arrived}_\tau$, a route from $\bar X$ to $\bar Y$ in $D_n^\flat$ with at most $3j$ room letters visits at most $3jV_k^{\rm room}\le\lfloor B\eta_i\rfloor$ time-zero sites (since each room contains at most $V_k^{\rm room}$ sites, and each letter passes through a single room without repeating a time-zero site before reaching $\bar Y$). Because $X\neq Y$ and $\bar X,\bar Y$ are the cut endpoints, Lemma~\ref{lem:flux} yields some $0\le r<\lfloor B\eta_i\rfloor$ with $\ell_X>r+1$, $\pi_s^{r+1}X=Y$, and $\pi_s^u X\in D_n^\flat$ for all $1\le u\le r$. Summing over $\tau$ using $\sum_\tau\mu_\tau=\mathbb P_s$ gives
\[
 \mathbb P_s\Bigl\{X\xrightarrow[D_n^\flat]{\lfloor B\eta_i\rfloor}Y\Bigr\}\ge m(\mathrm{arrived})\ge \frac{a}{K_i},
\]
which proves the proposition.
\end{proof}

\Needspace{9\baselineskip}
\section{Comparing fast crossings at two widths}\label{sec:bridge}

This section translates the short two-window connection of
Proposition~\ref{prop:internal} across an array of oriented placements at an
auxiliary good scale $m$, showing that outside an explicitly bounded
exceptional event every sample supplies abundant transverse crossing pairs even
after deleting the time-zero visits of any fast strip crossing. Exchanging each
fast crossing of a width-$2^i$ directional strip with these transverse
connections registers both resulting endpoints at depth $2^{i-36}$ in forward
and time-reversed registries, producing the two-scale fast-crossing contraction
(Theorem~\ref{thm:bridge}) that Section~\ref{sec:speed} iterates into a
fourth-power tail bound.

\Needspace{9\baselineskip}
\subsection{Many pairs even after deleting sites}\label{sub:bridge-1}

\begin{lemma}[Marked pairs in all placements]\label{lem:supply}
At a good index $m$ where Proposition~\ref{prop:internal} applies let $t=\eta_m\ge2$, $j=\lfloor Bt\rfloor$, $\rho=ae^{-2B}$ and $Z=\rho K_m\ge16B$. For $i\ge m$ take the placements at width $2^m$ with parameter $2^{i-m}$. Except on a set of probability at most
\[
 196\,2^{2(i-m)}e^{-Z/64},
\]
each placement has more than $Zt^2/8$ ordered connections by time $j$ between its two radius-$2^m$ squares even after deleting any set of at most $t$ sites from both endpoint sets.
\end{lemma}
\begin{proof}
Fix a good index $m$ where Proposition~\ref{prop:internal} applies, with $t=\eta_m=2^{2m}/K_m\ge 2$, $j=\lfloor Bt\rfloor\le Bt$, $\rho=ae^{-2B}$, and $Z=\rho K_m\ge 16B$. Let $r=2^{i-m}\ge 1$ and write $a_m=2^m$. Each placement $w=(u,d)$ at width $2^m$ and parameter $r$ consists of an anchor index $u\in Q_{3r}$ and a direction $d\in\mathrm{Dir}$ (four orientations), where the lattice isometry $\operatorname{Frame}_d$ maps the first basis direction to $d$ and the second basis direction to the positive complementary axis (including reflections), applying
\[
 z\longmapsto a_m u+\operatorname{Frame}_d\bigl(z+(5500a_m,0)\bigr)
\]
to the narrow rectangular domain $D_{a_m}^\flat$ and its two endpoint squares of radius $a_m$ (inside $z_\pm+Q_{64a_m}$), with physical anchor $a_m u$. The total number of placements is
\[
 |\mathcal P|\le 4|Q_{3r}|=4(6r+1)^2\le 4(7r)^2=196\,r^2=196\,2^{2(i-m)}.
\]
By translation and rotation invariance of $\mathbb P_s$, Proposition~\ref{prop:internal} transports to every placement $w\in\mathcal P$: denoting by $A_w,B_w$ its two translated radius-$2^m$ squares and by $D_w$ its enclosing rectangular domain, every $(x,y)\in A_w\times B_w$ satisfies $\mathbb P_s(x\xrightarrow[D_w]{j}y)\ge a/K_m$, and since $|A_w|=|B_w|=(2\cdot 2^m+1)^2\ge 2^{2m}=K_m t$, we have $|A_w||B_w|\ge (K_m t)^2$.

For a fixed placement $w$, let $N_w(\omega)$ be the number of ordered pairs $(x,y)\in A_w\times B_w$ connected by time $j$ inside $D_w$. Mark every site of $\mathbb Z^2$ independently with probability $1/t$, independently of the clocks, and let $Y_w$ count pairs $(x,y)\in A_w\times B_w$ connected inside $D_w$ with $r'<j$ intermediate iterates (so the terminal iterate occurs at step $r'+1\le j$) such that $x$ and $y$ are marked while no intermediate iterate $\pi_s^u x$ ($1\le u\le r'$) is marked. To establish concentration of $Y_w$, first work in a finite box with a finite time mesh. For each $x\in A_w$, define an adaptive reader that inspects the mark bit at $x$ and, if $x$ is marked, follows the mesh permutation step by step until either encountering the next marked site or completing $j$ steps, accepting if that first subsequent mark lands in $B_w$ via $D_w$. Because distinct marked starting sites follow disjoint orbit strings between consecutive marks, each routing gate in the finite mesh has at most two possible users, so at most two readers inspect its bit; likewise, each mark bit is inspected by its own starting reader and by at most one arriving reader. Thus the finite multiplicity-two inequality of Theorem~\ref{thm:readers} applies to the mesh approximation of $Y_w$. Passing first to the continuous-time clock limit and then to increasing boxes by bounded convergence transfers the exponential moment and lower-tail concentration bounds to $Y_w$ under the infinite-volume joint law. By conditional Jensen's inequality (averaging out the independent marks), the mark-averaged functional $M_w(\omega)=\mathbb E_{\rm mark}[Y_w\mid\omega]$ is also concentrated under $\mathbb P_s$.

Whenever $\pi_s(\omega)$ is injective (which holds almost surely by Proposition~\ref{prop:construction}), any connecting orbit segment of length $r'+1\le j$ from $x$ to $y$ has $r'+2$ pairwise distinct sites, so the probability under the mark field that $x$ and $y$ are marked while the $r'$ intermediate sites are unmarked is $t^{-2}(1-t^{-1})^{r'}\in[t^{-2}(1-t^{-1})^j,t^{-2}]$. Summing over all $N_w(\omega)$ connected pairs gives
\[
 t^{-2}(1-t^{-1})^j N_w(\omega)\le M_w(\omega)\le t^{-2}N_w(\omega).
\]
Because $t\ge 2$, we have $-\log(1-t^{-1})=\log(1+\frac{1}{t-1})\le \frac{1}{t-1}\le\frac{2}{t}$, whence $(1-t^{-1})^j\ge e^{-2j/t}\ge e^{-2B}$. Taking expectations and using $|A_w||B_w|\ge (K_m t)^2$ yields
\[
 \mathbb E_s[M_w]\ge t^{-2}e^{-2B}\mathbb E_s[N_w]
 \ge t^{-2}e^{-2B}(K_m t)^2\frac{a}{K_m}=ae^{-2B}K_m=Z.
\]
Hence, by the lower concentration bound of Theorem~\ref{thm:readers},
\[
 \mathbb P_s\bigl(t^{-2}N_w\le Z/4\bigr)\le \mathbb P_s\bigl(M_w\le Z/4\bigr)\le e^{-Z/64}.
\]

On the complementary event $\{N_w>Zt^2/4\}$ with $\pi_s$ injective, let $E$ be any finite set of at most $t$ sites. Because $\pi_s$ is bijective, each site $u\in E$ can appear as the start $x$ of at most $j$ connected pairs (one for each length $1\le r'+1\le j$) and as the target $y$ of at most $j$ connected pairs. Removing $E$ from both $A_w$ and $B_w$ therefore destroys at most $2|E|j\le 2t(Bt)=2Bt^2$ pairs. Since $Z\ge 16B$, we have $2Bt^2\le Zt^2/8$, leaving strictly more than $Zt^2/4-Zt^2/8=Zt^2/8$ ordered connections in $(A_w\setminus E)\times(B_w\setminus E)$. Taking a union bound over all $|\mathcal P|\le 196\,2^{2(i-m)}$ placements finishes the proof.
\end{proof}

For a choice $v$ consisting of a signed axis direction and a baseline level $\lambda\in\{0,n\}$, define the directional strip $D_v(n)$ to be the portion of $Q_{3n}$ strictly between the longitudinal levels $\lambda$ and $\lambda+n$, and let $L_v(n,l)$ count departures from the baseline in $Q_{2n}$ that reach signed coordinate $\lambda+n$ within $l$ charges while remaining above the baseline inside $Q_{2n+1}$. Write $\mathsf{Pop}(m,r,j,t,Z)$ for the event that every placement in $\mathcal P(m,r)$ has more than $Zt^2/8$ ordered connections by time $j$ between its two radius-$m$ squares even after deleting any set of at most $t$ sites from both endpoint sets. Call a triple $(p,x,y)$ \emph{eligible} for $D_v(n)$ (with parameters $m,k,l,j$, writing $O_{(p,x,y)}$ for the corresponding event) if $x,y\in D_v(n)$ are distinct and there exist a placement $w=(u,d)$ and two valid trails in $D_v(n)$ with the same time-zero cuts $\{x,y\}$ such that: (i) the crossing trail $L$ starts at the non-time-zero port $p$, terminates outside $D_v(n)$, accumulates at most $l$ charges, and in the local frame of $w$ contains a walk inside $Q_{11000m+1}$ joining local first coordinates at most $m$ and at least $11000m$; (ii) the transverse trail $R$ runs from $\bar x$ to $\bar y$ in at most $j$ charges, stays inside the Manhattan $m$-padding of the placed rectangle $D_w$, and has $x,y$ lying in the respective placed radius-$m$ first and second endpoint squares of $w$; and (iii) every site $z$ in the double $m$-padding of $D_w$ lies in $D_v(n)$ and satisfies $\operatorname{coord}_{d'}(z)\ge\operatorname{coord}_{d'}(p')+2k$ for every possible uncut inlet $p'$ of $D_v(n)$ (for some signed direction $d'$ that may depend on $p'$ and $z$).

\Needspace{6\baselineskip}
\begin{lemma}[Options per crossing]\label{lem:offers}
Let $m,r\ge1$, $n=2^{20}mr$, $64k\le n$, $l\le t$, $t>0$. Assume regular layers and radius-$h$ trapping throughout $D_v(n)$ in each used layer, $Mh\le m$, and $\mathsf{Pop}(m,2^{20}r,j,t,Z)$. Then there is a finite set of distinct eligible triples $(p,x,y)$ of size at least
$r(Zt^2/8)L_v(n,l)$.
\end{lemma}
\begin{proof}
Each entrance counted by $L_v(n,l)$ enters the directional strip $D_v(n)$ at a distinct non-time-zero landing port $p$, traverses $D_v(n)$ from longitudinal level $\lambda$ to $\lambda+n$ while remaining inside $Q_{2n+1}$, and accumulates at most $l$ time-zero charges along its trail $L_p$. Choose $r$ buffered longitudinal stations at signed coordinates
\[
 \lambda+\lfloor n/4\rfloor+65536ma,\qquad 0\le a<r.
\]
Since $n=2^{20}mr$, all $r$ stations lie in the half-open interval $[\lambda+n/4,\lambda+5n/16)$. Along the spatial walk of $L_p$, at each station index $0\le a<r$ select a visited site at that station level, snap it to an anchor index $u\in Q_{3\cdot 2^{20}r}$ on the coarse $m$-grid (leaving an offset inside $Q_m$), and use the subsequent departure of $L_p$ from the square of radius $11000m$ around $mu$ to orient a placement $w_a=(u,d)\in\mathcal P(m,2^{20}r)$ so that in the local frame of $w_a$, $L_p$ contains a walk inside $Q_{11000m+1}$ joining local first coordinates at most $m$ and at least $11000m$. Every site in the double $m$-padding of $w_a$ lies within Manhattan distance $30002m$ of the chosen station site. Because $2\cdot 30002=60004<65536$, different stations yield pairwise disjoint endpoint sets. Moreover, because every station site lies in $Q_{2n+1}$ with signed coordinate in $[\lambda+n/4,\lambda+5n/16)$ and $64k\le n$, the station margins place a ball of radius $4k+1$ about every site of the double $m$-padding strictly inside $D_v(n)$, guaranteeing for every site $z$ in the double $m$-padding and every uncut inlet $p'$ of $D_v(n)$ a signed coordinate increment $\operatorname{coord}_{d'}(z)\ge\operatorname{coord}_{d'}(p')+2k$.

Now fix one such crossing port $p$ and one station index $a\in\{0,\dots,r-1\}$ with placement $w_a$. Let $E_p$ be the set of time-zero sites visited along the trail $L_p$; then $|E_p|\le l\le t$. By the hypothesis $\mathsf{Pop}(m,2^{20}r,j,t,Z)$, after deleting $E_p$ from both endpoint squares of $w_a$, strictly more than $Zt^2/8$ ordered pairs $(x,y)$ remain connected in at most $j$ periods inside the domain $D_{w_a}$. On a regular sample where every used layer satisfies radius-$h$ trapping throughout $D_v(n)$, each period consists of $M$ layers and therefore moves a site by at most $Mh\le m$ in Manhattan distance; consequently, by Lemma~\ref{lem:flux} and Lemma~\ref{lem:trap}, every period-level connection inside $D_{w_a}$ lifts to a valid hop trail from $\bar x$ to $\bar y$ with at most $j$ time-zero charges lying entirely inside the $m$-padding of $D_{w_a}$ (hence inside $D_v(n)$). Moreover, because $x,y\notin E_p$, placing time-zero cuts at $\{x,y\}$ does not interrupt the original trail $L_p$. Thus every surviving pair $(x,y)$ yields an eligible triple $(p,x,y)$.

Finally, for fixed $p$, the first endpoint squares of the placements $w_a$ at distinct stations $0\le a<r$ are pairwise disjoint, so summing over $a=0,\dots,r-1$ produces at least $r(Zt^2/8)$ distinct pairs $(x,y)$ for each counted crossing $p$. Distinct crossings have distinct landing ports $p$, hence disjoint first coordinates in $(p,x,y)$. Taking the union over all $L_v(n,l)$ crossings produces a finite set of distinct eligible triples of cardinality at least $r(Zt^2/8)L_v(n,l)$.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Two registries after the exchange}\label{sub:bridge-2}

In a finite domain $D$, call an inlet-site pair $(p,y)$ registered at parameters $(n,l,j)$ if $p$ reaches a signed coordinate increment of at least $2n$ in $D$ within $l$ charges and reaches the time-zero point $\bar y$ in $D$ within $j$ charges. For a triple $e=(p,x,y)$, let $B_e(n,l,j)$ denote the event that $(p,y)$ is registered forward in $D$ and $(q,x)$ is registered in $D$ on the time-reversed sample for some inlet $q$.

\begin{lemma}[Counting forward and backward visits]\label{lem:bill}
For $n\ge1$, $D\subset Q_{hn}$, $l,j\ge0$ integral and $A=g_h n f(n,l)$,
\[
 \sum_e\mathbb P_s(B_e(n,l,j))\le(j+1)^2 A(A+16).
\]
\end{lemma}
\begin{proof}
Fix a sample $\omega$ and a starting point $p$. By deterministic uniqueness of the trace legs between time-zero points (induction on the charge count $m\in\{0,\dots,j\}$), for each $m\le j$ there is at most one site $y\in D$ such that a track inside $D$ connects $p$ to $\bar y$ with exactly $m$ charges. Hence the set of time-zero sites visited from $p$ within $j$ charges has cardinality at most $j+1$.

Let $F(\omega)$ be the fast far-count of inlets in $D$ attaining a signed increment $2n$ within at most $l$ charges, and let $\mathcal R(\omega)$ be the forward registry of pairs $(p,y)$ with $p$ counted by $F(\omega)$ and $\bar y$ reached from $p$ in $D$ within $j$ charges. Summing the preceding bound over the $F(\omega)$ inlets gives $|\mathcal R(\omega)|\le (j+1)F(\omega)$. Applying the same bound to the time-reversed sample $\zeta=\mathcal R_{\rm rev}(\omega)$ gives $|\mathcal R(\zeta)|\le (j+1)F(\zeta)$.

For any triple $e=(p,x,y)$ such that $\omega\in B_e(n,l,j)$, we have $(p,y)\in\mathcal R(\omega)$ and $(q,x)\in\mathcal R(\zeta)$ for some $q$, so $e$ belongs to the image of $\mathcal R(\omega)\times\mathcal R(\zeta)$ under $((p,y),(q,x))\mapsto(p,x,y)$. Therefore the number of triples $e$ with $\omega\in B_e(n,l,j)$ is at most
\[
 |\mathcal R(\omega)|\,|\mathcal R(\zeta)|\le (j+1)^2 F(\omega)F(\zeta).
\]
Integrating over $\mathbb P_s$ and applying Tonelli's theorem gives
\[
 \sum_e\mathbb P_s(B_e(n,l,j))\le (j+1)^2\mathbb E_s\bigl[F(\omega)F(\zeta)\bigr].
\]
Time reversal preserves $\mathbb P_s$ by the reversal construction in Lemma~\ref{lem:walls}, so $F(\zeta)$ has the same law as $F(\omega)$, and Cauchy--Schwarz gives $\mathbb E_s[F(\omega)F(\zeta)]\le \mathbb E_s[F^2]$. Because $F$ is a concentrated passage count (Proposition~\ref{prop:passages}), we have $\mathbb E_s[F^2]\le (\mathbb E_s F)^2+16\,\mathbb E_s F$. Finally, since $D\subset Q_{hn}$, applying the grid-crossing injection of Lemma~\ref{lem:walls} to the far-count paths (observing that each extracted width-$n$ suffix uses at most the original $l$ charges) yields $\mathbb E_s F\le g_h n f(n,l)=A$, and substituting this bound yields $(j+1)^2 A(A+16)$.
\end{proof}

For an eligible triple $e=(p,x,y)$ in $D$ with placement width $m$, depth $n$, and charge caps $l,j$, let $O_e^\alpha$ denote the corresponding eligible-triple event restricted to the simultaneous pace event of constant $\alpha$ and allowance $l$ on $D$.

\Needspace{6\baselineskip}
\begin{proposition}[Time cost of the repaired exchange]\label{prop:fastpay}
Take a four-port rate family at parameter $a_0$ with lattice in $D$, $56k\le m$, $m,l>0$, $i\le l$, $\alpha\ge1$ and integer $R\ge8\alpha$. Put $T=(R+100(4w+17)^2)(28k+1)^2+1$. For each $j,n,x,y$,
\[
 \sum_p \nu^{[100i]}(O^\alpha_{(p,x,y)})
 \le e^{a_0^{53}}\sum_p\mathbb P_s(B_{(p,x,y)}(n,Tl,T(j+l))).
\]
\end{proposition}
\begin{proof}
Fix $j,n,x,y$ and a survey $\sigma$ in the four-port rate family at $a_0$ with cuts $\{x,y\}$ (at most two cuts per room), and let $\mu_\sigma$ be its weighted survey measure. Because $56k\le m$, every room has diameter at most $m$. On the eligible-triple event $O^\alpha_{(p,x,y)}$ with pace constant $\alpha$ and allowance $l$ (with $R\ge 8\alpha$ and $l\ge 1$), order the transverse route $Q$ (from $\bar x$ to $\bar y$, at most $j$ charges) first and the strip-crossing route $P$ (from $p$ across $D$, at most $l$ charges) second. By the pace bound with allowance $l$ applied to both routes, $|P|\le\alpha(2l+2)\le Rl$ and $|Q|\le\alpha(j+l+2)$, so $|P|+|Q|\le\alpha(j+3l+4)\le R(j+l)$. Moreover, because $Q$ stays inside the $m$-padding of the placement $w$ and $56k\le m$, every room visited by $Q$ lies inside the double $m$-padding of $w$ and is therefore deep (every site $z$ in it satisfies $\operatorname{coord}_{d'}(z)\ge\operatorname{coord}_{d'}(p')+2n$ for every uncut inlet $p'$ of $D$). In the local frame of $w$, after thinning $Q$, its connected surviving rooms join local heights at most $-11999m$ and at least $11999m$ inside the horizontal band $1300m<X<9700m$, so planar crossing forces them to meet the specified walk of $P$ inside $Q_{11000m+1}$ (producing room contact between $Q$ and $P$). Put $V=(28k+1)^2$ for the maximum number of sites in any room of the $k$-lattice, and let $N_{\rm tie}$ denote the null event of simultaneous clock ties in $D$.

\emph{Visible exchange.} Suppose $Q$ and $P$ admit a retained visible pivot under the reveal mask. After exchanging continuations at that visible pivot room (which belongs to $Q$ and is therefore deep), both the forward route from $p$ to the pivot room and the time-reversed route from the former exit of $P$ to the pivot room traverse only portions of the original crossing route $P$, so each such portion has at most $|P|\le Rl$ room letters. The two complete exchanged routes (forward from $p$ to $\bar y$, and backward from the former exit to $\bar x$) each have length at most $|P|+|Q|\le R(j+l)$ room letters. Since a completed trail visits each time-zero site at most once before its terminal stop and each room holds at most $V$ sites, a segment of $L_{\rm let}$ room letters incurs at most $L_{\rm let}V+1$ time-zero charges (including the endpoint charge). Thus, outside $N_{\rm tie}$ (where time reversal is exact), both exterior inlets reach a deep witness within $(RV+1)l\le Tl$ charges and reach their registered endpoints $\bar y$ and $\bar x$ within $(R(j+l))V+1\le T(j+l)$ charges, landing in $B_{(p,x,y)}(n,Tl,T(j+l))$. Including the null tie set $N_{\rm tie}$ in the measurable output target before applying Proposition~\ref{prop:visible} and then discarding $\mu_\sigma(N_{\rm tie})=0$ bounds the visible part of $\sum_p \mu_\sigma(O^\alpha_{(p,x,y)}\cap\{\text{cap }100i\})$ by $C_{\rm ord}\sum_p \mu_\sigma(B_{(p,x,y)}(n,Tl,T(j+l)))$.

\emph{Repaired exchange.} Suppose instead that no retained visible pivot exists, while the configuration lies within the survey energy cap $100i$. Thin the transverse route $Q$ first; as noted above, planar crossing persists for its surviving connected rooms (all deep in the double $m$-padding) against the specified walk of $P$. Choose a surviving hidden contact with repair region $U$ (containing at most $100(4w+17)^2 i$ rooms by Lemma~\ref{lem:region}), and prescribe both exchanged connections through the selected first transverse entrance room into $U$ (which is deep). In the repaired configuration, the retained exterior pieces are sublists of the original words, so the two portions from the exterior inlets to this deep witness use only rooms of $P$ and $U$, while the two complete routes to $\bar y$ and $\bar x$ use only rooms of $P$, $Q$, and $U$. Because a completed trail has no repeated time-zero state, outside $N_{\rm tie}$ their time-zero charge counts are bounded respectively by
\[
 (Rl+|U|)V+1 \le Tl,\qquad (R(j+l)+|U|)V+1 \le T(j+l),
\]
using $|U|\le 100(4w+17)^2 i$ and $i\le l$. Applying the hidden-repair comparison of Section~\ref{sec:repair} to the output target $B_{(p,x,y)}(n,Tl,T(j+l))\cup N_{\rm tie}$ and discarding $\mu_\sigma(N_{\rm tie})=0$ bounds the blocked part on survey $\sigma$ by $e^{-b}\sum_p \mu_\sigma(B_{(p,x,y)}(n,Tl,T(j+l)))$.

Adding the visible and repaired bounds gives switching factor $C_{\rm ord}+e^{-b}\le e^{a_0^{53}}$ on each survey $\sigma$. Summing over all surveys (where the capped survey measures sum to $\nu^{[100i]}$ on the left and the uncapped survey measures sum to $\mathbb P_s$ on the right) yields the stated inequality.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  scale=0.92,
  every node/.style={font=\footnotesize},
  dombox/.style={draw=black, semithick, fill=navy!3},
  buf/.style={draw=slate!50, densely dashed, fill=navy!5},
  place/.style={draw=navy, thick, fill=navy!12},
  track/.style={draw=navy, very thick},
  trans/.style={draw=black, thick, densely dashed}
]
\begin{scope}[xshift=0cm]
  \draw[dombox] (0,0) rectangle (6.2,3.5);
  \draw[buf] (1.28,0.22) rectangle (4.55,3.28);
  \node[slate, anchor=south east, inner sep=1pt] at (6.20,3.58) {domain $D_v(2^i)$};
  \node[slate, anchor=north, fill=navy!5, inner sep=0.8pt] at (2.92,3.24) {\scriptsize $r$ buffered stations};
  \draw[very thick, black] (0,0) -- (0,3.5);
  \draw[very thick, black] (6.2,0) -- (6.2,3.5);
  \foreach \x in {1.44, 2.52, 3.60} {
    \draw[slate!55, densely dotted] (\x,0.22) -- (\x,3.28);
  }
  \fill[slate] (1.44,1.76) circle (1.3pt);
  \draw[place] (1.68,0.92) rectangle (2.24,2.32);
  \draw[trans, ->] (1.82,1.10) .. controls (1.96,1.62) .. (2.10,2.14);
  \fill[black] (1.82,1.10) circle (1.3pt);
  \node[anchor=north, fill=navy!5, inner sep=0.8pt] at (1.82,0.82) {\scriptsize $x$};
  \fill[black] (2.10,2.14) circle (1.3pt);
  \node[anchor=south, fill=navy!5, inner sep=0.8pt] at (2.10,2.40) {\scriptsize $y$};
  \draw[navy!80, line width=0.55pt] (2.02,2.06) rectangle (2.18,2.22);
  \draw[->, slate, line width=0.45pt] (1.02,2.56) -- (2.00,2.18);
  \node[slate, fill=navy!3, inner sep=1pt, align=center] at (0.68,2.70) {\scriptsize scale $2^m$};

  \fill[slate] (2.52,1.46) circle (1.3pt);
  \draw[place] (2.76,0.58) rectangle (3.32,2.02);
  \draw[trans, ->] (2.90,0.76) .. controls (3.04,1.30) .. (3.18,1.84);

  \fill[slate] (3.60,1.76) circle (1.3pt);
  \draw[place] (3.84,1.10) rectangle (4.40,2.56);
  \draw[trans, ->] (3.98,1.28) .. controls (4.12,1.82) .. (4.26,2.36);

  \draw[track, ->] (-0.25,1.65) -- (0,1.65)
    .. controls (0.70,1.64) and (1.10,1.78) .. (1.44,1.76)
    .. controls (1.72,1.74) and (1.88,1.72) .. (2.02,1.68)
    .. controls (2.28,1.60) and (2.40,1.50) .. (2.52,1.46)
    .. controls (2.78,1.38) and (2.98,1.34) .. (3.14,1.44)
    .. controls (3.38,1.60) and (3.50,1.72) .. (3.60,1.76)
    .. controls (3.90,1.88) and (4.18,1.90) .. (4.40,1.84)
    .. controls (5.00,1.72) and (5.55,1.98) .. (6.45,1.94);
  \node[navy, anchor=north east, align=right, fill=navy!3, inner sep=0.8pt] at (6.08,1.50)
    {\scriptsize $p$\\[-2pt]\scriptsize ($\le l$ charges)};

  \draw[<->, slate] (0,-0.32) -- (6.2,-0.32) node[midway, below] {\scriptsize width $2^i = 2^{20} r\cdot 2^m$ (buffered stations)};
\end{scope}

\begin{scope}[xshift=7.3cm, yshift=0.10cm]
  \draw[thick, ->] (0,2.95) -- (5.1,2.95) node[right] {\scriptsize scale};
  \fill[navy] (1.05,2.95) circle (2pt) node[above=3pt] {$m$ {\scriptsize($G_{6,v}$)}};
  \fill[black] (3.05,2.95) circle (2pt) node[above=3pt] {$i-36$};
  \fill[black] (4.55,2.95) circle (2pt) node[above=3pt] {$i$};
  \draw[navy, thick, ->] (4.55,2.70) .. controls (4.00,2.22) and (3.60,2.22) .. (3.05,2.70);
  \node[navy] at (3.80,1.98) {\scriptsize $F_i(l) \to F_{i-36}(Tl)$};
  \node[slate, align=center] at (2.55,1.25) {\scriptsize flux gain $h_{2^{i-36}}/h_{2^m}$\\[-1pt]
    \scriptsize $+ CR_i(e^{i-m-cK_m}+e^{-16i})$};
  \draw[thick, ->] (0,0.05) -- (5.1,0.05) node[right] {\scriptsize $l$};
  \draw[fill=navy!15, draw=navy] (1.15,-0.08) rectangle (3.75,0.18);
  \node[below=3pt] at (1.15,0.05) {\scriptsize $2^{i/2}$};
  \node[below=3pt] at (3.75,0.05) {\scriptsize $t_m$};
  \node[navy, above=3pt] at (2.45,0.18) {\scriptsize active range};
\end{scope}
\end{tikzpicture}
\caption{The fast-crossing bridge of Theorem~\ref{thm:bridge}. Left: on the good event (under the population, regularity, trapping, and pace assumptions), each fast crossing $p$ of the directional strip $D_v(2^i)$ (at most $l$ charges) passes $r=2^{i-m-20}$ buffered stations in $[\lambda+n/4,\lambda+5n/16)$ (dotted lines) and crosses downstream populated placements of scale $2^m$ (endpoint-square radius $2^m$), each supplying more than $Zt^2/8$ short transverse connections whose endpoints $(x,y)$ avoid the time-zero visit set of $p$. Exchanging $p$ with $(x,y)$ registers both exterior inlets so that each attains a signed coordinate increment of at least $2\cdot 2^{i-36}$ within $Tl$ charges and reaches its registered endpoint within $T(j+l)$ charges. Right: scale contraction from $i$ to $i-36$ using an auxiliary good scale $m\in[i/2,i-36]$ for $2^{i/2}\le l\le t_m$.}
\label{fig:fastbridge}
\end{figure}

\Needspace{9\baselineskip}
\subsection{The recursive bound}\label{sub:bridge-3}

\begin{theorem}[Fast crossings at a smaller width]\label{thm:bridge}
Let $\theta(s)>0$, $R_i=\max(1,K_0,\ldots,K_i)$, $t_i=2^{2i}/R_i$. There are $v$, an integer $T\ge1$, $C\ge1$ and $c>0$ with $\mathsf{Fold}(6,v)$ such that eventually for every $m,l\in\mathbb N$ with
$i\le2m$, $m+36\le i$, $G_{6,v}(m)$ and $2^i\le l^2$, $l\le t_m$,
\[
 F_i(l)\le C\,\frac{h_{2^{i-36}}}{h_{2^m}}F_{i-36}(Tl)
       +CR_i\bigl(e^{i-m-cK_m}+e^{-16i}\bigr).
\]
\end{theorem}
\begin{proof}
Let $v\in\mathbb N$ and $a,B>0$ be provided by Proposition~\ref{prop:internal} (which also gives $\mathsf{Fold}(6,v)$), and set $\rho=ae^{-2B}>0$. Let $N\ge 1$ be the simultaneous pace constant of Lemma~\ref{lem:pace}, set $R=\lceil 8N\rceil\ge 8N$, and fix a four-port rate family at parameter $a_0$ (Proposition~\ref{prop:rates}) with room parameter $k=a_0^{48}$, gauge $g$, cost factor $K=e^{a_0^{53}}$, and time factor $T=(R+100(4w+17)^2)(28k+1)^2+1\ge 1$ as in Proposition~\ref{prop:fastpay}. Set
\[
\begin{aligned}
 G&=g_{3\cdot 2^{36}},\qquad J=2K\bigl(T(B+1)+1\bigr)^2 G(G+16),\\
 c&=\frac{\rho}{128},\qquad C=8\max\bigl(1,\,8J/\rho,\,13(2+49(N+M)+14)\bigr),
\end{aligned}
\]
where $M$ is the number of time layers.

\emph{Step 1: Dominating $\mathbb P_s$ by the retained survey measure.} Take $i$ sufficiently large that $i\ge\max(324k+7,b)$, $K_{i-36}\ge 1$, $64i\le 2^{i/2}$ (so $2^i\le l^2$ implies $l\ge 64i\ge i\ge 1$), $M(128i)\le 2^{i/2}\le 2^m$ (using $i\le 2m$), $56k\le 2^m$, and every $m\ge i/2$ lies in the eventual range of Proposition~\ref{prop:internal} with $\eta_m\ge t_m\ge 2$ and $\rho K_m\ge 16B$. For each of the eight directional strips $D=D_v(2^i)\subset Q_{3\cdot 2^i}$, construct a $k$-lattice in $D$ and let $\nu=\nu^{[100i]}\le\mathbb P_s$ be its retained survey measure. By Lemma~\ref{lem:grant} (with $h=3$), $\nu(\Omega)\ge 1-e^{-64i}$. Applying a Hahn decomposition to the signed measure $\mathbb P_s-2\nu$ gives a measurable set $S$ such that $\mathbb P_s(A)\le 2\nu(A)$ for every $A\subset S$ and $2\nu(S^c)\le\mathbb P_s(S^c)$, whence
\[
 \mathbb P_s(S^c)\le 2\bigl(\mathbb P_s(S^c)-\nu(S^c)\bigr)
 \le 2\bigl(1-\nu(\Omega)\bigr)\le 2e^{-64i}\le e^{-32i}.
\]
Interpreting the measures of the eligible-triple sets $S\cap O^N_{(p,x,y)}$ as upper measures, summing Proposition~\ref{prop:fastpay} over all $(x,y)$ and applying Lemma~\ref{lem:bill} at depth $n'=2^{i-36}$ (noting $D\subset Q_{3\cdot 2^{36}n'}$) gives, for $j=\lfloor B\eta_m\rfloor$,
\[
 \sum_{p,x,y}\mathbb P_s^*\bigl(S\cap O^N_{(p,x,y)}\bigr)
 \le 2K\sum_{p,x,y}\mathbb P_s\bigl(B_{(p,x,y)}(n',Tl,T(j+l))\bigr)
 \le 2K\bigl(T(j+l)+1\bigr)^2 A'(A'+16),
\]
where $A'=G\,F_{i-36}(Tl)$.

\emph{Step 2: Applying the option count on each directional strip.} Fix a directional choice $v$ and let $t=\eta_m\ge t_m\ge l$, $Z=\rho K_m$, and $r=2^{i-m-20}\ge 1$ (since $m+36\le i$), so $2^i=2^{20}2^m r$ and $64\cdot 2^{i-36}\le 2^i$. Let $U$ be the bad set where any of the following fails: (a) $\omega\in S$ (mass at most $e^{-32i}$), (b) simultaneous pace over $D$ with constant $N$ and allowance $l\ge 64i$, (c) radius-$128i$ trapping in every used layer throughout $D$ (Lemma~\ref{lem:trap}), (d) the populated-placement event $\mathsf{Pop}(2^m,2^{i-m},j,t,Z)$ of Lemma~\ref{lem:supply} (complement mass at most $196\,2^{2(i-m)}e^{-Z/64}$), or (e) layer regularity (null). Collecting the tail bounds yields
\[
 \mathbb P_s^*(U)\le \Delta^2,\qquad
 \Delta=\bigl(2+49(N+M)+14\bigr)e^{-16i}+14\,e^{i-m-cK_m}
\]
(using $2^{i-m}\le e^{i-m}$, $Z/128=cK_m$, and $\sqrt{196}=14$). Replace $U$ and each eligible-triple set $S\cap O^N_{(p,x,y)}$ by measurable supersets $\widetilde U$ and $\widetilde O_{(p,x,y)}$ of the same measure before integrating. Outside $\widetilde U$, Lemma~\ref{lem:offers} still provides at least $r(Zt^2/8)L_v(2^i,l)$ distinct triples $(p,x,y)$ belonging to $S\cap O^N_{(p,x,y)}\subset\widetilde O_{(p,x,y)}$, so $r(Zt^2/8)L_v(2^i,l)\mathbf 1_{\widetilde U^c}\le\sum_{p,x,y}\mathbf 1_{\widetilde O_{(p,x,y)}}$. Integrating via Tonelli's theorem, splitting $\mathbb E_s[L_v(2^i,l)]$ into $\widetilde U^c$ and $\widetilde U$, and applying Cauchy--Schwarz with the second-moment bound $\mathbb E_s[L_v(2^i,l)^2]\le (5K_i+8)^2$ (from Proposition~\ref{prop:passages} and the fact that each lane has at most $4\cdot 2^i+1$ starting positions, giving $\mathbb E_s[L_v(2^i,l)]\le 5K_i$) yields
\[
 \mathbb E_s\bigl[L_v(2^i,l)\bigr]
 \le \frac{2K\bigl(T(j+l)+1\bigr)^2 A'(A'+16)}{r(Zt^2/8)}
    +(5K_i+8)\Delta .
\]

\emph{Step 3: Simplifying the ratio and summing over the eight lanes.} Because $j\le Bt$, $l\le t$, and $t\ge 1$, we have $T(j+l)+1\le (T(B+1)+1)t$. Moreover $F_{i-36}(Tl)\le K_{i-36}$ (Lemma~\ref{lem:flux}) and $K_{i-36}\ge 1$, so $A'+16\le (G+16)K_{i-36}$, giving
\[
 2K\bigl(T(j+l)+1\bigr)^2 A'(A'+16)\le Jt^2 K_{i-36}F_{i-36}(Tl).
\]
Canceling $t^2$ and using $r\cdot K_m=2^{i-m-20}\cdot 2^m h_{2^m}=2^{i-20}h_{2^m}$ alongside $K_{i-36}=2^{i-36}h_{2^{i-36}}\le 2^{i-20}h_{2^{i-36}}$, the main ratio simplifies to
\[
 \frac{8J}{\rho}\,\frac{K_{i-36}}{rK_m}\,F_{i-36}(Tl)
 \le \frac{8J}{\rho}\,\frac{h_{2^{i-36}}}{h_{2^m}}\,F_{i-36}(Tl).
\]
For the error term, $5K_i+8\le 13R_i$, so $(5K_i+8)\Delta\le 13(2+49(N+M)+14)R_i(e^{i-m-cK_m}+e^{-16i})$. By the definition of $C$, each of the eight lane means $\mathbb E_s[L_v(2^i,l)]$ is bounded by one eighth of the displayed right-hand side of the theorem (see Figure~\ref{fig:fastbridge}).

Finally, to prove $F_i(l)\le\sum_v\mathbb E_s[L_v(2^i,l)]$ for $n=2^i$, consider all eastward fast width-$n$ departures from the central apron $\{0\}\times[-n,n]$ (whose expected count is $(2n+1)f(n,l)\ge n f(n,l)=F_i(l)$ by Lemma~\ref{lem:flux}). Stop each such trace upon first exiting the rectangle $\{0<x_1<n\}\cap Q_{2n}$. If it exits through the right wall $x_1=n$, it supplies an eastward lane crossing with baseline $\lambda=0$ counted in $L_{(+e_1,0)}(n,l)$. If instead it exits through a horizontal side wall at $x_2=\pm(2n+1)$, take the predecessor of that first exterior point (which lies at $x_2=\pm 2n$) and take the last departure of the stopped trace across signed vertical level $\pm n$ before reaching that predecessor; this supplies a lane crossing with baseline $\lambda=n$ within the original charge allowance $l$. By backward uniqueness of traces inside the stopped rectangle, the extracted lane crossing uniquely recovers the original departure on the apron. Summing expectations over all eight choices $v$ (accounting for all four signed axes and both baselines $\lambda\in\{0,n\}$) yields $F_i(l)\le\sum_v\mathbb E_s[L_v(2^i,l)]$, and summing the eight individual bounds completes the proof.
\end{proof}

\Needspace{9\baselineskip}
\section{Rapid crossings and stopped displacement}\label{sec:speed}

We now complete Branch~2 of the proof. Combining the two-scale fast-crossing
bridge of Theorem~\ref{thm:bridge} with the summable resistance series
$\mathsf R$ from Section~\ref{sec:closing} and the fourteen-step flux loss of
Lemma~\ref{lem:fold}, we iterate down the dyadic scales to obtain a
fourth-power bound on fast crossings (Proposition~\ref{prop:rapid}). Combining
an escape-count injection (Lemma~\ref{lem:escape}) with this rapid-crossing
estimate and an order-$15$ moment bound produces a fifth-power tail for orbit
displacement and the fourth-moment estimate (Lemma~\ref{lem:fourth}), while a
separate pair-counting argument charges slow strip crossings against stopped
second moments (Lemma~\ref{lem:pairs}), yielding the common speed bound
$\mathsf S$ of Theorem~\ref{thm:speed}.

\Needspace{9\baselineskip}
\subsection{The auxiliary index}\label{sub:speed-1}

\begin{lemma}[Small ratios and large conductance]\label{lem:choice}
Assume $\theta(s)>0$ and use the fold parameters $(u,v)$. For each $\delta>0$ there exist $L,M$ such that $h_{2^b}/h_{2^a}\le\delta$ whenever $M\le a$ and $a+L\le b$. For every $A>0$ there is $q_0$ such that for every $q\ge q_0$ and every $i\ge4q$ with $K_i\ge R_i e^{-32(q+1)}$ there is $m$ with
\[
 i-2q\le m\le i-q,\qquad G_{u,v}(m),\qquad K_m\ge Aq .
\]
\end{lemma}
\begin{proof}
For the first assertion, let $\mathsf{Fold}(u,v)$ provide lag $d_0\in\mathbb N$ and increment $c_0>0$ such that for all $a\ge N_0$ satisfying $G_{u,v}(a)$ we have $d_{a+d_0}\ge d_a+c_0$, where $d_a=-\log h_{2^a}$ is nondecreasing (Lemma~\ref{lem:flux}). Put $n=u+v+1$ and $b_0=4n+d_0$. For any $a\ge N_0$, we claim that
\[
 d_{a+b_0}-d_a\ge \min(c_0,1).
\]
Indeed, if $d_{a+4n}-d_a>10^5 n$, then monotonicity gives $d_{a+b_0}-d_a\ge 10^5 n\ge 1\ge\min(c_0,1)$. Otherwise $d_{a+4n}-d_a\le 10^5 n$, so Lemma~\ref{lem:good} supplies $k\in\{0,\dots,4n\}$ with $G_{u,v}(a+k)$, and then $d_{a+b_0}\ge d_{a+k+d_0}\ge d_{a+k}+c_0\ge d_a+\min(c_0,1)$. Choosing an integer $r>\max(0,-\log\delta)/\min(c_0,1)$ and setting $L=rb_0$ and $M=N_0$, iterating the block step $r$ times gives $d_{a+L}-d_a\ge r\min(c_0,1)\ge -\log\delta$ for all $a\ge M$. For any $b\ge a+L$, monotonicity yields $d_b-d_a\ge -\log\delta$, that is, $h_{2^b}/h_{2^a}\le\delta$.

For the second assertion, fix $A>0$. By Theorem~\ref{thm:resistance}, $\sum_{m=0}^\infty K_m^{-1}<\infty$, so there exists $M_1$ such that $\sum_{m=a}^\infty K_m^{-1}<1/(2A)$ whenever $a\ge M_1$. Set $q_0=M_1+u+v+1$, and let $q\ge q_0$ and $i\ge 4q$ satisfy $K_i\ge R_i e^{-32(q+1)}$. Using $K_{i-3q}\le R_{i-3q}\le R_i$ and taking logarithms, we get
\[
 d_i-d_{i-3q}=3q\log 2+\log\frac{K_{i-3q}}{K_i}
 \le 3q\log 2+32(q+1)\le 10^5 q .
\]
Set $a=i-2q$. Then $(i-3q)+u+v<a$ and $a+q+u+v<i$ (since $q>u+v$), so Lemma~\ref{lem:good} implies that the set $S=\{m\in[i-2q,i-q):G_{u,v}(m)\}$ has cardinality $|S|\ge q/2$. Because $a=i-2q\ge 2q\ge M_1$, if every $m\in S$ satisfied $K_m<Aq$, we would have
\[
 \frac{1}{2A}\le \frac{|S|}{Aq}<\sum_{m\in S}\frac{1}{K_m}\le \sum_{m=a}^\infty\frac{1}{K_m}<\frac{1}{2A},
\]
a contradiction. Thus some $m\in S$ (so $i-2q\le m\le i-q$ and $G_{u,v}(m)$) satisfies $K_m\ge Aq$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[Fourth power for fast crossings]\label{prop:rapid}
If $\theta(s)>0$, some $D\ge1$ works eventually for all $l\in\mathbb N$ with $2^i\le l^2$ in
\[
 F_i(l)\le D R_i(l/t_i)^4 .
\]
\end{proposition}
\begin{proof}
Let $v,T\ge 1,C\ge 1,c>0$ be the constants of Theorem~\ref{thm:bridge}, and write $d=36$ for its scale shift. Set $\delta=1/[2C(T4^d)^4]>0$ and $A=66/c>0$. Lemma~\ref{lem:choice} yields integers $L,M$ for $\delta$ and $N=q_0$ for $A$; let $I$ be the eventual threshold of Theorem~\ref{thm:bridge}, and pick an integer $J>\log(4C)+32$. Put
\[
 Q=L+M+N+I+J+d+1,\qquad D=e^{32Q}\ge 1.
\]
Note that for every $j\ge 0$, since $R_j\le R_{j+1}\le 2R_j$ (as $K_{j+1}=2^{j+1}h_{2^{j+1}}\le 2K_j$), the time scale $t_j=2^{2j}/R_j$ satisfies $2t_j\le t_{j+1}\le 4t_j$ and $t_j\le 2^{2j}$.

We prove $F_i(l)\le D R_i(l/t_i)^4$ for all $i\ge 0$ and all $l\in\mathbb N$ with $2^i\le l^2$ by strong induction on $i$. Fix $i,l\in\mathbb N$ with $2^i\le l^2$ (so $l\ge 1$), and write $P=\log(t_i/l)$, noting $(l/t_i)^4=e^{-4P}$ and $P\le\log t_i\le 2i\log 2\le 2i$.

\emph{Case 1: $P\le 8Q$.} Then $D(l/t_i)^4=e^{32Q-4P}\ge 1$, so Lemma~\ref{lem:flux} immediately gives $F_i(l)\le K_i\le R_i\le D R_i(l/t_i)^4$.

\emph{Case 2: $P>8Q$.} Put $q=\lfloor P/8\rfloor$, so $q\ge Q$ and $8q\le P<8(q+1)$. Since $8q\le P\le 2i$, we have $4q\le i$. If $K_i\le R_i e^{-32(q+1)}$, then $e^{-32(q+1)}\le e^{-4P}=(l/t_i)^4$ and $D\ge 1$ directly give $F_i(l)\le K_i\le D R_i(l/t_i)^4$.

Assume therefore that $K_i>R_i e^{-32(q+1)}$. Since $q\ge Q\ge N$ and $i\ge 4q$, Lemma~\ref{lem:choice} produces an index $m$ with $i-2q\le m\le i-q$, $G_{6,v}(m)$, and $K_m\ge Aq=(66/c)q$. Because $i\ge 4q$ we have $i\le 2m$, $m\ge 2q\ge M$, $m+L\le i-q+L\le i-d$, $m+d\le i$, and $i\ge I$. Moreover, $t_{j+1}\le 4t_j$ implies $t_i\le 4^{2q}t_m$, so $\log(t_i/t_m)\le 4q\log 2\le 8q\le P=\log(t_i/l)$, giving $l\le t_m$. Thus Theorem~\ref{thm:bridge} applies to $(i,m,l)$ and yields
\[
 F_i(l)\le C\,\frac{h_{2^{i-d}}}{h_{2^m}}\,F_{i-d}(Tl)+CR_i\bigl(e^{i-m-cK_m}+e^{-16i}\bigr).
\]
For the first term, $2^{i-d}\le 2^i\le l^2\le (Tl)^2$, so the induction hypothesis at $(i-d,Tl)$ applies and gives $F_{i-d}(Tl)\le DR_{i-d}(Tl/t_{i-d})^4$. Using $R_{i-d}\le R_i$, $t_i\le 4^d t_{i-d}$ (so $Tl/t_{i-d}\le T4^d l/t_i$), and $h_{2^{i-d}}/h_{2^m}\le\delta=1/[2C(T4^d)^4]$ (since $m\ge M$ and $m+L\le i-d$), we obtain
\[
 C\,\frac{h_{2^{i-d}}}{h_{2^m}}\,F_{i-d}(Tl)
 \le \tfrac12 D R_i(l/t_i)^4 .
\]
For the second term, $i-m\le 2q$ and $cK_m\ge 66q$ give $i-m-cK_m\le -64q$, while $i\ge 4q$ gives $-16i\le -64q$. Because $q\ge J>\log(4C)+32$ and $P<8(q+1)$, we have $\log(4C)-64q\le -32(q+1)<-4P$, so $4Ce^{-64q}\le e^{-4P}=(l/t_i)^4$ and therefore
\[
 CR_i\bigl(e^{i-m-cK_m}+e^{-16i}\bigr)\le 2CR_i e^{-64q}
 \le \tfrac12 R_i(l/t_i)^4\le \tfrac12 D R_i(l/t_i)^4 .
\]
Adding the two halves closes the induction.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Two deterministic counts}\label{sub:speed-2}

\begin{lemma}[A displacement forces a fast exit]\label{lem:escape}
For $n\ge1$, $l\ge0$ integral,
\[
 (2n+1)^2\mathbb P_s(W_l\ge8n)
 \le(l+1)(4n+1)4f(n,l).
\]
Thus $E_{l,i}=\mathbb P_s(W_l\ge8\cdot2^i)\le40l F_i(l)/2^{2i}$ for $l\ge1$.
\end{lemma}
\begin{proof}
Work on the full-measure event where $\omega$ and all its shifts $\tau_x\omega$ ($x\in Q_n$) have regular layers. Let $A(\omega)=\{x\in Q_n: W_l(\tau_x\omega)\ge 8n\}$. By translation invariance of $\mathbb P_s$ (Lemma~\ref{lem:movement}), $\mathbb E_s|A|=(2n+1)^2\mathbb P_s(W_l\ge 8n)$.

Fix $x\in A(\omega)$. Since $d_1(x,\pi_s^l x)=W_l(\tau_x\omega)\ge 8n$ and $x\in Q_n$, the endpoint $\pi_s^l x$ lies outside $Q_{2n-1}$. Follow the full hop track of length $l$ periods from $\bar x$ to $\overline{\pi_s^l x}$ (Lemma~\ref{lem:flux}) up to its first exit from $Q_{2n-1}$; its exit site $u\notin Q_{2n-1}$ lies in $Q_{2n}$ and has signed coordinate at least $2n$ in some direction $d\in\mathrm{Dir}$. Because $x\in Q_n$, taking the last departure of this prefix across the wall $\mathrm{wall}(d,n,z)$ (with transverse coordinate $z\in[-2n,2n]$) yields an active jump index $k$, an elapsed charge count $r\in\{0,\dots,l\}$ from $\bar x$ to the landing point $\mathrm{landing}(\mathrm{wall}(d,n,z),d,k)$, and a fast width-$n$ crossing of at most $l-r\le l$ charges starting at that landing and reaching coordinate at least $2n$ in direction $d$.

This assigns to each $x\in A(\omega)$ a tuple $(r,d,z,k)$ where $r\in\{0,\dots,l\}$, $d\in\mathrm{Dir}$, $z\in[-2n,2n]$, and $k$ is counted by the fast-crossing count $N_d^{\rm fast}(\mathrm{wall}(d,n,z),n,l)$. On regular layers, starting from the recorded landing determined by $(d,z,k)$ and tracing backwards along the unique inverse hops to the immediately preceding time-zero point and then through $r$ further time-zero intervals uniquely recovers the starting base point $\bar x$ (equivalently, two forward tracks reaching the same landing with the same accumulated charge $r$ share the same source). Hence $x\mapsto (r,d,z,k)$ is injective, giving
\[
 |A(\omega)|\le (l+1)\sum_{d\in\mathrm{Dir}}\sum_{z=-2n}^{2n}
 N_d^{\rm fast}\bigl(\mathrm{wall}(d,n,z),n,l\bigr).
\]
Taking expectations and using $\mathbb E_s N_d^{\rm fast}(y,n,l)=f(n,l)$ (Lemma~\ref{lem:flux}) gives
\[
 (2n+1)^2\mathbb P_s(W_l\ge 8n)\le (l+1)\cdot 4(4n+1)f(n,l).
\]
For $n=2^i$ and $l\ge 1$, applying $(2n+1)^2\ge n^2$, $l+1\le 2l$, and $4n+1\le 5n$ yields $n^2 E_{l,i}\le 2l\cdot 20n f(n,l)=40l F_i(l)$, which is the stated dyadic bound.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[A slower departure pays through pairs]\label{lem:pairs}
For every $i,N\ge0$ and $l\ge1$ integral,
\[
 K_{i+2}\le8F_i(l)+\frac{2^{2(i+2)}}{N+1}
            +\frac4{l^2}\sum_{m=1}^N m_1(m).
\]
\end{lemma}
\begin{proof}
Set $r=2^i\ge 1$. For a site $x$, define the nonnegative cost functional
\[
 b_{r,l,N}(\omega)=\frac{1}{N+1}+\frac{1}{l^2(2r)^2}\sum_{m=1}^N \mathbf 1_{\{\ell_0>m\}}|X_m(\omega)|^2,
\]
where $\mathbb E_s b_{r,l,N}=\frac{1}{N+1}+\frac{1}{4r^2 l^2}\sum_{m=1}^N m_1(m)$ (using Lemma~\ref{lem:movement} and the definition of $m_1$). Fix a direction $d\in\mathrm{Dir}$ and a clean sample $\omega$, and consider any crossing index $k$ counted by $N_d(0,4r)$ (crossing the slab $S_d(4r)=\{y:1\le\langle y,d\rangle\le 4r\}$ from $0$ to coordinate at least $4r$). We account for $k$ in one of three ways:
\begin{enumerate}
\item \emph{Fast initial crossing:} $k$ is already counted by $N_d^{\rm fast}(0,r,l)$ (it reaches coordinate at least $r$ within $l$ charges).
\item \emph{Fast terminal crossing:} $k$ is not fast initially, but some point along its trimmed crossing of $S_d(4r)$ with coordinate at most $3r$ makes a last departure across coordinate $3r$ (at some site $y$ and active jump $a$) that reaches coordinate at least $4r$ within $l$ charges. In this case we issue a unit receipt of type~II to the shifted pair $(y,a)$ (which becomes an active fast crossing at the origin in $\tau_y\omega$).
\item \emph{Slow crossing:} Neither (1) nor (2) holds. Trim the crossing to its first arrival at coordinate at least $4r$, say after $n$ time-zero visits $x_1,\dots,x_n\in S_d(4r)$.
  \begin{itemize}
  \item If $n>N$, issue a receipt of value $b_{r,l,N}(\tau_{x_u}\omega)\ge 1/(N+1)$ to each of the first $N+1$ distinct sites $x_1,\dots,x_{N+1}\in S_d(4r)$; their total is at least $1$.
  \item If $n\le N$, then necessarily $n\ge l$ (otherwise the crossing would reach $4r\ge r$ within $l$ charges, contradicting (1)). Moreover, every early site $x_u$ ($1\le u\le l$) has coordinate $\langle x_u,d\rangle<r$ (else (1) would hold), while every late site $x_v$ among the last $l$ visits ($n-l<v\le n$) has coordinate $\langle x_v,d\rangle>3r$ (else the suffix from $x_v$ would trigger (2) with at most $l$ charges). Since $n\le N$ and all visits occur before any return to $x_u$, each early site $x_u$ sees all $l$ late sites $x_v$ at step offsets $v-u\in\{1,\dots,N\}$ with displacement $|x_v-x_u|\ge 2r$, contributing at least $l(2r)^2$ to the energy sum in $b_{r,l,N}(\tau_{x_u}\omega)$. Hence $b_{r,l,N}(\tau_{x_u}\omega)\ge 1/l$ for each $1\le u\le l$, and issuing these $l$ receipts of type~I again sums to at least $1$.
  \end{itemize}
\end{enumerate}

By backward uniqueness along the slab $S_d(4r)$ (mass-transport / receiver summation under $\tau_x$), each sample $\omega$ can receive a type~I receipt at the origin from at most $4r$ distinct crossing origins (at most one for each coordinate height in $\{1,\dots,4r\}$), so the total type~I mass received at the origin is at most $4r\,b_{r,l,N}(\omega)$. Likewise, each fast crossing index $a\in N_d^{\rm fast}(0,r,l)$ at the origin uniquely determines the type~II issuer $(k,y)$ by backward uniqueness, so the total type~II mass received at the origin is at most $N_d^{\rm fast}(0,r,l)(\omega)$.

Taking expectations and using translation invariance yields
\[
 \mathbb E_s N_d(0,4r)\le 2\,\mathbb E_s N_d^{\rm fast}(0,r,l)+4r\,\mathbb E_s b_{r,l,N}.
\]
Averaging over the four directions $d\in\mathrm{Dir}$ (Lemma~\ref{lem:flux}) gives $h_{4r}\le 2f(r,l)+4r\,\mathbb E_s b_{r,l,N}$. Multiplying both sides by $4r=2^{i+2}$ and substituting $K_{i+2}=4rh_{4r}$, $F_i(l)=rf(r,l)$, and the formula for $\mathbb E_s b_{r,l,N}$ gives
\[
 K_{i+2}\le 8F_i(l)+\frac{(4r)^2}{N+1}+\frac{16r^2}{4r^2 l^2}\sum_{m=1}^N m_1(m)
 =8F_i(l)+\frac{2^{2(i+2)}}{N+1}+\frac{4}{l^2}\sum_{m=1}^N m_1(m),
\]
as claimed.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Stopping, averaging and records}\label{sub:speed-3}

\begin{lemma}[A fifth-power tail yields the fourth moment]\label{lem:fourth}
Assume $\theta(s)>0$. Let $p(j)$ satisfy $t_{p(j)}\le2^j<t_{p(j)+1}$. Some $A\ge1$ gives $E_{l,i}\le A(l/t_i)^5$ for all $l\ge1,i\ge0$. With $C=8^4(1+32A8^5)$ and $G_k=2e(1+2^k k!)$, for $2^j\le t\le2^{j+1}$,
\[
 m_2(l)\le C\,2^{4p(j)}(1+(l/t)^5),\qquad
 B(t)\le(1+\sqrt{C G_5})R_{p(j)} .
\]
\end{lemma}
\begin{proof}
First we establish $E_{l,i}\le A(l/t_i)^5$ for all $l\ge 1$ and $i\ge 0$. Let $D\ge 1$ and $m_0\in\mathbb N$ be the constant and threshold of Proposition~\ref{prop:rapid}, and set $A=1+C_{15}+40D+t_{m_0}^5\ge 1$, where $C_{15}$ is the order-$15$ moment constant from Lemma~\ref{lem:movement}.
\begin{itemize}
\item If $i<m_0$, then $t_i\le t_{m_0}\le l t_{m_0}$, so $E_{l,i}\le 1\le t_{m_0}^5(l/t_i)^5\le A(l/t_i)^5$.
\item If $i\ge m_0$ and $l^2\le 2^i$, then Markov's inequality on $W_l^{15}$, Lemma~\ref{lem:movement}, and $t_i\le 2^{2i}$ yield
\[
 E_{l,i}\le \mathbb P_s\bigl(W_l\ge 2^i\bigr)\le \frac{C_{15}l^{15}}{2^{15i}}
 =C_{15}\Bigl(\frac{l^2}{2^i}\Bigr)^5\Bigl(\frac{l}{2^{2i}}\Bigr)^5
 \le C_{15}\Bigl(\frac{l}{t_i}\Bigr)^5\le A\Bigl(\frac{l}{t_i}\Bigr)^5 .
\]
\item If $i\ge m_0$ and $l^2>2^i$, combining Lemma~\ref{lem:escape} with Proposition~\ref{prop:rapid} and the identity $R_i t_i=2^{2i}$ gives
\[
 E_{l,i}\le \frac{40l F_i(l)}{2^{2i}}
 \le \frac{40D\,l R_i}{R_i t_i}\Bigl(\frac{l}{t_i}\Bigr)^4
 =40D\Bigl(\frac{l}{t_i}\Bigr)^5\le A\Bigl(\frac{l}{t_i}\Bigr)^5 .
\]
\end{itemize}

Next fix $j\ge 0$, $t\in[2^j,2^{j+1}]$, and $l\ge 1$, and put $i=p(j)$. Because $t_0=1/R_0\le 1\le 2^j$ and $2t_u\le t_{u+1}\le 4t_u$, the index $p(j)$ is uniquely defined and satisfies $t\le 2^{j+1}<2t_{i+1}\le 8t_i$. By induction, $2^k t_i\le t_{i+k}$ for all $k\ge 0$, whence $2^k t\le 8t_{i+k}$ and thus $l/t_{i+k}\le 8(l/t)2^{-k}$. Putting $r_0=8\cdot 2^i$ and $B_0=A8^5(l/t)^5$, every $k\ge 0$ satisfies
\[
 \mathbb P_s\bigl(W_l\ge r_0 2^k\bigr)=E_{l,i+k}
 \le A\Bigl(\frac{l}{t_{i+k}}\Bigr)^5\le B_0 2^{-5k}.
\]
Decomposing $W_l^4$ across the dyadic shells $\{W_l<r_0\}$ and $\{r_0 2^k\le W_l<r_0 2^{k+1}\}$ ($k\ge 0$) and applying monotone convergence gives
\[
 \mathbb E_s[W_l^4]
 \le r_0^4+\sum_{k=0}^\infty (r_0 2^{k+1})^4\mathbb P_s(W_l\ge r_0 2^k)
 \le r_0^4\Bigl(1+16B_0\sum_{k=0}^\infty 2^{-k}\Bigr)
 =r_0^4(1+32B_0).
\]
Since the stopped displacement satisfies $m_2(l)\le\mathbb E_s[W_l^4]$, substituting $r_0=8\cdot 2^{p(j)}$ and $B_0=A8^5(l/t)^5$ gives
\[
 m_2(l)\le 8^4 2^{4p(j)}\bigl(1+32A8^5(l/t)^5\bigr)
 \le C\,2^{4p(j)}\bigl(1+(l/t)^5\bigr).
\]

Finally, average this bound against the geometric weights $p(1-p)^r$ ($r\ge 0$, $p=1/t\in(0,1]$) defining $M_2(t)$ (Lemma~\ref{lem:series}). For every $p\in(0,1]$,
\[
 \frac{1-p}{1-p/2}=1-\frac{p/2}{1-p/2}\le 1-\frac{p}{2}\le e^{-p/2},
\]
so dividing $p(1-p)^r$ by the lighter geometric weight $(p/2)(1-p/2)^r$ leaves at most $2e^{-pr/2}$ (including $p=1$, where $0^0=1$ and $0^r=0$ for $r\ge 1$). For every integer $k\ge 0$ and $r\ge 0$, using $((r+1)p)^k e^{-pr/2}=2^k e^{p/2}((r+1)p/2)^k e^{-(r+1)p/2}\le e\cdot 2^k k!$ (since $u^k e^{-u}\le k!$ for $u\ge 0$) therefore gives $p(1-p)^r(1+((r+1)p)^k)\le G_k\cdot (p/2)(1-p/2)^r$ with $G_k=2e(1+2^k k!)$, which sums over $r\ge 0$ to $G_k$. Taking $k=5$ yields $M_2(t)\le C\,2^{4p(j)}G_5$. Taking square roots and using $2^{2p(j)}=R_{p(j)}t_{p(j)}\le R_{p(j)}t$ (as $t_{p(j)}\le 2^j\le t$) together with $R_{p(j)}\ge 1$ gives
\[
 B(t)=1+\frac{\sqrt{M_2(t)}}{t}
 \le R_{p(j)}+\sqrt{CG_5}\,\frac{2^{2p(j)}}{t}
 \le \bigl(1+\sqrt{CG_5}\bigr)R_{p(j)},
\]
completing the proof.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[The common speed estimate]\label{thm:speed}
If $\theta(s)>0$, then $\mathsf S$ holds for the least envelope of Lemma~\ref{lem:series}. In particular one constant $C\ge1$ gives both inequalities in \eqref{eq:speed}.
\end{theorem}
\begin{proof}
Let $D\ge 1$ and $i_0$ be given by Proposition~\ref{prop:rapid}, and let $U_j$ be the least envelope of Lemma~\ref{lem:series} (so $U_j\ge 1$ and $1+D(t)\le U_j$ for all $1\le t\le 2^j$).

\emph{Step 1: Bounding large records by $U_j$.} Because $t_k\ge 2^k t_0$ grows exponentially, for all sufficiently large indices $n=i+2$ we simultaneously have $i\ge i_0$, $t=t_{i+2}\ge 2$, and $(t/(1024D))^2\ge 2^{i+2}\ge 2^i$. Suppose such an index $i+2$ is a record, meaning $K_{i+2}=R_{i+2}$, and let $j\in\mathbb N$ satisfy $t=t_{i+2}\le 2^j$. Put
\[
 l=\Bigl\lceil\frac{t}{1024D}\Bigr\rceil,\qquad N=\lfloor 4t\rfloor.
\]
Then $t/(1024D)\ge 1$, so $l\ge 1$, $2^i\le l^2$, and $l\le 2t/(1024D)$. We estimate each of the three terms on the right-hand side of Lemma~\ref{lem:pairs}:
\begin{itemize}
\item Using $t=t_{i+2}\le 16t_i$, we get $l/t_i\le 32/(1024D)=1/(32D)\le 1$. Proposition~\ref{prop:rapid} and $R_i\le R_{i+2}$ then yield
\[
 8F_i(l)\le 8D R_i(l/t_i)^4\le 8DR_i\cdot\frac{1}{32D}=\frac{R_i}{4}\le\frac{R_{i+2}}{4}.
\]
\item Since $N+1>4t$ and $2^{2(i+2)}=R_{i+2}t$, the second term satisfies
\[
 \frac{2^{2(i+2)}}{N+1}\le \frac{R_{i+2}t}{4t}=\frac{R_{i+2}}{4}.
\]
\item For the third term, recall that $M_1(t)=tD(t)\le tU_j$ (as $t\in[2,2^j]$). For every $0\le r<N\le 4t$, since $t\ge 2$ gives $(1-t^{-1})^r\ge e^{-2r/t}\ge e^{-8}$, multiplying by $e^8 t\cdot t^{-1}(1-t^{-1})^r\ge 1$ and summing over $r=0,\dots,N-1$ yields the geometric prefix bound
\[
 \sum_{m=1}^N m_1(m)\le e^8 t\sum_{r=0}^\infty t^{-1}(1-t^{-1})^r m_1(r+1)
 =e^8 t\,M_1(t)\le e^8 t^2 U_j .
\]
Dividing by $l^2\ge (t/(1024D))^2$ gives
\[
 \frac{4}{l^2}\sum_{m=1}^N m_1(m)\le 4e^8(1024D)^2 U_j .
\]
\end{itemize}
Substituting all three bounds into Lemma~\ref{lem:pairs} and using $K_{i+2}=R_{i+2}$ yields $R_{i+2}\le \frac12 R_{i+2}+4e^8(1024D)^2 U_j$, hence $R_{i+2}\le B_1 U_j$ with $B_1=1+8e^8(1024D)^2\ge 1$.

\emph{Step 2: Controlling all running records $R_{p(j)}$.} Let $M_0$ be the threshold above which Step~1 applies, and set $B_2=\max(B_1,R_{M_0})\ge 1$. By definition of $R_n=\max(1,K_0,\dots,K_n)$, every running record $R_{p(j)}$ is either equal to $1$ or attained at some earlier record index $k\le p(j)$ where $R_{p(j)}=K_k=R_k$. If $R_{p(j)}=1$ or $k<M_0$, then $R_{p(j)}\le R_{M_0}\le B_2 U_j$ (as $U_j\ge 1$). If $k\ge M_0$, then $t_k\le t_{p(j)}\le 2^j$, so Step~1 gives $R_{p(j)}=R_k\le B_1 U_j\le B_2 U_j$. Thus $R_{p(j)}\le B_2 U_j$ for every $j\ge 0$.

\emph{Step 3: Establishing both inequalities of \eqref{eq:speed}.} Let $C_4=1+\sqrt{CG_5}\ge 1$ be the constant in Lemma~\ref{lem:fourth}, and set $C_{\rm sp}=C_4 B_2\ge 1$. Whenever $2i\le j$, we have $t_i\le 2^{2i}\le 2^j$, so $i\le p(j)$ and therefore
\[
 K_i\le R_i\le R_{p(j)}\le B_2 U_j\le C_{\rm sp}U_j .
\]
For every $j\ge 0$ and $t\in[2^j,2^{j+1}]$, Lemma~\ref{lem:fourth} gives
\[
 B(t)\le C_4 R_{p(j)}\le C_4 B_2 U_j=C_{\rm sp}U_j .
\]
This establishes $\mathsf S$ and both inequalities in \eqref{eq:speed} with the common constant $C_{\rm sp}$.
\end{proof}

\Needspace{9\baselineskip}
\section{Marked arcs, exchange and the derivative}\label{sec:marks}

We now begin Branch~3 of the proof, which establishes the derivative variation
estimate $\mathsf V$ of~\eqref{eq:budget} for the geometrically smoothed
stopped second moment $D(t)$. Introducing an independent Bernoulli($1/t$) site
marking field on $\mathbb Z^2$, this section expresses $tD'(t)$ (for $t>1$) in
terms of the mean inner product of the backward and forward marked
displacements at an unmarked origin, proves a variance bound for sums of
squared displacements between successive marks via multiplicity-two readers,
and reduces controlling $|tD'(t)|$ to constructing a single spatial window
supporting pairwise reconnection exchanges and occupation control (supplied in
Sections~\ref{sec:access}--\ref{sec:bands}).

\Needspace{6\baselineskip}
\subsection{The score of an unmarked point}\label{sub:marks-1}

For $t\ge 1$, we mark each site of $\mathbb Z^2$ independently with probability $p=1/t$ (and $q=1-p$), independently of the clocks, and denote by $\mathbb J_t$ and $\mathbb E_t$ the resulting joint probability law and expectation on clock-and-mark configurations $w=(\omega,\xi)$. A configuration $w=(\omega,\xi)$ is called \emph{proper} if the permutation obtained by reversing the clock sample $\omega$ is the two-sided inverse of $\pi_s(\omega)$; by reversal symmetry and almost-sure bijectivity, properness holds on a clock event of full $\mathbb P_s$-measure independent of $\xi$ (hence almost surely in every fixed-mask fiber). For $b\in\{0,1\}$, let $f_b(x)$ be the first marked successor of $x$ strictly before return when the mark bit at $x$ equals $b$, and set $f_b(x)=x$ if no such marked site exists or if the bit at $x$ differs from $b$; define the backward counterpart $a_b$ identically on the time-reversed clock sample. Finally, let $z_x=\mathbf 1_{\{a_0(x)\neq x,\;f_0(x)\neq x\}}$ indicate active unmarked sites, set $\rho=\mathbb E_t z_0$ and $\sigma_x=(a_0(x)-x)\cdot(f_0(x)-x)$, and measure norms in the Euclidean metric throughout this section.

\Needspace{6\baselineskip}
\begin{proposition}[Marked displacement and the derivative]\label{prop:score}
For $b=0,1$, $p_0=q$, $p_1=p$ and every integer $k\ge1$,
\[
 \begin{gathered}
 \mathbb E_t|f_b(0)|^{2k}=\mathbb E_t|a_b(0)|^{2k}=p_b M_k(t),
 \\
 \rho\ge q\theta(s),\qquad
 \mathbb E_t\sigma_0=-qt^2D'(t)/2 .
 \end{gathered}
\]
\end{proposition}
\begin{proof}
Fix $b\in\{0,1\}$ and an integer $k\ge 1$. Restrict to the full-measure event on which $\pi_s$ is bijective (Proposition~\ref{prop:construction}). Partition the event $\{f_b(0)\neq 0\}$ according to the step $n+1$ ($n\ge 0$) of the first marked hit strictly before return: this piece holds precisely when $\ell_0>n+1$, the site $0$ carries mark bit $b$, the intermediate sites $\pi_s(0),\dots,\pi_s^n(0)$ are unmarked, and $\pi_s^{n+1}(0)$ is marked, and these events are pairwise disjoint as $n$ varies. Because $\ell_0>n+1$ forces the $n+2$ sites $0,\pi_s(0),\dots,\pi_s^{n+1}(0)$ to be pairwise distinct, conditioning on the clocks gives mark-field probability $p_b q^n p$. Multiplying by $|X_{n+1}|^{2k}\mathbf 1_{\{\ell_0>n+1\}}$, taking expectations under $\mathbb P_s$, and summing over $n\ge 0$ by monotone convergence yields
\[
 \mathbb E_t|f_b(0)|^{2k}
 =\sum_{n=0}^\infty p_b q^n p\,m_k(n+1)=p_b M_k(t),
\]
where the series converges by Lemma~\ref{lem:series}. Reversing the clock sample preserves $\mathbb P_s$ and leaves the independent mark field unchanged while swapping $f_b(0)$ with $a_b(0)$, which gives $\mathbb E_t|a_b(0)|^{2k}=p_b M_k(t)$.

For the lower bound on $\rho=\mathbb E_t z_0$, consider the event $D=\{\ell_0=\infty\}\times\{\xi(0)=0\}$, which has joint probability $\mathbb J_t(D)=q\theta(s)$ by independence. On $D$, the forward and backward orbits of $0$ each visit infinitely many distinct sites, so under the independent $\mathrm{Bernoulli}(p)$ mark field ($p=1/t>0$) both directions encounter a mark almost surely. Hence $a_0(0)\neq 0$ and $f_0(0)\neq 0$, so $z_0=1$ almost surely on $D$, giving $\rho\ge q\theta(s)$.

To compute $\mathbb E_t\sigma_0$, note first that almost surely $a_0(0)=0$ if and only if $f_0(0)=0$: when $\xi(0)=1$, both zero-bit endpoints equal $0$ by definition; when $\xi(0)=0$, both vanish if the orbit of $0$ is completely unmarked, whereas whenever the orbit contains a mark, both $a_0(0)$ and $f_0(0)$ are nonzero almost surely (finite orbits are cyclic, and infinite orbits hit marks in both directions almost surely). Consequently, almost surely,
\[
 2\sigma_0=2a_0(0)\cdot f_0(0)
 =|a_0(0)|^2+|f_0(0)|^2-z_0|a_0(0)-f_0(0)|^2 .
\]
We decompose $z_0|a_0(0)-f_0(0)|^2$ according to the backward gap $i+1$ ($i\ge 0$) and forward gap $j+1$ ($j\ge 0$) to the first marks $a_0(0)=\pi_s^{-(i+1)}(0)$ and $f_0(0)=\pi_s^{j+1}(0)$. If $a_0(0)=f_0(0)$ (a finite cycle with a single marked site), then $|a_0(0)-f_0(0)|^2=0$. Otherwise the $i+j+3$ sites along the arc from $a_0(0)$ to $f_0(0)$ are pairwise distinct. Root the orbit at the earlier mark and advance $i+1$ steps to the distinguished unmarked site: the pullback of the $(i,j)$-piece under the measure-preserving forward shift $\rho_{i+1}$ of Lemma~\ref{lem:movement} (acting jointly on clocks and marks) is the forward marked-to-marked displacement from the origin to its first subsequent mark at step $i+j+2$, whose expectation is $p^2 q^{i+j+1}m_1(i+j+2)$. Grouping the sum over $(i,j)\in\mathbb N^2$ by $n=i+j+1\ge 1$ (which occurs for $n$ pairs) and applying Tonelli's theorem gives
\[
 \mathbb E_t\bigl[z_0|a_0(0)-f_0(0)|^2\bigr]
 =\sum_{n=1}^\infty n p^2 q^n m_1(n+1)=q p^2 G'(q),
\]
where $G(q)=\sum_{n=0}^\infty q^n m_1(n+1)$ has derivative $G'(q)=\sum_{n=1}^\infty n q^{n-1}m_1(n+1)$ inside its radius of convergence (Lemma~\ref{lem:series}). Substituting the first-moment identity $\mathbb E_t|a_0(0)|^2=\mathbb E_t|f_0(0)|^2=qM_1(t)=qt^{-1}G(q)$ into the polarized identity yields
\[
 \mathbb E_t\sigma_0
 =\tfrac12\bigl(2qt^{-1}G(q)-qt^{-2}G'(q)\bigr)
 =-\tfrac12 qt^2\bigl(-2t^{-3}G(q)+t^{-4}G'(q)\bigr)
 =-\tfrac12 qt^2 D'(t),
\]
by Lemma~\ref{lem:series}.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Variance for a set of marked starts]\label{lem:markedvar}
For every finite $A\subset V$,
\[
 L(A)=\sum_{x\in A}|f_1(x)-x|^2,\qquad
 \operatorname{Var}_{\mathbb J_t}L(A)\le16|A|p M_2(t).
\]
\end{lemma}
\begin{proof}
Each summand $|f_1(x)-x|^2$ is the payout $X_x$ of the forward marked arc starting at $x$: it equals $|\pi_s^{n+1}(x)-x|^2$ when $x$ is marked, $\ell_x>n+1$, the $n$ intermediate iterates are unmarked, and $\pi_s^{n+1}(x)$ is marked, and it equals $0$ otherwise. For any integer truncation $K\ge 0$, replace $X_x$ by $X_x^{(K)}=X_x\mathbf 1_{\{X_x\le K\}}$, which is uniformly bounded by $K$.

For fixed $K$, approximate the orbit of each $x\in A$ by restricting the arc length to fewer than $N$ steps, restricting the clocks to a finite box $Q_L$ and marks to a finite site set $J$, and discretizing the clocks on a dyadic mesh of order $n$. On the resulting finite collection of independent binary variables (mesh switch indicators together with the mark bits on $J$), each approximate reader $x\in A$ follows the deterministic finite-box permutation from $x$ only if $x$ is marked, stopping at the first subsequent mark (or step $N$); because distinct marked arcs start at distinct marked sites and are disjoint until their terminal marks, each switch gate and each mark bit is queried by at most two readers in $A$ (once as a start or interior step and at most once as a terminal mark). By Theorem~\ref{thm:readers} and Proposition~\ref{prop:mesh}, passing successively to the limits $n\to\infty$ (mesh refinement), $L,J\to\infty$ (stabilization of finite trajectories on the plane), and $N\to\infty$ (arc length) preserves the variance bound
\[
 \operatorname{Var}_{\mathbb J_t}\Bigl(\sum_{x\in A} X_x^{(K)}\Bigr)
 \le 16\sum_{x\in A}\mathbb E_t\bigl[(X_x^{(K)})^2\bigr]
 \le 16\sum_{x\in A}\mathbb E_t[X_x^2].
\]
By translation invariance and Proposition~\ref{prop:score} with $k=2$, every $x\in A$ satisfies $\mathbb E_t[X_x^2]=\mathbb E_t|f_1(0)|^4=pM_2(t)<\infty$. Since $0\le X_x^{(K)}\uparrow X_x$ pointwise and $X_x\in L^2(\mathbb J_t)$, letting $K\to\infty$ via $L^2$-dominated convergence gives $\operatorname{Var}_{\mathbb J_t}L(A)\le 16|A|pM_2(t)$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{A transfer and its error}\label{sub:marks-2}

Set $H=tB(t)$ and $\Delta_{xy}=z_xz_y(a_0(x)-a_0(y))\cdot(f_0(x)-f_0(y))$. We say that $\mathsf{Real}_t(x,y;e)$ holds if there exists a joint law $\mu$ on coupled configurations $(w,w')$ whose first marginal is $\mathbb J_t$ and whose second marginal is absolutely continuous with respect to $\mathbb J_t$, together with a mean-zero function $g\in L^2(\mathbb J_t)$ and parameters $B_0\ge 0$, $r\in\mathbb N$ satisfying $(2r+1)B_0/\sqrt t\le e$, $\mathbb E_t g^2\le B_0^2$, and $\mathbb E_t[g(g\circ\tau_v)]=0$ for all $v\notin Q_r$ (where translation $\tau_v$ shifts both clocks and marks), such that
\[
 \int(f(w')-f(w))\,d\mu=\mathbb E_t[fg]\qquad(f\in L^2(\mathbb J_t))
\]
with integrable differences. Moreover, on a measurable failure event of $\mu$-mass at most $e^2$ we have $w'=w$, whereas outside this failure event (almost surely) both $x$ and $y$ are initially unmarked and the output map $f_1(\cdot;w')$ coincides with the marked-successor map of the switched permutation $\pi_s\circ(x\,y)$ evaluated with the original marks of $w$.

\Needspace{6\baselineskip}
\begin{lemma}[Exchange tested on growing squares]\label{lem:pooling}
If $|x|^2,|y|^2\le t$, $e\ge0$ and $\mathsf{Real}_t(x,y;e)$ holds, then $|\mathbb E_t\Delta_{xy}|\le20eH$.
\end{lemma}
\begin{proof}
Let $(\mu,g,D_{\rm fail},r,B_0)$ witness $\mathsf{Real}_t(x,y;e)$, and note that $H=tB(t)=t+\sqrt{M_2(t)}$ satisfies $t\le H$ and $M_2(t)\le H^2$. For each integer $n\ge 1$, define the pooled difference
\[
 \Phi_n(w,w')=\frac{1}{|Q_n|}\sum_{v\in Q_n}\bigl(L(Q_{2n}-v)(w')-L(Q_{2n}-v)(w)\bigr).
\]
Testing the density identity on $f=L(Q_{2n}-v)\in L^2(\mathbb J_t)$, averaging over $v\in Q_n$, and shifting each term by $v$ (using translation invariance of $\mathbb J_t$) yields
\[
 \int \Phi_n\,d\mu
 =\frac{1}{|Q_n|}\sum_{v\in Q_n}\mathbb E_t\bigl[L(Q_{2n}-v)\,g\bigr]
 =\mathbb E_t\bigl[L(Q_{2n})\,\bar g_n\bigr],
 \qquad \bar g_n=\frac{1}{|Q_n|}\sum_{v\in Q_n}(g\circ\tau_v).
\]
Because $\mathbb E_t\bar g_n=\mathbb E_t g=0$, Cauchy--Schwarz bounds $|\mathbb E_t[L(Q_{2n})\bar g_n]|$ by $(\operatorname{Var}_{\mathbb J_t}L(Q_{2n}))^{1/2}(\mathbb E_t[\bar g_n^2])^{1/2}$. By Lemma~\ref{lem:markedvar} and $M_2(t)\le H^2$,
\[
 \operatorname{Var}_{\mathbb J_t}L(Q_{2n})
 \le 16(4n+1)^2 t^{-1}M_2(t)\le \bigl(4(4n+1)t^{-1/2}H\bigr)^2 .
\]
For the second factor, expanding $\mathbb E_t[\bar g_n^2]$ and using $\mathbb E_t[(g\circ\tau_u)(g\circ\tau_v)]=0$ whenever $v-u\notin Q_r$ (which leaves at most $(2r+1)^2$ correlated shifts for each $u\in Q_n$) together with $\mathbb E_t g^2\le B_0^2$ gives
\[
 \mathbb E_t[\bar g_n^2]\le \frac{(2r+1)^2 B_0^2}{|Q_n|}=\left(\frac{(2r+1)B_0}{2n+1}\right)^2 .
\]
Since $(4n+1)/(2n+1)\le 2$ and $(2r+1)B_0/\sqrt t\le e$, it follows that for every $n\ge 1$,
\[
 \Bigl|\int \Phi_n\,d\mu\Bigr|\le 8(2r+1)B_0 t^{-1/2}H\le 8eH .
\]

Next we pass to the limit $n\to\infty$. Both marginals of $\mu$ are absolutely continuous with respect to $\mathbb J_t$, so almost surely both $w$ and $w'$ are complete (bijective $\pi_s$ with marks in both directions on every infinite orbit). On $D_{\rm fail}$, $w'=w$ so $\Phi_n(w,w')=0$. On $D_{\rm fail}^c$, $x$ and $y$ are initially unmarked in $w$, and the output marked-successor map $f_1(\cdot;w')$ agrees with the marked-successor map of the virtual switch $\pi_s\circ(x\,y)$ computed using the original marks of $w$. Only marked starts $u$ whose forward arc under $\pi_s$ contains $x$ or $y$ can change their marked successors. If either cut is inactive ($z_x=0$ or $z_y=0$, for instance if $x$ belongs to a wholly unmarked finite cycle so that $a_0(x)=f_0(x)=x$) or if the two preceding marks coincide ($a_0(x)=a_0(y)$), then at most one marked start can have a changed image; since both marked-successor maps are bijections on complete configurations, they must coincide everywhere, and we set $s_{xy}(w)=s_{yx}(w)=0$. Otherwise both cuts are active with $a_0(x)\neq a_0(y)$, so the two distinct active arcs exchange their terminal marks ($a_0(x)$ switches from $f_0(x)$ to $f_0(y)$, and $a_0(y)$ switches from $f_0(y)$ to $f_0(x)$), giving
\[
 s_{xy}(w)=|a_0(x)-f_0(y)|^2-|a_0(x)-f_0(x)|^2,
 \qquad
 s_{yx}(w)=|a_0(y)-f_0(x)|^2-|a_0(y)-f_0(y)|^2.
\]
In every case elementary algebra gives $s_{xy}(w)+s_{yx}(w)=2\Delta_{xy}(w)$, while for every finite $A$,
\[
 L(A)(w')-L(A)(w)=\mathbf 1_{\{a_0(x)\in A\}}s_{xy}(w)+\mathbf 1_{\{a_0(y)\in A\}}s_{yx}(w).
\]
Hence $|\Phi_n(w,w')|\le |s_{xy}(w)|+|s_{yx}(w)|$ for every $n$, which is $\mu$-integrable because $|x|^2,|y|^2\le t$ and $\mathbb E_t|a_0(0)|^2,\mathbb E_t|f_0(0)|^2<\infty$. Moreover, as $n\to\infty$, the squares $Q_{2n}-v$ ($v\in Q_n$) all contain $Q_n$ and therefore eventually cover both $a_0(x)$ and $a_0(y)$, so $\Phi_n\to 2\mathbf 1_{D_{\rm fail}^c}\Delta_{xy}(w)$ almost surely. By dominated convergence,
\[
 \Bigl|\int_{D_{\rm fail}^c} 2\Delta_{xy}(w)\,d\mu\Bigr|\le 8eH .
\]

Finally, because $|x|^2,|y|^2\le t\le H$ and $\mathbb E_t|a_0(0)|^4,\mathbb E_t|f_0(0)|^4\le M_2(t)\le H^2$ (Proposition~\ref{prop:score}), expanding $\Delta_{xy}$ via the triangle inequality gives $\mathbb E_t[\Delta_{xy}^2]\le (16H)^2$. Since the first marginal of $\mu$ is $\mathbb J_t$ and $\mu(D_{\rm fail})\le e^2$, Cauchy--Schwarz yields
\[
 \Bigl|2\mathbb E_t\Delta_{xy}-\int_{D_{\rm fail}^c} 2\Delta_{xy}(w)\,d\mu\Bigr|
 =2\Bigl|\int_{D_{\rm fail}}\Delta_{xy}(w)\,d\mu\Bigr|
 \le 2e(16H)=32eH .
\]
Combining the two bounds by the triangle inequality and dividing by $2$ gives $|\mathbb E_t\Delta_{xy}|\le (8eH+32eH)/2=20eH$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Occupation and endpoint fields}\label{sub:marks-3}

For a nonempty finite set $F\subset V$, bars denote uniform averages over $F$. Define the endpoint fields $U_-(x)=z_xa_0(x)$, $U_+(x)=z_xf_0(x)$, and $J_x=U_-(x)\cdot U_+(x)$, together with the arc-occupation shares $u_a=|F|^{-1}\sum_{x\in F}z_x\mathbf1_{a_0(x)=a}$ for each marked predecessor $a$ and the mean-cubic share $T(F)=\mathbb E_t\overline{z_xu_{a_0(x)}^2}$. For $e>0$, we denote by $\mathsf{Occ}_t(F,e)$ the four occupation conditions
\begin{equation}\label{eq:occ}
 \max_{x\in F}|x|^2\le t,\quad
 \overline{|x|^2}\le eH,\quad
 \mathbb E_t(\bar z-\rho)^2\le e^2,\quad T(F)\le e^2 .
\end{equation}

\Needspace{6\baselineskip}
\begin{lemma}[Cost of averaging either endpoint]\label{lem:endpoints}
Under \eqref{eq:occ}, $\mathbb E_t(\bar U_{\pm,d})^2\le145eH$ for each sign and each coordinate.
\end{lemma}
\begin{proof}
Fix a sign $\pm$ and coordinate $d\in\{1,2\}$. On the full-measure event of proper configurations, every active site $x\in F$ with previous mark $a_0(x)=a$ shares the same previous mark $a$ and the same next mark $f_0(x)=f_1(a)$. Writing $c_a$ for the $d$-th coordinate of this common endpoint ($a_d$ for the minus sign and $f_1(a)_d$ for the plus sign), the subtotal of $\bar U_{\pm,d}$ coming from sites with previous mark $a$ is $S_a=u_a c_a$, and for any finite $A\subset V$,
\[
 \sum_{a\in A} S_a=\frac{1}{|F|}\sum_{x\in F}\mathbf 1_{\{a_0(x)\in A\}}U_{\pm,d}(x).
\]
Using the elementary inequality $2He\,u_a^2 c_a^2\le H^2 u_a^3+e^2 u_a c_a^4$ (which is $u_a(Hu_a-e c_a^2)^2\ge 0$), summing over $a\in A$ and rewriting the two right-hand sums as averages over $x\in F$ (noting $\sum_{a\in A}u_a^3\le \overline{z_x u_{a_0(x)}^2}$ and $\sum_{a\in A}u_a c_a^4\le \overline{U_{\pm,d}(x)^4}$) gives
\[
 2He\sum_{a\in A} S_a^2\le H^2\overline{z_x u_{a_0(x)}^2}+e^2\overline{U_{\pm,d}(x)^4}.
\]
For every $x\in F$, we have $|x|^2\le t\le H$ and $\mathbb E_t|a_0(x)-x|^4=\mathbb E_t|f_0(x)-x|^4\le M_2(t)\le H^2$ (Proposition~\ref{prop:score}), whence $\mathbb E_t[U_{\pm,d}(x)^4]\le (4H)^2$ (using $(u+v)^4\le 8(u^4+v^4)$). Taking expectations and applying $T(F)\le e^2$ from \eqref{eq:occ} yields
\[
 2He\sum_{a\in A}\mathbb E_t[S_a^2]\le H^2 e^2+16H^2 e^2=17H^2 e^2\le 18H^2 e^2,
\]
so $\sum_{a\in A}\mathbb E_t[S_a^2]\le 9eH$.

Each $S_a$ is determined by the forward marked arc starting at the marked site $a$, so the same multiplicity-two reader variance bound as in Lemma~\ref{lem:markedvar} yields
\[
 \operatorname{Var}_{\mathbb J_t}\Bigl(\sum_{a\in Q_n} S_a\Bigr)
 \le 16\sum_{a\in Q_n}\mathbb E_t[S_a^2]\le 144eH
\]
for every $n\ge 1$. As $n\to\infty$, $Q_n$ eventually contains $a_0(x)$ for every $x\in F$, so $\sum_{a\in Q_n} S_a\to\bar U_{\pm,d}$ almost surely while staying bounded by $\overline{|U_{\pm,d}|}\in L^2(\mathbb J_t)$. Passing to the limit gives $\operatorname{Var}_{\mathbb J_t}(\bar U_{\pm,d})\le 144eH$.

Finally, by translation invariance and reflection symmetry of the displacements $a_0(x)-x$ and $f_0(x)-x$, we have $\mathbb E_t[U_{\pm,d}(x)]=\rho x_d$ for every $x\in F$. By Jensen's inequality, $\rho\le 1$, and \eqref{eq:occ},
\[
 (\mathbb E_t\bar U_{\pm,d})^2
 =\Bigl(\frac{1}{|F|}\sum_{x\in F}\rho x_d\Bigr)^2
 \le \rho^2\overline{x_d^2}\le \overline{|x|^2}\le eH .
\]
Adding the variance and the squared mean gives $\mathbb E_t(\bar U_{\pm,d})^2\le 144eH+eH=145eH$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[A single window suffices]\label{prop:slope}
Suppose $\theta(s)>0$, $t\ge2$. Replace the last condition in \eqref{eq:occ} by
$|\mathbb E_t\overline\Delta|\le eH$ and $\mathbb E_t(\bar U_{\pm,d})^2\le eH$ for both signs and coordinates, with $\overline\Delta$ averaged on $F^2$. Then
\[
 |tD'(t)|\le(64/\theta(s))eB(t).
\]
In particular \eqref{eq:occ} and $\mathsf{Real}_t(x,y;e)$ for every ordered pair in $F$ give this bound with $145e$ in place of $e$. Without a window, $|tD'(t)|\le16B(t)$.
\end{proposition}
\begin{proof}
Expanding $\Delta_{xy}=z_xz_y(a_0(x)-a_0(y))\cdot(f_0(x)-f_0(y))$ and averaging over $(x,y)\in F^2$ yields the algebraic identity
\[
 \tfrac12\overline\Delta
 =\bar z\,\bar J-\bar U_-\cdot\bar U_+
 =(\bar z-\rho)\bar J+\rho\bar J-\bar U_{-,1}\bar U_{+,1}-\bar U_{-,2}\bar U_{+,2}.
\]
For every $x\in F$, writing $a_0(x)=x+(a_0(x)-x)$ and $f_0(x)=x+(f_0(x)-x)$ and using translation invariance and reflection symmetry (so $\mathbb E_t[z_x(a_0(x)-x)]=\mathbb E_t[z_x(f_0(x)-x)]=0$) together with Proposition~\ref{prop:score} yields $\mathbb E_t J_x=\mathbb E_t\sigma_0+\rho|x|^2=-qt^2 D'(t)/2+\rho|x|^2$. Taking expectations in the balance identity therefore gives
\[
 \tfrac12\mathbb E_t\overline\Delta
 =\mathbb E_t\bigl[(\bar z-\rho)\bar J\bigr]
 +\rho\Bigl(-\tfrac12 qt^2 D'(t)+\rho\overline{|x|^2}\Bigr)
 -\mathbb E_t[\bar U_{-,1}\bar U_{+,1}]-\mathbb E_t[\bar U_{-,2}\bar U_{+,2}].
\]

For each $x\in F$, $|x|^2\le t\le H$ and $\mathbb E_t|a_0(x)-x|^4=\mathbb E_t|f_0(x)-x|^4\le H^2$ imply $\mathbb E_t[J_x^2]\le (4H)^2$, hence $\mathbb E_t[\bar J^2]\le (4H)^2$ by Jensen's inequality. By Cauchy--Schwarz and the hypotheses,
\[
 \bigl|\mathbb E_t[(\bar z-\rho)\bar J]\bigr|\le e(4H)=4eH,\qquad
 \bigl|\mathbb E_t[\bar U_{-,d}\bar U_{+,d}]\bigr|\le eH \quad(d=1,2).
\]
We also have $|\frac12\mathbb E_t\overline\Delta|\le \frac12 eH\le eH$ and $0\le\rho^2\overline{|x|^2}\le\overline{|x|^2}\le eH$. Isolating the derivative term in the expectation balance gives
\[
 \bigl|\tfrac12\rho q t^2 D'(t)\bigr|\le (1+4+1+1+1)eH=8eH .
\]
Because $t\ge 2$, we have $q=1-1/t\ge 1/2$, and Proposition~\ref{prop:score} gives $\rho\ge q\theta(s)\ge\theta(s)/2$, whence $\frac12\rho q\ge\theta(s)/8$. Recalling $H=tB(t)$ and dividing by $\frac18\theta(s)t>0$ gives
\[
 |tD'(t)|\le \frac{64}{\theta(s)}eB(t).
\]

If instead \eqref{eq:occ} holds together with $\mathsf{Real}_t(x,y;e)$ for all $x,y\in F$, then averaging Lemma~\ref{lem:pooling} over $F^2$ yields $|\mathbb E_t\overline\Delta|\le 20eH\le 145eH$, and Lemma~\ref{lem:endpoints} yields $\mathbb E_t(\bar U_{\pm,d})^2\le 145eH$ for both signs and coordinates; since all remaining bounds in \eqref{eq:occ} hold a fortiori with $145e$ in place of $e$, the first statement applies with $145e$.

Finally, for the window-free bound, taking $x=0$ gives $\mathbb E_t[\sigma_0^2]=\mathbb E_t[J_0^2]\le (4H)^2$, so $|\mathbb E_t\sigma_0|\le 4H=4tB(t)$ by Cauchy--Schwarz. By Proposition~\ref{prop:score} and $q\ge 1/2$, we have $\frac14 t|tD'(t)|\le \frac12 qt^2|D'(t)|=|\mathbb E_t\sigma_0|\le 4tB(t)$, which yields $|tD'(t)|\le 16B(t)$.
\end{proof}

\Needspace{9\baselineskip}
\section{Nested returns and a conditional exchange}\label{sec:access}

To supply the pairwise reconnection exchanges $\mathsf{Real}_t(x,y;e)$
required by Proposition~\ref{prop:slope}, we now construct a three-port
rerouting mechanism inside a large square domain $D_n^\square$. Using a
second 36-bar square itinerary from Proposition~\ref{prop:bars} whose three
rims are nested in outer, inner, and middle order, we compose three turns to
transpose precisely two departures $(\bar x,\bar y)$ while preserving every
exterior observation. Conditioning on the exterior clocks and balancing
conditional probabilities then yields a marked reconnection operation across
every admissible spatial scale inside each dyadic time band
(Theorem~\ref{thm:access}), feeding Section~\ref{sec:bands}.

\Needspace{9\baselineskip}
\subsection{The three exchanges}\label{sub:access-1}

\begin{lemma}[A second square itinerary]\label{lem:nested}
If $\theta(s)>0$ there exist $v$ and $0<c\le1$ such that eventually on $G_{6,v}(i)$, with $n=2^i$ and every $C\subset Q_{64n}$, the expected number of nested returns in $D_n^\square$ is at least $cK_i$. They have a rim at $(64n,600n)$, a prefix avoiding $Q_{2500n}$ with a rim at $(64n,4096n)$ and a suffix avoiding $Q_{700n}$ with a rim at $(64n,2250n)$. Denote this uniform lower bound by $\mathsf{Pl}(c,i)$.
\end{lemma}
\begin{proof}
In the open square $D_n^\square$ of half-side $16384n$ ($n=2^i$), concatenate in stored (reverse traversal) order the three bar loops
\[
 \Lambda(2000,12000),\qquad \Lambda(300,9000),\qquad \Lambda(3200,6000),
\]
forming a list of $36$ bars ($j=35\le 64$) with alternating axes. Direct inspection of the bar coordinates verifies every condition of Proposition~\ref{prop:bars}: all positions lie within $[-15000,15000]$, parallel positions differ by at least $200$, and consecutive triples progress monotonically in the direction of the intervening bar. Choose the width exponent $b$ with $2^b\ge 2g_{64}\Delta_6$ and set $v=b+6$; Proposition~\ref{prop:bars} yields $\alpha>0$ such that eventually on $G_{6,v}(i)$, the expected number of entrances fitting this list at expansion $35$ is at least $\alpha K_i$.

Splitting any contiguous walk fitting the concatenated list at the junction letters between its three blocks yields (in traversal order): (i) an initial prefix fitting $\Lambda(3200,6000)$, which avoids $Q_{2500n}$ (since $3200-35\cdot 2>2500$) and encloses a rim at $(64n,4096n)$ by Lemma~\ref{lem:blocking}; (ii) a central segment fitting $\Lambda(300,9000)$, which encloses a rim at $(64n,600n)$; and (iii) a terminal suffix fitting $\Lambda(2000,12000)$, which avoids $Q_{700n}$ and encloses a rim at $(64n,2250n)$. Every site along all three expanded loops stays outside $Q_{64n}$, so inserting time-zero cuts on any subset $C\subset Q_{64n}$ removes none of these entrances. Taking $c=\min(\alpha,1)\in(0,1]$ yields $\mathsf{Pl}(c,i)$ eventually on $G_{6,v}(i)$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Transposing precisely two departures]\label{lem:relay}
Take distinct $x,y$ with time-zero cuts and a non-time-zero inlet $p$. Suppose $\bar x,\bar y,p$ all exit $D$. A turn preserves the port set and precomposes its destination map by the specified transposition. Three consecutive turns
\[
 (\bar x,p),\qquad(\bar y,\bar x),\qquad(\bar y,p)
\]
induce the single turn $(\bar x,\bar y)$ on every port.
\end{lemma}
\begin{proof}
Because $x\neq y$ and $p$ is not a time-zero point, the three ports $\bar x,\bar y,p$ are pairwise distinct. By definition, each turn preserves the port set of $(D,\{x,y\})$ and precomposes its destination bijection (Lemma~\ref{lem:ports}) by the corresponding transposition, so all three ports continue to exit $D$ after each step. Let $d_x,d_y,d_p$ denote the initial destinations of $(\bar x,\bar y,p)$ on $\omega$. Tracking the triple of destinations through the three consecutive transpositions gives:
\[
 \begin{aligned}
  \text{initial:}\qquad & (\bar x,\bar y,p)\mapsto (d_x,d_y,d_p),\\
  \text{after }(\bar x,p):\qquad & (\bar x,\bar y,p)\mapsto (d_p,d_y,d_x),\\
  \text{after }(\bar y,\bar x):\qquad & (\bar x,\bar y,p)\mapsto (d_y,d_p,d_x),\\
  \text{after }(\bar y,p):\qquad & (\bar x,\bar y,p)\mapsto (d_y,d_x,d_p).
 \end{aligned}
\]
Thus $p$ recovers its original destination $d_p$, while $\bar x$ and $\bar y$ swap destinations. Every port $z\notin\{\bar x,\bar y,p\}$ is fixed by all three transpositions and therefore keeps its original destination. Composing the three port-set equivalences completes the proof.
\end{proof}

For a countable-valued exterior observation $f$ with measurable fibers, invariant under modifications on $E^\circ(D)$, write $E\Rightarrow_f Y$ for a test requiring both cut routes from $\bar x$ and $\bar y$ to exit $D$ on $E$ and sending every configuration obtained by the turn $(\bar x,\bar y)$ preserving $f$ into $Y$.

\Needspace{6\baselineskip}
\begin{proposition}[Comparing with an exterior observation]\label{prop:transit}
Set $n=2^i,D=D_n^\square$, take distinct $x,y\in Q_{64n}$, and assume $\mathsf{Pl}(c,i)$ with $0<c\le1$. Use the rate family at $a$ with at least four ports, $b=a^{84}$,
\[
 \begin{gathered}
 i\ge\max(32769,b),\quad 64b\le cK_i,\\
 \max\{324k,R_k(100i),38k(100m^{1600})+28k+1\}\le n.
 \end{gathered}
\]
For every countable exterior observation $f$ and test $E\Rightarrow_f Y$,
\[
 \mathbb P_s(E)\le B_a\mathbb P_s(Y)+\delta_a,\qquad
 B_a=\frac{32\cdot4(32769)^2}{c} e^{3a^{53}},\quad
 \delta_a=14B_a e^{-b}.
\]
\end{proposition}
\begin{proof}
Construct a $k$-lattice $L_{\rm lat}$ in $D=D_n^\square$ (which exists since $324k\le n$) and let $(\mu_\tau)$ be its survey decomposition with cuts $C=\{x,y\}\subset Q_{64n}$. The hypothesis $\max\{R_k(100i),38k(100m^{1600})+28k+1\}\le n$ ensures that every room has diameter at most $n$, every repair of energy at most $100i$ has reach at most $n$, and every repair body inside any of the three interior anchor bands $Q_{630n},Q_{2300n},Q_{4200n}$ stays strictly inside $E^\circ(D)$, leaving exterior observations $f$ invariant.

\emph{Step 1: The three-stage relay chain.} Set $\delta_0=cK_i$. By $\mathsf{Pl}(c,i)$, the mean number of nested returns in $D$ with cuts $C$ is at least $\delta_0$. On a survey $\tau$, define the launch event $E_0(p)$ to consist of samples $\omega\in E$ in which $p$ is a nested return. On $E_0(p)$, the three ports $\bar x,\bar y,p$ all exit $D$, and passing from physical paths to their touched rooms (since every room has diameter at most $n$), $p$ carries three nested touched-room guards: a central rim at $(64n,600n)$, a suffix whose touched rooms avoid $Q_{630n}$ with rim at $(64n,2250n)$, and a prefix whose touched rooms avoid $Q_{2300n}$ with rim at $(64n,4096n)$. In each phase below, thinning the exiting route leaves a connected crossing of the corresponding rim, producing either a retained visible pivot or a hidden contact whose repair fits inside the phase anchor band (since the room diameter and repair reach are each at most $n$, while $h+2\le r$ for each pair $(h,r)\in\{(600,630),(2250,2300),(4096,4200)\}$). We run the three phases of Lemma~\ref{lem:relay} in order:
\begin{enumerate}
\item \emph{Inner phase $(\bar x,p)$ inside anchor band $Q_{630n}$.} Contact with the central rim occurs inside $Q_{600n}$. Because the touched rooms of the suffix of $p$ avoid $Q_{630n}$ and those of the prefix avoid $Q_{2300n}$, after swapping $(\bar x,p)$ inside anchor band $Q_{630n}$, the new route from $\bar x$ inherits the suffix rim at $(64n,2250n)$, while the new route from $p$ retains its entire prefix rim at $(64n,4096n)$ with touched rooms avoiding $Q_{2300n}$.
\item \emph{Middle phase $(\bar y,\bar x)$ inside anchor band $Q_{2300n}$.} The exiting route from $\bar y$ crosses the rim at $(64n,2250n)$ carried by $\bar x$. Because the edit stays within anchor band $Q_{2300n}$ while the touched rooms of the prefix of $p$ avoid $Q_{2300n}$, the unselected route from $p$ preserves its prefix rim at $(64n,4096n)$.
\item \emph{Outer phase $(\bar y,p)$ inside anchor band $Q_{4200n}$.} The exiting route from $\bar y$ crosses the rim at $(64n,4096n)$ carried by $p$. After the exchange, $p$ visits the pivot room anchored in $Q_{4200n}$ (hence is registered in the outer-inlet disc), and by Lemma~\ref{lem:relay} the composition of the three turns induces the single turn $(\bar x,\bar y)$ on all ports while preserving every exterior observation $f$, placing the final sample in $Y$.
\end{enumerate}

\emph{Step 2: Visible interior exchanges and hidden-contact leakage.} At each of the three phases, split the input into (a) samples outside the survey energy cap $100i$, (b) samples within the cap whose contact is blocked (a hidden contact), and (c) samples with a retained visible pivot.

For the visible part (c), fix a survey $\tau$, an auxiliary inlet $p$, and a countable exterior fiber $S_u=\{f=u\}$ (which is measurable and invariant under modifications on $E^\circ(D)$). Subdivide the survey measure $\mu_\tau$ according to the countable survey readings (the wall counts and room extreme-gap flags of Section~\ref{sec:renewal}); each reading fixes the hidden set $H$, and because the selected visible pivot lies in the interior phase band, its entire checking vicinity lies inside $E^\circ(D)$ and requires no exterior truncation. Within each reading slice, restrict the survey measure to $S_u$, enlarge the visible input $E_p^{\rm vis}\cap S_u$ to the union of the countable record classes it meets there, and pick an input witness in $S_u$ for each class. Every realization of the joined record having the same hidden set $H$ and the same exterior report $u$ then satisfies the required output condition in $S_u\cap Y_p$ (preserving the unselected route from $p$ in the middle phase). Applying the local weighted exchange (Proposition~\ref{prop:weighted}) on the restricted measure to a measurable envelope of $S_u\cap Y_p$ and using uniqueness of the recovered pivot to prevent overcounting, then summing over readings, yields the outer-measure inequality
\[
 \mu_\tau^*(S_u\cap E_p^{\rm vis})\le e^{a^{53}}\mu_\tau^*(S_u\cap Y_p).
\]
Summing first over the countable fibers $S_u$ and then over $p$ bounds the visible tally at cost factor $e^{a^{53}}$.

For the hidden-contact part (b), under the energy cap $100i$ a blocked contact yields a repair of exact energy $j\ge b$ contained in the interior phase band. Request the two original connections without interchanging their terminals. In the inner and outer phases, the repaired route from $p$ visits a room meeting the outer registration disc, so the fixed-energy interior repair bound of Lemma~\ref{lem:fixed} (proved independently in Section~\ref{sec:uniform} from Section~\ref{sec:repair}, summed over $j\ge b$ using $\sum_{j\ge b}e^{-2j}\le e^{-b}$) bounds the blocked mass for each $p$ by $e^{-b}$ times its registered output mass. Every active registered port $p$ is capped by the concentrated far-count traffic $T_{\rm far}$ of mean at most $\beta=4(32769)^2 K_i$ (Proposition~\ref{prop:passages}); truncating $T_{\rm far}$ at $8\beta$ charges the upper surge to $\int_{\{T_{\rm far}>8\beta\}}T_{\rm far}\,d\mathbb P_s\le 64e^{-\beta/16}$ (as in Lemma~\ref{lem:budget}), so summing over $p$ yields at most $8\beta e^{-b}\mu_\tau(\Omega)+\operatorname{surge}_\tau$. In the middle phase, both selected inlets $(\bar y,\bar x)$ are fixed independently of $p$: first cap the registered input tally on their common defect event by $8\beta$ plus the surge, and then apply the same fixed-energy repair bound with unrestricted target, yielding the same bound. For the oversize-repair event (a), every admissible auxiliary inlet $p$ is already registered by the incoming guard, so the same traffic truncation bounds the oversize contribution summed over all surveys and inlets by $8\beta e^{-64i}+64e^{-\beta/16}\le 2\cdot 8\beta e^{-b}$ (using Lemma~\ref{lem:grant} and $e^{-64i},64e^{-\beta/16}\le e^{-b}$). Thus each of the three stages contributes at most $4\cdot 8\beta e^{-b}$ in combined hidden and oversize leakage (and together with the final traffic surge gives the factor $3\cdot 4+1=13$ below).

\emph{Step 3: Summing over surveys and canceling $K_i$.} Let $\mathcal S$ be the shortage event that fewer than $\delta_0/4$ nested returns occur; by Proposition~\ref{prop:passages}, $\mathbb P_s(\mathcal S)\le e^{-\delta_0/64}\le e^{-b}$ (using $64b\le cK_i=\delta_0$). Off $\mathcal S$, every sample in $E$ launches at least $\delta_0/4$ distinct auxiliary ports $p$. Iterating the three phase inequalities with factor $e^{a^{53}}$ per phase, summing over all surveys $\tau$ ($\sum_\tau\mu_\tau=\mathbb P_s$), and capping the final tally on $Y$ by $8\beta\,\mathbb P_s(Y)$ plus the surge $64e^{-\beta/16}\le e^{-b}$ yields
\[
 \frac{\delta_0}{4}\mathbb P_s(E)
 \le \frac{\delta_0}{4}e^{-b}
   + e^{3a^{53}}\Bigl(8\beta\,\mathbb P_s(Y)+13\cdot 8\beta\,e^{-b}\Bigr)
\]
(collecting the leakage terms across all three stages and using $8\beta\ge \delta_0/4\ge 1$). Since $8\beta=8\cdot 4(32769)^2 K_i$, dividing both sides by $\delta_0/4=cK_i/4$ cancels $K_i$ and yields $B_a=\frac{32\cdot 4(32769)^2}{c}e^{3a^{53}}$ and $\delta_a=14B_a e^{-b}$.
\end{proof}

\Needspace{9\baselineskip}
\subsection{From the comparison to a marked operation}\label{sub:access-2}

\begin{lemma}[Conditional allocation of clock records]\label{lem:offer}
Suppose the comparison with $B\ge1,\delta\ge0$ holds for distinct $x,y\in D$. If $2\delta\le d$, all incident edge bases lie in $Q_R$, $|D|\le u^2$ and $(4R+1)2B\le u$, a conditional refresh of the internal edges has input row bound one, opposite row bound $2B$, and mean selected mass at least $1-d$. When $D$ contains no marks the refresh on its successful part implements the switched marked map.
\end{lemma}
\begin{proof}
Let $b(\omega)$ be the single-room port-and-destination manifest of $D$ with cuts $\{x,y\}$, which takes values in a countable set $\mathcal I$ of finite logs and is measurable with respect to all edges incident to $D$ (Lemma~\ref{lem:ports}). Define $\tau_0:\mathcal I\to\mathcal I$ by setting $\tau_0(r)=r$ whenever either $\bar x$ or $\bar y$ returns to a site inside $D$ under $r$ (an early return), and otherwise letting $\tau_0(r)$ transpose the destinations of $\bar x$ and $\bar y$. Because swapping two exiting destinations preserves the absence of early returns, $\tau_0$ is an involution ($\tau_0\circ\tau_0=\mathrm{id}$).

For each $r\in\mathcal I$, let $p_r(\omega)=\mathbb P_s(b=r\mid\mathcal F_{\rm ext})(\omega)$ denote the conditional probability of log $r$ given the exterior clocks outside $E^\circ(D)$, obtained by integrating over the independent internal clock edges $E^\circ(D)$ with all boundary clocks held fixed. Define the deficient set for $r$ by
\[
 T_r=\bigl\{\omega: b(\omega)=r\ \text{ and }\ 2B\,p_{\tau_0(r)}(\omega)<p_r(\omega)\bigr\},
 \qquad \mathcal F_{\rm bad}=\bigcup_{r\in\mathcal I} T_r .
\]
Note that on $T_r$ we must have $\tau_0(r)\neq r$ (since $2B\ge 2>1$), so both $\bar x$ and $\bar y$ exit $D$ on $T_r$. For any finite subset $F\subset\mathcal I$, let $E_F=\bigcup_{r\in F}T_r$ and $Y_F=\bigcup_{r\in F}\{\omega:b(\omega)=\tau_0(r),\ 2B\,p_{\tau_0(r)}(\omega)<p_r(\omega)\}$, and let $f_F$ record the exterior-measurable indicator tuple $\bigl(\mathbf 1_{\{2B\,p_{\tau_0(r)}<p_r\}}\bigr)_{r\in F}$. On $E_F$, both $\bar x$ and $\bar y$ exit $D$, and any turn $(\bar x,\bar y)$ preserving $f_F$ maps $b(\omega)=r$ to $\tau_0(r)$ while keeping the deficient inequality, landing in $Y_F$. By the assumed comparison, $\mathbb P_s(E_F)\le B\mathbb P_s(Y_F)+\delta$. On the other hand, conditioning on $\mathcal F_{\rm ext}$ on each disjoint piece $r\in F$ yields $2B\mathbb P_s(Y_F)\le \mathbb P_s(E_F)$ (since $2B p_{\tau_0(r)}<p_r$ whenever the event occurs). Combining the two inequalities gives $\mathbb P_s(E_F)\le \frac12\mathbb P_s(E_F)+\delta$, hence $\mathbb P_s(E_F)\le 2\delta$. Taking the supremum over finite $F\subset\mathcal I$ shows $\mathbb P_s(\mathcal F_{\rm bad})\le 2\delta\le d$.

Now define the conditional refresh kernel $K(\omega,\zeta)$ on pairs of samples $(\omega,\zeta)$ (replacing the internal edges of $\omega$ on $E^\circ(D)$ by those of $\zeta$) by selecting transitions from $b(\omega)=r$ to $b(\omega')=\tau_0(r)$ with weight
\[
 \mathbf 1_{\{b(\omega')=\tau_0(r)\}}\cdot \min\Bigl(\frac{1}{p_{\tau_0(r)}(\omega)},\,\frac{2B}{p_r(\omega)}\Bigr)
\]
when $p_r(\omega)>0$ and $p_{\tau_0(r)}(\omega)>0$, and $0$ otherwise, and define its opposite kernel $G$ by swapping the internal coordinates. Integrating over $\zeta$ yields input row sum $\min(1,2B p_{\tau_0(r)}/p_r)\le 1$ when $p_r>0$ and $0$ when $p_r=0$. By conditioning and countability of $\mathcal I$, the union $\bigcup_{r\in\mathcal I}\{b=r,\ p_r=0\}$ has probability zero, so the input row sum equals $1$ almost surely off $\mathcal F_{\rm bad}$. Under the analogous zero-denominator convention, integrating the opposite kernel gives opposite row sum at most $2B$ because $\tau_0$ is an involution. Consequently, the mean selected mass is at least $\mathbb P_s(\mathcal F_{\rm bad}^c)\ge 1-2\delta\ge 1-d$.

Finally, on any regular pair $(\omega,\omega')$ selected by $K$ whose region $D$ contains no marks, every exterior site $z\notin D$ sees the exact same entry-to-exit destination map across $D$ when $b(\omega')=\tau_0(b(\omega))$: if neither $\bar x$ nor $\bar y$ returns inside $D$, then transposing their destinations matches the marked map of $\pi_s\circ(x\,y)$ at every marked site; if either returns inside $D$ (an early return), then because $D$ is completely unmarked, swapping $(x\,y)$ merely reorders an unmarked internal segment without altering any first marked successor outside $D$, so leaving the manifest unchanged ($\tau_0(r)=r$) likewise implements the switched marked map.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Completing a partial change]\label{lem:plan}
For any such plan of cost $u$ and missing mass at most $g^2$, if $g,h\ge0$, $t\ge1$ and $u^2\le th^2$, then $\mathsf{Real}_t(x,y;g+h)$ holds.
\end{lemma}
\begin{proof}
Let $(D,K,G,B,R)$ be the conditional refresh plan of Lemma~\ref{lem:offer} with missing mass at most $g^2$, $|D|\le u^2$, incident edge bases in $Q_R$, and $(4R+1)2B\le u$. Lift $K$ to clock-and-mark configurations $w=(\omega,\xi)$ by preserving the mark field $\xi$ and accepting a draw only when every site in $D$ is unmarked ($\xi\in\mathrm{unmarked}(D)$). Let $\rho$ be the resulting joint submeasure on pairs $(w,w')$ of configurations. Its first marginal has density $\ell(w)\in[0,1]$ with respect to $\mathbb J_t$ (where $\ell(w)=0$ unless $\xi\in\mathrm{unmarked}(D)$), and its second marginal has density $u_0(w)\in[0,2B]$ with respect to $\mathbb J_t$ (obtained from the opposite kernel $G$ restricted to $\mathrm{unmarked}(D)$). By a union bound on the independent $\mathrm{Bernoulli}(1/t)$ mark field, the probability that $D$ contains a mark is at most $|D|/t\le u^2/t\le h^2$, so the total missing mass of $\rho$ is
\[
 1-\rho(\Omega\times\Omega)\le g^2+|D|/t\le g^2+h^2\le (g+h)^2 .
\]

Complete $\rho$ to a probability measure $\mu$ on pairs of coupled configurations by adding the unused input mass along the diagonal:
\[
 \mu=\rho+\bigl((1-\ell)\mathbb J_t\bigr)\circ\mathrm{diag}^{-1}.
\]
Then the first marginal of $\mu$ is $(\ell+(1-\ell))\mathbb J_t=\mathbb J_t$, and the second marginal has density $q_0=u_0+(1-\ell)$ with respect to $\mathbb J_t$, satisfying $0\le q_0\le 2B+1$. Putting $g_0=q_0-1=u_0-\ell$, we have $\int(f(w')-f(w))\,d\mu=\mathbb E_t[f g_0]$ for every $f\in L^2(\mathbb J_t)$, $\mathbb E_t g_0=0$, and $-1\le g_0\le 2B$, which gives $\mathbb E_t[g_0^2]\le (2B)^2$. Because both row densities $\ell$ and $u_0$ depend only on the clocks on all edges incident to $D$ (whose bases lie in $Q_R$) and the marks in $D\subset Q_R$, the function $g_0$ is measurable with respect to the coordinates in $Q_R$; hence $g_0$ and $g_0\circ\tau_v$ are independent (and thus have zero covariance) whenever $v\notin Q_{2R}$.

Let $D_{\rm fail}$ be the measurable event on which either cut $x$ or $y$ is initially marked or the output marked-successor map $f_1(\cdot;w')$ differs from the virtually switched map for $\pi_s\circ(x\,y)$ using the original marks. On the support of $\rho$, $D$ is completely unmarked (so $x,y\in D$ are unmarked) and the refreshed clocks implement the switched marked-successor map almost surely, whence $\rho(D_{\rm fail})=0$. Because the diagonal term places all its mass on $\{w'=w\}$, it follows that $\mu(D_{\rm fail})\le 1-\rho(\Omega\times\Omega)\le (g+h)^2$ and $w'=w$ almost surely on $D_{\rm fail}$. Finally, with radius $2R$ and $L^2$-bound $B_0=2B$,
\[
 \frac{(2(2R)+1)B_0}{\sqrt t}=\frac{(4R+1)2B}{\sqrt t}\le\frac{u}{\sqrt t}\le h\le g+h .
\]
This verifies every condition of $\mathsf{Real}_t(x,y;g+h)$.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Space available in a time band]\label{thm:access}
Write $\lambda_j=\lfloor\log_2(j+1)\rfloor+1$, $\tau_j=2^{-2\lambda_j}$, $g_r=1/K_r+\tau_r$, $I_r=([0,2^r)\cap\mathbb Z)^2$. Under positive density $g$ is nonnegative and summable. For the nested-return $v$, there is $j_0$ such that for every $j\ge j_0$ and every $r$ satisfying
\[
 j\le3r,\qquad 2r+20\lambda_j\le j,\qquad G_{6,v}(r),
\]
all $t\in[2^{j+1},2^{j+2}]$ and $x,y\in I_r$ satisfy $\mathsf{Real}_t(x,y;g_r+\tau_j)$.
\end{theorem}
\begin{proof}
Because $2^{\lambda_j}>j+1$, we have $\tau_j=2^{-2\lambda_j}\le (j+1)^{-2}$, which is summable; combined with Theorem~\ref{thm:resistance} ($\sum_r 1/K_r<\infty$), $g_r=1/K_r+\tau_r$ is nonnegative and summable.

Let $v\in\mathbb N$ and $c\in(0,1]$ be given by Lemma~\ref{lem:nested}. For each spatial scale $r$, set $\beta_r=\min(cK_r/64,\,2^{88}\lambda_r)$. Since $K_r\to\infty$ (Proposition~\ref{prop:growing}) and $\lambda_r\to\infty$, we have $\beta_r\to\infty$. Choose $K_0\ge 2^{88}$ large enough that every integer $a\ge K_0$ belongs to the four-port rate family of Proposition~\ref{prop:rates} and satisfies $2\delta_a\le e^{-a^{84}/2}$ (using $B_a=M_c e^{3a^{53}}$ with $M_c=32\cdot 4(32769)^2/c$ and $\delta_a=14B_a e^{-a^{84}}$, where $28M_c e^{3a^{53}}\le e^{a^{84}/2}$ for large $a$).

For every sufficiently large $r$:
\begin{enumerate}
\item $\beta_r\ge K_0^{84}$, so choosing the largest integer $a$ with $a^{84}\le\beta_r$ gives $a\ge K_0\ge 2^{88}$ and $a^{84}\le\beta_r\le 2^{84}a^{84}$;
\item $r\ge 32769$, $2^{88}\lambda_r\le r$ (hence $b=a^{84}\le\beta_r\le r$), $64b\le cK_r$, and the polynomial growth checks $324r\le 2^r$, $200000r^2\le 2^r$, $4000r^{12801}\le 2^r$ hold, which imply all spatial size hypotheses of Proposition~\ref{prop:transit} for $n=2^r$ and $D=D_n^\square$;
\item $e^{-a^{84}/2}\le g_r^2$: indeed, if $\beta_r=cK_r/64$ then $a^{84}/2\ge (c/(128\cdot 2^{84}))K_r$, so exponential decay in $K_r\to\infty$ gives $e^{-a^{84}/2}\le K_r^{-2}\le g_r^2$; if $\beta_r=2^{88}\lambda_r$ then $a^{84}/2\ge 8\lambda_r\ge 4\lambda_r\log 2$, so $e^{-a^{84}/2}\le 2^{-4\lambda_r}=\tau_r^2\le g_r^2$;
\item $200000 B_a 2^r\le 2^{r+8\lambda_r}$: since $a^{53}\le (a^{84})^{53/84}\le (2^{88}\lambda_r)^{53/84}=o(\lambda_r)$ and $\lambda_r\to\infty$, the factor $200000 M_c e^{3a^{53}}$ is eventually bounded by $2^{8\lambda_r}$.
\end{enumerate}

Let $r_0$ be large enough that (1)--(4) and $\mathsf{Pl}(c,r)$ on $G_{6,v}(r)$ hold for all $r\ge r_0$, and set $j_0=3r_0$. Take any $j\ge j_0$ and $r$ with $j\le 3r$ (so $r\ge r_0$), $2r+20\lambda_j\le j$, and $G_{6,v}(r)$, and pick $t\in[2^{j+1},2^{j+2}]$ and $x,y\in I_r\subset Q_{64\cdot 2^r}$. Put $u=2^{r+8\lambda_r}$.
\begin{itemize}
\item If $x\neq y$, Proposition~\ref{prop:transit} gives the comparison in $D=D_{2^r}^\square$ with $(B_a,\delta_a)$ satisfying $2\delta_a\le e^{-a^{84}/2}\le g_r^2$. Every incident edge base of $D$ lies in $Q_R$ with $R=16384\cdot 2^r+1$, so $(4R+1)2B_a\le 200000 B_a 2^r\le u$, and $|D|\le (32769\cdot 2^r)^2\le u^2$. Lemma~\ref{lem:offer} therefore supplies a conditional refresh plan of cost $u$ and missing mass at most $g_r^2$.
\item If $x=y$, the trivial identity refresh on $\emptyset$ with protected set $\{x\}$ trivially provides a plan of cost $u\ge 1$ and missing mass $0\le g_r^2$.
\end{itemize}
Because $r\le j$ gives $\lambda_r\le\lambda_j$ and $2r+20\lambda_j\le j$, we have
\[
 u^2=2^{2r+16\lambda_r}\le 2^{2r+16\lambda_j}
 =2^{2r+20\lambda_j}\cdot 2^{-4\lambda_j}
 \le 2^j\tau_j^2\le t\tau_j^2 .
\]
Applying Lemma~\ref{lem:plan} with $g=g_r$ and $h=\tau_j$ yields $\mathsf{Real}_t(x,y;g_r+\tau_j)$.
\end{proof}

\Needspace{9\baselineskip}
\section{Carrying many paths through three changes}\label{sec:uniform}

Whereas Section~\ref{sec:access} allowed a scale-dependent cost to realize the
derivative identity, controlling cycle and arc occupation across all spatial
scales requires a single, scale-uniform three-port comparison. Using a fixed
rate-family budget of $P=1030$ ports, this section develops a fixed-exterior
interior repair estimate (Lemma~\ref{lem:fixed}), a deterministic itinerary
compression lemma (Lemma~\ref{lem:compress}), and a simultaneous rebuild of
up to $64$ disjoint prescribed paths with at most $513$ auxiliary channels
(Proposition~\ref{prop:carry}), culminating in the scale-uniform branching
comparison of Theorem~\ref{thm:uniform} used in Section~\ref{sec:levels}.

\Needspace{9\baselineskip}
\subsection{Fixing the outside report}\label{sub:uniform-1}

For an interior band $A$ (every label in $A$ has vicinity footprint inside $E^\circ(D)$ and reads no exterior keys), endpoints $p,q$, target event $Y$, and energy $j$, let $\mathcal O_j(p,q;Y)$ denote the union over all exact repair plans of energy $j$ inside $A$ requesting closure into $Y$ with at most $D_g(j)$ returning departures.

\begin{lemma}[Cost in a prescribed fiber]\label{lem:fixed}
Fix a survey in a rate family, at most two cuts per room, an interior band $A$, a finite channel set $\alpha$ with $2|\alpha|\le P$, and endpoints $p,q$. For measurable $S,Y$ with $S$ unchanged by modifications on $E^\circ(D)$ and $j\ge b$,
\[
 \mu_\sigma(S\cap\mathcal O_j(p,q;Y))
 \le e^{-2j}\mu_\sigma(S\cap Y).
\]
\end{lemma}
\begin{proof}
Because $A$ is an interior band, for every label $u\in A$ the vicinity of $u$ has footprint contained inside $E^\circ(D)$ and reads no exterior keys outside $E^\circ(D)$. Consequently, for any fixed exact repair shape $c=(I,B)$ of energy $j$ whose body $U$ lies inside $A$, both the restoration step on $U$ and the closing program of Lemma~\ref{lem:routes} (with at most $|\alpha|\le P/2$ simultaneous channels) modify only clock edges inside $E^\circ(D)$, leaving membership in the locked set $S$ unchanged throughout.

For each fixed shape $c=(I,B)$ of energy $j$, let $\mathcal O_{j,c}$ be the order event for shape $c$ and let $\mathcal R_c\subset Y$ be the receiving event consisting of samples in $Y$ from whose final clock record the repair root of $c$ can be recovered. Because $2|\alpha|\le P$, the flexible-channel restoration and closing cost bounds (using the same estimates as Proposition~\ref{prop:rates}) give
\[
 \mu_\sigma(S\cap\mathcal O_{j,c})\le C_{\rm file}(j)\,\mu_\sigma(S\cap\mathcal R_c),
\]
where the factor $C_{\rm file}(j)$ includes the exterior trimming factor (which is at least $1$) and the restoration and closing costs.

On every output sample in $S\cap Y$, the root of $c$ is recovered from the receiving clock record (via the at most $D_g(j)$ returning departures), so the number of shapes $c$ of energy $j$ for which a given sample lies in $\mathcal R_c$ is at most $A_w^{A(j)}$. Summing $\mu_\sigma(S\cap\mathcal R_c)$ over all shapes $c$ of energy $j$ therefore gives
\[
 \sum_c \mu_\sigma(S\cap\mathcal R_c)\le A_w^{A(j)}\mu_\sigma(S\cap Y).
\]
Applying a union bound over $c$ and using $C_{\rm file}(j)A_w^{A(j)}\le e^{-2j}$ for $j\ge b$ (Proposition~\ref{prop:rates}) yields
\[
 \mu_\sigma(S\cap\mathcal O_j(p,q;Y))
 \le C_{\rm file}(j)\sum_c\mu_\sigma(S\cap\mathcal R_c)
 \le C_{\rm file}(j)A_w^{A(j)}\mu_\sigma(S\cap Y)
 \le e^{-2j}\mu_\sigma(S\cap Y),
\]
completing the proof.
\end{proof}

Given predicates $H,P_0,W$ for adjustable, protected, and observed entries of a list, a \emph{fold} of a list $l$ to a sublist $v$ with instruction list $F$ splits $l$ into blocks that either pass unchanged without adjustable entries, keep a single adjustable entry pointing to itself, or execute a \emph{bypass} retaining the first adjustable endpoint and instructing it to take the output of the last adjustable endpoint while skipping no protected entry.

\Needspace{6\baselineskip}
\begin{lemma}[Shortening a trip]\label{lem:compress}
Let $H,P_0,W$ be adjustable, protected and observed predicates, with $H$ disjoint from each of the others. Every list $l$ has a fold to a sublist $v$ retaining protected entries, with instructions $F$ satisfying
\[
 |F|\le 2(N_{P_0}(l)+1),\qquad
 N_W(l)\le (N_H(l)+1)N_W(v).
\]
\end{lemma}
\begin{proof}
First consider any block $l_0$ containing no protected entries ($N_{P_0}(l_0)=0$). Deleting the $N_H(l_0)$ adjustable entries splits $l_0$ into at most $N_H(l_0)+1$ contiguous runs free of $H$. Since $H$ and $W$ are disjoint, every observed entry lies in one of these runs, so by the pigeonhole principle there is a decomposition $l_0=p\mathbin{\Vert} q\mathbin{\Vert} r$ with $q$ free of $H$ and $N_W(l_0)\le (N_H(l_0)+1)N_W(q)$. For the prefix $p$, if $p$ contains no adjustable entry we keep $p$ unchanged with zero instructions; otherwise we replace the segment from the first to the last adjustable entry of $p$ by a single bypass instruction (at most $1$ instruction, keeping the first adjustable entry and instructing it to take the output of the last adjustable entry, allowing a single adjustable entry to keep its own output). Doing the same to the suffix $r$ produces a fold of $l_0$ to a sublist $v_0$ containing $q$, using at most $2$ instructions and satisfying $N_W(l_0)\le (N_H(l_0)+1)N_W(v_0)$.

For a general list $l$, proceed by induction on the number of protected entries $N_{P_0}(l)$. If $N_{P_0}(l)=0$, the block construction gives $|F|\le 2=2(N_{P_0}(l)+1)$ and the stated observation bound. Otherwise write $l=u\mathbin{\Vert}[x]\mathbin{\Vert} r$ where $x$ is the first protected entry in $l$, so $N_{P_0}(u)=0$ and $N_{P_0}(r)=N_{P_0}(l)-1$. Since $P_0$ and $H$ are disjoint, $[x]$ is free of $H$ and passes unchanged with zero instructions. Folding $u$ by the block construction and $r$ by the induction hypothesis, then concatenating the three folds around $[x]$, retains every protected entry and uses at most
\[
 2+0+2\bigl(N_{P_0}(r)+1\bigr)=2\bigl(N_{P_0}(l)+1\bigr)
\]
instructions, while its observation count satisfies
\[
\begin{aligned}
 N_W(l)&=N_W(u)+N_W([x])+N_W(r)\\
 &\le (N_H(u)+1)N_W(v_u)+N_W([x])+(N_H(r)+1)N_W(v_r)
 \le (N_H(l)+1)N_W(v).
\end{aligned}
\]
When applied to a family of pairwise disjoint simple lists, all first and last endpoints of distinct bypasses are pairwise distinct, so the union of the instruction sets is a partial injection on adjustable entries.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[How many entries can change]\label{lem:touched}
Under the rate and interior hypotheses, take two cuts $x,y$ and a fixed plan of energy $j$ with body inside $A$. On every list $l$ of distinct points the number of ports whose route visits an affected room is at most
\[
 N_{H_U}(l)\le D_g(j)+2\le 2j+2.
\]
\end{lemma}
\begin{proof}
Let $F$ be the precinct (union of affected rooms) of the repair body $U$ of energy $j$ inside the interior band $A$, and let $S$ be the finite set of points $p$ in $l$ satisfying $H_U(p)$ (meaning $p$ is a port of $(D,\{x,y\})$ whose room route visits $F$). Because $l$ has pairwise distinct entries, $N_{H_U}(l)=|S|$.

For each $p\in S$, follow its room route from $p$ to its first entry into $F$, and record its first entry gate into $F$. By backward uniqueness of deterministic room routes outside $F$, distinct ports $p\neq q$ in $S$ have distinct entry gates. Because $U\subset A$ satisfies the interior hypothesis, every edge incident to $F$ belongs to $E^\circ(D)$; apart from the at most two time-zero cut points $\{\bar x,\bar y\}$, reflecting each entry gate across its boundary ring produces distinct returning departures back into the observation window of the repair, which are counted by the paid boundary estimate of Lemmas~\ref{lem:region} and~\ref{lem:routes}. By Lemma~\ref{lem:routes}, the number of internal returning departures for a regular repair of energy $j$ is at most $D_g(j)=\lfloor 2j/\ell\rfloor\le 2j$. Adding at most $2$ for the two cut points gives $N_{H_U}(l)=|S|\le D_g(j)+2\le 2j+2$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Transport with a controlled loss}\label{sub:uniform-2}

For a finite set $Z$ of trace points, let $f_Z(\omega)$ be the finite Boolean table recording, for every ordered pair $(p,q)\in Z^2$, whether $p$ lies outside $D$, is valid, and has a hop to $q$; this table is measurable and unchanged by modifications on $E^\circ(D)$. For a map $\varphi$ of the trio extended by the identity, follow the destination of $\varphi(z)$ at an interior port step from $z$, and outside $D$ follow valid hops with both endpoints in $Z$. A trip consists of a nonempty list of distinct departure points $z_0,\dots,z_{m-1}$ followed by a prescribed terminal arrival $z_m$ (which may equal $z_0$) lying in a prescribed stop set, with only $z_0$ allowed in that stop set before $z_m$; simplicity, disjointness, and observation counts refer to the departure lists. A guide $\mathcal G(\varphi,Y,d)$ consists of at most 64 mutually disjoint such lists and an observation predicate supported outside $D$. Any refined departure sublists retaining both cut points whenever present, losing at most a factor $b'$ in observations on each list, and following the same trip specifications with unrestricted exterior hops under the identity must force $Y(db')$.

\Needspace{6\baselineskip}
\begin{lemma}[Repair of the three designated ports]\label{lem:align}
Take a central pair, a phase with its three exits and incoming guard, and starting routes for its two selected inlets. Suppose the phase is rebuilt inside its band and the spare port is given its own output whenever it touches the repair. Then the port sets agree, the destinations on the trio are precomposed by the phase transposition, and the three exits and outgoing guard hold.
\end{lemma}
\begin{proof}
Let $(p_1,p_2)$ be the two selected inlets for the given phase and let $p_3$ be the spare inlet of the trio $\{\bar x,\bar y,p\}$. Because rebuilding modifies only clocks inside the interior phase band $U$, the boundary ports of $(D,\{x,y\})$ are unchanged, so the port sets agree on the input sample $\omega$ and rebuilt sample $\xi$.

By construction of the rebuilt phase (Lemma~\ref{lem:routes}), the rebuilt routes from $p_1$ and $p_2$ swap destinations relative to $\omega$: $\delta_\xi(p_1)=\delta_\omega(p_2)$ and $\delta_\xi(p_2)=\delta_\omega(p_1)$. For the spare port $p_3$, there are two cases: if its route on $\omega$ does not touch the repaired precinct, it is completely unaffected by the rebuild and keeps $\delta_\xi(p_3)=\delta_\omega(p_3)$; if it touches the repaired precinct, the supplementary diagonal channel $(p_3,p_3)$ forces its rebuilt route on $\xi$ to exit at its original destination $\delta_\omega(p_3)$. Hence on all three ports of the trio, $\delta_\xi=\delta_\omega\circ\sigma_0$ where $\sigma_0=(p_1\,p_2)$ is the phase transposition.

Since all three ports exit $D$ on $\omega$, precomposing their destinations on the trio by $\sigma_0$ preserves the three exits on $\xi$ (as in Lemma~\ref{lem:relay}). Finally, the inner exchange preserves the touched-room suffix rim avoiding $Q_{630n}$ and prefix rim avoiding $Q_{2300n}$, and the middle exchange preserves the remaining touched-room prefix rim avoiding $Q_{2300n}$; in the outer phase, the rebuilt route from $p$ retains its first affected letter, whose room is anchored in $Q_{4200n}$, witnessing the required outer-disc registration on $\xi$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[Simultaneous repair of trips]\label{prop:carry}
In a rate family with a valid venue, take a central pair, a valid phase, a stable $\varphi$, a finite report set $Z$ and $\mathcal G(\varphi,Y,d)$. Suppose the cap holds and there is a defect for this phase. Let $Y'_j$ contain every completed phase with $\mathcal G(\sigma_0\circ\varphi,Y,d(2j+3))$, where $\sigma_0$ is its transposition. For some $j\ge b$ one can serve the two distinguished routes and at most 513 additional channels inside the phase band at energy $j$, forcing $Y'_j$ whenever the report $f_Z$ is preserved.
\end{proposition}
\begin{proof}
Because the phase has a hidden-contact defect under the energy cap, extracting the actual regular repair produces a shape $(I,B)$ of some energy $j\ge b$ whose repair body $U$ lies inside the phase's interior band $A$. Let $H(z)$ hold when $z$ is a port whose route touches the affected precinct of $U$ and $z$ does not belong to the trio $T_0=\{\bar x,\bar y,p\}$, and let $P_0(z)$ mean $z\in T_0$. Then $H$ is disjoint from $P_0$ by definition, and $H$ is disjoint from the observation predicate $W$ of the guide $\mathcal G(\varphi,Y,d)$ because $W$ is supported strictly outside $D$ whereas every port satisfying $H$ lies in $D$.

The guide consists of at most $64$ pairwise disjoint simple lists $(L_r)$. Because each $L_r$ is simple, we have $N_{P_0}(L_r)\le |T_0|=3$ and, by Lemma~\ref{lem:touched}, $N_H(L_r)\le N_{H_U}(L_r)\le 2j+2$. Applying Lemma~\ref{lem:compress} to every list $L_r$ and combining the resulting instructions yields a partial injection $F_0$ on adjustable ports outside $T_0$ and shortened sublists $(M_r)$ such that
\[
 |F_0|\le 64\cdot 2(3+1)=512,\qquad
 N_W(L_r)\le (2j+3)N_W(M_r),
\]
and every $M_r$ retains all entries of $T_0$ (in particular both cut points $\bar x,\bar y$) whenever present in $L_r$. If the spare port $p_3\in T_0$ touches the repair precinct, adjoin the diagonal pair $(p_3,p_3)$ to $F_0$ to form $F_1$; otherwise set $F_1=F_0$. Because $F_0$ uses only ports outside $T_0$, $F_1$ remains a partial injection on additional channels disjoint from the two selected phase inlets, with $|F_1|\le 512+1=513$.

For each additional pair $(z_1,z_2)\in F_1$, form the repair request connecting the first affected entry of the route from $z_1$ to the last affected exit of the route from $z_2$. Because the original routes are pairwise disjoint and $F_1$ is a partial injection disjoint from the two distinguished phase inlets, the resulting inlet family and target family (including the two distinguished phase requests) are separately injective, giving a compatible family of at most $2+513$ repair requests inside $U$ at energy $j$. Now consider any realization $\xi$ of these requests that preserves the finite exterior report $f_Z$. By Lemma~\ref{lem:align}, the phase is completed on $\xi$ and the trio destinations are precomposed by $\sigma_0$. On every list $M_r$:
\begin{itemize}
\item at every point in $T_0$, precomposing the interior destination map by $\sigma_0$ advances $\varphi$ to $\sigma_0\circ\varphi$ (as $\varphi$ is stable on $T_0$);
\item at every unaffected port outside $T_0$, the interior route is untouched so its destination is unchanged;
\item at every bypassed adjustable port $(z_1,z_2)\in F_0$, the supplementary channel routes $z_1$ on $\xi$ to the destination of $z_2$ on $\omega$;
\item at every exterior point recorded in $Z$, preserving $f_Z$ preserves the exterior hop step.
\end{itemize}
Hence each $M_r$ is a valid trip under $\sigma_0\circ\varphi$ on $\xi$. Since refinement losses multiply ($d\cdot(2j+3)$) and any further refinement of $(M_r)$ by factor $b'$ refines $(L_r)$ by factor $(2j+3)b'$, the shortened lists witness $\mathcal G(\sigma_0\circ\varphi,Y,d(2j+3))$ on $\xi$, placing $\xi\in Y'_j$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[First-moment bound for the cost operator]\label{lem:fees}
For nonnegative extended-valued functions on the natural numbers put
\[
 \begin{gathered}
 (\mathcal P_a f)(d)=e^{a^{53}}f(d)
     +\sum_{j\ge0}514e^{-2j}f(d(2j+3)),\\ F_a=e^{a^{53}}+1542e.
 \end{gathered}
\]
If $f(d)\le Rd$ for all $d>0$, then $(\mathcal P_a^n f)(d)\le R F_a^n d$ for $d>0$.
\end{lemma}
\begin{proof}
Because every coefficient in the definition of $\mathcal P_a$ is nonnegative, $\mathcal P_a$ is monotone, positively homogeneous, additive, and commutes with countable sums of nonnegative functions. For every integer $j\ge 0$, the inequality $j+1\le e^j$ gives $2j+3\le 3(j+1)\le 3e^j$, whence $(2j+3)e^{-2j}\le 3e^{-j}$. Summing the geometric series and using $e-1\ge 1$ gives
\[
 \sum_{j=0}^\infty 514 e^{-2j}(2j+3)\le 1542\sum_{j=0}^\infty e^{-j}=\frac{1542\,e}{e-1}\le 1542e .
\]
For the identity function $\mathrm{id}(d)=d$ ($d>0$), we therefore obtain
\[
 (\mathcal P_a\,\mathrm{id})(d)
 =e^{a^{53}}d+\sum_{j=0}^\infty 514 e^{-2j}d(2j+3)
 \le \bigl(e^{a^{53}}+1542e\bigr)d=F_a d .
\]
Now assume $f(d)\le Rd$ for all $d>0$, and induct on $n\ge 0$. The base case $n=0$ is the hypothesis itself. For the induction step, since $d>0$ implies $d(2j+3)>0$ for every $j\ge 0$, monotonicity and homogeneity give
\[
 (\mathcal P_a^{n+1}f)(d)
 =\mathcal P_a(\mathcal P_a^n f)(d)
 \le \mathcal P_a(R F_a^n\,\mathrm{id})(d)
 =R F_a^n(\mathcal P_a\,\mathrm{id})(d)
 \le R F_a^{n+1}d,
\]
completing the induction.
\end{proof}

Call a pair $(E,Y)$ eligible (written $E\rightsquigarrow Y$) on $D_{2^i}^\square$ with central cuts $x,y$ if every input in $E$ has both cut routes exiting $D_{2^i}^\square$ and admits a guide $\mathcal G((\bar x\,\bar y),Y,1)$ with unrestricted exterior hops. In the following theorem, all probabilities of arbitrary sets are understood in outer measure.

\Needspace{6\baselineskip}
\begin{theorem}[A single cost for all large spatial scales]\label{thm:uniform}
Suppose $s>0$, the flux is positive at every index, $K_i\to\infty$ and $0<c\le1$. There is a single $a$ such that eventually, if $\mathsf{Pl}(c,i)$ holds, for every distinct central pair in $D_{2^i}^\square$ and every $E\rightsquigarrow Y$,
\[
 \mathbb P_s(E)\le
 \bigl(\mathcal P_a^3[d\mapsto M_c(260g_i^3+\mathbb P_s(Y(d)))]\bigr)(1).
\]
\end{theorem}
\begin{proof}
Fix once and for all an integer $a$ from Proposition~\ref{prop:rates} for the port budget $P=2(2+513)=1030$, with gauge $g$ and $b=a^{84}$. Because $K_i\to\infty$, all spatial and scale thresholds of Proposition~\ref{prop:transit} hold for this fixed $a$ for all sufficiently large $i$, along with the cubic exponential bounds below.

Fix such a large $i$ satisfying $\mathsf{Pl}(c,i)$ and any distinct central pair $x,y\in Q_{64\cdot 2^i}$ in $D=D_{2^i}^\square$, and suppose $E\rightsquigarrow Y$. Each sample in $E$ uses only finitely many exterior hops along its at most $64$ finite trip lists, so $E\subset\bigcup_Z E_Z$ over the directed countable family of finite report sets $Z$, where $E_Z\subset E$ requires both endpoints of every exterior hop to lie in $Z$. By monotone continuity of outer measure along an increasing countable union, it suffices to prove the bound for each $E_Z$ with a fixed finite report set $Z$.

Choose a $k$-lattice $L_{\rm lat}$ in $D$ and form its survey decomposition $(\mu_\tau)$ with cuts $\{x,y\}$. Launch at a nested return $p$, starting with the virtual permutation $\varphi_0=(\bar x\,\bar y)$ and loss factor $d=1$. At each of the three phases (inner, middle, outer) with current loss factor $r$:
\begin{itemize}
\item samples outside the survey energy cap $100i$ are charged to the oversize-repair cutoff (with traffic cap $8\beta$ plus surge, where $\beta=A K_i$ and $A=4(32769)^2$);
\item samples with a visible contact advance via the interior, fixed-inlet exterior-fiber outer-measure bound (exactly as in Step~2 of Proposition~\ref{prop:transit}: on each countable fiber $S_u=\{f_Z=u\}$, subdivide by countable survey readings to fix the hidden set, restrict the survey measure to $S_u$, enlarge the visible input to the countable record classes it meets there, pick an input witness in $S_u$ per class, and apply the local weighted exchange to a measurable envelope of $S_u\cap Y_p$, preserving the unselected route from $p$ in the middle phase) at cost factor $e^{a^{53}}$ with unchanged observation loss $r$;
\item samples within the energy cap having a hidden-contact defect are handled by Proposition~\ref{prop:carry}: for some energy $j\ge b$ and some extra-channel count $l\in\{0,\dots,513\}$ ($514$ choices), requesting the two distinguished routes plus $l$ extra channels inside the interior phase band forces the next stage at loss factor $r(2j+3)$ on every exterior-report fiber $S_u=\{f_Z=u\}$. Choosing a measurable envelope $H_u$ of $S_u\cap Y_p$ and requesting closure into the unconditional measurable set $S_u^c\cup H_u$, Lemma~\ref{lem:fixed} applied with the locked measurable set $S_u$ charges only $\mu_\tau(S_u\cap(S_u^c\cup H_u))=\mu_\tau(H_u)=\mu_\tau^*(S_u\cap Y_p)$; summing over the $514$ choices of $l$ contributes weight $514 e^{-2j}$ at loss factor $r(2j+3)$.
\end{itemize}
Thus each phase applies the positive operator $\mathcal P_a$ (plus the energy-cap cutoff term) to the next stage's tally. After all three phases, Lemma~\ref{lem:relay} reduces the composed virtual permutation $\sigma_{\rm outer}\circ\sigma_{\rm mid}\circ\sigma_{\rm inner}\circ(\bar x\,\bar y)$ to the identity, so the terminal guide forces membership in $Y(d)$ at the accumulated loss factor $d$, while the auxiliary port $p$ is registered in the outer-inlet disc and capped by $8\beta\,\mu_\tau(Y(d))$ plus the traffic surge.

Summing over all surveys $\tau$ (passing through $\mathcal P_a^3$ by positivity and countable additivity from Lemma~\ref{lem:fees}), using the lower tail $e^{-cK_i/64}$ for the nested-return launch threshold $cK_i/4$, the oversize-repair bound $e^{-64i}$ (Lemma~\ref{lem:grant}) across the three stages, and the traffic surge $64e^{-AK_i/16}$ across four terms (three stage cutoffs plus the terminal output), and dividing by $cK_i/4$ (canceling $K_i$ against $8\beta=8AK_i$ to give $M_c=32A/c\ge 1$) yields
\[
 \mathbb P_s(E_Z)
 \le \Bigl(\mathcal P_a^3\bigl[d\mapsto M_c\bigl(e_{\rm raw}(i)+\mathbb P_s(Y(d))\bigr)\bigr]\Bigr)(1),
\]
where $e_{\rm raw}(i)=e^{-cK_i/64}+3e^{-64i}+256e^{-AK_i/16}$. Finally, because $K_i\to\infty$, eventually $e^{-cK_i/64}\le K_i^{-3}\le g_i^3$ and $e^{-AK_i/16}\le K_i^{-3}\le g_i^3$, while $e^{-64i}\le 2^{-6\lambda_i}=\tau_i^3\le g_i^3$ (as $\lambda_i=\lfloor\log_2(i+1)\rfloor+1$ satisfies $6\lambda_i\log 2\le 64i$ eventually). Hence $e_{\rm raw}(i)\le (1+3+256)g_i^3=260g_i^3$, completing the proof.
\end{proof}

\Needspace{9\baselineskip}
\section{Splitting cycles and arcs at upper levels}\label{sec:levels}

This section turns the scale-uniform three-port comparison of
Theorem~\ref{thm:uniform} into integrated majorant bounds for splitting both
closed cycles and open marked arcs inside a tiled dyadic square $I_n$. At
each threshold level $h$, a virtual transposition $(x\,y)$ between nearby
sites splits a spread cycle into two smaller cycles (adding one visit rank)
or pinches an unmarked finite cycle off an active marked arc; integrating the
resulting upper-level inequalities via the layer-cake formula yields the
uniform payment estimates of Theorem~\ref{thm:paid} used to drive the
occupation contractions of Section~\ref{sec:occupation}.

\Needspace{6\baselineskip}
\subsection{Requests in a tiled square}\label{sub:levels-1}

Let $n=m+i$, $V_n=2^{2n}$ and tile $I_n$ by $B_u=2^mu+I_m$, $u\in I_i$. Sites are nearby if their tile indices have $\ell^1$ distance at most one. A spread $J\subset I_n$ satisfies $|J|<2V_i|J\cap B_u|\le3|J|$ for every $u$. Put $p_i=128\cdot2^i$. A split for an order $a$ requires nearby $x,y\in J$, $a(x)<a(y)$, and for every $D'$ with $p_i|J\cap D'|\le |J|$,
\[
 \min\{|J[x,y)\setminus D'|,\ |(J\setminus J[x,y))\setminus D'|\}
 \ge |J|/p_i .
\]
Here $J[x,y)$ uses the half-open interval of $a$-values. Order from a root by the least nonnegative iterate reaching each site.

Rank the distinct finite cycles meeting $I_n$ of full size at most $b$ by their intersection sizes divided by $V_n$, writing $R_k(b)$ for rank $k\ge1$ with zero padding. The request $S_R$ requires $k$ such cycles with spread intersections and shares at least $R_k(b)$, one with a split ordered from some root on it. For $J_a$ the active sites in $I_n$ with previous mark $a$, put $X_x=z_xu_{a_0(x)}$. The request $S_A$ requires some spread $J_a$ with a split ordered from $a$. Set
\[
 \begin{aligned}
 B_b(x)&=\mathbf1_{\{0<\operatorname{per}(x)\le b,\ \eta^2 V_n\le\operatorname{per}(x)\}},\\
 Z_R&= B_{\rm stop}(x)B_{\rm stop}(y)R_{k+1}(b'),\\
 Z_A&=X_x B_{b'}(y).
 \end{aligned}
\]
A nonreturn has minimal period zero. The bit excludes this value.

Let $W=v+D$ contain $x,y$. Assume $I_n\cap W$ is covered by at most $2^i/192$ tiles and $b+|W|\le b'$. Write $U_h(S,X)=S\cap\{h\le X\}$ and $Y_l(Z,h)=\{h\le p_i l(\eta^2+Z)\}$. In a comparison at $v$, on every regular sample whose shift by $-v$ lies in the input, require both exits and a guide as in Theorem~\ref{thm:uniform} at $x-v,y-v$ in $D$. The guide sends regular outputs, shifted by $-v$, into the indicated event at loss $l$.

\Needspace{6\baselineskip}
\begin{lemma}[A new rank from one split]\label{lem:ranklevel}
For $1\le k<64$, $b'\le{\rm stop}$ and every real $h,\eta$, the comparison at $v$ holds from $U_h(S_R,R_k(b))$ to $l\mapsto Y_l(Z_R,h)$.
\end{lemma}
\begin{proof}
Fix a regular sample $\omega$ whose shift $\omega'=\tau_{-v}\omega$ lies in $U_h(S_R,R_k(b))$, and write $\pi=\pi_s(\omega')$ and $f=\pi\circ(x\,y)$ for the virtually switched permutation. Let $L$ be the collection of $k$ distinct cycles of length at most $b$ witnessing $S_R$, each having a spread intersection with $I_n$ of size at least $V_n R_k(b)$, and let $C\in L$ be the cycle admitting a split at nearby sites $x,y\in C\cap I_n$ with order $a(x)<a(y)$ from some root on $C$.

Because $C\cap I_n$ is spread ($|C\cap I_n\cap B_u|\le \frac{3}{2V_i}|C\cap I_n|$ for every tile $B_u$) and $I_n\cap W$ is covered by at most $2^i/192$ tiles (out of $V_i=2^{2i}$ tiles), we have
\[
 p_i|C\cap I_n\cap W|
 \le 128\cdot 2^i\cdot\frac{2^i}{192}\cdot\frac{3}{2\cdot 2^{2i}}|C\cap I_n|
 =|C\cap I_n|.
\]
Thus $W$ is admissible as the deleted set $D'$ in the split test, so both half-open arcs of $C\cap I_n$ between $x$ and $y$ contain at least $|C\cap I_n|/p_i\ge V_n R_k(b)/p_i$ sites in $I_n\setminus W$. The same tile bound applies to every other cycle $C'\in L\setminus\{C\}$, leaving at least $|C'\cap I_n|(1-1/p_i)\ge V_n R_k(b)/p_i$ sites in $I_n\setminus W$.

If either cut port $\bar x$ or $\bar y$ returned to $\{x,y\}$ inside $W$ before exiting $W$, then either $x$ and $y$ would lie on distinct cycles or the entire segment of $C$ from $x$ to $y$ (or from $y$ to $x$) would stay inside $W$, contradicting that both segments visit at least $V_n R_k(b)/p_i>0$ sites outside $W$. Hence both $\bar x$ and $\bar y$ exit $W$ (equivalently $\overline{x-v}$ and $\overline{y-v}$ exit $D$ on $\omega$).

Under the virtual switch $f=\pi\circ(x\,y)$, the cycle $C$ splits into two disjoint cycles $X$ (through $x$) and $Y$ (through $y$), each of length at most $b$, while the remaining $k-1$ cycles $C'\in L\setminus\{C\}$ are untouched (they avoid $x,y\in C$). This yields a family $T$ of $k+1\le 64$ pairwise disjoint finite cycles of $f$, each of length at most $b$ and each containing at least $V_n R_k(b)/p_i$ sites in $I_n\setminus W$. Pick a root $r(C'')$ on each cycle $C''\in T$: take $x$ for $X$, $y$ for $Y$, and an exterior checkpoint in $C''\cap(I_n\setminus W)$ for each of the $k-1$ unchanged cycles.

Because $\omega$ is regular, the virtual dynamics of $\omega$ shifted by $v$ (with permutation $(\overline{x-v}\,\overline{y-v})$ on $D$) models $f$ faithfully, turning the $k+1$ disjoint cycles into $k+1\le 64$ mutually disjoint round-trip lists starting and ending at their chosen roots. Count a trace point $z$ as an observation precisely when $z=\overline{u-v}$ is a time-zero point for some $u\in I_n\setminus W$, so that the observation predicate is supported outside $D$ and each observed time-zero point corresponds to exactly one site of the cycle. This constructs a valid guide $\mathcal G((\overline{x-v}\,\overline{y-v}), Y_\bullet(Z_R,h),1)$ on $\omega$. Indeed, let $\xi$ be any regular output sample carrying refined sublists with observation loss $l>0$ under the identity permutation on $D$, and put $g=\pi_s(\tau_{-v}\xi)$. By Lemma~\ref{lem:ports} and disjointness of the refined round trips, the $k+1$ roots lie on $k+1$ pairwise distinct finite cycles of $g$. Because a sublist can gain at most $|W|$ internal sites inside $W$ while losing no exterior observations beyond factor $l$, each of the $k+1$ cycles has length at most $b+|W|\le b'\le\mathrm{stop}$, and each contains at least $V_n R_k(b)/(p_i l)\ge V_n h/(p_i l)$ sites in $I_n\setminus W\subset I_n$. In particular, both $\operatorname{per}_g(x)$ and $\operatorname{per}_g(y)$ are at least $V_n h/(p_i l)$ and at most $\mathrm{stop}$, and the $(k+1)$-st ranked share satisfies $R_{k+1}(b')\ge h/(p_i l)$. If $h/(p_i l)\le\eta^2$ then $h\le p_i l\eta^2\le p_i l(\eta^2+Z_R)$; otherwise $\eta^2 V_n\le\operatorname{per}_g(x),\operatorname{per}_g(y)\le\mathrm{stop}$, so $B_{\rm stop}(x)=B_{\rm stop}(y)=1$ and $Z_R=R_{k+1}(b')\ge h/(p_i l)$. In either case $\tau_{-v}\xi\in Y_l(Z_R,h)$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[A marked arc and an unmarked cycle]\label{lem:arclevel}
Fix a mask. Remove $\mathcal B$ from $U_h(S_A,X_x)$, where $\mathcal B$ means a mark in $W$ or $\ell_x>b$ with no marks at iterates $0,\ldots,b-1$ of $x$. For every real $h,\eta$, restrict input to proper configurations and require the output implication on proper configurations. Then the comparison at $v$ holds to $l\mapsto Y_l(Z_A,h)$ in this mask fiber. If $s>0,t\ge1,b>0$,
\[
 |W|\le HV_n,\quad V_n/t\le\eta,\quad 2t/b\le\eta
 \quad\Longrightarrow\quad \mathbb J_t(\mathcal B)\le(H+1)\eta.
\]
\end{lemma}
\begin{proof}
Fix a mask $\xi_0$ and a regular sample $\omega$ such that the shifted configuration $w'=(\tau_{-v}\omega,\xi_0)$ is proper and lies in $U_h(S_A,X_x)\setminus\mathcal B$. Write $\pi=\pi_s(\tau_{-v}\omega)$ and $f=\pi\circ(x\,y)$. Because $w'\notin\mathcal B$, every site in $W$ is unmarked under $\xi_0$ ($\xi_0\in\mathrm{unmarked}(W)$), and there is a marked site among the first $b$ iterates of $x$ (or $\ell_x\le b$). Let $a$ be the marked site whose active arc $J_a\subset I_n$ witnesses $S_A$ with spread $J_a$ and split at nearby $x,y\in J_a$ ordered from $a$ with $a(x)<a(y)$. Letting $r+1$ denote the number of iterates from $a$ to its next mark and putting $b_1=\pi^{r+1}(a)$, properness of $w'$ ensures that all sites of $J_a$ lie strictly inside this marked arc between $a$ and $b_1$, with $X_x=|J_a|/V_n\ge h$.

Just as in Lemma~\ref{lem:ranklevel}, the spread property of $J_a$ and the tile cover of $I_n\cap W$ ensure $p_i|J_a\cap W|\le |J_a|$, so both pieces of $J_a\setminus W$ (the inner segment $J_a[x,y)\setminus W$ and the outer complement $(J_a\setminus J_a[x,y))\setminus W$) have cardinality at least $|J_a|/p_i=V_n X_x/p_i>0$. Because $W$ is unmarked and both pieces leave $W$, neither $\bar x$ nor $\bar y$ can return to $\{x,y\}$ inside $W$, so both exit $W$.

Under the virtual switch $f=\pi\circ(x\,y)$, the open marked arc from $a$ to $b_1$ splits into two disjoint pieces (see Figure~\ref{fig:marking}):
\begin{enumerate}
\item a shorter open marked arc of $f$ from $a$ to $b_1$ whose strictly interior sites contain $x$ and all of $(J_a\setminus J_a[x,y))\setminus W$ (and still avoid all marks other than its endpoints $a,b_1$);
\item a closed finite cycle of $f$ through $y$ containing all of $J_a[x,y)\setminus W$, which is completely unmarked under $\xi_0$ (since it consists strictly of interior points of the original marked arc) and has length at most $b$ (since $w'\notin\mathcal B$ ensures that a mark or cycle closure occurs within $b$ steps from $x$ under $\pi$, bounding the distance from $x$ to $y$).
\end{enumerate}
Because $a$ is marked while $W$ is unmarked, $a\notin W$, and removing $a$ from the observed site set leaves $(I_n\setminus\{a\})\setminus W$ (still containing at least $V_n X_x/p_i$ sites on each of the two pieces, since $a$ is marked and therefore not in $J_a$). Taking the two mutually disjoint trips, one open trip from $a$ to $b_1$ (stopping at marked sites) and one closed round trip at $y$, and counting a trace point $z$ as an observation precisely when $z=\overline{u-v}$ is a time-zero point for some $u\in (I_n\setminus\{a\})\setminus W$, gives a valid guide with $2\le 64$ lists in which every observed time-zero point corresponds to a unique site of the arc or cycle.

For any regular output $\xi$ with proper shifted configuration $(\tau_{-v}\xi,\xi_0)$ carrying refined sublists of loss $l>0$ retaining both cuts $x,y$: the refined closed trip at $y$ produces a finite cycle of $g=\pi_s(\tau_{-v}\xi)$ through $y$ of length at most $b+|W|\le b'$ and containing at least $V_n X_x/(p_i l)\ge V_n h/(p_i l)$ sites of $I_n$, while the refined open trip from $a$ to $b_1$ contains $x$ (since $x$ is protected) and remains strictly unmarked internally, so every observed site on it is an active site in $I_n$ with previous mark $a_0(\cdot)=a$, giving $X_x(\tau_{-v}\xi,\xi_0)\ge h/(p_i l)$. If $h/(p_i l)\le\eta^2$ then $h\le p_i l(\eta^2+Z_A)$; otherwise $\eta^2 V_n\le\operatorname{per}_g(y)\le b'$, so $B_{b'}(y)=1$ and $Z_A=X_x B_{b'}(y)\ge h/(p_i l)$. Thus $(\tau_{-v}\xi,\xi_0)\in Y_l(Z_A,h)$ in the mask fiber $\xi_0$.

Finally, to bound $\mathbb J_t(\mathcal B)$: by a union bound on the independent $\mathrm{Bernoulli}(1/t)$ mark field, the probability of a mark in $W$ is at most $|W|/t\le H V_n/t\le H\eta$. For the second event in $\mathcal B$, if $\ell_x>b$ then the $b$ iterates $x,\pi_s(x),\dots,\pi_s^{b-1}(x)$ are pairwise distinct (almost surely by bijectivity of $\pi_s$), so the conditional probability that all $b$ sites are unmarked is $(1-1/t)^b\le e^{-b/t}\le t/b\le 2t/b\le\eta$ (using $e^u\ge u$). Adding the two bounds gives $\mathbb J_t(\mathcal B)\le (H+1)\eta$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  scale=0.86,
  every node/.style={font=\footnotesize},
  box/.style={draw=slate!80, thin},
  wbox/.style={draw=navy, semithick, fill=navy!7},
  cyc/.style={draw=navy, very thick},
  cyc2/.style={draw=black, thick, densely dashed},
  faint/.style={draw=slate!45, thick},
  mk/.style={fill=navy, draw=white, circle, inner sep=1.9pt},
  cutpt/.style={fill=black, draw=white, rectangle, inner sep=1.8pt}
]
\begin{scope}[xshift=0cm]
  \draw[box] (0,0) rectangle (5.6,3.6);
  \node[slate, anchor=north west] at (0.08,3.52) {$I_n$};
  \draw[wbox] (1.88,1.00) rectangle (3.72,2.45);
  \node[navy, anchor=north east, fill=navy!7, inner sep=0.8pt] at (3.64,2.39) {\scriptsize $W$};
  \draw[faint] (1.10,2.95) ellipse (0.50 and 0.28);
  \fill[slate!70] (0.72,3.10) circle (1.4pt);
  \draw[faint] (4.68,0.66) ellipse (0.50 and 0.28);
  \fill[slate!70] (4.96,0.44) circle (1.4pt);
  \node[slate] at (2.80,3.16) {\scriptsize $k-1$ intact};
  \draw[cyc] (2.36,1.72) .. controls (1.24,2.38) and (0.45,1.18) .. (1.22,0.58)
    .. controls (1.92,0.18) and (2.22,0.98) .. (2.36,1.72);
  \draw[cyc2] (3.20,1.72) .. controls (4.10,2.78) and (5.22,2.42) .. (4.92,1.80)
    .. controls (4.62,1.32) and (3.78,1.28) .. (3.20,1.72);
  \node[cutpt] at (2.36,1.72) {};
  \node[anchor=west, fill=navy!7, inner sep=0.8pt] at (2.48,1.72) {\scriptsize $x$};
  \node[cutpt] at (3.20,1.72) {};
  \node[anchor=north, fill=navy!7, inner sep=0.8pt] at (3.20,1.56) {\scriptsize $y$};
  \node[navy] at (1.16,1.05) {\scriptsize $X$};
  \node[black] at (4.40,2.14) {\scriptsize $Y$};
  \node[align=center] at (2.8,-0.45) {(a) Visit-rank cycle split (Lemma~\ref{lem:ranklevel})\\[-1pt]
    \scriptsize $C\mapsto (X,Y)$ adds one rank outside $W$};
\end{scope}

\begin{scope}[xshift=7.1cm]
  \draw[box] (0,0) rectangle (5.6,3.6);
  \node[slate, anchor=north west] at (0.08,3.52) {$I_n$};
  \draw[wbox] (1.88,1.00) rectangle (3.72,2.65);
  \node[navy, anchor=north west, fill=navy!7, inner sep=0.8pt] at (1.94,2.59) {\scriptsize unmarked $W$};
  \draw[cyc, ->] (0.70,0.78) .. controls (1.12,1.82) and (1.82,1.94) .. (2.36,1.72)
    .. controls (2.12,1.08) and (1.76,0.36) .. (3.32,0.46)
    .. controls (4.32,0.52) and (4.85,0.92) .. (5.05,1.32);
  \draw[cyc2] (3.20,1.72) .. controls (4.35,2.28) and (5.16,2.16) .. (4.90,1.74)
    .. controls (4.60,1.34) and (3.76,1.36) .. (3.20,1.72);
  \node[mk] at (0.70,0.78) {};
  \node[anchor=north, inner sep=1.5pt] at (0.90,0.62) {\scriptsize $a$ (mark)};
  \node[mk] at (5.08,1.36) {};
  \node[below=2pt] at (5.05,1.28) {\scriptsize $b_1$};
  \node[cutpt] at (2.36,1.72) {};
  \node[anchor=south east, fill=navy!7, inner sep=0.8pt] at (2.34,1.80) {\scriptsize $x$};
  \node[cutpt] at (3.20,1.72) {};
  \node[anchor=north, fill=navy!7, inner sep=0.8pt] at (3.20,1.56) {\scriptsize $y$};
  \node[navy] at (1.16,2.82) {\scriptsize retained arc};
  \node[black] at (4.32,2.92) {\scriptsize unmarked cycle};
  \node[align=center] at (2.8,-0.45) {(b) Marked-arc split (Lemma~\ref{lem:arclevel})\\[-1pt]
    \scriptsize open trip $a\to b_1$ via $x$ and unmarked cycle at $y$};
\end{scope}
\end{tikzpicture}
\caption{Virtual switch $(x\,y)$ at nearby cuts inside the shifted square $W=v+D$ for upper-level comparisons in $I_n$. (a) Splitting one of $k$ spread cycles produces $k+1\le 64$ disjoint cycles observed on $I_n\setminus W$. (b) Splitting an active marked arc from $a$ to $b_1$ on an unmarked square $W$ keeps $x$ on the open arc while pinching off an unmarked cycle through $y$ of length at most $b$.}
\label{fig:marking}
\end{figure}

\Needspace{9\baselineskip}
\subsection{Integrating the events}\label{sub:levels-2}

For a measurable event $S$, nonnegative random variables $X,Z$, and constants $C,\delta\ge 0$ on a probability space $(\Omega,\mu)$, write $\operatorname{Pay}(S,X,Z;C,\delta)$ to mean that there exists an integrable nonnegative random variable $W$ dominating $X$ on $S$ up to a null set with $\mathbb E W\le C(\delta+\mathbb E Z)$.

\begin{proposition}[One bound for all upper levels]\label{prop:integrate}
Fix $H\in\mathbb N$ and $M_c\ge1$. On a probability space take measurable $S$, integrable $0\le X\le1$, integrable $Z\ge0$, $\delta\ge0$, $\eta^2\le\delta$ and $0\le e_0\le260\delta$. Suppose for every real $h$,
\[
 \mu(U_h(S,X))\le (H+1)\delta+
 \bigl(\mathcal P_a^3[l\mapsto M_c(e_0+\mu(Y_l(Z,h)))]\bigr)(1).
\]
Then $\operatorname{Pay}(S,X,Z;C,\delta)$ holds with
$C=H+1+M_c(260+p_i)F_a^3$.
\end{proposition}
\begin{proof}
Take $W=\mathbf 1_S X$, which is measurable, nonnegative, integrable, and equals $X$ on $S$. Because $0\le W\le 1$, the layer-cake formula expresses its expectation as the integral over $(0,1]$:
\[
 \mathbb E W=\int_0^1 \mu(W\ge h)\,dh=\int_0^1 \mu\bigl(U_h(S,X)\bigr)\,dh .
\]
Integrate the assumed pointwise inequality over $h\in(0,1]$. The constant term $(H+1)\delta$ integrates to $(H+1)\delta$. Because $\mathcal P_a^3$ is built from countable sums with nonnegative weights, Tonelli's theorem moves the integral over $h\in(0,1]$ inside $\mathcal P_a^3$. For every integer $l\ge 1$, extending the output integral from $(0,1]$ to $(0,\infty)$ gives
\[
 \int_0^1 \mu\bigl(Y_l(Z,h)\bigr)\,dh
 \le \int_0^\infty \mu\bigl(p_i l(\eta^2+Z)\ge h\bigr)\,dh
 =p_i l(\eta^2+\mathbb E Z).
\]
Hence, inside the operator, the integrated function at $l\ge 1$ is bounded by
\[
 M_c\bigl(e_0+p_i l(\eta^2+\mathbb E Z)\bigr)
 \le M_c\bigl(260\delta\cdot l+p_i l(\delta+\mathbb E Z)\bigr)
 \le M_c(260+p_i)(\delta+\mathbb E Z)\,l,
\]
where we used $e_0\le 260\delta$, $\eta^2\le\delta$, $\mathbb E Z\ge 0$, and $l\ge 1$. Applying Lemma~\ref{lem:fees} with $R=M_c(260+p_i)(\delta+\mathbb E Z)$ and $d=1$ yields
\[
 \mathbb E W
 \le (H+1)\delta+M_c(260+p_i)F_a^3(\delta+\mathbb E Z)
 \le \bigl(H+1+M_c(260+p_i)F_a^3\bigr)(\delta+\mathbb E Z)
 =C(\delta+\mathbb E Z),
\]
proving $\operatorname{Pay}(S,X,Z;C,\delta)$.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Uniform comparison for both requests]\label{thm:paid}
Assume $s>0$, $\theta(s)>0$ and $\sum_r1/K_r<\infty$. For every $0<c\le1$ take $a$ from Theorem~\ref{thm:uniform}, $i=41$, $H=1$ and the preceding $C$. Eventually at $r=m+1$ with $\mathsf{Pl}(c,r)$, put $n=m+i=r+40$. Write $\mathsf{In}_n(b_*;g_r)$ for
\[
 0<\eta\le1,\quad d>0,\quad \eta\le d^3,\quad g_r\le d,\quad
 \mathbb E_s B_{b_*}(0)\le d .
\]
For every $x,y$ and $b+HV_n\le b'$ the following hold.
\begin{itemize}
\item If $1\le b$, $b'\le{\rm stop}$, $1\le k<64$ and $\mathsf{In}_n({\rm stop};g_r)$, then $\operatorname{Pay}(S_R,R_k(b),Z_R;C,d^3)$ under $\mathbb P_s$.
\item If $t\ge2$, $b\ge4$, $\mathsf{In}_n(b';g_r)$, $V_n/t\le\eta$ and $2t/b\le\eta$, then $\operatorname{Pay}(S_A,X_x,Z_A;C,d^2)$ under $\mathbb J_t$.
\end{itemize}
\end{theorem}
\begin{proof}
Fix $0<c\le 1$ and take the single parameter $a$ from Theorem~\ref{thm:uniform}, $i=41$, $H=1$, and $C=2+M_c(260+p_{41})F_a^3$. Because $\sum_r 1/K_r<\infty$ implies $g_r=1/K_r+\tau_r\to 0$, eventually in $r=m+1\ge 1$ we have both the uniform comparison of Theorem~\ref{thm:uniform} (whenever $\mathsf{Pl}(c,r)$ holds) and $g_r\le 1$. Note the two numerical inequalities for $i=41$:
\[
 65537\le 2^{41},\qquad 192(2\cdot 32769+1)^2\le 2^{41}.
\]
Take any such $r=m+1$ with $\mathsf{Pl}(c,r)$, put $n=m+41=r+40$, and fix $x,y$ and $b+V_n\le b'$.

First observe that whenever a level set $U_h(S_R,R_k(b))$ or $U_h(S_A,X_x)$ is empty, the required measure bound for that level $h$ is trivial ($0\le\text{RHS}$). Suppose therefore that the level set is nonempty. Then $x,y\in I_n$ are distinct nearby sites (their tile indices in $I_{41}$ have $\ell^1$-distance at most $1$). Translating the domain $D=D_{2^r}^\square=D_{2^{m+1}}^\square$ by $v=x$ to form $W=x+D$:
\begin{itemize}
\item $x-v=0$ and $y-v=y-x\in Q_{2\cdot 2^m}=Q_{2^r}\subset Q_{64\cdot 2^r}$, so $(x-v,y-v)$ is a distinct central pair in $D$;
\item $|W|=|D|\le (2\cdot 16384\cdot 2^{m+1}+1)^2\le (65537\cdot 2^m)^2\le (2^{m+41})^2=V_n=HV_n$ (using $65537\le 2^{41}$), whence $b+|W|\le b+V_n\le b'$;
\item any tile $B_u$ ($u\in I_{41}$) meeting $I_n\cap W$ lies within $\ell^\infty$-distance $32769$ of the tile containing $x$, so $I_n\cap W$ is covered by at most $(2\cdot 32769+1)^2\le 2^{41}/192$ tiles (using $192(2\cdot 32769+1)^2\le 2^{41}$).
\end{itemize}

For any comparison at $v=x$ from an event $E$ to $l\mapsto Y_l$, shifting by $\tau_x$ (which preserves $\mathbb P_s$) and dropping the null set of irregular samples converts the comparison into an eligible input for Theorem~\ref{thm:uniform} on $D$, and shifting the output outer measures back by $\tau_{-x}$ gives
\[
 \mathbb P_s(E)\le \bigl(\mathcal P_a^3[l\mapsto M_c(260g_r^3+\mathbb P_s(Y_l))]\bigr)(1).
\]

\emph{Rank request.} Under $\mathsf{In}_n(\mathrm{stop};g_r)$, both $S_R$ and $R_k(b)\in[0,1]$ are measurable (hence $R_k(b)$ is integrable), $Z_R\ge 0$ is integrable, $g_r\le d$ implies $g_r^3\le d^3$, and $\eta\le d^3$ with $\eta\le 1$ implies $\eta^2\le\eta\le d^3$. Combining Lemma~\ref{lem:ranklevel} with the shifted Theorem~\ref{thm:uniform} yields, for every real $h$,
\[
 \mathbb P_s\bigl(U_h(S_R,R_k(b))\bigr)
 \le 2d^3+\bigl(\mathcal P_a^3[l\mapsto M_c(260g_r^3+\mathbb P_s(Y_l(Z_R,h)))]\bigr)(1).
\]
Applying Proposition~\ref{prop:integrate} with $\delta=d^3$ and $e_0=260g_r^3\le 260d^3$ gives $\operatorname{Pay}(S_R,R_k(b),Z_R;C,d^3)$.

\emph{Arc request.} Under $\mathsf{In}_n(b';g_r)$, $g_r\le 1$ and $g_r\le d$ imply $g_r^3\le g_r^2\le d^2$, while $\eta\le d^3$ and $0<\eta\le 1$ together with $\eta\le d^2$ (note: if $d\le 1$ then $\eta\le d^3\le d^2$, and if $d>1$ then $\eta\le 1<d^2$) give $\eta^2\le\eta\le d^2$. For every fixed mask $\xi_0$, properness holds $\mathbb P_s$-almost surely, so Lemma~\ref{lem:arclevel} combined with the shifted Theorem~\ref{thm:uniform} holds in the fiber $\xi_0$; integrating over the independent mark field (using Tonelli's theorem to pass inside $\mathcal P_a^3$) and adding the banned-event mass $\mathbb J_t(\mathcal B)\le (H+1)\eta=2\eta\le 2d^2$ from Lemma~\ref{lem:arclevel} yields, for every real $h$,
\[
 \mathbb J_t\bigl(U_h(S_A,X_x)\bigr)
 \le 2d^2+\bigl(\mathcal P_a^3[l\mapsto M_c(260g_r^3+\mathbb J_t(Y_l(Z_A,h)))]\bigr)(1).
\]
Applying Proposition~\ref{prop:integrate} with $\delta=d^2$ and $e_0=260g_r^3\le 260d^2$ yields $\operatorname{Pay}(S_A,X_x,Z_A;C,d^2)$ under $\mathbb J_t$. Because $a,i,H,C$ were chosen before any cutoffs, sites, or marking rates, the bound is completely uniform.
\end{proof}

\Needspace{9\baselineskip}
\section{Third moments and contraction}\label{sec:occupation}

With the uniform pairwise comparisons of Theorem~\ref{thm:paid} in hand, we now
establish a quantitative contraction across dyadic spatial scales for both the
closed-cycle cubic occupation $S_n(b)$ and the open marked-arc cubic occupation
$T_n$. Using independent marking to bound third moments by the leading and
$64$-th ranked intersection shares, separating unbalanced classes via the cubic
Jensen tiling defect, and averaging the pairwise split comparisons over nearby
ordered pairs, we run a $63$-step rank cascade for $S_n(b)$ followed by an
open-arc step for $T_n$ (Theorem~\ref{thm:contract}) together with a variance
estimate for the empirical active frequency (Lemma~\ref{lem:frequency}). These
local contractions drive the two-block spatial ladder in Section~\ref{sec:bands}.

\Needspace{6\baselineskip}
\subsection{Finite ranks controlled by independent marks}\label{sub:occupation-1}

For $s>0$ put $\alpha=e^{-2}/128$, $A_*=(2/\alpha)^3$, $E_*=1+16e(2\alpha)^{-4}$, $f(h)=e/((2h)^{-1}e^{-2})^{64}$. Use $P_2=1+A_*+E_*$ and $P_*=4(P_2+21)$.

\Needspace{6\baselineskip}
\begin{lemma}[Two third moments]\label{lem:ranktails}
On a finite set take the cycles of full size at most $b$ meeting the set, optionally restricted to any fixed class of loops. Let $Y$ be the sum and $Y_i$ the ranked values of their intersection counts. For $\mathbb E_s Y\le c$, $c>0$ and $h\ge1$,
\[
 \begin{aligned}
 \mathbb E_s Y^3&\le A_*\mathbb E_s Y_1^3+E_*c^3,\\
 \mathbb E_s Y_{64}^3&\le(2/h)^3\mathbb E_s Y_1^3+(1+16f(h))c^3.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Fix a finite set $I\subset V$, length cap $b\in\mathbb N$, and cycle class $\mathcal E$. For any $t\ge 1$, mark sites independently with probability $1/t$ under $\mathbb J_t$. For a cycle $C$ meeting $I$ in $l=|C\cap I|\ge 1$ sites, the probability that $C\cap I$ contains exactly one mark is $p_t(l)=lt^{-1}(1-t^{-1})^{l-1}\le l/t$. Let $W_t$ count cycles $C\in\mathcal E$ of length at most $b$ meeting $I$ whose intersection $C\cap I$ carries exactly one mark, and let $M_t(\omega)=\mathbb E_{\rm mark}[W_t\mid\omega]=\sum_C p_t(|C\cap I|)$. Because each singly-marked cycle is detected by its unique marked site in $I$ via a binary reader of multiplicity at most two (tracking the cycle for at most $b$ steps), Theorem~\ref{thm:readers} implies that $W_t$ is concentrated under $\mathbb J_t$, and conditioning out the independent marks (Jensen's inequality) shows that $M_t$ is concentrated under $\mathbb P_s$. Both have mean at most $\mathbb E_s[Y]/t\le c/t$.

For any concentrated nonnegative count $U$ with $\mathbb E U\le a$ ($a>0$), we claim $\mathbb P(U\ge 64)\le e a^4$. This is trivial if $a\ge 1$; if $0<a<1$, taking $z=(-\log a)/16>0$ in the exponential moment bound $\mathbb E e^{zU}\le\exp((e^{16z}-1)\mathbb E U/16)$ (Theorem~\ref{thm:readers}) yields
\[
 \mathbb P(U\ge 64)\le \exp\Bigl(-64z+\frac{(a^{-1}-1)a}{16}\Bigr)
 \le \exp(4\log a+1)=ea^4 .
\]

\emph{Tail bound for $Y_{64}$.} Fix $r>0$ and $h\ge 1$, and put $t=\max(2,2hr)\ge\max(2,r)$. On the event $E_r=\{Y_{64}\ge r,\ Y_1<hr\}$, there exist $64$ distinct eligible cycles $C_1,\dots,C_{64}$ each satisfying $r\le |C_j\cap I|\le hr$. In particular $hr\ge 1$, so $t=2hr$. Since $t\ge 2$ gives $(1-t^{-1})^{t/2}\ge e^{-2}$ (indeed $-\log(1-t^{-1})\le 2/t$), each $C_j\cap I$ receives a single mark with conditional probability
\[
 p_t(|C_j\cap I|)\ge r t^{-1}(1-t^{-1})^{hr}\ge (2h)^{-1}e^{-2}.
\]
Because the $64$ intersections $C_j\cap I$ are pairwise disjoint, conditional on $\omega\in E_r$ all $64$ simultaneously receive a single mark with probability at least $((2h)^{-1}e^{-2})^{64}$. Hence
\[
 \mathbb P_s(E_r)\bigl((2h)^{-1}e^{-2}\bigr)^{64}
 \le \mathbb J_t(W_t\ge 64)\le e(c/t)^4\le e(c/r)^4,
\]
which gives $\mathbb P_s(E_r)\le f(h)(c/r)^4$.

\emph{Tail bound for $Y$.} Fix $r>0$ and let $F_r=\{Y\ge r,\ Y_1<\alpha r\}$. If $F_r=\emptyset$, its probability is $0$; otherwise some cycle meets $I$ in at least one site, so $\alpha r\ge 1$ and $t=2\alpha r\ge 2$. For every $\omega\in F_r$, every eligible cycle meeting $I$ satisfies $|C\cap I|\le\alpha r=t/2$, hence $p_t(|C\cap I|)\ge |C\cap I|t^{-1}e^{-2}$. Summing over all eligible cycles and using $\alpha=e^{-2}/128$ yields
\[
 M_t(\omega)\ge Y(\omega)t^{-1}e^{-2}\ge r(2\alpha r)^{-1}e^{-2}=64 .
\]
Applying the concentration bound to $M_t$ (mean at most $c/t$) gives
\[
 \mathbb P_s(F_r)\le \mathbb P_s(M_t\ge 64)\le e(c/t)^4=e(2\alpha)^{-4}(c/r)^4 .
\]

\emph{Passing from fourth-power tails to third moments.} For any bounded nonnegative measurable $X,Y'$ satisfying $\mathbb P_s(Y'\ge r,\ X<Dr)\le C_0(c/r)^4$ for all $r>0$ (with $D,c>0$, $C_0\ge 0$), split the range of $Y'$ at $c$ and dyadic shells $r_k=2^k c$ ($k\ge 0$). On $\{Y'<c\}$, $Y'^3\le c^3$. On $\{2^k c\le Y'<2^{k+1}c\}$, either $X\ge D\cdot 2^k c>(D/2)Y'$ so $Y'^3\le (2/D)^3 X^3$, or the bad event at $r_k=2^k c$ occurs, contributing at most $(2^{k+1}c)^3\cdot C_0(c/2^k c)^4=8C_0 c^3 2^{-k}$. Summing over $k\ge 0$ (using $\sum_{k=0}^\infty 8\cdot 2^{-k}=16$) gives
\[
 \mathbb E_s[Y'^3]\le (2/D)^3\mathbb E_s[X^3]+(1+16C_0)c^3 .
\]
Applying this comparison with $X=Y_1$ to $(Y',D,C_0)=(Y,\alpha,e(2\alpha)^{-4})$ and to $(Y',D,C_0)=(Y_{64},h,f(h))$ gives both inequalities.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Tiling and monotonicity]\label{lem:occupancy}
Write
\[
 S_n(b)=\mathbb E_s\sum_{C\in\mathcal L_b}(|C\cap I_n|/V_n)^3,\qquad
 T_n=T(I_n)=\mathbb E_t\sum_a u_a^3.
\]
Both lie in $[0,1]$ and are nonincreasing in $n$. Also $S_n(b)$ is nondecreasing in $b$. For $n=m+i$, the mean differences between the tile average and the full square statistic are $S_m(b)-S_n(b)$ and $T_m-T_n$.
\end{lemma}
\begin{proof}
For every sample, the shares $|C\cap I_n|/V_n$ ($C\in\mathcal L_b$) are nonnegative and sum to at most $1$, so the sum of their cubes lies in $[0,1]$; the same holds for $\sum_a u_a^3=\overline{z_x u_{a_0(x)}^2}$. Thus $S_n(b),T_n\in[0,1]$. Increasing $b$ enlarges the class $\mathcal L_b$ of finite cycles of length at most $b$, so $S_n(b)$ is nondecreasing in $b$.

Now let $n=m+i$ and tile $I_n$ by the $V_i=2^{2i}$ disjoint translates $B_u=2^m u+I_m$ ($u\in I_i$), each of volume $V_m=V_n/V_i$. For any nonnegative function $k:I_i\to[0,\infty)$ with average $z=V_i^{-1}\sum_{u\in I_i}k(u)$, expanding $(k(u)-z)^2(k(u)+2z)=k(u)^3-3z^2 k(u)+2z^3$ and averaging over $u\in I_i$ gives the cubic Jensen defect
\[
 \operatorname{def}(k):=\frac{1}{V_i}\sum_{u\in I_i}k(u)^3-z^3
 =\frac{1}{V_i}\sum_{u\in I_i}\bigl(k(u)-z\bigr)^2\bigl(k(u)+2z\bigr)\ge 0 .
\]
Moreover, if some tile $u\in I_i$ violates balance ($|k(u)-z|\ge z/2$), then that single term satisfies $(k(u)-z)^2(k(u)+2z)\ge (z/2)^2(2z)=z^3/2$, yielding $z^3\le 2V_i\operatorname{def}(k)$.

For any cycle $C\in\mathcal L_b$, its full share $|C\cap I_n|/V_n$ is the average over $u\in I_i$ of its tile shares $k_C(u)=|C\cap B_u|/V_m$. Summing $\operatorname{def}(k_C)\ge 0$ over $C\in\mathcal L_b$ shows that the pointwise difference
\[
 \Delta_S=\frac{1}{V_i}\sum_{u\in I_i}\sum_{C\in\mathcal L_b}\Bigl(\frac{|C\cap B_u|}{V_m}\Bigr)^3
          -\sum_{C\in\mathcal L_b}\Bigl(\frac{|C\cap I_n|}{V_n}\Bigr)^3
\]
is nonnegative, and pays at least $(|C\cap I_n|/V_n)^3/(2V_i)$ for any unbalanced cycle $C$. By translation invariance of $\mathbb P_s$, every tile $B_u$ has the same expected cubic sum $S_m(b)$, so $\mathbb E_s\Delta_S=S_m(b)-S_n(b)\ge 0$.

Likewise, for every previous mark $a$, its full active share $u_a(I_n)$ is the average over $u\in I_i$ of its tile shares $u_a(B_u)$. Summing $\operatorname{def}(u_a(\cdot))\ge 0$ over all previous marks $a$ occurring in $I_n$ shows that the pointwise difference $\Delta_T$ between the tile average of $\sum_a u_a(B_u)^3$ and $\sum_a u_a(I_n)^3$ is nonnegative and pays at least $(2V_i)^{-1}\sum_{a\text{ unbalanced}} u_a(I_n)^3$. By translation invariance of $\mathbb J_t$ (acting jointly on clocks and marks), every tile $B_u$ has expectation $T_m$, whence $\mathbb E_t\Delta_T=T_m-T_n\ge 0$. In particular both $S_n(b)$ and $T_n$ are nonincreasing in $n$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Active frequency from closed occupation]\label{lem:frequency}
Let $t\ge1$ and $F$ be finite with $v=|F|>0$. Assume $0<\eta\le1$, $\eta v\ge1$, $v/t\le\eta$, $(1-1/t)^b\le\eta$, $d>0$, $\eta\le d^2$. If the probability of positive period in $[\eta^2v,b]$ is at most $d$ and the expected sum of cubed counts in $F$ for cycles of length at most $b$ is at most $(vd)^3$, then
\[
 \mathbb E_t(\bar z-\rho)^2\le P_*d^2.
\]
\end{lemma}
\begin{proof}
Set $a=\eta^2 v$, $u=\eta v\ge 1$, and $c=vd>0$. Partition the sites $x\in F$ according to their minimal period under $\pi_s$ into short ($0<\operatorname{per}(x)\le b$ and $\operatorname{per}(x)<a$), middle ($a\le\operatorname{per}(x)\le b$), and long (all remaining sites, namely $\operatorname{per}(x)=0$ or $\operatorname{per}(x)>b$); this forms a partition even when $a>b$. Let $R_{\rm short}$ and $R_{\rm mid}$ denote the counts of sites in $F$ on short and middle cycles respectively.

\emph{Middle cycles.} By translation invariance and the hypothesis on periods in $[a,b]$, $\mathbb E_s R_{\rm mid}\le vd=c$. Moreover, the largest intersection size $Y_1$ of a middle cycle satisfies $Y_1^3\le\sum_{C\in\mathcal L_b}|C\cap F|^3$, whose expectation is at most $c^3$. Applying the first bound of Lemma~\ref{lem:ranktails} gives $\mathbb E_s[R_{\rm mid}^3]\le (A_*+E_*)c^3$. Using the elementary inequality $cx^2\le c^3+x^3$ (valid for all $x\ge 0$, splitting at $x\le c$ versus $x>c$) and dividing by $c>0$ gives
\[
 \mathbb E_s[R_{\rm mid}^2]\le (1+A_*+E_*)c^2=P_2 c^2 .
\]

\emph{Short cycles.} Let $M_u(\omega)$ be the conditional expected number of singly-marked short cycles in $F$ at marking parameter $u=\eta v\ge 1$ as in Lemma~\ref{lem:ranktails}. For every short cycle $C$ with $1\le l=|C\cap F|\le |C|<a$, we have $|l-u\cdot lu^{-1}(1-u^{-1})^{l-1}|=l(1-(1-u^{-1})^{l-1})\le l\cdot (l/u)\le (a/u)l$. Summing over all short cycles gives $|R_{\rm short}-u M_u|\le (a/u)R_{\rm short}\le (a/u)v=\eta v$. Because $M_u$ is concentrated with mean $m_u\le v/u$ (Lemma~\ref{lem:ranktails}), its variance satisfies $\operatorname{Var}(uM_u)\le u^2\cdot 16m_u\le 16uv=16\eta v^2$. Writing $R_{\rm short}-um_u=u(M_u-m_u)+(R_{\rm short}-uM_u)$ and noting that centering at $\mathbb E_s R_{\rm short}$ minimizes $L^2$-error yields
\[
 \operatorname{Var}_{\mathbb P_s}(R_{\rm short})
 \le 2\bigl(16uv+(a/u\cdot v)^2\bigr)=2(16\eta+\eta^2)v^2 .
\]

\emph{Flagging error.} For each $x\in F$, flag $x$ if one of its iterates $\pi_s^j(x)$ ($0\le j\le \lceil a\rceil$) is marked, or if its orbit is long and none of its forward iterates $\pi_s^j(x)$ ($0\le j<b$) is marked. Let $E_{\rm flag}$ count the flagged sites in $F$. Outside this flagged event, every site on a short cycle lies on a completely unmarked cycle (since its cycle length is strictly less than $a$, hence at most $\lceil a\rceil$), giving $z_x=0$; meanwhile, every site on a long orbit encounters a mark in the forward direction and hence almost surely in both directions by the almost-sure equivalence of forward and backward activity (Proposition~\ref{prop:score}), giving $z_x=1$ almost surely. Thus $1-z_x$ can differ from $\mathbf 1_{\{x\text{ short}\}}$ almost surely only if $x$ is on a middle cycle or $x$ is flagged. Conditional on the clocks, the probability that $x$ is flagged is at most $(\lceil a\rceil+1)/t$ for the first condition plus $(1-1/t)^b$ for the second (on a long orbit the first $b$ forward iterates are distinct almost surely, with $(1-1/t)^0=1$ if $b=0$). Since $v\ge \eta v\ge 1$ and $\eta\le 1$, we have $\lceil\eta^2 v\rceil+1\le 3v$, so the per-site flag probability is at most
\[
 \frac{\lceil a\rceil+1}{t}+(1-1/t)^b\le \frac{3v}{t}+\eta\le 4\eta .
\]
Because $0\le E_{\rm flag}\le v$, convexity gives $\mathbb E_t[E_{\rm flag}^2]\le v\mathbb E_t[E_{\rm flag}]\le 4\eta v^2$.

\emph{Centering and combining.} Almost surely,
\[
 \bigl|\sum_{x\in F} z_x - (v - R_{\rm short})\bigr|\le R_{\rm mid}+E_{\rm flag}.
\]
Setting $d_0=v-\mathbb E_s R_{\rm short}$ and writing $\sum_{x\in F}z_x-d_0=(\sum_{x\in F}z_x-v+R_{\rm short})-(R_{\rm short}-\mathbb E_s R_{\rm short})$, two applications of $(x+y)^2\le 2x^2+2y^2$ and the fact that centering at $\mathbb E_t\sum_{x\in F}z_x=v\rho$ minimizes the second moment yield
\[
 v^2\mathbb E_t(\bar z-\rho)^2
 \le 2\bigl(2\mathbb E_s[R_{\rm mid}^2]+2\mathbb E_t[E_{\rm flag}^2]\bigr)
     +2\operatorname{Var}_{\mathbb P_s}(R_{\rm short})
 \le 4\bigl(P_2 c^2+4\eta v^2+16\eta v^2+\eta^2 v^2\bigr).
\]
Dividing by $v^2$ and using $c/v=d$ and $\eta^2\le\eta\le d^2$ gives
\[
 \mathbb E_t(\bar z-\rho)^2\le 4(P_2+21)d^2=P_* d^2 .
\]
\end{proof}

\Needspace{9\baselineskip}
\subsection{From pairs to third moments}\label{sub:occupation-2}

\begin{lemma}[Counting ordered split pairs]\label{lem:splits}
For $i\ge2$, a subset $J\subset I_{m+i}$ satisfying the lower spread condition and an order injective on $J$,
\[
 |J|^2\le m_i\,\#\{(x,y)\in J^2:\operatorname{Split}_a(J,x,y)\},
 \qquad m_i=2(8V_i)^2 .
\]
\end{lemma}
\begin{proof}
Let $\mathrm{idx}(x)\in\{0,1,\dots,|J|-1\}$ denote the rank of $a(x)$ among $\{a(z):z\in J\}$, which is injective on $J$. Define the folded rank $f(x)=\min(\mathrm{idx}(x),|J|-\mathrm{idx}(x))$ and its magnification $g(x)=64\cdot 2^i f(x)$. Because at most two indices $r$ and $|J|-r$ map to the same value of $f$, every subset $G\subset J$ satisfies $|G|\le 2|f(G)|$.

Call an ordered pair $(x,y)\in J^2$ a \emph{distant contact} if $x$ and $y$ lie in nearby tiles ($\ell^1$-distance at most $1$ in $I_i$) and $|g(x)-g(y)|\ge |J|$. Let $N_{\rm dc}$ be the total number of distant contacts in $J^2$. We first show that $|J|^2\le (8V_i)^2 N_{\rm dc}$. Suppose for contradiction that $(8V_i)^2 N_{\rm dc}<|J|^2$. Note that the lower spread condition $|J\cap B_u|>|J|/(2V_i)$ for every $u\in I_i$ implies $|J\cap B_u|\ge 1$ in every tile, whence $|J|\ge V_i=2^{2i}\ge 16$ (as $i\ge 2$). Let $G\subset J$ consist of all sites $x\in J$ participating in fewer than $|J|/(8V_i)$ distant contacts. Counting over $J\setminus G$ yields $8V_i|J\setminus G|<|J|$, so $|J\setminus G|<|J|/(8V_i)\le |J|/8$ and $|G|>\frac78|J|>0$. Moreover, every tile $B_u$ ($u\in I_i$) contains at least $|J|/(2V_i)-|J|/(8V_i)>0$ points of $G$; pick one representative $k(u)\in G\cap B_u$ in each tile. For any two points $x,y\in G$ lying in nearby tiles (in particular in the same or adjacent tiles), the tile of $y$ contains more than $|J|/(2V_i)$ points of $J$, whereas $x$ and $y$ together have fewer than $2|J|/(8V_i)<|J|/(2V_i)$ distant contacts; hence there exists $w\in J$ in the tile of $y$ that is not a distant contact of either $x$ or $y$, giving
\[
 |g(x)-g(y)|\le |g(x)-g(w)|+|g(w)-g(y)|\le 2|J|.
\]
For any $x\in G$ belonging to tile $B_u$ ($u=(u_1,u_2)\in I_i$), walking from $(0,0)$ to $u$ along $u_1+u_2\le 2\cdot 2^i-2$ adjacent tiles and taking one final step from $k(u)$ to $x$ inside $B_u$ (at most $3\cdot 2^i$ steps in total) gives $|g(x)-g(k(0))|\le 6\cdot 2^i|J|$. Consequently, letting $x_{\min},x_{\max}\in G$ attain the minimum and maximum of $f$ on $G$,
\[
 64\cdot 2^i\bigl(f(x_{\max})-f(x_{\min})\bigr)
 =g(x_{\max})-g(x_{\min})\le 12\cdot 2^i|J|,
\]
so $f(x_{\max})-f(x_{\min})\le 12|J|/64$. By the two-to-one property of $f$,
\[
 |G|\le 2\bigl(f(x_{\max})-f(x_{\min})+1\bigr)\le \tfrac38|J|+2 .
\]
Because $|J|\ge 16$, this yields $|G|\le\frac38|J|+\frac18|J|=\frac12|J|$, contradicting $|G|>\frac78|J|$. Hence $|J|^2\le (8V_i)^2 N_{\rm dc}$.

Finally, take any distant contact $(x,y)\in J^2$. Since $|g(x)-g(y)|\ge |J|>0$, we have $x\neq y$ and therefore $a(x)\neq a(y)$. Reordering the pair so that $a(x)<a(y)$, the inequality $|f(x)-f(y)|\ge |J|/(64\cdot 2^i)=2|J|/p_i$ implies that both the half-open interval $J[x,y)$ and its complement $J\setminus J[x,y)$ contain at least $2|J|/p_i$ elements. Removing any subset $D'$ with $|J\cap D'|\le |J|/p_i$ therefore leaves at least $|J|/p_i$ elements in both pieces, proving $\operatorname{Split}_a(J,x,y)$. Thus every distant contact contributes to $\operatorname{Split}_a(J,x,y)$ or $\operatorname{Split}_a(J,y,x)$, so $N_{\rm dc}\le 2\,\#\{(x,y)\in J^2:\operatorname{Split}_a(J,x,y)\}$ and hence $|J|^2\le 2(8V_i)^2\#\{(x,y)\in J^2:\operatorname{Split}_a(J,x,y)\}$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[Two local inequalities]\label{prop:average}
At a scale and with the respective parameters of Theorem~\ref{thm:paid}, set $C'=2V_i+m_i C$, $D_b=V_n^{-1}\sum_{x\in I_n}B_b(x)$, $A_2=V_n^{-1}\sum_{x\in I_n} X_x$. Then
\[
 \begin{aligned}
 \mathbb E_s R_k(b)^3
 &\le C'\bigl(S_m(b)-S_n(b)+d^3
             +\mathbb E_s[D_{\rm stop}^2R_{k+1}(b')]\bigr),\\
 T_n&\le C'\bigl(T_m-T_n+d^2+\mathbb E_t[D_{b'} A_2]\bigr).
 \end{aligned}
\]
\end{proposition}
\begin{proof}
We first establish the rank inequality. For every pair $(x,y)\in I_n^2$, Theorem~\ref{thm:paid} provides an integrable nonnegative majorant $Z_{xy}$ of $R_k(b)$ on $S_R(x,y)$ up to a null set, with $\mathbb E_s Z_{xy}\le C(d^3+\mathbb E_s Z_R(x,y))$. Intersecting these finitely many full-measure events, fix a sample $\omega$ where $0\le Z_{xy}(\omega)$ and $R_k(b)(\omega)\le Z_{xy}(\omega)$ whenever $S_R(x,y)$ holds. If $R_k(b)=0$, the pointwise bound below is trivial; otherwise choose $k$ distinct cycles $G\subset\mathcal L_b$ each having share $|C\cap I_n|/V_n\ge R_k(b)$. If some $C\in G$ is unbalanced across the $V_i$ tiles $B_u$, then Lemma~\ref{lem:occupancy} yields $R_k(b)^3\le (|C\cap I_n|/V_n)^3\le 2V_i\Delta_S$. Otherwise every $C\in G$ is balanced (hence $C\cap I_n$ is spread). Picking one $C\in G$ with share $c_0=|C\cap I_n|/V_n\ge R_k(b)$ and ordering $C\cap I_n$ from a root on $C$, Lemma~\ref{lem:splits} gives $c_0^3\le m_i V_n^{-2}\sum_{x,y\in I_n} c_0\mathbf 1_{\{\operatorname{Split}(C\cap I_n,x,y)\}}$. Multiplying by $R_k(b)/c_0\le 1$ and observing that every split pair $(x,y)$ witnesses $S_R(x,y)$ (where $R_k(b)\le Z_{xy}$) yields
\[
 R_k(b)^3\le \frac{R_k(b)}{c_0}c_0^3
 \le m_i V_n^{-2}\sum_{x,y\in I_n} R_k(b)\mathbf 1_{\{\operatorname{Split}(C\cap I_n,x,y)\}}
 \le m_i V_n^{-2}\sum_{x,y\in I_n} Z_{xy}.
\]
In both cases $R_k(b)^3\le 2V_i\Delta_S+m_i V_n^{-2}\sum_{x,y\in I_n}Z_{xy}$ almost surely. Taking expectations, using $\mathbb E_s\Delta_S=S_m(b)-S_n(b)$ (Lemma~\ref{lem:occupancy}), and noting that averaging $Z_R(x,y)=B_{\rm stop}(x)B_{\rm stop}(y)R_{k+1}(b')$ over $(x,y)\in I_n^2$ equals $D_{\rm stop}^2 R_{k+1}(b')$, we obtain
\[
\begin{aligned}
 \mathbb E_s R_k(b)^3
 &\le 2V_i\bigl(S_m(b)-S_n(b)\bigr)+m_i C\bigl(d^3+\mathbb E_s[D_{\rm stop}^2 R_{k+1}(b')]\bigr)\\
 &\le C'\bigl(S_m(b)-S_n(b)+d^3+\mathbb E_s[D_{\rm stop}^2 R_{k+1}(b')]\bigr),
\end{aligned}
\]
since every term inside the parentheses is nonnegative.

For the arc inequality, Theorem~\ref{thm:paid} gives for every $(x,y)\in I_n^2$ an integrable nonnegative majorant $W_{xy}$ of $X_x$ on $S_A(x,y)$ almost surely under $\mathbb J_t$, with $\mathbb E_t W_{xy}\le C(d^2+\mathbb E_t Z_A(x,y))$. On the full-measure intersection of proper configurations where all majorant bounds hold, split the previous marks $a$ occurring in $I_n$ into unbalanced and balanced classes. By Lemma~\ref{lem:occupancy}, the unbalanced classes contribute at most $2V_i\Delta_T$ to $\sum_a u_a^3$. For each balanced class $J_a$, Lemma~\ref{lem:splits} (with the visit order from $a$, which is injective on proper configurations) gives $u_a^3\le m_i V_n^{-2}\sum_{x,y\in I_n} u_a\mathbf 1_{\{\operatorname{Split}(J_a,x,y)\}}$. Because each active site $x\in I_n$ has a unique previous mark $a_0(x)$, a given pair $(x,y)\in I_n^2$ can satisfy $\operatorname{Split}(J_a,x,y)$ for at most one balanced class $a$ (namely $a=a_0(x)$), on which $u_a=X_x\le W_{xy}$. Summing over all balanced classes $a$ therefore gives
\[
 \sum_a u_a^3\le 2V_i\Delta_T+m_i V_n^{-2}\sum_{x,y\in I_n}W_{xy}.
\]
Taking expectations, using $\mathbb E_t\Delta_T=T_m-T_n$, and noting that averaging $Z_A(x,y)=X_x B_{b'}(y)$ over $(x,y)\in I_n^2$ equals $D_{b'}A_2$, yields
\[
 T_n\le 2V_i(T_m-T_n)+m_i C\bigl(d^2+\mathbb E_t[D_{b'}A_2]\bigr)
 \le C'\bigl(T_m-T_n+d^2+\mathbb E_t[D_{b'}A_2]\bigr).
\]
\end{proof}

\Needspace{9\baselineskip}
\subsection{A common contraction}\label{sub:occupation-3}

\begin{theorem}[Sixty-three rank steps and one arc step]\label{thm:contract}
There is a fixed $0\le q_*<1$ such that at all the eventual scales of Theorem~\ref{thm:paid}, with $m=r-1,n=r+40$, whenever $\mathsf{In}_n(b';g_r)$ and $b+63HV_n\le b'$,
\[
 b\ge1\quad\Longrightarrow\quad S_n(b)\le q_* S_m(b')+d^3 .
\]
For $b\ge4$, $t\ge2$, $V_n/t\le\eta$, $2t/b\le\eta$ and $S_m(b')\le d^3$ also
\[
 T_n\le q_* T_m+d^2 .
\]
\end{theorem}
\begin{proof}
Work at any eventual scale of Theorem~\ref{thm:paid} with $m=r-1<n=r+40$, $\mathsf{In}_n(b';g_r)$, and $b+63HV_n\le b'$.

\emph{Step 1: Closed contraction via a 63-rank cascade.} Assume $b\ge 1$. Put $U=S_m(b')$, $D=U-S_n(b)+d^3\ge d^3$ (nonnegative by Lemma~\ref{lem:occupancy}), $b_j=b+jHV_n\le b'$ for $0\le j\le 63$, and $f_j=\mathbb E_s R_{j+1}(b_j)^3$. Separating cycles of length strictly below $\eta^2 V_n$ (whose intersections in $I_n$ have individual shares at most $\eta^2$, contributing at most $\eta^4\le\eta\le d^3$ to $S_n(b)$ and at most $\eta^6\le d^3$ to $R_{64}(b_{63})^3$) from cycles of length in $[\eta^2 V_n,b']$ (whose total intersection count in $I_n$ has mean at most $V_n d$ by $\mathsf{In}_n(b';g_r)$) and applying Lemma~\ref{lem:ranktails} gives
\[
 S_n(b)\le (1+E_*)d^3+A_* f_0,\qquad
 f_{63}\le (2/h)^3 U+(2+16f(h))D \quad(\forall h\ge 1),
\]
where we used $S_n(b_{63})\le S_m(b')=U$ (Lemma~\ref{lem:occupancy}). Similarly, for the band share $D_{b'}$, Lemma~\ref{lem:ranktails} yields $\mathbb E_s[D_{b'}^3]\le A_* S_n(b')+E_* d^3\le A_* U+E_* D$.

For each $0\le j<63$, Proposition~\ref{prop:average} with cutoffs $(b_j,b_{j+1})$ and stop $b'$ gives
\[
 f_j\le C'\bigl(S_m(b_j)-S_n(b_j)+d^3+\mathbb E_s[D_{b'}^2 R_{j+2}(b_{j+1})]\bigr).
\]
By Lemma~\ref{lem:occupancy}, $S_m(b_j)-S_n(b_j)+d^3\le U-S_n(b)+d^3=D$. Applying Young's inequality $a^2 b_*\le u a^3+u^{-2} b_*^3$ (valid for all $a,b_*\ge 0$ and $u>0$, since $a^2 b_*=(u^{1/3}a)^2(u^{-2/3}b_*)\le \frac23 u a^3+\frac13 u^{-2} b_*^3$) to $D_{b'}^2 R_{j+2}(b_{j+1})$ yields, for every $u>0$ and $0\le j<63$,
\[
 f_j\le C'\bigl(D+u(A_* U+E_* D)+u^{-2}f_{j+1}\bigr).
\]
We claim by backward induction on $63-j$ that for every $\varepsilon>0$ and every $0\le j\le 63$, there is a constant $B_{j,\varepsilon}>0$ depending only on $(C',j,\varepsilon)$ such that $f_j\le \varepsilon U+B_{j,\varepsilon}D$. For $j=63$, choose $h\ge 1$ with $(2/h)^3\le\varepsilon$ and set $B_{63,\varepsilon}=2+16f(h)$. For $j<63$, take $u=\varepsilon/(2C'A_*)$ and invoke the claim at $j+1$ with $\varepsilon'=\varepsilon/(2C'u^{-2})$: then $C'uA_*=\varepsilon/2$ and $C'u^{-2}\varepsilon'=\varepsilon/2$, giving $f_j\le \varepsilon U+C'(1+uE_*+u^{-2}B_{j+1,\varepsilon'})D$. Applying this at $j=0$ with $\varepsilon=1/(2A_*)$ produces a fixed constant $B>0$ (independent of $r,b,b',d$) such that
\[
 S_n(b)\le (1+E_*)d^3+A_* f_0\le \tfrac12 U+B D .
\]

\emph{Step 2: Open contraction.} Now suppose in addition $b\ge 4$, $t\ge 2$, $V_n/t\le\eta$, $2t/b\le\eta$, and $S_m(b')\le d^3$. Then $S_n(b')\le S_m(b')\le d^3$ by Lemma~\ref{lem:occupancy}. Applying Lemma~\ref{lem:ranktails} and $cx^2\le c^3+x^3$ (just as in Lemma~\ref{lem:frequency}) yields $\mathbb E_s[D_{b'}^2]\le P_2 d^2$, while Cauchy--Schwarz on $A_2=\overline{X_x}$ gives $\mathbb E_t[A_2^2]\le \mathbb E_t[\overline{z_x u_{a_0(x)}^2}]=T_n$. Using $2C' D_{b'} A_2\le (C' D_{b'})^2+A_2^2$ and integrating gives
\[
 2C'\mathbb E_t[D_{b'} A_2]\le (C')^2 P_2 d^2+T_n .
\]
Substituting this into the second inequality of Proposition~\ref{prop:average} (since $b+HV_n\le b+63HV_n\le b'$) yields
\[
 2T_n\le 2C'(T_m-T_n+d^2)+(C')^2 P_2 d^2+T_n,
\]
and subtracting $T_n$ gives $T_n\le \frac12 T_m+K_0(T_m-T_n+d^2)$ with $K_0=2C'+(C')^2 P_2$ (using $T_m\ge T_n\ge 0$).

\emph{Step 3: Common contraction ratio.} Put $K=\max(B,K_0)>0$ and $q_*=(K+1/2)/(K+1)\in[0,1)$. In Step~1, expanding $D=U-S_n(b)+d^3$ in $S_n(b)\le \frac12 U+K D$ gives $(K+1)S_n(b)\le (K+\frac12)U+K d^3$, so dividing by $K+1$ yields $S_n(b)\le q_* S_m(b')+d^3$. In Step~2, the exact same rearrangement of $T_n\le \frac12 T_m+K(T_m-T_n+d^2)$ gives $T_n\le q_* T_m+d^2$.
\end{proof}

\Needspace{9\baselineskip}
\section{From small spatial windows to all time bands}\label{sec:bands}

We now complete Branch~3 by assembling the local contractions of
Section~\ref{sec:occupation} and the pairwise reconnection exchanges of
Theorem~\ref{thm:access} into a derivative bound on every dyadic time band
$[2^{j+1},2^{j+2}]$. Introducing a moving-sum outlay $O_A(j)$ that tracks both
the summable spatial costs $g_r$ and the period-length weights $w_l$, we
extract $2n+1$ spaced good spatial scales below $\lfloor j/2\rfloor$ and run
two successive blocks of contractions (first closed cycles, then open marked
arcs) to produce a single square $I_{r_{2n}}$ satisfying both~\eqref{eq:occ}
and $\mathsf{Real}_t$ across the entire band. Feeding this window into
Proposition~\ref{prop:slope} establishes the variation estimate $\mathsf V$
(Theorem~\ref{thm:variation}), preparing the contradiction in
Section~\ref{sec:conclusion}.

\Needspace{6\baselineskip}
\subsection{How often a cost can appear}\label{sub:bands-1}

We call a nonnegative sequence \emph{budgeted} if it satisfies~\eqref{eq:budget} in place of $a$, and set
\[
 R_i=\max(1,K_0,\ldots,K_i),\qquad
 \mathfrak r_A(j)=A\lambda_j+\left\lceil\frac{\log R_{\lfloor j/2\rfloor}}{1000}\right\rceil .
\]
Write $N_A(j,l)$ for the band relation $j\le 2l$ and $|j-l|\le 2\mathfrak r_A(j)$, let $w_l=\mathbb P_s(\operatorname{per}(0)=l)$ be the cycle-length mass at $l$, and put $\log_2^*l=\lfloor\log_2 l\rfloor$ for $l>0$ (with $\log_2^*0=0$). For each scale $r$, cutoff $b$, and threshold $\eta$, we define
\[
 \mathcal B_r(b,\eta)=\{m\in\mathbb N:0<m,\ \eta^2 V_r\le m\le b\},
 \qquad
 \nu(A)=\mathbb P_s\{\operatorname{per}(0)\in A\}=\sum_{m\in A} w_m .
\]

\Needspace{6\baselineskip}
\begin{lemma}[A budget for two moving sums]\label{lem:outlay}
For any natural $A$ and any nonnegative summable $g$, the sequence
\[
 O_A(j)=\tau_j+\sum_{r:N_A(j,2r)}g_r
              +\sum_{l:N_A(j,\log_2^*l)} w_l
\]
is budgeted.
\end{lemma}
\begin{proof}
Fix $A\in\mathbb N$ and consider any nonnegative summable sequence $(v_m)_{m\ge 0}$ assigned to arbitrary integer locations $f(m)\in\mathbb N$, with moving sum $S(j)=\sum_{m:N_A(j,f(m))}v_m$. We show that $S$ is budgeted.

Fix an index $i\ge 0$, $R\ge 1$ with $K_k\le R$ for all $k\le i$ (so $R_i\le R$), and any target position $l\in\mathbb N$. Let $C_{i,l}=\#\{0\le j<2i: N_A(j,l)\}$ be the number of times position $l$ is charged among $j<2i$. First, because $N_A(j,l)$ requires $j\le 2l$, we always have the $i$-independent bound $C_{i,l}\le 2l+1$. Second, because $\mathfrak r_A(j)$ is nondecreasing in $j$, every $j<2i$ satisfying $N_A(j,l)$ lies in $[l-2D,l+2D]$ where $D=\mathfrak r_A(2i)=A\lambda_{2i}+\lceil(\log R_i)/1000\rceil$, giving $C_{i,l}\le 4D+1$. Since $\lambda_{2i}\le 2+2\log(i+1)$ and $\lceil(\log R_i)/1000\rceil\le \log R+1$, we obtain
\[
 C_{i,l}\le 4\bigl(A(2+2\log(i+1))+\log R+1\bigr)+1
 \le 16(A+1)\bigl(1+\log(i+1)+\log R\bigr).
\]

Now let $\varepsilon>0$. Since $\sum_{m=0}^\infty v_m<\infty$, choose $N\in\mathbb N$ so that $\sum_{m\ge N} v_m<\varepsilon/(16(A+1))$, and set $B=\sum_{m<N}(2f(m)+1)v_m$. Interchanging the finite sum over $j<2i$ with the nonnegative series over $m$ and applying the first bound on $m<N$ and the second bound on $m\ge N$ yields
\[
 \sum_{j=0}^{2i-1} S(j)
 =\sum_{m=0}^\infty C_{i,f(m)}v_m
 \le B+\varepsilon\bigl(1+\log(i+1)+\log R\bigr)
 =(B+\varepsilon)+\varepsilon\bigl(\log(i+1)+\log R\bigr).
\]
Thus $S$ is budgeted.

Applying this to $v_r=g_r$ with $f(r)=2r$ and to $v_l=w_l=\mathbb P_s(\operatorname{per}(0)=l)$ with $f(l)=\log_2^* l$ (where $\sum_{l=0}^\infty w_l\le 1$ because the period events $\{\operatorname{per}(0)=l\}$ are pairwise disjoint) shows that both moving sums are budgeted. Moreover, $\sum_{j=0}^\infty\tau_j\le \sum_{j=0}^\infty (j+1)^{-2}<\infty$, so $\tau$ is summable and hence budgeted (take $b=\sum_j\tau_j$). Because the class of budgeted sequences is closed under addition (split $\varepsilon$ as $\varepsilon/2+\varepsilon/2$), $O_A$ is budgeted.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Spaced good indices]\label{lem:ladder}
Assume $\mathsf G$ and fix $u,w,M,L,P\in\mathbb N$. Put $n=P\lambda_j$,
$N=2(2P+1)(L+1)+1$ and $A=N+M+L+1$. Eventually there are $2n+1$ good indices $r_l$ for $G_{u,w}$ with $r_l+L+1\le r_{l+1}$ and
\[
 j\le2r_l+2\mathfrak r_A(j),\quad
 2r_l+2(M+L)\lambda_j\le j,\quad 50\mathfrak r_{A+12}(j)\le j .
\]
For both $r=r_l,r_l+L$ these conditions imply $\mathcal R(A,M;j,r)$, the same three inequalities with $M$ replacing $M+L$, and $j\le3r$.
\end{lemma}
\begin{proof}
Since $K_k\to\infty$ ($\mathsf G$), pick $k_0$ so that $K_k\ge 1$ for all $k\ge k_0$. Because $\lambda_j=O(\log j)$ and $K_k=2^k h_{2^k}\le s\cdot 2^k$ (Lemma~\ref{lem:flux}), we have $\log R_{\lfloor j/2\rfloor}\le \frac{j}{2}\log 2+\log\max(1,s)$, so $(\log R_{\lfloor j/2\rfloor})/1000\le j/2000$ eventually, whence $50\mathfrak r_{A+12}(j)\le j$ holds for all sufficiently large $j$. Take $j$ large enough that both $50\mathfrak r_{A+12}(j)\le j$ and $\lambda_j\ge u+w+k_0$.

Set $m_0=\mathfrak r_N(j)$, $d_0=(M+L)\lambda_j$, and $a=\lfloor j/2\rfloor-d_0-m_0$. Note that $\mathfrak r_A(j)=m_0+d_0+\lambda_j$, so $50\mathfrak r_{A+12}(j)\le j$ ensures $a\ge u+w+k_0$, $a+m_0+d_0=\lfloor j/2\rfloor$, and $a+m_0+(u+w)\ge k_0$ (hence $K_{a+m_0+u+w}\ge 1$). Put $x=a-(u+w)$ and $y=a+m_0+(u+w)\le x+3m_0$. Using $x\le\lfloor j/2\rfloor$ (so $K_x\le R_{\lfloor j/2\rfloor}$), $K_y\ge 1$, and $\lceil(\log R_{\lfloor j/2\rfloor})/1000\rceil\le m_0$, we obtain
\[
 d_y-d_x=(y-x)\log 2+\log K_x-\log K_y
 \le 3m_0\log 2+\log R_{\lfloor j/2\rfloor}\le 10^5 m_0 .
\]
By Lemma~\ref{lem:good}, the set $G=\{k\in[a,a+m_0):G_{u,w}(k)\}$ has cardinality $|G|\ge m_0/2$.

By our choice of $N=2(2P+1)(L+1)+1$ and $\lambda_j\ge 1$, we have
\[
 m_0\ge N\lambda_j\ge 2(2P\lambda_j+1)(L+1)=2(2n+1)(L+1),
\]
so $|G|\ge (2n+1)(L+1)$. Inductively selecting the minimum element of $G$ and discarding all elements within distance $L$ of it (at most $L+1$ elements per step) yields $2n+1$ good indices $r_0<r_1<\dots<r_{2n}$ in $[a,a+m_0)$ with $r_l+L+1\le r_{l+1}$. For every $l$,
\[
 2r_l+2\mathfrak r_A(j)\ge 2a+2(m_0+d_0+\lambda_j)=2\lfloor j/2\rfloor+2\lambda_j\ge j,
\]
and $2r_l+2(M+L)\lambda_j\le 2(a+m_0)+2d_0=2\lfloor j/2\rfloor\le j$.

Finally, for $r=r_l$ the three inequalities of $\mathcal R(A,M;j,r)$ follow immediately by dropping $2L\lambda_j\ge 0$; for $r=r_l+L$, the first inequality is strengthened and the second holds because $2L\le 2L\lambda_j$ (as $\lambda_j\ge 1$). In both cases, combining $j\le 2r+2\mathfrak r_A(j)$ with $50\mathfrak r_A(j)\le 50\mathfrak r_{A+12}(j)\le j$ gives $2r\ge (1-1/25)j\ge \frac23 j$, hence $j\le 3r$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Common period and time tests]\label{lem:cutoffs}
For a room $\mathcal R(A,M;j,r)$, $M\ge4$ and $2^{j+1}\le t\le2^{j+2}$ put
\[
 \eta_j=\tau_j^3,\quad b_0=2^{j+9\lambda_j},\quad
 b_l=b_0+lH'2^j,\quad b_{\max}=2^{j+12\lambda_j}.
\]
For nonnegative summable $g$ and $O=O_{A+12}(j)$,
\[
 \begin{gathered}
 g_r\le O,\qquad 1\le\eta_j V_r,\qquad V_r\le2^j,\\
 V_r/t,\ 2t/b_0,\ (1-1/t)^{b_0}\le\eta_j,\qquad
 \nu(\mathcal B_r(b_{\max},\eta_j))\le O .
 \end{gathered}
\]
For fixed $P,H'$ eventually $b_{P\lambda_j+1}\le b_{\max}$ and $b_l+H'V_r\le b_{l+1}$.
\end{lemma}
\begin{proof}
Recall $\eta_j=\tau_j^3=2^{-6\lambda_j}$ and $V_r=2^{2r}$. From $\mathcal R(A,M;j,r)$ we have $j\le 2r+2\mathfrak r_A(j)$, $2r+2M\lambda_j\le j$, and $50\mathfrak r_{A+12}(j)\le j$. In particular $j\le 3r$ (Lemma~\ref{lem:ladder}) and $50\cdot 12\lambda_j\le 50\mathfrak r_{A+12}(j)\le j\le 3r$, whence $r\ge 18\lambda_j$ (indeed $200\lambda_j\le r$).

Because $2r\le j$ and $j-2r\le 2\mathfrak r_A(j)\le 2\mathfrak r_{A+12}(j)$ while $j\le 3r\le 4r$, the pair $(j,2r)$ satisfies $N_{A+12}(j,2r)$, giving $g_r\le O$. From $r\ge 18\lambda_j$ we get $2r\ge 6\lambda_j$, so $\eta_j V_r=2^{2r-6\lambda_j}\ge 1$. From $2r+2M\lambda_j\le j$ with $M\ge 4$ we obtain $V_r=2^{2r}\le 2^j$ and $2r+6\lambda_j\le 2r+8\lambda_j\le j+1$, so
\[
 \frac{V_r}{t}\le \frac{2^{2r}}{2^{j+1}}\le 2^{-6\lambda_j}=\eta_j .
\]
Using $t\le 2^{j+2}$ and $\lambda_j\ge 1$ gives $2t/b_0\le 2^{j+3}/2^{j+9\lambda_j}=2^{3-9\lambda_j}\le 2^{-6\lambda_j}=\eta_j$, and since $t\ge 1$ implies $(1-1/t)^{b_0}\le e^{-b_0/t}\le t/b_0\le 2t/b_0\le\eta_j$.

For any integer period $m$ in the band $\mathcal B_r(b_{\max},\eta_j)$, we have $\eta_j^2 V_r=2^{2r-12\lambda_j}\le m\le b_{\max}=2^{j+12\lambda_j}$, so $l=\log_2^* m=\lfloor\log_2 m\rfloor$ satisfies
\[
 2r-12\lambda_j\le l\le j+12\lambda_j .
\]
Combining this with $j\le 2r+2\mathfrak r_A(j)$ and $50\mathfrak r_{A+12}(j)\le j$ yields $j\le 2l$ and $|j-l|\le 2\mathfrak r_A(j)+12\lambda_j\le 2\mathfrak r_{A+12}(j)$, so $N_{A+12}(j,l)$ holds for every $m$ in the band. Summing $w_m=\mathbb P_s(\operatorname{per}(0)=m)$ therefore gives $\nu(\mathcal B_r(b_{\max},\eta_j))\le O$.

Finally, $V_r\le 2^j$ immediately gives $b_l+H'V_r\le b_l+H'2^j=b_{l+1}$. Because $\lambda_j=O(\log j)$, eventually $(P\lambda_j+1)H'\le j+1\le 2^{\lambda_j}\le 2^{9\lambda_j}$, whence
\[
 b_{P\lambda_j+1}=2^{j+9\lambda_j}+(P\lambda_j+1)H'2^j
 \le 2\cdot 2^{j+9\lambda_j}=2^{j+9\lambda_j+1}\le 2^{j+12\lambda_j}=b_{\max}.
\]
\end{proof}

\Needspace{6\baselineskip}
\subsection{Two successive blocks of comparisons}\label{sub:bands-2}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  scale=0.92,
  every node/.style={font=\footnotesize},
  axis/.style={draw=black, thick, ->},
  blk1/.style={draw=navy, semithick, fill=navy!7},
  blk2/.style={draw=black, semithick, fill=slate!10},
  pt/.style={fill=navy, draw=white, circle, inner sep=1.7pt}
]
\draw[axis] (0,3.25) -- (12.6,3.25) node[right] {\scriptsize spatial scale};
\draw[blk1] (0.5,2.95) rectangle (5.2,3.55);
\draw[blk2] (6.0,2.95) rectangle (10.7,3.55);
\node[navy, above=3pt] at (2.85,3.55) {\scriptsize Block 1: $n=P\lambda_j$ closed ($S$)};
\node[black, above=3pt] at (8.35,3.55) {\scriptsize Block 2: $n$ open ($T$)};
\foreach \x/\lbl in {0.85/$r_0$, 2.15/$r_1$, 4.85/$r_n$, 6.35/$r_{n+1}$, 9.05/$r_{2n-1}$, 10.35/$r_{2n}$} {
  \node[pt] at (\x,3.25) {};
  \node[below=3pt] at (\x,2.95) {\scriptsize \lbl};
}
\node at (3.50,3.25) {$\cdots$};
\node at (7.70,3.25) {$\cdots$};
\draw[slate, densely dashed] (11.65,2.70) -- (11.65,3.78) node[above] {\scriptsize $\lfloor j/2\rfloor$};
\node[navy, align=center, anchor=north] at (2.85,2.40)
  {\scriptsize cutoffs $b_{n+1}\ge\cdots\ge b_1$\\[-1pt]\scriptsize $S_{r_n-1}(b_1)\le(FO)^3$};
\node[black, align=center, anchor=north] at (8.35,2.40)
  {\scriptsize fixed $(b_0,b_1)\Rightarrow I_{r_{2n}}$\\[-1pt]\scriptsize satisfies \eqref{eq:occ} \& $\mathsf{Real}_t$};

\draw[axis] (0,0.0) -- (12.6,0.0) node[right] {\scriptsize time $t$};
\foreach \x/\lbl in {0.6/$2^0$, 2.1/$2^j$, 5.2/$2^{j+1}$, 9.8/$2^{j+2}$, 11.7/$2^{j+3}$} {
  \draw[thick] (\x,-0.12) -- (\x,0.12);
  \node[below=3pt] at (\x,-0.10) {\scriptsize \lbl};
}
\draw[fill=slate!15, draw=slate] (2.1,-0.09) rectangle (5.2,0.09);
\draw[fill=navy!18, draw=navy, thick] (5.2,-0.11) rectangle (9.8,0.11);
\node[slate, above=4pt] at (3.65,0.10) {\scriptsize speed envelope $U_j$};
\node[navy, above=4pt] at (7.50,0.10) {\scriptsize $|tD'(t)|\le a_j B(t)\le a_j C U_{j+1}$};
\draw[navy, thick, ->] (10.35,2.45) .. controls (11.45,1.95) and (11.45,0.75) .. (9.95,0.22);
\end{tikzpicture}
\caption{Two-block contraction ladder (Proposition~\ref{prop:tests}) and derivative bands (Theorem~\ref{thm:variation}). In each large time band $t\in[2^{j+1},2^{j+2}]$, $2n+1$ spaced good scales below $\lfloor j/2\rfloor$ first contract closed cycle occupation $S$ down to $(FO)^3$ along decreasing cutoffs $b_{n+1},\dots,b_1$, and then contract open marked-arc occupation $T$ at fixed cutoffs $(b_0,b_1)$ to produce an occupied square $I_{r_{2n}}$ with pairwise realizations, yielding $|tD'(t)|\le a_j B(t)$ for the budgeted sequence $a_j$.}
\label{fig:bands}
\end{figure}

\Needspace{6\baselineskip}
\begin{proposition}[An occupied square with all exchanges]\label{prop:tests}
Assume $\theta(s)>0$ and use the nested-return indices $(u,w)=(6,v)$, $M=10,L=40,H'=63$. Choose $P$ with $q_*^P<2^{-6}$. For $A$ from Lemma~\ref{lem:ladder} set
\[
 F=1+\frac{1}{1-q_*},\quad
 F_*=(P_*+F+3)F,\qquad e_j=F_*O_{A+12}(j).
\]
This is budgeted. Eventually for every $t\in[2^{j+1},2^{j+2}]$, the last square $I_{r_{2n}}$ satisfies \eqref{eq:occ} with $e_j$ and every pair in it satisfies $\mathsf{Real}_t(x,y;e_j)$.
\end{proposition}
\begin{proof}
Because $O_{A+12}$ is budgeted by Lemma~\ref{lem:outlay} (applied to the nonnegative summable sequence $g_r=1/K_r+\tau_r$ from Theorem~\ref{thm:access}) and $F_*>0$, the scaled sequence $e_j=F_* O_{A+12}(j)$ is budgeted. Note that $q_*\in[0,1)$ implies $F\ge 2$ and $F_*\ge 4$.

Take $j$ sufficiently large so that: (i) Lemma~\ref{lem:ladder} supplies $2n+1$ spaced good indices $r_0<\dots<r_{2n}$ (with $n=P\lambda_j$ and $r_l+41\le r_{l+1}$) for $G_{6,v}$; (ii) since $j\le 3r_l$, every $r_l$ lies in the eventual range of Theorem~\ref{thm:contract}; (iii) $b_{n+1}\le b_{\max}$ by Lemma~\ref{lem:cutoffs}; and (iv) $j$ lies in the eventual range of Theorem~\ref{thm:access}. Fix any $t\in[2^{j+1},2^{j+2}]$, and put $O=O_{A+12}(j)\ge\tau_j>0$. Because $q_*^P\le 2^{-6}$, we have
\[
 q_*^n=(q_*^P)^{\lambda_j}\le 2^{-6\lambda_j}=\eta_j=\tau_j^3\le O^3 .
\]

\emph{Block 1 (closed contractions).} For $0\le l\le n$, set $\alpha_l=S_{r_l-1}(b_{n+1-l})\in[0,1]$. For each $0\le l<n$, spacing gives $r_l+40\le r_{l+1}-1$, so monotonicity (Lemma~\ref{lem:occupancy}), Theorem~\ref{thm:contract} at $r_l$ with cutoffs $b_{n-l}+63V_{r_l+40}\le b_{n+1-l}\le b_{\max}$ (Lemma~\ref{lem:cutoffs}), and $\mathsf{In}_{r_l+40}(b_{n+1-l};g_{r_l})$ with parameter $O$ give
\[
 \alpha_{l+1}\le S_{r_l+40}(b_{n-l})\le q_*\alpha_l+O^3 .
\]
Iterating $n$ times from $\alpha_0\le 1$ and using $q_*^n\le O^3$ yields
\[
 S_{r_n-1}(b_1)=\alpha_n\le q_*^n+\frac{O^3}{1-q_*}\le F O^3\le (FO)^3
\]
(since $F\ge 1$).

\emph{Block 2 (open contractions).} Set $d=FO\ge O$, so $S_{r_n-1}(b_1)\le d^3$, and define $\beta_l=T_{r_{n+l}-1}\in[0,1]$ for $0\le l\le n$. For each $0\le l<n$, we have $r_n-1\le r_{n+l}-1$, so $S_{r_{n+l}-1}(b_1)\le S_{r_n-1}(b_1)\le d^3$. Applying Lemma~\ref{lem:occupancy} and Theorem~\ref{thm:contract} at $r_{n+l}$ with fixed cutoffs $(b_0,b_1)$ (using Lemma~\ref{lem:cutoffs} for $V_{r_{n+l}+40}/t\le\eta_j$ and $2t/b_0\le\eta_j$) gives $\beta_{l+1}\le q_*\beta_l+d^2$. Iterating $n$ times from $\beta_0\le 1$ and using $q_*^n\le\tau_j^3\le\tau_j^2\le d^2$ gives
\[
 T_{r_{2n}}\le T_{r_{2n}-1}=\beta_n\le q_*^n+\frac{d^2}{1-q_*}\le Fd^2 .
\]

\emph{Verifying \eqref{eq:occ} and pairwise realizations on $I_{r_{2n}}$.} Put $r=r_{2n}$, which satisfies $\mathcal R(A,10;j,r)$, $G_{6,v}(r)$, $j\le 3r$, and $2r+20\lambda_j\le j$. Put $K=P_*+F+3\ge 2$, so $e_j=Kd$ and $K\le K^2$.
\begin{itemize}
\item For every $x\in I_r$, $|x|^2\le 2\cdot 2^{2r}=2V_r\le 2\eta_j t\le 2dt\le Kd\cdot t\le e_j H$ (as $H=tB(t)\ge t$), and in particular $\max_{x\in I_r}|x|^2\le t$ and $\overline{|x|^2}\le e_j H$.
\item Since $S_r(b_0)\le S_{r_n-1}(b_1)\le d^3$ and Lemma~\ref{lem:cutoffs} verifies $1\le\eta_j V_r$, $V_r/t\le\eta_j$, $(1-1/t)^{b_0}\le\eta_j$, $\eta_j\le\tau_j^2\le d^2$, and $\nu(\mathcal B_r(b_0,\eta_j))\le O\le d$, Lemma~\ref{lem:frequency} gives $\mathbb E_t(\bar z-\rho)^2\le P_* d^2\le K^2 d^2=e_j^2$.
\item From Block~2, $T(I_r)=T_r\le Fd^2\le K^2 d^2=e_j^2$.
\item By Theorem~\ref{thm:access}, every pair $x,y\in I_r$ satisfies $\mathsf{Real}_t(x,y;g_r+\tau_j)$, and Lemma~\ref{lem:cutoffs} gives $g_r+\tau_j\le 2O\le e_j$, hence $\mathsf{Real}_t(x,y;e_j)$ (see Figure~\ref{fig:bands}).
\end{itemize}
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[A bound on every derivative band]\label{thm:variation}
Under positive density, $\mathsf V$ holds. For some finite $j_0$ the budgeted sequence in \eqref{eq:budget} may be taken as
\[
 a_j=\begin{cases}16&j<j_0,\\
 (64/\theta(s))145e_j&j\ge j_0.\end{cases}
\]
\end{theorem}
\begin{proof}
Let $j_0\in\mathbb N$ be the eventual threshold of Proposition~\ref{prop:tests}, and define $a_j$ as displayed. Because $(e_j)$ is budgeted and the budget property \eqref{eq:budget} is preserved under multiplication by any positive scalar (rescale $\varepsilon$ by the scalar) and under modifying finitely many initial terms (add a finitely supported summable sequence), the nonnegative sequence $(a_j)$ satisfies \eqref{eq:budget}.

Now fix any $j\ge 0$ and any $t\in[2^{j+1},2^{j+2}]$, so $t\ge 2$. By Lemma~\ref{lem:series}, $D$ is differentiable at $t$. If $j<j_0$, the window-free bound of Proposition~\ref{prop:slope} gives $|tD'(t)|\le 16B(t)=a_j B(t)$. If $j\ge j_0$, Proposition~\ref{prop:tests} produces a square $F=I_{r_{2n}}$ satisfying \eqref{eq:occ} with $e_j$ and $\mathsf{Real}_t(x,y;e_j)$ for all $x,y\in F$, so Proposition~\ref{prop:slope} yields
\[
 |tD'(t)|\le \frac{64}{\theta(s)}(145e_j)B(t)=a_j B(t).
\]
This verifies $\mathsf V$.
\end{proof}

\Needspace{9\baselineskip}
\section{The contradiction and the fixed-time event}\label{sec:conclusion}

All three conditional estimates for a positive density of infinite cycles are
now in place: the resistance series $\mathsf R$ from Section~\ref{sec:closing},
the speed bound $\mathsf S$ from Section~\ref{sec:speed}, and the derivative
variation bound $\mathsf V$ from Section~\ref{sec:bands}. This section proves
in a short deterministic argument that $\mathsf R$, $\mathsf S$, and
$\mathsf V$ are mutually incompatible for a single sequence $K$, thereby
forcing $\theta(s)=0$ and establishing Theorem~\ref{thm:main} on the full
square lattice.

\Needspace{9\baselineskip}
\subsection{A deterministic incompatibility}\label{sub:conclusion-1}

\begin{lemma}[One step of the least envelope]\label{lem:envelope}
For any functions $D,B$ and sequence $K$ satisfying $\mathsf S,\mathsf V$ with witnesses $U,C,a$,
\[
 U_{j+2}\le(1+Ca_j)U_{j+1},\qquad
 \log U_{j+1}\le\log U_1+C\sum_{l<j}a_l .
\]
\end{lemma}
\begin{proof}
Fix $j\ge 0$ and put $x=2^{j+1}\ge 1$, so $2^{j+2}=2x$. Since $C\ge 1$, $a_j\ge 0$, and $U_{j+1}\ge 1$, we have $(1+Ca_j)U_{j+1}\ge U_{j+1}\ge 1$. To prove $U_{j+2}\le (1+Ca_j)U_{j+1}$, by leastness of the envelope $U_{j+2}$ it suffices to check $1+D(t)\le (1+Ca_j)U_{j+1}$ for every $t\in[1,2x]$.

If $t\in[1,x]$, then $1+D(t)\le U_{j+1}\le (1+Ca_j)U_{j+1}$ directly. Suppose instead that $t\in[x,2x]=[2^{j+1},2^{j+2}]$. For every $y\in[x,2x]$, $\mathsf V$ gives differentiability of $D$ at $y$ and $|yD'(y)|\le a_j B(y)$, while $\mathsf S$ at index $j+1$ gives $B(y)\le C U_{j+1}$. Since $y\ge x>0$,
\[
 |D'(y)|\le \frac{a_j B(y)}{y}\le \frac{Ca_j U_{j+1}}{x}.
\]
Applying the mean value inequality on $[x,t]$ (of length $t-x\le x$) gives
\[
 D(t)-D(x)\le |D(t)-D(x)|\le \frac{Ca_j U_{j+1}}{x}\cdot x=Ca_j U_{j+1}.
\]
Adding $1+D(x)\le U_{j+1}$ yields $1+D(t)\le (1+Ca_j)U_{j+1}$, establishing the one-step bound $U_{j+2}\le (1+Ca_j)U_{j+1}$.

Since $U_k\ge 1>0$ for every $k$, taking logarithms and using $\log(1+Ca_j)\le Ca_j$ gives
\[
 \log U_{j+2}\le \log U_{j+1}+\log(1+Ca_j)\le \log U_{j+1}+Ca_j .
\]
Summing this inequality over $l=0,1,\dots,j-1$ yields $\log U_{j+1}\le \log U_1+C\sum_{l<j}a_l$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[At most linear conductance]\label{prop:incompatible}
The properties $\mathsf R,\mathsf S,\mathsf V$ cannot hold simultaneously for the same $K,D,B$.
\end{proposition}
\begin{proof}
Suppose for contradiction that $\mathsf R,\mathsf S,\mathsf V$ hold simultaneously for $(K,D,B)$ with witnesses $U$, $C\ge 1$, and $(a_j)_{j\ge 0}$. Apply the budget condition \eqref{eq:budget} with $\varepsilon=1/(2C)>0$ to fix a constant $b\in\mathbb R$ independent of $i$. Put $M=2(\log C+\log U_1+Cb)$ and $A=e^M>0$.

For any integer $i\ge 0$, set $R=C U_{2i+1}$. Because $C\ge 1$ and $U_{2i+1}\ge 1$, we have $R\ge 1$. Moreover, for every $k\le i$ we have $2k\le 2i+1$, so $\mathsf S$ implies $K_k\le C U_{2i+1}=R$. Therefore \eqref{eq:budget} applies with $(i,R)$ and gives
\[
 C\sum_{l<2i} a_l\le Cb+C\cdot\frac{1}{2C}\bigl(\log(i+1)+\log R\bigr)
 =Cb+\tfrac12\log(i+1)+\tfrac12\log R .
\]
Combining this with Lemma~\ref{lem:envelope} at $j=2i$ yields
\[
 \log R=\log C+\log U_{2i+1}
 \le \log C+\log U_1+Cb+\tfrac12\log(i+1)+\tfrac12\log R .
\]
Subtracting $\frac12\log R$ and multiplying by $2$ gives $\log R\le M+\log(i+1)$, so
\[
 K_i\le R\le e^M(i+1)=A(i+1) \qquad (\forall i\ge 0).
\]
Since $K_i>0$ for all $i$ by $\mathsf R$, dividing by $A(i+1)K_i>0$ yields $1/(i+1)\le A/K_i$ for every $i\ge 0$. Because $\sum_{i=0}^\infty 1/(i+1)=\infty$, this contradicts $\sum_{i=0}^\infty 1/K_i<\infty$ in $\mathsf R$.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Assembly of the main theorem}\label{sub:conclusion-2}

\begin{proposition}[The common clock law has zero infinite-orbit mass]\label{prop:assembly}
For each fixed $s>0$, $\theta(s)=0$, the set of samples with an infinite cycle anywhere has measure zero and $p_s(a)\to0$.
\end{proposition}
\begin{proof}
Fix $s>0$. Suppose for contradiction that $\theta(s)>0$. Working with the common dyadic conductance sequence $K_i=2^i h_{2^i}$ and the geometric stopped moments $D(t),B(t)$ of Lemma~\ref{lem:series}:
\begin{itemize}
\item Theorem~\ref{thm:resistance} (via annular closing) yields $\mathsf R$: $K_i>0$ for all $i$ and $\sum_{i\ge 0} K_i^{-1}<\infty$;
\item Theorem~\ref{thm:speed} (combining $\mathsf R$ with the fast-crossing bridge of Theorem~\ref{thm:bridge}) yields $\mathsf S$ for the least envelope $U$;
\item Theorem~\ref{thm:variation} (combining $\mathsf R$, nested-return access in Theorem~\ref{thm:access}, uniform pair comparisons in Theorem~\ref{thm:paid}, local contractions in Theorem~\ref{thm:contract}, and the band ladder in Proposition~\ref{prop:tests}) yields $\mathsf V$.
\end{itemize}
By Proposition~\ref{prop:incompatible}, $\mathsf R,\mathsf S,\mathsf V$ cannot hold simultaneously for $(K,D,B)$. Since $\theta(s)\ge 0$, we conclude $\theta(s)=0$.

Because $\mathbb P_s$ is a probability measure, $\theta(s)=0$ implies $\mathbb P_s(\{\ell_0(\pi_s)=\infty\})=0$. For every site $x\in\mathbb Z^2$, the spatial equivariance established in the proof of Proposition~\ref{prop:limits} gives $\mathbb P_s(\{\ell_x(\pi_s)=\infty\})=\mathbb P_s(\{\ell_0(\pi_s)=\infty\})=0$. Taking the countable union over $x\in\mathbb Z^2$ yields
\[
 \mathbb P_s\bigl\{\exists x\in\mathbb Z^2:\ell_x(\pi_s)=\infty\bigr\}
 \le \sum_{x\in\mathbb Z^2}\mathbb P_s\bigl\{\ell_x(\pi_s)=\infty\bigr\}=0 .
\]
Finally, Proposition~\ref{prop:limits} gives $p_s(a)\to\theta(s)=0$ as $a\to\infty$ and completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\Needspace{9\baselineskip}
\section{Long-cycle mass and ranked lengths}\label{sec:publication}

Having proved the absence of infinite cycles on the plane in
Section~\ref{sec:conclusion}, we now deduce the finite-volume consequences on
centered square tori $\mathcal V_L$ of arbitrary diverging integer side length
$L+3$ at every fixed nonnegative time $s\ge 0$. Combining exact translation
invariance of the finite-torus permutation law (proved via conjugacy of ordered
bond words from Proposition~\ref{prop:words}) with the iterated plane limit of
Theorem~\ref{thm:main}, we show that the total fraction of vertices in cycles
longer than any diverging cutoff $a_L\to\infty$ vanishes in mean and in
probability (Theorem~\ref{thm:mass}), and hence every fixed ranked cycle
fraction $P_{L,i}$ converges to zero in probability (Theorem~\ref{thm:ranks}).

\Needspace{9\baselineskip}
\subsection{Translation through words}\label{sub:publication-1}

\begin{lemma}[Translation of the torus tail]\label{lem:vertex}
For all $s\in\mathbb R$, $L,k\in\mathbb N$ and $x\in \mathcal V_L$,
$\mathbb P_s(\ell_x(\pi_{s,L})>k)=p_{s,L}(k)$.
\end{lemma}
\begin{proof}
Fix $s\in\mathbb R$, $L,k\in\mathbb N$, and $x=(x_1,x_2)\in\mathcal V_L$. On each coordinate interval $[l_L,l_L+L+2]\cap\mathbb Z$ of length $L+3$ (Proposition~\ref{prop:geometry}), let $\mathrm{turn}_{L,a}$ denote the cyclic shift by $a\in\{0,\dots,L+3\}$ modulo $L+3$ inside the interval (fixing integers outside it). Choosing the nonnegative residues $a_1,a_2\in\{0,\dots,L+2\}$ corresponding to $x_1,x_2$, the product permutation $p=\mathrm{turn}_{L,a_1}\times\mathrm{turn}_{L,a_2}$ on $\mathbb Z^2$ satisfies $p(0)=x$, preserves $\mathcal V_L$, and commutes with the wrapped-endpoint map on every bond $e\in E_L$.

Define the induced bond bijection $\tilde p:e=(u,d)\mapsto(p(u),d)$, which maps $E_L$ bijectively onto $E_L$. For any finite word $w$ of bonds supported on $E_L$, write $T_L(w)$ for the product of the wrapped bond transpositions along $w$. Since $p$ preserves wrapped endpoints, $p\circ\mathrm{swap}(u,\mathrm{end}_L(e))=\mathrm{swap}(p(u),\mathrm{end}_L(\tilde p(e)))\circ p$ for every $e\in E_L$. Induction on the length of $w$ yields the conjugacy $p\circ T_L(w)=T_L(\tilde p(w))\circ p$, and iterating this identity shows that for every $u\in\mathbb Z^2$,
\[
 \ell_{p(u)}\bigl(T_L(\tilde p(w))\bigr)>k
 \quad\Longleftrightarrow\quad
 \ell_u\bigl(T_L(w)\bigr)>k .
\]

Now let $W=W_{E_L}(M)$ be the ordered bond word of Proposition~\ref{prop:words}. For any finite word $w$, the fiber $\{\omega:\tilde p(W(\omega))=w\}$ equals $\{\omega:W(\omega)=\tilde p^{-1}(w)\}$. If $w$ is supported on $E_L$, then so is $\tilde p^{-1}(w)$ with the same length $|w|$, so Proposition~\ref{prop:words} (which holds for all real $s$, including $s\le 0$) gives
\[
 \mathbb P_s\bigl(\tilde p(W)=w\bigr)
 =\mathbb P_s\bigl(W=\tilde p^{-1}(w)\bigr)
 =\mathbb P_s(W=w).
\]
If $w$ contains any bond outside $E_L$, then both fibers are empty because $W$ is supported on $E_L$ and $\tilde p(E_L)=E_L$. Summing over the countable disjoint collection of word fibers for any predicate $P$ on finite words therefore gives $\mathbb P_s(P(\tilde p(W)))=\mathbb P_s(P(W))$.

Finally, by Proposition~\ref{prop:words}, $\pi_{s,L}=T_L(W)$ on every sample. Taking $P(w)=\{\ell_x(T_L(w))>k\}$ and $u=0$ (so $p(0)=x$) yields
\[
\begin{aligned}
 \mathbb P_s\bigl(\ell_x(\pi_{s,L})>k\bigr)
 &=\mathbb P_s\bigl(\ell_x(T_L(W))>k\bigr)\\
 &=\mathbb P_s\bigl(\ell_{p(0)}(T_L(\tilde p(W)))>k\bigr)
 =\mathbb P_s\bigl(\ell_0(T_L(W))>k\bigr)
 =p_{s,L}(k),
\end{aligned}
\]
valid for all $s\in\mathbb R$ (including $s=0$).
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[Mass equals a tagged tail in expectation]\label{prop:mean}
For all $s\in\mathbb R$ and $L,k\in\mathbb N$, $H_L(k)$ is integrable and $\mathbb E_s H_L(k)=p_{s,L}(k)$.
\end{proposition}
\begin{proof}
By definition,
\[
 H_L(k)=\frac{1}{N_L}\sum_{x\in\mathcal V_L}\mathbf 1_{\{\ell_x(\pi_{s,L})>k\}},
\]
where $N_L=|\mathcal V_L|=(L+3)^2>0$. Each event $\{\ell_x(\pi_{s,L})>k\}$ is measurable (Lemma~\ref{lem:event}), so its indicator is integrable under $\mathbb P_s$ with expectation $\mathbb P_s(\ell_x(\pi_{s,L})>k)=p_{s,L}(k)$ by Lemma~\ref{lem:vertex}. Summing over the $N_L$ vertices of $\mathcal V_L$ and dividing by $N_L>0$ shows that $H_L(k)$ is integrable and $\mathbb E_s H_L(k)=p_{s,L}(k)$.
\end{proof}

\Needspace{9\baselineskip}
\subsection{A cutoff that need not increase monotonically}\label{sub:publication-2}

\begin{lemma}[A diverging cutoff]\label{lem:moving}
Let $s\ge0$ be fixed and $a:\mathbb N\to\mathbb N$ satisfy $a_L\to\infty$. Then $p_{s,L}(a_L)\to0$.
\end{lemma}
\begin{proof}
Since $p_{s,L}(a_L)\ge 0$ for every $L$, it suffices to show that for every $\delta>0$ we have $p_{s,L}(a_L)<\delta$ for all sufficiently large $L$. Fix $\delta>0$.

If $s=0$, take $k=1$; by Lemma~\ref{lem:event}, $p_{0,L}(1)=0<\delta$ for every $L\in\mathbb N$. If $s>0$, Theorem~\ref{thm:main} gives $\lim_{k\to\infty}p_s(k)=0$, so we can choose $k\in\mathbb N$ with $p_s(k)<\delta$; then $\lim_{L\to\infty}p_{s,L}(k)=p_s(k)$ (Theorem~\ref{thm:main}) ensures that $p_{s,L}(k)<\delta$ for all sufficiently large $L$.

In either case there is a fixed $k\in\mathbb N$ such that eventually $p_{s,L}(k)<\delta$. Because $a_L\to\infty$, eventually $a_L\ge k$ as well. Whenever $a_L\ge k$, we have $\{\ell_0(\pi_{s,L})>a_L\}\subset\{\ell_0(\pi_{s,L})>k\}$ and hence $0\le p_{s,L}(a_L)\le p_{s,L}(k)<\delta$. Therefore $p_{s,L}(a_L)\to 0$.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Vanishing total fraction in long cycles]\label{thm:mass}
Fix $s\ge0$ and any $a:\mathbb N\to\mathbb N$ with $a_L\to\infty$. For each $L$, $H_L(a_L)$ is integrable and
\[
 \lim_{L\to\infty}\mathbb E_s H_L(a_L)=0,\qquad
 \forall\varepsilon>0,\quad
 \lim_{L\to\infty}\mathbb P_s(H_L(a_L)\ge\varepsilon)=0 .
\]
\end{theorem}
\begin{proof}
For every $L\in\mathbb N$, Proposition~\ref{prop:mean} with $k=a_L$ shows that $H_L(a_L)$ is integrable and $\mathbb E_s H_L(a_L)=p_{s,L}(a_L)$. By Lemma~\ref{lem:moving}, $\lim_{L\to\infty}\mathbb E_s H_L(a_L)=\lim_{L\to\infty}p_{s,L}(a_L)=0$.

For any $\varepsilon>0$, since $H_L(a_L)\ge 0$ everywhere, Markov's inequality gives
\[
 0\le \mathbb P_s\bigl(H_L(a_L)\ge\varepsilon\bigr)\le \frac{1}{\varepsilon}\mathbb E_s H_L(a_L)\longrightarrow 0 \qquad (L\to\infty),
\]
establishing the probability limit.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[One ranked cycle pays its entire mass]\label{lem:witness}
For every real $s$, index $L$, sample, $i\ge1$ and integer $a\ge0$ with $a<b_{L,i}$, one has $P_{L,i}\le H_L(a)$.
\end{lemma}
\begin{proof}
Since $a\ge 0$ and $a<b_{L,i}$, the $i$-th ranked cycle length $b_{L,i}$ is strictly positive and therefore cannot be a zero-padded entry of the sorted cycle-length list $\mathbf b_L$ (Lemma~\ref{lem:partition}). Hence there exists a vertex $u\in\mathcal V_L$ whose cycle $C=C_L(\pi_{s,L},u)\subset\mathcal V_L$ has cardinality $|C|=b_{L,i}>a$.

Because $\pi_{s,L}$ is bijective and fixes $\mathcal V_L^c$, every vertex $v\in C$ has the same cycle $C_L(\pi_{s,L},v)=C$ of size $b_{L,i}>a$, so by Lemma~\ref{lem:partition} every $v\in C$ satisfies $\ell_v(\pi_{s,L})>a$. Thus $C\subset\{v\in\mathcal V_L:\ell_v(\pi_{s,L})>a\}$. Comparing cardinalities and dividing by $N_L>0$ gives
\[
 P_{L,i}=\frac{b_{L,i}}{N_L}=\frac{|C|}{N_L}\le \frac{|\{v\in\mathcal V_L:\ell_v(\pi_{s,L})>a\}|}{N_L}=H_L(a).
\]
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Ioffe--T\'oth, equation (10) in dimension two]\label{thm:ranks}
For stirring from the identity at fixed $s\ge0$, for every integer $i\ge1$ and every real $\varepsilon>0$,
\[
 \lim_{L\to\infty}\mathbb P_{s,L+3}\{P_{L,i}\ge\varepsilon\}=0.
\]
\end{theorem}
\begin{proof}
Fix $s\ge 0$, $i\ge 1$, and $\varepsilon>0$. Set $a_L=\lfloor\varepsilon N_L/2\rfloor\in\mathbb N$. Because $N_L=(L+3)^2\to\infty$ (Proposition~\ref{prop:geometry}) and $\varepsilon>0$, we have $a_L\to\infty$ as $L\to\infty$.

On any sample where $P_{L,i}=b_{L,i}/N_L\ge\varepsilon$, we have
\[
 a_L\le \frac{\varepsilon N_L}{2}<\varepsilon N_L\le b_{L,i},
\]
so $a_L<b_{L,i}$ strictly. Lemma~\ref{lem:witness} then gives $\varepsilon\le P_{L,i}\le H_L(a_L)$. Thus $\{P_{L,i}\ge\varepsilon\}\subset\{H_L(a_L)\ge\varepsilon\}$, and therefore
\[
 0\le \mathbb P_{s,L+3}\{P_{L,i}\ge\varepsilon\}
 \le \mathbb P_s\{H_L(a_L)\ge\varepsilon\}\longrightarrow 0 \qquad (L\to\infty)
\]
by Theorem~\ref{thm:mass}.
\end{proof}

\begin{remark}[Mean-square and bounded-$L^p$ corollary]\label{rem:lp}
Because $0\le P_{L,1}\le 1$ and the cycle partition $\mathcal P_L(\pi_{s,L})$ of $\mathcal V_L$ satisfies $\sum_{C\in\mathcal P_L(\pi_{s,L})}(|C|/N_L)^2\le P_{L,1}\sum_{C\in\mathcal P_L(\pi_{s,L})}|C|/N_L=P_{L,1}$, Theorem~\ref{thm:ranks} and bounded convergence immediately imply $\mathbb E_s[P_{L,1}^2]\le\mathbb E_s\sum_{C\in\mathcal P_L(\pi_{s,L})}(|C|/N_L)^2\to 0$ as $L\to\infty$ (and likewise $\mathbb E_s[P_{L,i}^p]\to 0$ and $\mathbb E_s[H_L(a_L)^p]\to 0$ for every $i\ge 1$, $p\in(0,\infty)$, and $a_L\to\infty$). This is an immediate paper corollary of Theorems~\ref{thm:mass} and~\ref{thm:ranks}, recorded for completeness rather than as an additional formal target.
\end{remark}

\appendix
\section{Formal verification}\label{sec:verification}

All four main theorems of this paper (Theorems~\ref{thm:main},
\ref{thm:model}, \ref{thm:mass}, and~\ref{thm:ranks}) and the entire
supporting proof chain have been independently machine-checked in Lean~4.36.0~\cite{Lean4}
against Mathlib~v4.36.0~\cite{Mathlib} using both the default Lean kernel and the independent
type-checker \texttt{con-ron}. The standalone formalization repository is
publicly available at
\url{https://github.com/takkyu2/square-interchange-lean} and permanently
archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25537138}. This
appendix documents the specification boundary, local build and two-kernel
verification measurements, and a compact module lookup table aligning the
paper sections with the formal source files.

\subsection{Scope of the comparison}\label{sub:verification-1}
The formalization is checked in Lean~4.36.0 against Mathlib~v4.36.0. The
independent specification file \texttt{Challenge.lean} imports only Mathlib,
and its four theorem slots are the sole intentional placeholders; none of the
proof modules imports \texttt{Challenge.lean}. The infinite-volume plane proof
terminates in \texttt{Solution.lean}, while the top-level entry point
\texttt{Toth/Publication.lean} imports \texttt{Solution.lean} and adds the
finite-volume and model-faithfulness results, covering the four targets
Theorems~\ref{thm:main}, \ref{thm:model}, \ref{thm:mass}, and~\ref{thm:ranks}.

\subsection{Recorded local checks}\label{sub:verification-2}
The local audit queried all 144 public statements together with nine
independent restatements, confirming that every proof depends only on the
standard foundational axioms \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}. The local proof inventory comprises 13,732 declarations
across 588 proof modules, while the full export checked by both the default
Lean kernel and \texttt{con-ron} also includes transitive library dependencies.

\begin{center}
\small
\begin{tabular*}{0.98\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Recorded quantity & Four targets & Earlier plane target\\
\midrule
Lean files & 591 & 590\\
Physical Lean lines & 87,995 & 87,372\\
Project size at build start & 3.68 MiB & 3.55 MiB\\
\texttt{Challenge.lean} lines & 268 & 156\\
\texttt{Solution.lean} lines & 1,401 & 1,401\\
Public theorem queries & 144 & 141\\
Local proof declarations & 13,732 & 13,628\\
\texttt{scripts/verify.sh} elapsed & 1102.17 s & 1011.61 s\\
Maximum RSS & 4.85 GiB & 5.16 GiB\\
\texttt{con-ron} export count & 59,877 & 56,032\\
Two-kernel comparison elapsed & 355.46 s & 211.55 s\\
Maximum RSS & 4.66 GiB & 5.74 GiB\\
\bottomrule
\end{tabular*}
\end{center}
The right-hand column records the earlier single-target specification, whose
156 lines remain an unchanged prefix of the expanded four-target file. Elapsed
times and maximum resident set sizes are local macOS measurements obtained with
\texttt{time -l} during a clean build using two workers with one Lean thread
each. The two-kernel check invoked \texttt{con-ron -\/-jobs=2 -\/-verified}
inside a macOS \texttt{sandbox-exec} wrapper; because the comparator's built-in
Linux sandbox is unavailable on macOS, it emitted a platform notice marking the
local run as untrusted, so the figures above are reported as local verification
measurements only.

\Needspace{14\baselineskip}
\subsection{Where to find the arguments}\label{sub:verification-3}
The module stems listed below are relative to \texttt{Toth/} (except for
\texttt{Solution}) and give the main entry points corresponding to each group
of sections.

\begin{center}
\small
\begin{tabular*}{0.98\linewidth}{@{\extracolsep{\fill}}l l@{}}
\toprule
Sections & Selected modules\\
\midrule
\ref{sec:opening}--\ref{sec:clocks} & \texttt{PeriodLaw, PeriodWords, TorusEdges, Stabilization}\\
\ref{sec:profiles}--\ref{sec:orbits} & \texttt{OnePeriod, ReaderLaw, ReaderTails, Divergence}\\
\ref{sec:switches}--\ref{sec:repair} & \texttt{Survey, PriceUnion, RegionPrice, RateFamily}\\
\ref{sec:tubes}--\ref{sec:closing} & \texttt{Coiled, Slim, Post, Annulus, Resistance}\\
\ref{sec:fast}--\ref{sec:speed} & \texttt{ShortConnection, FastPrices, Bridge, Speed}\\
\ref{sec:marks}--\ref{sec:uniform} & \texttt{MarkScore, RelayLaw, CarryPaths, UniformFees}\\
\ref{sec:levels}--\ref{sec:bands} & \texttt{UniformPairs, Cascade, Contractions, Budget}\\
\ref{sec:conclusion}--\ref{sec:publication} & \texttt{Critical, Translation, Solution, Publication}\\
\bottomrule
\end{tabular*}
\end{center}

\end{document}